\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,booktabs,array,tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hmargin=1.15in,vmargin=1.11in]{geometry}
\usepackage{etoolbox,afterpage}
\makeatletter
\patchcmd{\@setauthors}{\MakeUppercase{\authors}}{\normalfont\small\authors}{}{\PackageError{author}{The author block could not be set}{}}
\makeatother
\usepackage{refcount}
\usepackage[hidelinks,bookmarksnumbered,bookmarksdepth=3,linktocpage=true]{hyperref}
\hypersetup{pdftitle={Lusztig's conjectures for Coxeter groups of spherical rank three},pdfauthor={Yifeng Zhang}}
\allowdisplaybreaks[2]
\newcommand{\roomfor}[1]{\par
 \ifdim\pagetotal<\pagegoal
  \ifdim\dimexpr\pagegoal-\pagetotal\relax<#1\baselineskip\relax
    \newpage
  \fi
 \fi}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\newcommand{\HH}{\mathcal H}

\newcommand{\ba}{\mathbf a}

\newcommand{\spc}{\operatorname{sp}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexa}[1]{\href{https://hexagonmath.org/#1}{Hexagon:#1}}

\title[Lusztig's conjectures in spherical rank three]{Lusztig's conjectures for Coxeter groups\\of spherical rank three}
\author{Yifeng Zhang\\
School of Mathematical Sciences \\
South China Normal University \\
{\tt calvinz314159@gmail.com}}

\date{}
\begin{document}
\begin{abstract}
The spherical rank of a Coxeter system is the largest rank of a finite standard parabolic.
Lusztig's fifteen conjectures relate Kazhdan--Lusztig cells to the leading coefficients of products in the Hecke algebra.
We prove P1--P15 for positive integral weights in finite rank and spherical rank at most three.
For nonnegative ordered weights, spherical factors and two additional words determine the \(a\)-function, and every two-sided cell meets a finite standard parabolic.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}
Let $(W,S)$ be a Coxeter system with $S$ finite.
A subset $J\subseteq S$ is spherical if the standard parabolic $W_J$ it generates is finite. The spherical rank is the maximum of $|J|$ over such subsets.
It can be small even when $S$ is large.
An ordered weight $L$ assigns elements of a totally ordered abelian group to the simple generators, with equal values on conjugate generators.
In the canonical basis $\{C_w:w\in W\}$ of the Hecke algebra write $h_{x,y,z}$ for the coefficient of $C_z$ in $C_x C_y$.
Multiplication on the two sides defines the Kazhdan--Lusztig cells \cite{KL,LusztigBook}.
When it exists, the largest exponent among the $h_{x,y,z}$ for fixed $z$ is Lusztig's $\ba_L(z)$.
The conjectures P1--P15 of \cite[\S14.2]{LusztigBook} connect this degree with the trace, cell preorders, parabolic restriction and the leading ring.

For positive integral weights in finite rank, Chen and Hu \cite[Theorem~1.3]{CHbound} prove boundedness and Tang \cite[Theorem~1.1]{TangSharp} determines the sharp bound.
In equal parameters the Hodge theory of Elias and Williamson \cite{EW} supplies positivity.
In unequal parameters Xie treats complete graphs \cite{XieComplete} and Gao and Xie treat hyperbolic groups of ordinary rank three \cite{GaoXie}.
Guilhot describes the cells of affine Weyl groups of root rank two by means of factors in finite parabolics \cite{Guilhot}.
Guilhot and Parkinson prove P1--P15 for $\widetilde C_2$ and $\widetilde G_2$ using balanced representations and Plancherel measure \cite{GPC,GPG}.
At positive integral weights Tang proves P1--P15 for $B_n$, $\widetilde B_n$ and $\widetilde C_n$ \cite[Theorem~1]{TangP}, and for extended affine Weyl groups with weights invariant under the length-zero subgroup \cite[Theorem~1.1]{TangAff}.
For the two affine diagrams $\widetilde B_3$ and $\widetilde C_3$ we use Opdam's spectral decomposition \cite{OpdamSpectral,OpdamSupport} and the separation of central characters developed in \cite{TangAff} to determine individual degrees.
This also supplies the affine inputs to our induction.

Finding the value at an individual element requires both a lower bound from its factors and an upper bound on all products with that output.
Tang's pointwise estimates \cite[round~18]{TangArchive} give the lower bound from an intrinsic parabolic factor under the hypotheses recalled in Section~\ref{sub:starfunctional}.
Our argument uses parabolic induction \cite{GeckInd,GeckRelative}, degree detection \cite{SeriesII} and the reduction and two-dimensional results of \cite{SeriesV,SeriesVI}.
The new cases include diagrams on four and five generators with overlapping spherical triples.
We isolate two words on four generators whose contributions must be allowed in the degree calculation.
The variation of cells with the weights is the subject of Bonnaf\'e's semicontinuity conjectures \cite{BonSemi}.
For the relation to integral filtrations see \cite{ZS,ZFinite,ZAffine} in finite and affine types and \cite{SeriesIII,SeriesIV} for general finite-rank systems.

\begin{theorem}\label{th:overviewVII}
Suppose $S$ is finite and the spherical rank of $(W,S)$ is at most three.
At every positive integral weight, P1--P15 hold.
At every nonnegative ordered weight, $\ba_L(w)$ is the following maximum.
A factor of $w$ means a consecutive subword in some reduced expression of $w$, read as a group element.
Include the intrinsic degree $\ba_{L|_J}(h)$ of every factor $h\in W_J$ with $J$ spherical.
On each induced path with successive edge labels $4,3,4$ or $4,3,5$, number the vertices $0,1,2,3$ in that order and denote the weights by $a,b,b,c$.
Digits in a word denote simple generators.
On the path $4,3,4$ use both orientations. Include
\[
\begin{aligned}
  2a+2b+c &\quad\text{on }4,3,4\text{ for the word }0101210323,\\
  a+5b &\quad\text{on }4,3,5\text{ for the word }w_{\{1,2,3\}}12\,010,
\end{aligned}
\]
whenever the indicated word or its inverse is a factor.
Here $w_J$ is the longest element of $W_J$. In the second case $c=b$ and the displayed product is evaluated in $W$ before taking a reduced expression.

Every two-sided cell meets a finite standard parabolic, and
\[
   \ba_L(W)=\bigcup_{J\ \mathrm{spherical}}\ba_{L|_J}(W_J).
\]
Compare the linear pieces of these finite parabolic values and
include the coordinate hyperplanes and all sign images.
This gives a finite arrangement on whose facets the left,
right and two-sided partitions are constant.
Each partition refines on passage to a more generic incident facet, with integral filtrations of the corresponding cell modules.
\end{theorem}

Section~\ref{sec:pre} presents the parabolic tests and the finite and affine inputs.
Sections~\ref{sec:gramhigh} and~\ref{sec:paircomponents} control common inversions and diagrams with no irreducible spherical triple.
Sections~\ref{sec:threefive} and~\ref{sec:cyclefive} treat stars, complete bipartite diagrams, the affine chain and cycles.
Section~\ref{sec:stargram} incorporates the two additional words into the parabolic test.
Section~\ref{sec:fourpaths} completes the induction and proves the theorem.
The finite comparisons are given with the corresponding
root and degree estimates.

\section*{Declaration of AI use}
\begingroup\small
\interlinepenalty=10000
During the preparation of this work, OpenAI ChatGPT and Codex were used to assist with literature searches, proof drafting and revision, the development of computational checks, and manuscript preparation.
The computational methods and their verification records are identified in the text and the accompanying archive.
The author is responsible for the content of the submitted manuscript.
\par\endgroup

\section{Preliminary}\label{sec:pre}
\subsection{Weights, cells and their modules}\label{sub:weight}
Let $(W,S)$ be a Coxeter system, with $S$ finite unless a
reflection subgroup is under discussion. Write $m_{st}$ for
the order of $st$, $\ell$ for length, $\le$ for Bruhat order
and $W_K$ for the parabolic subgroup generated by $K\subset S$.
We call $K$ spherical if $W_K$ is finite and then
write $w_K$ for its longest element. A set is
$2$-spherical if every pair of its members is spherical.
In diagrams we draw an edge when the exponent is at
least three, and allow the label $\infty$.
The spherical rank
is the largest cardinality of a spherical subset of $S$. A dot
between factors indicates addition of lengths. A prefix, suffix
or factor is understood in a reduced expression, so $u$ is a
factor of $w$ if $w=x\cdot u\cdot y$ for some $x,y$. Write
$\mathcal L(w),\mathcal R(w)$ for its left and right descent
sets, given by the simple reflections decreasing length on the
respective sides. Every finite subgroup is contained in a
conjugate of a finite standard parabolic
\cite[Proposition~29]{Cass}. We use the exchange condition, the word property, parabolic
factorization and the following facts
\cite[Chs.~1--2]{BjBr}, \cite[\S1]{BonDyer}. A descent set
generates a finite parabolic, and the longest word of any
subset of the left descents is a prefix. The element $u$ is
shortest in $W_Ku$ precisely if it has no left descent in
$K$. If $u$ has none but $uq$ does for $q\in S$, then
$uq=pu$ for some $p\in K$ and $\ell(uq)=\ell(u)+1$.
Ordering by prefixes gives the right weak order.
Each pair $x,y$ has a greatest common prefix, denoted
$x\wedge y$, by \cite[Theorem~3.2.1]{BjBr}. We will
use one more descent observation of Xi
\cite[Lemma~2.2]{XiComplete}. If the three exponents
among distinct $r,s,t$ are at least three, an element
with reduced prefix $rs$ cannot have $t$ as a left
descent. One may take its parabolic prefix on the three
letters before applying the result.

For two further prefix tests use the geometric representation
\cite[\S\S5.3--5.6]{Humphreys}, \cite[\S2.1 and
Proposition~2.1]{HL}. Write $\alpha_s$ for its simple roots
of norm one, with $(\alpha_s,\alpha_t)=-c_{st}$ for $s\ne t$,
where $c_{st}=\cos(\pi/m_{st})$ and $c_{st}=1$ for infinite
exponent. The action is $s(\beta)=\beta-2(\beta,\alpha_s)\alpha_s$.
For any reduced expression $s_1\cdots s_k$ of $x$ the roots
$s_1\cdots s_{j-1}(\alpha_{s_j})$ form its inversion set $\operatorname{Inv}(x)$,
the positive roots taken to negative roots by $x^{-1}$.
For a positive root $\beta$ with reflection $s_\beta$,
$\ell(s_\beta x)>\ell(x)$ exactly when $x^{-1}\beta$
is positive, by the inversion criterion
\cite[\S5.7]{Humphreys}. We also use the finiteness
criterion in \cite[\S6.4]{Humphreys}. The standard
form is positive definite exactly in finite type.
In a triangle with one exponent two and the others
$m,k$ this means $1/m+1/k>1/2$, by the determinant.
Two roots in one inversion set have inner product greater than $-1$.
Indeed if their inner product is at most $-1$, their
nonnegative span contains infinitely many positive roots of
their dihedral subsystem \cite[\S1.3 and Example~2.1]{HLR}.
All would be inversions. In particular a prefix $rs$
excludes descent $t$ if $c_{st}+2c_{rs}c_{rt}\ge1$, by
pairing $r(\alpha_s)$ with $\alpha_t$. This includes Xi's
observation.

In the geometric representation each reflection
determines a pair of opposite roots, and the roots
in the span of the simple roots for $K$ are precisely
the roots of the subsystem on $K$
\cite[\S5]{Humphreys}. We recall the double coset
factorization \cite[Proposition~2.7 and
Corollary~2.8]{BKPST}. If $d$ has no left or right
descent in $K$, it is shortest in $W_K d W_K$. Put
$P'=K\cap d K d^{-1}$ and $R'=d^{-1}P'd$.
Then
\[
 W_K\cap d W_Kd^{-1}=W_{P'},\qquad
 W_K\cap d^{-1} W_Kd=W_{R'}.
\]
Each element of the double coset is uniquely
$u\cdot d\cdot v$ with $u,v\in W_K$ and $v$ shortest
in $W_{R'}v$. In particular $dv$ is shortest on
the left for $K$. We use also the inverse form of
this rule.

Let $\bar S$ be the set of $W$-conjugacy classes in $S$.
They are the components obtained by joining pairs with finite
odd exponent. Put $\Lambda=\Z[\bar S]$ as a free abelian
group, with basis elements $\bar s$. A weight $L$ is a
homomorphism from $\Lambda$ into a totally ordered abelian
group. Write $L(s)=L(\bar s)$ and extend to $W$ by adding
along a reduced word. Replace the target by the image
$\Gamma_L$ without changing the cells
\cite[Proposition~2.2]{BonSemi}. An integral weight takes
values in $\Z$. Positive and nonnegative refer to the values
on $S$, and the zero set is $\{s:L(s)=0\}$.

Put $A_L=\Z[\Gamma_L]$, now the group ring with monomials
$v^g$. The Hecke algebra $\HH_L$ has standard basis $T_w$,
length-additive products $T_xT_y=T_{xy}$, and
$T_s^2=1+(v^{L(s)}-v^{-L(s)})T_s$. The bar involution sends
$v^g$ to $v^{-g}$ and $T_w$ to $T_{w^{-1}}^{-1}$.
Use the bar-fixed basis
\[
       C_w=T_w+\sum_{y<w}p_{y,w}T_y,\qquad
       p_{y,w}\in\bigoplus_{g<0}\Z v^g,\qquad
       C_x C_y=\sum_z h_{x,y,z} C_z .
\]
This is the negative-power convention of
\cite[\S\S3--6]{LusztigBook}, \cite[\S1]{BonSemi}.
The $A_L$-linear anti-involution $*$ inverts indices of
either basis. The standard trace $\tau(T_w)=\delta_{w,1}$
satisfies $\tau(T_xT_y)=\delta_{x,y^{-1}}$.
Superscripts or subscripts specify the weight when necessary.

The left preorder $\leq_L$ is generated by $z\leq_L y$
if $h_{x,y,z}\ne0$ for some $x$. The subscript here denotes
the side. Use $\leq_R$ for right multiplication and
$\leq_{LR}$ for the preorder generated by both. One may
use simple generators, since they generate the algebra.
Mutual reachability defines the left, right and two-sided
cells. Write $\sim_\bullet^X$ for the equivalence at weight
$X$, with $\bullet=L,R,LR$. A lower set contains all
predecessors of its members. Its span is an ideal on the
chosen side. For a cell $E$ the module $V_E^X$ is the
quotient of its weak lower span by its strict lower span.
It has basis indexed by $E$. A two-sided section carries
two actions and an internal multiplication. Augmentation
$v^g\mapsto1$ gives the group ring $\Z W$ and the integral
module $\widehat V_E^X$. See \cite[\S8]{LusztigBook} and
\cite[\S2]{BonSemi}.

Leading words give $x\cdot y\le_R x$ and $x\cdot y\le_L y$.
Suppose $L$ is positive. We recall the right cover formula
\cite[(2.2)]{SeriesII}. For $ys<y<w<ws$ with
$\ell(w)=\ell(y)+1$, put $c=L(w)-L(y)$. Then
\begin{equation}\label{eq:covercoef}
 [C_y](C_w C_s)=
 \begin{cases}
  0& L(s)<c,\\
  1& L(s)=c,\\
  v^{L(s)-c}+v^{c-L(s)}& L(s)>c .
 \end{cases}
\end{equation}
The left version follows by inversion.
More generally, when
$sy>y$ and all weights are positive, the top term
in $C_sC_y$ is $C_{sy}$. The only other terms have
indices $z<y$ with $sz<z$. In descending Bruhat order
the coefficient $M^s_{z,y}$ is the unique bar-fixed
polynomial with the same nonnegative part as
\begin{equation}\label{eq:Msimple}
       v^{L(s)}p_{z,y}-
       \sum_{\substack{z<t<y\\st<t}} M^s_{t,y}p_{z,t}
\end{equation}
by \cite[\S6, in particular Proposition~6.4]{LusztigBook}. Each constant term
is used once in completing the polynomial by bar.
The exponents of $M^s_{z,y}$ are strictly between
$-L(s)$ and $L(s)$, by this rule and descending
induction, as in \cite[Proposition~6.4]{LusztigBook}.
By \cite[\S\S4--5]{LusztigBook} the recursion for $p_{z,w}$
uses only bar coefficients within $[z,w]$. For a simple reflection $s$ we have $C_s=T_s+v^{-L(s)}$ at positive weights,
and for $sx<x$ we have $C_sC_x=(v^{L(s)}+v^{-L(s)})C_x$
\cite[\S6]{LusztigBook}.

At positive weights the right descent set is constant on a left cell
\cite[\S8.6]{LusztigBook}. Changing signs on any set of
weight classes gives an isomorphism $T'_s\mapsto\epsilon_s T_s$,
where $\epsilon_s=-1$ on the changed classes and $1$ elsewhere.
It takes $C'_w$ to $\epsilon_w C_w$ for the resulting sign
character and commutes with $*$. Thus the preorders are
unchanged, and one twists each external action accordingly
\cite[Proposition~2.4 and Corollary~2.5]{BonSemi}.

\subsection{Arrangements and specialization}\label{sub:arr}
A finite rational arrangement is given by nonzero forms
$\lambda\in\Lambda$, up to proportionality, and is
\emph{complete} if it includes the coordinate forms.
A facet prescribes all their signs. A chamber has no zero
signs. A facet $F$ is incident to a facet $F'$ on its
boundary side, written $F\subseteq\overline{F'}$, if the
signs on $F$ are obtained from those on $F'$ by allowing
some signs to become zero. For a complete arrangement the set
$I_F=\{s\in S:X(s)=0\}$ is independent of $X\in F$.
Put $W_F=\langle I_F\rangle$. Write $\operatorname{tr}^{F}_\bullet$
for the translation equivalence of $W_F$ on the left, right
or both sides. The join $\vee$ of equivalences is the
equivalence generated by their union.

We use the ordered-weight form of Bonnaf\'e's conjectures
\cite[\S\S3.B--3.E, 4]{BonSemi}. Conjecture~A asks for a
finite complete arrangement satisfying the following for
each side.
\begin{enumerate}
\item[(a)] The partition is fixed on every facet $F$, defining
$\sim_\bullet^F$.
\item[(b)] With $C$ ranging over the incident chambers one has
\begin{equation}\label{eq:join}
          {\sim_\bullet^F}
          =\operatorname{tr}^{F}_\bullet\ \vee\
                 \bigvee_{F\subseteq\overline C}{\sim_\bullet^C}.
\end{equation}
\end{enumerate}
The inclusion from right to left in~\eqref{eq:join} is
called refinement here. The converse is generation.
When A holds, the smallest such arrangement is the essential
arrangement \cite[Proposition~3.11]{BonSemi}. Conjecture~B
uses this arrangement. Fix a cell $E$ on $F$ and a weight
in one incident chamber. The chamber cells in $E$ are to be
grouped in finitely many blocks with smaller cells placed in
the same or earlier blocks. The integral module of $E$ should
have a filtration whose sections are the direct sums of the
chamber modules in these blocks. A positive-domain statement
uses only strictly positive weights, so the translations in
\eqref{eq:join} are trivial.

\begin{lemma}[Finite sign tests {\cite[Lemma~2.1]{SeriesII}}]\label{lem:sign}
The signs of finitely many lattice elements at an ordered
weight are realized by an integral weight. At bounded
input lengths the canonical columns, the inverses of the
transition matrices, the products and all comparisons
between their exponents are determined by a finite list
of such tests.
\end{lemma}

The sign realization is also \cite[Lemma~2.2]{ZS}.
The extension to products follows by triangularity as
in \cite[Lemma~2.2]{ZFinite}.

A weak specialization $Y\to X$ is a homomorphism
$\psi:\Gamma_Y\to\Gamma_X$ preserving nonnegativity with
$\psi Y=X$. Extension along $v^g\mapsto v^{\psi g}$,
denoted by $\spc$, identifies the standard bases. One has
\begin{equation}\label{eq:trans}
       \spc(C_w^Y)=C_w^X+\sum_{z<w}n_{zw}C_z^X,\qquad
                              n_{zw}\in\Z .
\end{equation}
Indeed both triangular changes have nonpositive exponents,
and bar invariance of the resulting entries forces exponent
zero. See \cite[Lemma~5.1]{ZS}, \cite[Lemma~2.1]{ZFinite}
and \cite[(2.1)]{ZAffine} for this comparison, also in the
dagger convention. The lexicographic lift $(X,Y)$ has
$X$ as first coordinate and specializes weakly to $X$.
We will also use the description of orders in
\cite[Appendix~A, Proposition~A.6]{BonSemi}. On a
finite-rank lattice any weight is equivalent, after
identifying the image as an ordered group, to a finite
lexicographic list of real linear forms. Each successive
form is needed only on the common kernel of the preceding
ones and may be extended to the whole space. The length
of the list is at most the rank of the lattice.

\subsection{The leading ring and the integral hypothesis}\label{sub:properties}
For $p\in A_L$ let $\deg p$ be its largest exponent, with
$\deg0=-\infty$. Write $[v^g]p$ for its coefficient at $g$.
Chen and Hu \cite[Theorems~1.3--1.5, (1.2)--(1.3)]{CHbound}
give a uniform bound, depending only on $(W,S)$, for the
number of times a descent can be retained in the standard
basis expansion along a reduced word. In particular integral
weights have a finite degree bound, also at zero coordinates
where a retention gives zero. In
\cite[Theorem~B.1 and (B.2)]{CHbound} the proof assigns
to a path of the standard product $T_xT_y$ ending at
$z$ a set of positive roots made negative by both $y$
and $z$. In our convention this set is contained in
$\operatorname{Inv}(y^{-1})\cap\operatorname{Inv}(z^{-1})$.
Distinct roots in it have pairings of absolute value
less than one.
The negative triangular
changes of basis preserve a global upper bound. For integral
weights put
\[
 \ba_L(z)=\max_{x,y}\deg h_{x,y,z},\qquad
 \Delta_L(z)=-\deg\tau(C_z),\qquad
 \gamma_{x,y,z^{-1}}=[v^{\ba_L(z)}]h_{x,y,z}.
\]
Thus $\Delta$ may be infinite, and $\ba\ge0$ by $h_{1,z,z}=1$.
At ordered weights we use the same definition of $\ba$
when the maximum exists. An index $d$ is distinguished if
$\ba(d)=\Delta(d)$, and then
$n_d=[v^{-\ba(d)}]\tau(C_d)$.

By the \emph{integral hypothesis} on a zero set we mean that
every nonnegative integral weight with that zero set has the
following properties. We list the exact inputs so that the
statements for general systems are conditional only where
indicated.
\begin{enumerate}
\item[(H1)] One has $\ba\le\Delta$. The value weakly increases
on moving down the two-sided preorder. A comparison at equal
value on any side implies equivalence on that side.
\item[(H2)] The leading product
$t_xt_y=\sum_z\gamma_{x,y,z^{-1}}t_z$ on
$J=\bigoplus_w\Z t_w$ is associative, with $t_w^*=t_{w^{-1}}$.
A nonzero summand requires $x,y,z$ in one two-sided cell,
$z\sim_L y$, $z\sim_R x$ and $x\sim_L y^{-1}$.
\item[(H3)] Each left cell $D$ contains a unique distinguished
element $d$, with $d=d^{-1}$ and $n_d=\pm1$. The idempotent
$f_D=n_dt_d$ selects $D$ by right multiplication and $D^{-1}$
by left multiplication. The trace $\tau_J$ given by $n_d$ on
$t_d$ for distinguished $d$ and zero on other basis elements
satisfies $\tau_J(t_x^*t_y)=\delta_{xy}$.
\item[(H4)] On a level of $\ba$, every coefficient operator
of the left action commutes with every coefficient operator
of the right action. Here the actions are on the quotient
of the span of indices of value at least that level by the
span of those of strictly larger value.
\end{enumerate}
These are the usual consequences of Lusztig's P1--P15
\cite[\S\S14,18]{LusztigBook}. In particular (H3) uses
P2, P3, P5--P7 and P13, with no global unit required.
Under P4, (H4) is equivalent to P15 with independent
parameters \cite[\S14.2]{LusztigBook}, as in
\cite[\S2.3]{SeriesII}. Indeed, if the endpoints have
equal value, P4 forces each contributing intermediate index
to have that value. Taking coefficients in the two parameters
separately gives (H4), and summing gives P15. The
reformulation in \cite[\S14.15]{LusztigBook} assumes
P9 and P10 as well. Compare \cite[\S2]{Giso},
\cite[Proposition~2.3]{ZFinite} and \cite[\S2]{ZAffine}.
For the weaker hypotheses used below, P1 and P4 refer
just to the first two statements of (H1), and P7 to
cyclic symmetry of $\gamma$. Property P2 says that
$\gamma_{x,y,d}\ne0$ for distinguished $d$ requires
$x=y^{-1}$. We use these labels also at
zero or signed weights with the same formulas.
In the numbering of \cite[\S14.2]{LusztigBook}, P9
and P11 require that a comparison at equal value
give equivalence on the left and on both sides,
respectively. P13 requires a unique distinguished
$d$ in each left cell and $\gamma_{x^{-1},x,d}\ne0$
for every $x$ of that cell.
For completeness, P3 requires, for every $y$, a unique
distinguished $d$ with $\gamma_{y^{-1},y,d}\ne0$.
In that case P5 gives $\gamma_{y^{-1},y,d}=n_d=\pm1$.
Property P6 gives $d^2=1$. The three left cell
relations of P8 follow by cycling $x\sim_L y^{-1}$ for a
nonzero $\gamma_{x,y,z}$. P10 is the right version of P9.
P12 identifies the value on a standard parabolic with the
intrinsic value, and P14 gives $x\sim_{LR}x^{-1}$.

Write $J[e]$ for the span of the indices of value $e$.
Throughout, (T) means that the maxima exist, P1 and P4
hold and the leading coefficients have cyclic symmetry.
Under (T) the leading product is associative, with the
support in (H2) and the trace
$\tau_J(t_z)=[v^{-\ba(z)}]\tau(C_z)$ satisfying
\begin{equation}\label{eq:weakorth}
            \tau_J(t_x^*t_y)=\delta_{xy}.
\end{equation}
See \cite[\S4.1]{SeriesII}, following the quotient argument
of \cite[Lemmas~3.6--3.7]{XieComplete}. Under (T) and P15,
the connected components of the graphs of nonzero left
and right leading multiplication are the respective cells.
Equal-value comparisons give equivalences on each side.
Adding P2 gives (H1)--(H4)
\cite[Proposition~4.9 and Corollary~4.10]{SeriesII}.

For type $A$ at positive weight we use the description in
\cite[Corollary~5.6 and Theorem~5.10]{GeckMurphy}.
Row insertion of a permutation in one-line notation
gives its insertion and recording tableaux. In each
row replace the first entry larger than the incoming
letter, inserting the displaced entry into the next
row. Append at the end if there is no larger entry,
and record the step in the new box. A two-sided
cell is specified by the shape, a left cell by the
recording tableau and a right cell by the insertion
tableau. For shape $\lambda$ at common weight $b>0$
the value is $b\sum_i(i-1)\lambda_i$. Indeed Geck uses
the conjugate shape, and the longest element of the
Young subgroup with block sizes $\lambda'_j$ has length
$\sum_j\binom{\lambda'_j}{2}=\sum_i(i-1)\lambda_i$.
The distinguished elements are the involutions.
Within a shape the leading basis multiplies as matrix
units with these row and column indices, up to the
sign of the intermediate distinguished element.
For permutations the lengths of the first row and
first column are the maximum lengths of increasing
and decreasing subsequences, respectively
\cite{Schensted}.

We will use the finite classification
\cite[Ch.~2]{Humphreys}, in particular the irreducible
spherical triples $A_3,B_3,H_3$. At a common positive
weight $b$ the seven two-sided cells of $H_3$ have values
$0,b,2b,3b,5b,6b,15b$ and respective sizes
$1,18,25,32,25,18,1$ by \cite[\S8, type $H_3$]{MMMTZ}
and \cite[Example~5.1, (5.1), arXiv~v3]{RT}.
Every coatom of the longest element $w_0$ in $H_3$ has
value $6b$. Indeed $w_0$ is central since conjugation by
$w_0$ acts on the labelled diagram. For adjacent simple
generators $i,j$, the element $z=w_0ij$ is right equivalent
to $w_0i$ and left equivalent to $w_0j$. The returning
coefficients are both one by \eqref{eq:covercoef}, since
$i$ is a right descent of $z$ and $j$ a left descent.
The diagram is connected, so all coatoms have the same
value. Every element different from $w_0$ has a right
ascent $i$ and is a suffix of $w_0i$. Thus the common
value is the largest one below $15b$ by finite P4.

On a triple braid, say $m_{st}=3$, the right elementary
star moves between $xs$ and $xst$ when $x$ has neither
right descent, and between $xt$ and $xts$ under the same
condition. A dot product with a simple letter increasing
length gives the increasing move. Inversion gives the left
moves. At positive weights a right star stays within a
right cell and preserves left equivalence, by
\cite[arXiv~v1, Theorem~6.2, Example~6.3, (6.4) and Corollary~6.5]{BGVogan}.
Inversion interchanges the two sides. For the original
star operation see \cite[\S4]{KL}. For the preorder
statement and a counterexample when the two star letters
have weight zero, see \cite[Lemma~10.4 and the following example]{ZOrder}.

For later root estimates we recall Moreau's decomposition
\cite[p.~274]{Moreau}. In a Euclidean space let $C$ be a
closed convex cone, with polar $N$ given by $(v,c)\le0$
for all $c\in C$. If $u_C,u_N$ are the nearest points to
$u$ in these cones, then $u=u_C+u_N$ and $(u_C,u_N)=0$.

\subsection{Induction from a standard parabolic}\label{sub:parind}

Let $K\subseteq S$. Write $W^K$ for the shortest
representatives of the cosets $wW_K$, and $\HH_K$ for the
Hecke algebra of $W_K$ over the ambient coefficient ring.
The canonical basis restricts to $\HH_K$. We use Geck's parabolic
induction theorem \cite{GeckInd},
\cite[Proposition~3.2, Corollary~3.5 and
Theorem~3.6]{GeckRelative}. For a left cell $D$ in $W_K$
the induced module $\HH_L\otimes_{\HH_K}V_D^L$ is a
subquotient of the regular module with canonical basis
indexed by $xb$, $x\in W^K$, $b\in D$. In this quotient,
for $\bar C_b$ the class of $C_b$ in $V_D^L$, one has
\begin{equation}\label{eq:induce}
 T_x\otimes\bar C_b
 =\bar C_{xb}+\sum_{\substack{y\in W^K,\ \ell(y)<\ell(x)\\c\in D}}
            a_{yc}\bar C_{yc},\qquad \deg a_{yc}<0 .
\end{equation}

The zero-weight extension is
\cite[\S2.7, (2.8)]{SeriesII}. In particular the
parabolic equivalences lift by induction, the one-sided
partitions restrict by intersection, and the parabolic prefix map
$\pi_K(w)$, with $\pi_K(w)^{-1}w$ shortest modulo $W_K$
on the left, preserves the right preorder. Invert to
obtain the suffix map $\rho_K$ and the left preorder.
For spherical $K$ at positive weights,
$C_{w_K}=\sum_{y\in W_K}v^{L(y)-L(w_K)}T_y$, and
$C_{w_K}\HH_L$ has canonical basis indexed by words
starting with $w_K$ \cite[\S\S8,12]{LusztigBook}.

\subsection{Zero weights}\label{sub:zero}
Suppose $L$ vanishes exactly on $I$ and is positive elsewhere.
Let $G=W_I$,
$\widetilde S=\{gsg^{-1}:g\in G,\ s\in S\setminus I\}$ and
$\widetilde W=\langle\widetilde S\rangle$. By
\cite[Theorems~1.1, 1.8 and Corollaries~1.3--1.4]{BonDyer},
$(\widetilde W,\widetilde S)$ is a Coxeter system and
$W=\widetilde W\rtimes G$. Its weight at $gsg^{-1}$ is
$L(s)$. In this Coxeter system we can use the
positive roots of the original representation whose
reflections belong to $\widetilde W$. The simple
roots are $g\alpha_s$ for $g\in G$, $s\notin I$.
In particular positivity and inversions for these
roots can be read in the original representation
\cite[Theorems~1.1, 3.6 and Lemma~3.5]{BonDyer}.
In $w=xg$ with $x\in\widetilde W$ and $g\in G$,
$\widetilde\ell(x)$ counts the letters outside $I$ in any
reduced expression of $w$. We recall the matrix rule. For
$gsg^{-1},hth^{-1}$ use a shortest representative $v$ of
\[
  W_{I\cap s^\perp}g^{-1}h W_{I\cap t^\perp},\qquad
    s^\perp=\{q\in S:m_{qs}=2\}.
\]
For $s\ne t$ the exponent is $m_{st}$ if $v=1$ and $\infty$
otherwise. For $s=t$ the generators agree if $v=1$.
Otherwise the exponent is $m_{su}/2$ if $v=u\in I$ and
$\infty$ if $\ell(v)>1$, with $\infty/2=\infty$.

Bonnaf\'e \cite[Proposition~2.10 and Corollary~2.13]{BonSemi}
identifies the Hecke algebra with the corresponding crossed
product. For $x,y\in\widetilde W$ and $g,h\in G$ one has
\begin{equation}\label{eq:zero}
 C_{xg}=\widetilde C_x T_g,\qquad
 C_{xg} C_{yh}=\sum_z\widetilde h_{x,gyg^{-1},z} C_{zgh}.
\end{equation}
The left, right and two-sided cells are respectively
$G\widetilde D$, $\widetilde D G$ and $G\widetilde D G$,
taking a cell $\widetilde D$ on the corresponding side.

Here is the resulting transfer of the integral hypothesis,
as in \cite[\S2]{ZFinite}. If the positive system satisfies
(H1)--(H4), then $\ba(xg)=\widetilde{\ba}(x)$ by
\eqref{eq:zero}, and the trace vanishes off the identity
group component. Comparisons are comparisons in the positive
system up to the action of $G$. Thus (H1) follows. The leading
ring is $\widetilde J\rtimes G$, with trace supported on
$\widetilde J[1_G]$, where $[1_G]$ denotes the identity
component of this crossed product. The idempotent of
$G\widetilde D$ is the original idempotent of $\widetilde D$
in that component. This proves (H2)--(H3). In a triple product
with inputs $xg,yh,uk$, both orders in (H4) give the positive
comparison with inputs $x,gyg^{-1},(gh)u(gh)^{-1}$ and group
component $ghk$. Thus (H4) holds as well.

\subsection{Positive factor formulas}\label{sub:markers}
We specify the cell descriptions used in the examples and
applications. A complete Coxeter graph here means
$m_{st}\ge3$ for all distinct $s,t$, allowing $\infty$.
A right-angled system has off-diagonal exponents $2,\infty$.
For a positive ordered weight call each spherical longest
element $w_K$ \emph{active}, with $F_L(w_K)=L(w_K)$.
This includes $1$ and the simple letters. If $m_{st}=2k\ge4$
is finite and $L(s)>L(t)$, also declare the alternating
word $d=tw_{\{s,t\}}$ of length $2k-1$ active, with
\[
        F_L(d)=L(s)+(k-1)(L(s)-L(t)).
\]
It begins and ends with $s$. In a right-angled system the
active elements are exactly the longest elements on
sets of mutually commuting letters, called cliques.
In a complete graph or an irreducible
infinite nonaffine system of rank three, finite standard
parabolics have rank at most two.

\begin{proposition}[Xie and Gao--Xie]\label{prop:factor}
For a complete graph, a right-angled system or an irreducible
infinite nonaffine system of rank three, the integral hypothesis
holds at positive weights. At positive integral weights one has
\begin{equation}\label{eq:factors}
 \ba_L(w)=\max\{F_L(d):d\text{ active and a factor of }w\}.
\end{equation}
Each right cell has a unique shortest member $h$, a prefix of
every member. All its proper prefixes have strictly smaller
value, and $h$ ends in an active $d$ attaining its value.
Right cells are the connected components of the graph of
right simple steps at constant value. For complete graphs
each level is a single two-sided cell.
\end{proposition}
For complete graphs use
\cite[Theorems~6.13, 7.3 and~8.2]{XieComplete}.
For right-angled systems apply
\cite[Theorems~9.5--9.6 and B.1]{XieComplete},
using Theorem~B.1 on every standard parabolic.
In rank three \cite[Theorem~9.1]{GaoXie} gives P1--P15.
We use the cell formula of
\cite[\S3 and Theorem~9.2(1)--(3)]{GaoXie} only for
$S=\{r,s,t\}$ with $m_{rt}=2$ and
$1/m_{rs}+1/m_{st}<1/2$, where $1/\infty=0$.
For the shortest prefixes and the extension to positive
ordered weights see \cite[Proposition~2.2 and the
paragraph following Example~3.3]{SeriesII}.

\subsection{Finite parabolics and affine Weyl groups}\label{sub:affinput}

In finite type we use
\cite[\S15]{LusztigBook}, \cite{EW},
\cite[Propositions~5.1--5.2]{Giso} and
\cite[Theorem~4.1]{TangP} for the positive integral hypothesis.
For rank at most three one can instead use
\cite[Theorem~9.1]{GaoXie}, including the finite
case $B_3$ discussed in \cite[\S25.1.A]{BonBook}.

For an irreducible finite factor with two weight classes
write $a,b$ for the simple values. The positive essential
walls in $B_n$ are $b=ja$ for $1\le j<n$, with $b$ the
end parameter \cite[Theorem~4.9]{ZS}. In $F_4$ they are
$b=a$, $b=2a$ and $a=2b$ \cite[Theorem~5.4]{BonSemi}.
In $I_2(2k)$ only $b=a$ occurs
\cite[Proposition~5.1]{BonSemi}, in agreement with $B_2$.
A one-class factor has no positive wall. The full
arrangements include the coordinates and all sign images.

The finite partition and integral conclusions A and B are
assembled in \cite[Table~1 and Corollary~4.4]{ZFinite}.
Left cells restrict to left cells by nonempty intersection
with a standard parabolic
\cite{GeckInd,GeckRelative}, \cite[Remark~3.13]{BonSemi}.

We also recall the finite character formula. For a positive
integral weight write $s_\chi$ for the Schur element of a
generic simple character $\chi$, normalized by
$\tau=\sum_\chi s_\chi^{-1}\chi$ over a splitting field.
Identify characters by deformation at $v=1$. For any constituent
of a left cell module in our $C$ convention the cell value is
$\tfrac12\deg_v s_\chi$. In the convention obtained by
$T_s\mapsto-T_s^{-1}$ one uses the sign twist, or equivalently
minus half the least exponent. See
\cite[\S\S20.6, 20.10--20.11]{LusztigBook},
\cite[\S4]{TangP} and \cite[\S4.1]{TangAff}.
For $F_4$ these latter values are linear on the chambers
defined by the three walls above, by \cite[Table~1]{Giso}.
For $B_n$ use the product of Chlouveraki and Jacon
\cite[Theorem~3.2]{CJ} with $q=v^{2a}$ and parameters
$v^{2b},-1$. In a label consisting of two partitions of
total size $n$, the only mixed factors have degrees determined
by $ah\pm b$, where
\[
 h=\lambda_i-i+\mu'_j-j+1,\qquad (i,j)\in\lambda .
\]
Here $\lambda,\mu$ are the two partitions in either order
and $\mu'_j$ is the height of column $j$. In particular
$1-n\le h\le n-1$, by $i,j\ge1$, $j\le\lambda_i$ and
$\lambda_i+\mu'_j\le n$. Thus both extreme degrees are
linear on those same chambers.

For an irreducible affine Weyl group we take the Coxeter
group itself. Write
\[
           W=\mathcal T\rtimes W_0,\qquad m=|W_0|,
\]
where $\mathcal T$ is the translation lattice and $W_0$
the finite Weyl group. In the Euclidean realization a word
traces a gallery of alcoves, the components cut out by the
reflecting hyperplanes. Starting at the fundamental alcove,
successive prefixes give the successive alcoves. A gallery
is reduced precisely when it crosses no hyperplane twice.
Use a reduced crystallographic root system $\Phi$ such that
$\mathcal T=Q^\vee$ is its coroot lattice. Write $\Phi^+$
for the positive roots, $\alpha_i$ for the simple roots and
$\varpi_i^\vee$ for the dual basis of fundamental coweights.
The hyperplanes are $H_{\alpha,j}=\{x:\alpha(x)=j\}$,
$\alpha\in\Phi^+$, $j\in\Z$. We use the left action on alcoves,
writing $\mathfrak a$ for the fundamental one, on which every
positive root lies between zero and one. Length counts the
hyperplanes separating $\mathfrak a$ and $w\mathfrak a$.
In particular, for translation $t_\lambda$ by $\lambda$
one has $\ell(t_\lambda)=\sum_{\alpha\in\Phi^+}|\alpha(\lambda)|$.
This length is invariant under conjugation. See
\cite[\S\S1.11--1.16]{LusztigBook},
\cite[Ch.~4]{Humphreys} and \cite[(1.17)]{Sol}.

For $\widetilde C_2$ and $\widetilde G_2$ we use the proofs
of P1--P15 at positive integral weights in
\cite[arXiv~v2, \S7.7]{GPC} and
\cite[arXiv~v5, Theorem~8.12 and \S9]{GPG} and the partitions of
\cite[Theorems~5.2 and~5.4]{Guilhot}. For equal positive
weights we use \cite[\S15]{LusztigBook} with \cite{EW,CHbound}.
The transition to ordered weights for the two unequal affine
systems of root rank two is also given in \cite[Lemma~6.2]{ZAffine}.
For $\widetilde B_3$ and $\widetilde C_3$ we give the
specific spectral and factor arguments we need in
Sections~\ref{sub:affaltspec}--\ref{sub:aff434}.
Compare \cite[Theorem~1.1]{TangAff} for the properties
in arbitrary affine type.

We spell out the connected-component formulation of
\cite[Conjecture~3.3 and Remark~5.6]{Guilhot}, including
its proposed extension to infinite Coxeter groups. At positive
integral weights let
\begin{equation}\label{eq:Gmax}
 m_L(w)=\max\{\ba_{L|_K}(d):d\in W_K,\ W_K\text{ finite},
                             \ d\text{ a factor of }w\}.
\end{equation}
The two-sided cells should be the connected components
of its fibres under left and right simple steps, and the
left cells the components under left steps alone. For
$\widetilde C_2$ and $\widetilde G_2$ this is
\cite[Theorems~5.1 and 5.3]{Guilhot}. With P12 and (H1)
it gives $\ba_L=m_L$. Indeed, an attaining factor $d$
has $m_L(d)=m_L(w)$ by inclusion of factors, and deleting
the parts around it stays in this fibre. Thus $w$ and $d$
are in one two-sided cell and P12 computes its value.
In particular the formula~\eqref{eq:factors} applies
to these two affine groups, by the dihedral calculation
\cite[Table~1]{Guilhot}. The value formula extends to
ordered positive weights by Lemma~\ref{lem:sign} and
the degree detection theorem recalled in Section~\ref{sub:prior}.

For affine type $\widetilde A_{n-1}$ with $3\le n\le5$
we shall use the following consequence of Shi's results.
At equal positive weights the two-sided order is the
reverse dominance order on partitions of $n$
\cite[Theorem~B]{ShiOrder}, \cite[(3.4.1)]{ShiCounter}.
Dominance compares all successive partial sums of the
parts. By \cite[Statement~4.5 and Theorem~4.8]{ShiCounter}
the two-sided cell of a word is the greatest lower bound
of the cells of its factors $w_I$ that are longest elements
of finite standard parabolics.
For these three values of $n$ dominance is a total
order by listing the partitions. Hence one of the
factors has the cell of the word. P4 and P12 give
$\ba_L=m_L$ in the notation of~\eqref{eq:Gmax}.

The integral hypothesis holds on every zero set in finite
and affine type. Apply the reduction in Section~\ref{sub:zero}
separately to each irreducible affine component. In such
a component a proper $I$ has $W_I$ finite, so
$\widetilde S$ is finite. Here is one way to see that
the new factors are finite or affine. In the geometric
representation with unit simple roots $\alpha_s$ and
pairings $-\cos(\pi/m_{st})$, with $\pi/\infty=0$,
take the roots $g\alpha_s$ of the new generators.
For two of them the pairing is $(\alpha_s,v\alpha_t)$
in the double coset notation of Section~\ref{sub:zero}.
When $v=1$ or $s=t,\ v\in I$ the matrix rule follows
directly from the reflection formula. For an infinite
exponent the images of the roots in the Euclidean quotient
are parallel. Indeed a rotation in the finite linear group
coming from two nonparallel reflecting hyperplanes would
have a fixed point and finite order. The pairing must be
$-1$. Indeed for $s\ne t$ it is nonpositive since
$v\alpha_t-\alpha_t$ is a nonnegative combination of roots
in $I$. For $s=t$ the same combination has a nonzero
coefficient at a node not commuting with $s$ when the
generators are distinct. To see this, apply the rightmost
letter of a shortest $v$ first. It does not commute with
$s$, and each subsequent step adds a nonnegative multiple
of the corresponding simple root by the root criterion for
length in $W_I$. Thus the pairing is strictly less than one.
The new Coxeter matrix of pairings is consequently positive
semidefinite, so the assertion follows from the classification
\cite[\S\S1.11--1.15]{LusztigBook}. For $I=S$ the positive
subgroup is trivial. For direct products the bases and
cell modules are tensor products, the functions $\ba$ add
and the preorders are componentwise, by multiplying structure
constants and using one factor at a time.

\subsection{Plancherel measure for the two affine diagrams of root rank three}
\label{sub:opdamprelim}

We state the analytic input used in
Section~\ref{sub:affaltspec} for $\widetilde B_3$ and
$\widetilde C_3$. It concerns the regular representation
at numerical parameters. No conclusion about cells is
included in this input.

Write $X=\mathcal T$, $Y=\operatorname{Hom}(X,\Z)$ and
$R_0=\Phi^\vee\subset X$ as in Section~\ref{sub:affinput}.
We use the root lattice datum $X=\Z R_0$. Thus the extended
group of \cite[\S2.1]{OpdamSpectral} is the Coxeter group
itself. Numbered references to \cite{OpdamSpectral} use
the fourth arXiv version. In Convention~2.1 take base $q=v>1$ and
$f_s=2L(s)$ for a positive real weight constant on conjugate
simple reflections. That convention allows real $f_s$.
Our $T_w$ is the orthonormal element $N_w$ of (2.17),
obtained from the unnormalized basis by multiplication by
$v^{-L(w)}$. At numerical parameters $*$ conjugates the
scalars and $T_w^*=T_{w^{-1}}$. We identify the regular
Hilbert spaces with $\ell^2(W)$ in this basis. Use
$\|h\|_2^2=\tau(h^*h)$ and write $\|\cdot\|_{\rm op}$ for
the regular operator norm. By \cite[\S2.5 and Proposition~2.9]{OpdamSpectral},
$\theta_\lambda=T_{t_\lambda}$ for dominant $\lambda$,
$\theta_{\lambda-\mu}=\theta_\lambda\theta_\mu^{-1}$,
and invariant Laurent polynomials in these Bernstein
elements are central.

\smallskip
\noindent\emph{The Plancherel input.}
Put $T=\operatorname{Hom}(X,\C^\times)$, with compact
part $T_u=\operatorname{Hom}(X,S^1)$. We use the central
decomposition of the standard trace
\[
 \tau(h)=\int_T\chi_t(h)\,d\nu(t).
\]
Here $\nu$ is a $W_0$-invariant probability measure and
$\chi_t$ is a tracial state with central character $W_0t$
almost everywhere \cite[Corollary~3.23, (3.44)]{OpdamSpectral}.
The residue algebra at $t$ is the quotient by the radical
of $(h,k)\mapsto\chi_t(h^*k)$. The regular space is the
direct integral over $W_0\backslash T$ of these finite
dimensional algebras with their trace norms
\cite[Definition~3.24 and Theorem~4.25]{OpdamSpectral}.
The map on algebra elements sends $h$ to its images in
these quotients and hence intertwines both multiplication
actions. In particular a bounded invariant scalar function
on the central spectrum acts with norm at most its essential
supremum. An invariant indicator gives a central orthogonal
projection, and the scalar of a central Bernstein element
at $W_0t$ is its evaluation at $t$. For such multipliers we
use the extended trace,
equivalently the vector state at the identity.

We spell out the data to handle singular rays.
Use the root labels of
\cite[\S2.3 and (3.47)]{OpdamSpectral}. Give affine coroots
the invariant labels $q_{wa}=q_a$ with $q_{a+1}=q(s_a)$
for the simple ones. Adjoin $2\beta$ to $R_0$ whenever
$\beta^\vee\in 2Y$ and put
$q_{\beta^\vee/2}=q_{1+\beta^\vee}/q_{\beta^\vee}$.
In this enlarged set let $R_1$ consist of the roots
$\alpha$ whose double is absent.
For a coset $B$ of a connected algebraic subtorus $T^B$
put $R_B=\{\beta\in R_0:\beta(T^B)=1\}$. This is a
parabolic subsystem. With $q_{\beta^\vee/2}=1$ if
$2\beta$ was not adjoined, put
\[
 \begin{aligned}
 R_B^p&=\left\{\beta\in R_B:
        \beta(B)\in\{-q_{\beta^\vee/2}^{1/2},
                 q_{\beta^\vee/2}^{1/2}q_{\beta^\vee}\}\right\},\\
 R_B^z&=\{\beta\in R_B:\beta(B)\in\{1,-1\}\}.
 \end{aligned}
\]
Here $\beta(B)$ denotes the constant value on $B$.
The coset is \emph{residual} if
$|R_B^p|-|R_B^z|=\operatorname{codim} B$, and the
essential pole roots are those in $R_B^p\setminus R_B^z$
\cite[(7.1)--(7.3) and Corollary~7.12]{OpdamSpectral}.
A residual point is a residual coset of dimension zero.

By
\cite[Theorems~3.25 and~3.29, (3.47)]{OpdamSpectral}
$\nu$ is the sum, over the residual cosets $B$ in $T$, of
measures with smooth densities $\rho_{B,v}$ on their
tempered compact forms. In the notation of
\cite[Proposition~7.3 and Definition~7.16]{OpdamSpectral},
\[
 B=t_B T^B,\qquad t_B=\zeta_B v^{r_B},\qquad
 B^{\rm temp}=t_B T^B_u,\qquad (v^{r_B})(\lambda)
                      =v^{\langle\lambda,r_B\rangle}.
\]
Here $T^B$ is the direction torus, $t_B$ lies in the
orthogonal subtorus, $\zeta_B$ is unitary, and
$r_B\in Y\otimes\mathbb R$ is orthogonal to the direction
space for a rational invariant inner product. Densities are
relative to probability Haar measure on $T^B_u$.
The list is finite \cite[Corollary~7.2]{OpdamSpectral}.
By \cite[Theorem~6.1(C) and its final assertion]{OpdamSupport},
no two distinct tempered forms contain one another and their
union is the support of $\nu$. Intersections are Haar null
on each form, since a proper closed subgroup of a connected
torus has measure zero. Hence positivity of $\nu$ gives
nonnegativity of each summand. Each form has a relatively
open part disjoint from the other forms, so the support
assertion gives nonvanishing.

For each $B$ use a Weyl translate to make its parabolic
root subsystem $R_B$ standard. The associated semisimple
parabolic datum uses the image of $R_B$ in
$X_B=X/(X\cap Y_B^\perp)$, where
$Y_B=Y\cap\operatorname{span}_{\mathbb Q}R_B^\vee$.
The labels are
restricted from the enlarged set above, as in
\cite[Proposition~7.3(iv)--(v)]{OpdamSpectral}. Put
$n_B=[W_0:W(R_B)]$. By
\cite[Theorem~4.23(ii), (4.29)]{OpdamSpectral}, for almost
all $z\in T^B_u$,
\begin{equation}\label{eq:aastate}
 \chi_{t_B z}(h)=\frac1{n_B}\sum_\delta
       d_{B,\delta}\operatorname{Tr}\pi_{B,\delta,z}(h).
\end{equation}
The sum is over the simple representations of the residue
algebra at $t_B$ for the semisimple parabolic root datum.
The coefficients $d_{B,\delta}$ are positive. The
$\pi_{B,\delta,z}$ are the unitary parabolically induced
modules, with the ordinary matrix trace in the display.
Indeed $t_B$ is a residual point for that datum by
Proposition~7.3(v) there. The inducing representations
are unitary by their residue algebra realization, and
\cite[Proposition~4.19]{OpdamSpectral} gives unitarity on
the whole compact induction torus. The genericity condition
of Theorem~4.23 concerns $z$, for a fixed weight. Its
exceptions form a Haar null set, even when $L$ lies on
a parameter wall. For a point torus use the decomposition
(3.46) directly. This use of the central measure avoids
any choice of the association factors as $v$ varies.

At fixed $L$ the residual cosets are identified along the
ray by raising the positive parts of the torus coordinates
to the power $\log v'/\log v$ and keeping the unitary parts.
Indeed this map preserves all coset inclusions and transports
the two sets of defining equations above. In fact the
map is a group automorphism on complex points preserving
each connected algebraic subtorus, since it preserves the
condition that any given character have value one.
Thus $T^B$, $\zeta_B$ and $r_B$ may be kept fixed.
The scalar in the density formula (3.47) is constant on
this ray by Theorem~3.25 there. By
\cite[(5.1) and Theorem~5.6]{OpdamSpectral}, applied to each semisimple
parabolic datum, the residue algebras at the corresponding
points are isomorphic as Hilbert algebras. In particular
the positive constants $d_{B,\delta}$ are fixed up to
permutation. For the scaling parameter in that theorem
take the ratio of the smaller logarithm to the larger one.
None of these assertions identifies inducing modules
at different weight directions.

\subsection{Degree detection and specialization}\label{sub:prior}

Here are the results on degrees used below. A column
means a left cell, and a row a right cell. For a cell
or a level the coordinate projection in the canonical
basis is denoted by $p_E$. A weak or strict cut at $e$
means the indices with $\ba\ge e$ or $\ba>e$,
respectively. We use $M_X^{\ge e}$ and $M_X^{>e}$ for
their integral spans in canonical coordinates.

Under the integral hypothesis on the zero set of an
ordered weight $L$, (H1)--(H4) hold at $L$. There is
a unique $z=d_L(w)$ with
$[v^0](h^L_{w^{-1},w,z}\tau(C_z^L))\ne0$. The coefficient
is one, the value is $\deg h^L_{w^{-1},w,z}$ and the
fibres of $d_L$ are the left cells
\cite[Theorem~3.1]{SeriesII}. Use $d_L(w^{-1})$ for
right cells. We distinguish the hypothesis on an entire
zero set from a hypothesis at a single weight.
At a fixed nonnegative ordered weight, {\rm(H1)--(H4)}
pass to standard parabolics with unchanged values, and
hold on a system of arbitrary rank if they hold on all
its finite-rank standard parabolics
\cite[Proposition~3.4]{SeriesII}. We use $\ba_D$ for the
intrinsic value function on $W_D$ at the restricted
weight. Thus \eqref{eq:Gmax} defines $m_L$ at every
nonnegative ordered weight by the finite-type results.
The support of an element is the set of letters in any
reduced expression, independent of the choice by the
word property. For a spherical factor it suffices to
compute its intrinsic value on its support.

For a weak specialization $Y\to X$ with group map
$\psi$, reverse the order of $\ker\psi$ while keeping
the quotient order to obtain $Y'$. Write
$b_w=\spc(C_w^Y)$ in $X$-coordinates. If (T) holds at
$Y,Y'$, it holds at $X$ and
\begin{equation}\label{eq:height}
 \ba_X(w)=\psi(\ba_Y(w)),\qquad
 M_X^{\ge e}=\bigoplus_{\psi(\ba_Y(w))\ge e}\Z b_w
\end{equation}
by \cite[Theorem~4.5]{SeriesII}. The strict version holds
as well. If P1 and P4 hold on a dense set of positive
integral directions, these assertions apply to every
weak specialization and values restrict to every
standard parabolic \cite[Theorem~4.7]{SeriesII}.
At a single weight satisfying (T), a nonzero trace
summand for $w^{-1},w$ with $w\in W_K$ has index in $W_K$.
Cycling the leading coefficient realizes $\ba(w)$ inside
$W_K$, giving the same restriction as in the proof of that
theorem.

For finite rank, the integral hypothesis on the relevant
zero sets gives refinement under specialization
\cite[Theorem~4.3]{SeriesIII}. Under the hypothesis on
all zero sets the parabolic Schur element
comparisons give an arrangement for A(a)
\cite[Corollary~5.7]{SeriesIII}. On an arrangement with
the sign images and coordinates included, chamber
linearity of the values suffices for constancy on each
facet under the hypotheses of
\cite[Theorem~6.1 and Corollary~6.7]{SeriesIII}.
For any incidence with constant partitions on the
facets, under the corresponding integral hypotheses,
the integral filtrations are those of
\cite[Theorem~6.3]{SeriesIV}. In particular A implies B
in this setting \cite[Corollary~6.4]{SeriesIV}.

\subsection{A criterion for systems of dimension two}\label{sub:crit}
We record the part of Xie's criterion that will be needed
for a reflection subgroup. Suppose all finite standard
parabolics have rank at most two and the weight is positive
integral. Write $f(w)$ for the right side of~\eqref{eq:factors},
whether or not the formula has been proved. Put
$\Omega_N=\{w:f(w)=N\}$ and $W_N=\{w:\ba(w)=N\}$, with
similar conventions for inequalities. Let $D_N$ be the
active elements of value $F_L(d)=N$. For $d\in D_N$ put
\[
 U_d=\{y:d\cdot y\in\Omega_N\},\qquad
 B_d=\{x\in U_d^{-1}: f(u)<N\text{ for every proper prefix }
                                      u\text{ of }xd\}.
\]
The dot in this definition requires length additivity.
In this dimension \cite[Theorems~3.17 and~4.1]{SeriesVI}
give $\ba=f$, P1--P15 and the right cells $bdU_d$
with $b\in B_d$ at positive levels. We often use the
following consequence. If every proper suffix of an element
of positive value has smaller value, then the element starts
in an active word of its value with the same left descents.
Indeed its expression $b\cdot d\cdot y$ forces $b=1$
since $dy$ has the same value. Then $d$ and $dy$ lie in
the same right cell.

Assume at a given $N$ that $W_{>N}=\Omega_{>N}$ is a
two-sided lower set. Use $\mathsf T_w$ for the image of
$T_w$ in the quotient by its canonical span, and take
degrees of vectors in the surviving standard basis.
The following are
\cite[Lemmas~3.2--3.4, 3.9]{XieComplete}. The images of
the $T_w$ with $w\in W_{\le N}$ form a basis. The other
standard images have strictly negative degree. Every
$\mathsf T_x\mathsf T_y$ has degree at most $N$, strictly
less if an input is removed. For a finite standard parabolic
this quotient agrees on its image with the analogous
finite quotient, since the factor description of $f$ there
is the intrinsic finite formula. We use the following three
conditions of \cite[Conjecture~9.3]{XieComplete}, equivalently
\cite[Conjecture~3.1]{GaoXie}.
\begin{enumerate}
\item[(i)] Equality $\deg(\mathsf T_x\mathsf T_y)=N$
requires $x,y\in\Omega_N$.
\item[(ii)] For $b\in B_d$ and $y\in U_d$ one has
$bdy=b\cdot d\cdot y$.
\item[(iii)] For $x\in U_d^{-1}$, $y\in U_d$, $u\le d$,
\[
       \deg(\mathsf T_{xu}\mathsf T_y)\le-\deg p_{u,d},
\]
strictly if $x\in B_d$ and $u<d$. Here $p_{d,d}=1$.
\end{enumerate}
Under these conditions and the higher-level hypotheses,
\cite[Theorems~9.4--9.6]{XieComplete} gives $W_N=\Omega_N$
and the right cells $bdU_d$ on this level, and the induction
proves P1--P15 when performed also in the standard
parabolics. See \cite[Theorem~3.2]{GaoXie}. The downward
induction may start at any common degree bound for this
group and its standard parabolics. Indeed one can start
above both that bound and $\max_d F_L(d)$ and apply the
degree estimate down to $N=\max_d F_L(d)+1$.
At each of these steps $\Omega_N$ is empty, so (i) rules
out degree $N$ in all standard products. The quotient here
is the whole algebra by downward induction. The two triangular
changes of basis then rule out degree $N$ in all canonical
products. This gives the sharp initial bound in
\cite[Theorem~9.6]{XieComplete}.
The initial bound is available by \cite{CHbound}.

For clarity we list the finite degree estimates used with
this criterion, from \cite[Lemmas~4.2, 4.11 and
Proposition~4.12]{XieComplete}. For $K=\{s,t\}$ with
$3\le m_{st}<\infty$ and surviving $u,v\in W_K$, let $c_z$
be the coefficient of $\mathsf T_z$ in
$\mathsf T_u\mathsf T_v$ in the finite quotient. Its degree
is at most $N$, with equality only if $f(u)=f(v)=N$.
One has $\deg c_1\le0$, and for $r\in K$ one has
$\deg c_r\le L(r)$, with equality only if $ru<u$ and
$vr<v$. If $\deg c_{st}>0$, the possibilities are
$L(s)$ with $su<u$ or $L(t)$ with $vt<v$, with two
additional alternatives for $u=v$. These are $L(s)+L(t)$
at $w_K$ and $|L(s)-L(t)|$ at the active alternating
word of length $m_{st}-1$.
For $d=w_K$ one has $-\deg p_{u,d}=L(d)-L(u)$.
For the active word of length $m_{st}-1$ one has
$-\deg p_{u,d}=F_L(d)-L'(u)$, where $L'$ changes the sign
of the lighter weight. The first formula holds also for
$m_{st}=2$ and singletons.
\subsection{The type \texorpdfstring{$B$}{B} Schur formula}\label{sub:dom}
A bipartition is an ordered pair of partitions, of total size $n$ in type $B_n$.
For the finite character labelled by $(\lambda,\mu)$, the Schur product described above gives the following formula. Write $n(\nu)=\sum_j(j-1)\nu_j$ and sort the combined rows as $\nu$.
With $h_{ij}^{\lambda,\mu}=\lambda_i-i+\mu'_j-j+1$
and $x_+=\max(x,0)$, its value is
\begin{align}
 -a n(\nu)&+a\sum_{\rho=\lambda,\mu}
               \sum_{(i,j)\in\rho}(h_{ij}^{\rho,\rho}-1)
       +\sum_{(i,j)\in\lambda}(a h_{ij}^{\lambda,\mu}+b)_+
       \notag\\[-2pt]
      &\hspace{30mm}
       +\sum_{(i,j)\in\mu}(a h_{ij}^{\mu,\lambda}-b)_+ .
       \label{eq:schur}
\end{align}
The two diagonal sums count both components even if equal.
To see this, use \cite[Theorem~3.2, formula~(2)]{CJ}
with the parameters of Section~\ref{sub:affinput}.
Each ordinary hook contributes a $v^{2a}$-integer of degree
$2a(h-1)$. Each mixed hook gives $-(1+v^{2(ah\pm b)})$,
of half-degree $(ah\pm b)_+$ even at equality, when the
factor is $-2$. The prefactor contributes $-a n(\nu)$
to the half-degree.

For $B_3$ take $a=1,b=t$. List the ten bipartitions as
\[
 (\varnothing,3),(\varnothing,21),(\varnothing,111),
 (1,2),(1,11),(2,1),(11,1),(3,\varnothing),
 (21,\varnothing),(111,\varnothing),
\]
writing strings for the parts of a partition. Let $e_j$ be
the $j$th coordinate vector in this order. A computer calculation
of the mixed hooks in~\eqref{eq:schur} gives the vector of values
\[
\begin{aligned}
 &(6-2t,\,2-t,\,0,\,3,\,1,\,3+t,\,1+t,\,6+3t,\,2+2t,\,t)\\
 &\quad +(t-1)_+(e_1+e_2+e_5+e_6+e_9+e_{10})
         +(t-2)_+(e_1+e_4+e_7+e_{10}).
\end{aligned}
\]
This simultaneously specifies the linear pieces on
$0<t<1$, $1<t<2$, $2<t$ and their common values at the
endpoints.
\subsection{Parabolic square tests and inversion pairs}\label{sub:gramtest}
We recall the step hypotheses and parabolic estimates
of \cite{SeriesV} at a single positive integral weight.
This form of the downward induction of
\cite[\S\S3,9]{XieComplete} requires just a test on squares. At first the spherical subsets may have any rank.
Take a positive integral weight, write $f=m_L$ as in
\eqref{eq:Gmax} and let $\Omega_N=\{x:f(x)=N\}$.
Each factor of an element of a standard parabolic lies in
that parabolic. By finite P12 we may compute the value of a
spherical factor on its support. Hence $f$ restricts to the
intrinsic factor maximum on every standard parabolic and
to the intrinsic $\ba$ on finite ones.

At step $N$ suppose that $\ba>N$ is exactly $f>N$,
that these values agree there, and that P1, P4 and P8
hold there. More explicitly, the set is lower for the
two-sided preorder, the values on it are monotone, the
trace bound holds and a leading coefficient at such an
output satisfies the cell conditions of {\rm(H2)}.
Write $Q_{\le N}$ for the quotient by this canonical
ideal and $\mathsf T_x$ for a standard image. Use the
surviving standard basis and the degrees recalled in
Section~\ref{sub:crit}. The test at this step is
\begin{equation}\label{eq:gramtest}
 f(x)<N\quad\Longrightarrow\quad
               \deg(\mathsf T_{x^{-1}}\mathsf T_x)<N .
\end{equation}

\begin{theorem}[{\cite[Theorem~3.29]{SeriesV}}]\label{th:gramtest}
Let $S$ be finite. Under the step hypotheses, \eqref{eq:gramtest} implies
$\{\ba=N\}=\Omega_N$ and the step hypotheses for $N-1$.
Thus if the test holds at every step, then $\ba=m_L$,
{\rm(T)} and P15 hold. Conversely these conclusions imply
the test at every step. In fact, $\ba=m_L$ alone implies
all these conclusions at a positive integral weight.
\end{theorem}

We recall the notation for this test and its proof
\cite[Lemmas~3.1, 3.31--3.32 and Theorems~3.29, 3.33]{SeriesV}.
A surviving index has $\ba\le N$. Use $t_z$ for the
orthonormal basis of the free integral lattice on these
indices, and $\widetilde t_z$ for $t_z$ on this set and
zero otherwise. Here $t_z$ denotes an index in the
quotient calculation, prior to identifying the actual
level $N$. Taking the coefficient of $v^N$ in the
quotient product gives an associative multiplication
$\circ$, the same in the surviving standard and canonical
bases. It is cyclic for the scalar product and inversion,
by \cite[Lemmas~3.4, 3.6--3.8]{XieComplete}. If $\mathscr B$
is the integral span of the products and $\mathscr Z$
the two-sided annihilator of the lattice under $\circ$, namely
$\{b:b\circ c=c\circ b=0\text{ for all }c\}$, then
\[
 \mathscr Z=\mathscr B^\perp=\{b:b^*\circ b=0\}.
\]
Indeed $\|b\circ c\|^2=\langle c,(b^*\circ b)\circ c\rangle$.

For a parabolic $W_F$ satisfying {\rm(H1)--(H4)} write
$\mathcal Q_N(F)$ for its intrinsic level section at $N$,
and $c_k$ for the class of $C_k$ there. The corrected
columns of \cite[Lemma~3.1]{SeriesV} form a bar-fixed
basis of
\[
  \HH_L\otimes_{\HH_F}\mathcal Q_N(F)
                   \otimes_{\HH_F}\HH_L .
\]
They differ from $T_p\otimes c_k\otimes T_q$,
$p,q^{-1}\in W^F$, by terms of negative degree at
smaller $\ell(p)+\ell(q)$. Opposite coefficient operators
commute in this basis. The construction uses the two
parabolic bar corrections of
\cite[Lemma~3.1]{TangP}, \cite[Lemma~4.4]{TangAff}.
When the higher middle terms vanish in $Q_{\le N}$,
multiplication gives a bimodule map into that quotient.

For a root $\rho$ write $l_L(\rho)=L(s)$ where its
reflection is conjugate to $s\in S$. Thus $l_L$ is
constant on root orbits. Write
\[
  P(w,y)=\{\alpha\in\operatorname{Inv}(y):
                       w\alpha\in\operatorname{Inv}(y)\},
  \qquad
  \delta_L(w)=\max\big(\{0\}\cup
       \{L(i):i\in\mathcal L(w)\mathbin{\triangle}\mathcal R(w)\}\big).
\]

We will use the weighted form \cite[Lemma~5.5]{SeriesV}
of \cite[Theorem~B.1 and (B.2)]{CHbound}. For $A,B\in W$
there is a subset $\mathcal R$ of
$\operatorname{Inv}(A)\cap\operatorname{Inv}(B)$ with
$|(\alpha,\beta)|<1$ for distinct members, such that
\[
 \deg(T_{A^{-1}}T_B)=\sum_{\alpha\in\mathcal R}l_L(\alpha).
\]
For $w\in W_D$ and $y$ shortest in $W_Dy$, taking
$A=w^{-1}y$ and $B=y$ gives $\mathcal R\subseteq P(w,y)$.
The contribution of an inversion retained in a standard
product has weight $l_L(\alpha)$, as the reflections in that
root and in the corresponding letter are conjugate.

Use the geometric representation of Section~\ref{sub:weight}.
An inequality between vectors is coordinatewise in the simple
roots. A negative vector has all coordinates nonpositive and
is nonzero. We use $c_{ij}=\cos(\pi/m_{ij})$ for $i\ne j$.
The first lemma has no rank restriction.

\begin{lemma}[{\cite[Lemma~5.1]{SeriesV}}]\label{lem:grammotion}
Let $y$ be shortest in $W_D y$ and $w\in W_D$.
Failure of length additivity in $y^{-1} w y$ is equivalent
to the existence of roots
\[
           \alpha,\ \beta=w\alpha\quad\text{in }
                                      \operatorname{Inv}(y).
\]
For each such pair there is a positive root $H$ in the
$W_D$-orbit of $\alpha$, outside the subsystem on $D$,
with $c_i=-(H,\alpha_i)\ge0$ for all $i\in D$. For
$J=\operatorname{supp}(w)$ one has
\begin{equation}\label{eq:grammotion}
          \frac{\alpha+\beta}{2}
           -\left(H+\sum_{i\in J}c_i\alpha_i\right)
             \in\sum_{i\in D}\mathbb R_{\ge0}\alpha_i .
\end{equation}
In particular if $D=S\setminus\{r\}$ and $J=D$, then
\begin{equation}\label{eq:gramstar}
             y^{-1}\left(\alpha_r+
                        \sum_{i\in D} c_{ri}\alpha_i\right)<0 .
\end{equation}
\end{lemma}
We also use the following parts of the proofs of
\cite[Lemmas~5.1, 5.2 and \S5.2]{SeriesV}.
Applying successive suffixes of a reduced word in $W_D$ to
$H$ increases its coordinates weakly, adding at least
$2c_i\alpha_i$ on the first use of $i$ from the right.
Thus the stabilizer of $H$ in $W_D$ is generated by the
$i$ with $c_i=0$. If $D=S\setminus\{r\}$, write
$H=b\alpha_r+\sum_{i\in D}p_i\alpha_i$. Then $b>0$ and
\[
     p_i+c_i=b c_{ri}+\sum_{j\in D\setminus\{i\}}p_j c_{ij}.
\]
A nonzero nonnegative vector stays nonnegative under $W$
if all its simple pairings are nonpositive, or if it is
supported on a $2$-spherical triple and has nonpositive
squared norm. Also, the sum of two positive roots with
inner product at most $-1$ cannot have negative image
under any group element.

\begin{lemma}[{\cite[Lemma~3.31]{SeriesV}}]\label{lem:gramcut}
Use the step hypotheses above at
$N$. Choose a shortest $x$ with $f(x)<N$ and
$\deg(\mathsf T_{x^{-1}}\mathsf T_x)=N$.
Let $D\subseteq S$ be such that $W_D$ satisfies P4, P8 and
the finite factor formula. Write $x=U\cdot y$ for its
parabolic decomposition and suppose $\operatorname{supp} U=D$.
For some $w\in W_D$ of full support in $D$, the product
$y^{-1} w y$ is not length-additive. More precisely, if $h'$ is obtained from
$T_{U^{-1}}T_U$ by deleting its canonical terms of
intrinsic value greater than $N$, then $\deg h'<N$
and the standard terms of $h'$ of full support in $D$
alone contribute the entire degree-$N$ vector of
$\mathsf T_{x^{-1}}\mathsf T_x$ after multiplication
by $\mathsf T_{y^{-1}}$ and $\mathsf T_y$.
\end{lemma}

\begin{lemma}[{\cite[Lemma~5.6]{SeriesV}}]\label{lem:gramexclude}
Assume the step hypotheses of Theorem~\ref{th:gramtest}.
Let $D\subseteq S$ be such that $W_D$ satisfies
P4, P8 and the factor formula. If $x=U\cdot y$ is a
shortest counterexample to~\eqref{eq:gramtest}, with
parabolic prefix $U$ on $D$ of support $D$, then
some $w\in W_D$ of full support there satisfies
\begin{equation}\label{eq:gramsaving}
       \sum_{\alpha\in P(w,y)} l_L(\alpha)>
                                \delta_L(w).
\end{equation}
In particular no such counterexample exists under
the diagram conditions of Lemma~5.3 of~\cite{SeriesV}.
\end{lemma}
For the strict degree saving, see the proof of
\cite[Lemma~5.6]{SeriesV}.

\paragraph{Projections and prefixes.}
For $x=U\cdot y$ as in Lemma~\ref{lem:gramcut}, write
$g(h)=\mathsf T_{y^{-1}}h\mathsf T_y$ with the middle
term taken in the quotient. Write $\Pi_M$ for projection
in the standard basis onto $\HH_M$ for $M\subseteq D$.
For $u=u_M\cdot u'$ and $v=v'\cdot v_M$ in $W_D$,
where $u_M,v_M\in W_M$ and $(u')^{-1},v'\in W^M$, one has
\[
 \Pi_M(T_uT_v)=\delta_{u',(v')^{-1}}T_{u_M}T_{v_M},
 \qquad \deg g(\Pi_M C_z)\le N-\ba_D(z) \quad(z\in W_D)
\]
by \cite[Lemma~3.31 and (3.19)]{SeriesV}.
The first formula uses only the parabolic decomposition.
The second uses the hypotheses of Lemma~\ref{lem:gramcut}.
Alternating these projections with signs $(-1)^{|D|-|M|}$
keeps exactly the standard indices of support $D$.
The \emph{surviving standard lift} $h''$ of the square
$h=T_{U^{-1}}T_U$ is its representative in the span of
the $T_w$ with $\ba_D(w)\le N$ modulo the intrinsic
canonical ideal of values $>N$. Like the canonical lift
$h'$ of Lemma~\ref{lem:gramcut}, it has degree less than
$N$ and its part of full support contributes the entire
degree-$N$ vector under $g$ \cite[proof of Lemma~5.6]{SeriesV}.

For a shortest failure of \eqref{eq:gramtest}, each
shorter surviving $z$ has $t_z\in\mathscr Z$ if $f(z)<N$
and $t_z\in\mathscr B$ if $f(z)=N$
\cite[Lemma~3.32]{SeriesV}. If $W_D$ satisfies {\rm(T)}
and $\ba_D=m_{L|_D}$, an attaining spherical factor of
the parabolic prefix $U$ becomes a prefix after absorbing
adjacent parabolic parts. Under {\rm(H1)--(H4)} each proper
suffix of $U$ has strictly smaller intrinsic value
\cite[Theorem~3.33]{SeriesV}. In that argument one uses
the map $\Phi(b_u)=\widetilde t_{uy}$ on the basis $b_u$
of the intrinsic leading ring of $W_D$.

\paragraph{Rows and corners.}
Assume {\rm(T)} and P15. For a row $D$ of value $e$
let $n$ be the minimum length in $D\cap D^{-1}$, called
its corner. The corner is nonempty by the support and
trace of $t_xt_x^*$ for $x\in D$.
A pair for the row consists of a shortest representative
$p\in W^F$ and an intrinsic distinguished element
$d\in W_F$ of value $e$ with $pd\in D$, for $F$ spherical.
Its cost is $2\ell(p)+\ell(d)$. Put $u=t_{pd}$.
In the section of value $e$ one has
\[
 u(n_dt_d)=u,\qquad
 [v^0](T_p c_d T_{p^{-1}})=n_d uu^*.
\]
By the proofs of \cite[Theorems~3.6, 3.20]{SeriesV},
a pair of cost at most $n+1$ suffices to prove P2 on
this row at positive integral weights. In fact the
constant vector is nonzero, supported in the corner
and a single basis vector by the length bound.
Then $u^*u=n_dt_d$ by cyclicity and the norm, and
left multiplication by $uu^*$ is an integral orthogonal
projection. It fixes $u$ and commutes with right
multiplication. Such a projection is diagonal, so it
selects the entire connected row and vanishes elsewhere.
This last argument works whenever the two identities
and the single-vector conclusion have been proved.

\paragraph{Finite criteria for P2.}
Suppose {\rm(T)} and $\ba=m_L$. For $k$ in a spherical
standard parabolic let $d_R(k),d_L(k)$ be the distinguished
elements of its intrinsic right and left cells. At positive
integral weights the finite length test with $B=\ell$ is
\[
              \ell(d_R(k))+\ell(d_L(k))\le 2\ell(k)
\]
for every such $k$. It implies {\rm(H1)--(H4)} and holds
on products of factors of rank at most two and of type
$A_3$ \cite[Theorem~3.6 and Corollary~3.7]{SeriesV}.
At nonnegative ordered weights one obtains {\rm(H1)--(H4)}
under either of the following conditions on every maximal
spherical $F$ \cite[Theorems~3.22 and~3.26]{SeriesV}.
One may allow products of factors of rank at most two and
of types $A_3,A_4$ in both conditions. In the first,
every other $F$ must have type $B_3,H_3$ or $D_4$.
In the second, every other $F$ must satisfy
$c_{hi}+c_{hj}\ge1$ whenever $h\notin F$ and $i,j\in F$
are joined by an edge.

\paragraph{Two reductions.}
For a finite set $S$, \cite[Theorem~4.8]{SeriesV}
reduces the positive integral properties to the maximal
$2$-spherical subsets. When they hold there, the ambient
value is the maximum of the intrinsic values of factors
in those parabolics.
Write $c_{\rm tor}(W)$ for the number of conjugacy classes
of elements of finite order. We use the level bound of
\cite[Theorem~1.1]{SeriesIII} and the integral filtrations
of \cite[Theorem~6.3]{SeriesIV} after proving the integral
properties.

\paragraph{Two degree estimates for the affine argument.}
At an integral weight, after reduction modulo a prime $p$
over $K=\mathbb F_p(v)$, put $F_p(x)=\tau(x^p)$.
The cocenter is the quotient by the additive span of
commutators. The $p$th power on it is additive and
Frobenius semilinear. The images of the standard elements
of minimum length in their conjugacy classes span it,
and for such elements of infinite order all positive
power traces vanish \cite[Lemmas~3.1 and~7.2]{SeriesI}.
Consequently
\[
   F_p(\HH_L\otimes K)=
    \sum_u \mathbb F_p(v^p)\,\tau(T_u^p)
\]
for one shortest representative $u$ of each finite order
class \cite[(3.2)]{SeriesIII}. This formula is unconditional.

For a finite parabolic and $k$ of intrinsic value $e$,
\cite[Theorem~4.11 and (4.16)]{SeriesII} gives a lift
$T_k$ plus a combination of strictly negative degree in
standard coordinates whose left multiplication matrix has
degree at most $e$. Its coefficient of $v^e$ restricted
to the intrinsic level $e$ is leading left multiplication
by $t_k$. Here finite P1 and P4 hold, and the leading
rings have integral units on each level by finite P2.

\section{Common inversions in higher rank}\label{sec:gramhigh}

The obstruction in~\eqref{eq:gramsaving} has two
consequences. For a fixed omitted generator only
finitely many pairs of roots can contribute in
indefinite type. The Coxeter diagram on the generator and its neighbours
also restricts which generators can occur last for the
first time.

\subsection{A bound on the possible pairs}\label{sub:grameffective}

Recall $P(w,y)$, $l_L$ and $\delta_L$ from
Section~5.3 of~\cite{SeriesV}.

\begin{theorem}\label{th:grameffective}
Let $S$ be finite, irreducible and $2$-spherical with
indefinite standard form. For each $r\in S$ put
$D=S\setminus\{r\}$. There is an explicit finite set
$\mathcal P_r$ of pairs of positive roots containing
all pairs
\[
     (\alpha,w\alpha),\qquad \alpha\in P(w,y),\qquad
     w\in W_D,\quad \operatorname{supp}(w)=D,\quad
     y\ \text{shortest in } W_Dy .
\]
At a positive integral weight suppose each proper standard
parabolic satisfies P4, P8 and the finite factor formula.
It suffices for $\ba=m_L$, {\rm(T)} and P15 in $W$ to
check for each $r$ and every full-support $w\in W_D$ that
\begin{equation}\label{eq:grameff}
         \sum_{\alpha:\,(\alpha,w\alpha)\in\mathcal P_r}
                     l_L(\alpha)\le \delta_L(w).
\end{equation}
The finite set here is an upper bound. We do not require
simultaneous realizability of the pairs.
\end{theorem}

\begin{proof}
Choose a shortest counterexample to the diagonal test
and take the last new letter $r$ as in the proof of
Theorem~4.1 of~\cite{SeriesVI}. Its support is $S$ by
Lemma~\ref{lem:gramcut} applied to its support.
The sufficiency of~\eqref{eq:grameff} then follows
from~\eqref{eq:gramsaving}.

We prove finiteness and effectivity. First, the inner
products of two roots that lie strictly between $-1$
and $1$ range over an effective finite set $B$.
Indeed the form on their span is positive definite,
so their reflections generate a finite subgroup by
discreteness as in Lemma~5.2 of~\cite{SeriesV}.
By \cite[Proposition~29]{Cass} the order of the product
is bounded by the largest order of a spherical standard
parabolic. Thus one may use the cosines of the angles
$k\pi/m$, $0<k<m$, with this bound on $m$.
In particular positive roots of bounded coordinate sum
can be enumerated. Every nonsimple positive root
$\rho$ has $(\rho,\alpha_s)>0$ for some $s$ since its
norm squared is one. Reflecting by $s$ preserves
positivity and decreases the sum by at least
$2\min(\{1\}\cup(B\cap\mathbb R_{>0}))$.

Fix $r$ and let $\alpha\in P(w,y)$, $\beta=w\alpha$.
Choose $H$ and $c_i$ as in Lemma~\ref{lem:grammotion}.
Then
\begin{equation}\label{eq:gramcsmall}
                         0\le c_i<1\qquad(i\in D).
\end{equation}
Indeed $y^{-1}(H+c_i\alpha_i)$ is negative by full
support and \eqref{eq:grammotion}. The roots $H,iH$
have sum $2(H+c_i\alpha_i)$ and inner product
$1-2c_i^2$, so the two-root argument at the end of
Lemma~5.2 of~\cite{SeriesV} gives the claim.
Also $(H,\alpha_r)>0$ since $(H,H)=1$ and all other
simple pairings are nonpositive.

Let $C$ have entries $c_{ij}$ off the diagonal and
zero on the diagonal. Its largest eigenvalue $\lambda$
is greater than one since the standard form is indefinite.
Choose a positive eigenvector $q$. Indeed a unit vector
maximizing the quadratic form of $C$ can be replaced by
its coordinatewise absolute value, and connectedness
excludes zero entries in the resulting eigenvector.
Using ordinary coordinates in the simple roots gives
\[
    (\lambda-1)\sum_{k\in S}q_k H_k
      =\sum_{i\in D}q_i c_i-q_r(H,\alpha_r)
          <\sum_{i\in D}q_i.
\]
This bounds the coordinate sum of $H$ effectively.
All numbers here can be chosen real algebraic.

For each possible $H$ put $F=\{i\in D:c_i=0\}$.
Write $\alpha=gH$ with $g$ shortest in $g W_F$.
The roots obtained by applying the successive suffixes
of one reduced word for $g$, starting with the empty
suffix, are distinct by the stabilizer assertion of
Lemma~\ref{lem:grammotion} and parabolic minimality of
the suffixes. They increase coordinatewise, with all
changes supported in $D$, hence are all inversions of
$y$. Two distinct ones have inner product strictly
greater than $-1$ by the inversion criterion in
Section~\ref{sub:weight}. It is also strictly below one.
Indeed the inner product is $(H,u H)$ for some
$u\in W_D$ not stabilizing $H$. In $uH-H$ at least
one coordinate $i$ with $c_i>0$ is positive and all
the others are nonnegative.
For each root $\rho$ on this list the polynomial
\[
                 \prod_{b\in B}\big((\rho,X)-b\big)
\]
vanishes at every other listed root and is nonzero
at $\rho$. These polynomials are linearly independent.
Consequently
\[
                1+\ell(g)\le
                   \binom{|S|+|B|}{|B|}.
\]
The same bound applies to $\beta$. In practice the
enumeration of suffixes may stop as soon as an inner
product fails either strict inequality. Thus a finite
set of possible pairs $(\alpha,\beta)$ is obtained,
independently of $w,y$.

For each enumerated $H$, retain all pairs $(gH,hH)$
from the bounded lists, with
\[
   \operatorname{supp}(g)\cup\operatorname{supp}(h)
                    \cup F=D.
\]
This supplies $\mathcal P_r$. Indeed $w\alpha=\beta$
for such a pair requires and is equivalent to
$w\in h W_F g^{-1}$, by the stabilizer description.
Every genuine pair is therefore retained. The resulting
set is finite even when $W_D$ and some $W_F$ are infinite.
\end{proof}

\begin{remark}\label{rem:grameligible}
When each $W_F$ occurring in these finite lists is
spherical, it suffices to check \eqref{eq:grameff}
on the finite union of the sets $h W_F g^{-1}$.
Even without this restriction, a pair may be dropped
if some nonzero nonnegative linear combination of
its two roots dominates a vector that stays nonnegative
under $W$, with the difference supported on $D$.
Indeed the inverse of $y$ sends every simple root of
$D$ to a positive root. The same observation may rule
out simultaneous occurrence of several pairs, in
which case one can take the maximum over the remaining
subsets in \eqref{eq:grameff}.
\end{remark}

\subsection{A restriction on the final new letter in arbitrary dimension}
\label{sub:laststar}

We now allow spherical subsets of any rank. We count
neighbours in the Coxeter diagram, so distinct commuting
generators are not neighbours. For $r\in S$ put
\[
    \Gamma(r)=\{i\in S\setminus\{r\}:m_{ri}\ge3\},
    \qquad R(r)=\{r\}\cup\Gamma(r).
\]

\begin{proposition}\label{prop:laststar}
Let $S$ be $2$-spherical and suppose $D=S\setminus\{r\}$.
If $y$ is shortest in $W_Dy$ and $w\in W_D$ has support
$D$, then failure of length additivity in $y^{-1}wy$
requires one of the following alternatives.
\begin{enumerate}
\item $R(r)$ is spherical.
\item $\Gamma(r)=\{i,j\}$, $m_{ri}=m_{rj}=3$ and
$m_{ij}\ge3$.
\end{enumerate}
In particular three neighbours are possible only for a
central vertex of a subdiagram of type $D_4$ on $R(r)$.
\end{proposition}

\begin{proof}
Use \eqref{eq:gramstar} and the two positivity observations
of Section~5.2 of~\cite{SeriesV}. In this proof write the
letters for the simple roots. Put
$v=r+\sum_{i\in\Gamma(r)}c_{ri}i$.
Any vector obtained by reducing the coefficients of
the neighbours, keeping them nonnegative, also has
negative image under $y^{-1}$.

If $\sum_{i\in\Gamma(r)}c_{ri}^2\ge1$, then $v$ pairs
nonpositively with every simple root, which is impossible.
This excludes four or more neighbours. For three neighbours
$i,j,k$ all incident labels are therefore three.
If $i,j$ are joined, reflecting $v$ by $r$ gives
$(r+i+j+k)/2$. When $k$ is joined to either of $i,j$
this vector has all simple pairings nonpositive. Otherwise
reflecting also by $k$ gives $(r+i+j)/2$, with the same
property. Both cases are impossible.

With two neighbours $i,j$ we need
\[
       1-c_{ri}^2-c_{rj}^2-2c_{ri}c_{rj}c_{ij}>0,
\]
by the positivity observation for a triple. When $i,j$
commute this is the positive determinant condition for
$R(r)$. Otherwise one incident label at least four would
violate the inequality. With at most one neighbour
the assertion follows from $2$-sphericity.
\end{proof}

\begin{corollary}\label{cor:laststar}
Let $S$ be $2$-spherical. At a positive integral weight
suppose every proper standard
parabolic satisfies P4, P8 and the finite factor formula.
If neither alternative in Proposition~\ref{prop:laststar}
holds at any vertex, then $W$ satisfies $\ba=m_L$,
{\rm(T)} and P15. The same conclusion holds if
for each vertex at least one of the following tests works.
\begin{enumerate}
\item The vertex is excluded by Proposition~\ref{prop:laststar}.
\item For every full-support $w\in W_D$ and every $y$
shortest in $W_D y$, either $y^{-1}wy$ is length-additive
or $w=A^{-1}\cdot B$ in $W_D$ with
\[
    \operatorname{Inv}(A y)\cap\operatorname{Inv}(B y)
        =\{\alpha_k\},
    \qquad
    L(k)\le L(u)\quad\hbox{for some }
      u\in\mathcal L(w)\mathbin{\triangle}\mathcal R(w).
\]
Here $D$ is the complement of the vertex being tested.
\end{enumerate}
\end{corollary}
\begin{proof}
If the diagonal test fails at a step, choose a shortest
counterexample $x$. It has full support in $S$.
Otherwise take $D=\operatorname{supp}(x)$ in
Lemma~\ref{lem:gramcut}, with $y=1$.
In a reduced expression for $x$ let $r$ be the last
letter to appear for the first time. Its preceding
prefix uses $D=S\setminus\{r\}$, hence the parabolic
prefix on $D$ has full support in $D$. The first test
is excluded by Lemma~\ref{lem:gramcut}. For the second,
the proof of \cite[Lemma~5.6]{SeriesV} gives a
coefficient of degree strictly below $N-L(u)$ in
the surviving standard lift, while the single common
inversion gives a product of degree at most $L(k)$.
Again this contradicts Lemma~\ref{lem:gramcut}.
Apply Theorem~\ref{th:gramtest}.
\end{proof}

\subsection{The triangle with two labels three}
\label{sub:lasttriangle}

We record an elementary comparison for the geometric
representation. If a nonnegative vector $z$ stays
nonnegative under all words for one Coxeter matrix, it
still does so after increasing any of the exponents.
Indeed write $s^+,s^-$ for the actions at the larger
and smaller matrix, respectively, using the common
basis of simple roots. Take a word $s_1\cdots s_n$
reduced at the larger matrix. In the telescoping
difference of the two actions on $z$ each term is
\[
      s_1^+\cdots s_{h-1}^+
          (s_h^+-s_h^-)s_{h+1}^-\cdots s_n^- z .
\]
The suffix acts on $z$ with nonnegative result.
The difference sends that vector to a nonnegative
multiple of $\alpha_{s_h}$, and the prefix sends
this root to a positive root. Thus all the terms
are nonnegative. One may also include further
generators by first taking them to commute with
all the original ones.

\begin{proposition}\label{prop:lasttriangle}
Suppose $S$ is irreducible and $2$-spherical, $|S|\ge4$,
and $\Gamma(r)=\{i,j\}$ with
$m_{ri}=m_{rj}=3$, $m_{ij}\ge3$. Put
$D=S\setminus\{r\}$ and $E=D\setminus\{i,j\}$.
Let $y$ be shortest in $W_Dy$ and $w\in W_D$ have
support $D$. If $y^{-1}wy$ is not length-additive,
then every root $H$ of Lemma~\ref{lem:grammotion}
for a common inversion equals $\alpha_r$, and
$P(w,y)$ is a singleton.

Suppose in addition that there is no spherical
four-vertex path $s,i,j,u$ with $s,u\in E$.
Then some member of $\{i,j\}$ lies in
$\mathcal L(w)\mathbin{\triangle}\mathcal R(w)$.
In particular~\eqref{eq:gramsaving} is impossible
at $r$ under this extra hypothesis, which holds
whenever every irreducible spherical subset has
at most three vertices.
\end{proposition}

\begin{proof}
Again write letters for roots. Use $H,b,p_k,c_k$
from Lemma~\ref{lem:grammotion} and put
$c=c_{ij}$. In this proof a vector is excluded if
it stays nonnegative under every group element.
By \eqref{eq:grammotion} and (5.3) of~\cite{SeriesV}
the vector
\[
        r+\sum_{k\in D} X_k k,\qquad X_k=(p_k+c_k)/b
\]
has negative image under $y^{-1}$. This remains
true if any of the $X_k$ are decreased to nonnegative
values.

Suppose $H\ne\alpha_r$. Positivity of its reflection
by $r$ gives $p_i+p_j\ge b$. Hence
\[
 X_i\ge\max\{p_i/b,\,1/2+c p_j/b\}
        \ge\frac{1/2+c}{1+c},
\]
and similarly for $j$. For $c\ge1/\sqrt2$ both bounds
are at least $1/\sqrt2$. But $r+(i+j)/\sqrt2$ has
norm squared $2-\sqrt2-c<0$, so is excluded by the
triple test of Section~5.2 of~\cite{SeriesV}.

It remains that $c=1/2$. Some $s\in E$ is joined
to one of $i,j$, say $i$, with $p_i/b\ge1/3$.
Indeed the assertion follows from $p_i+p_j\ge b$
if both vertices have neighbours in $E$. If only
$i$ does then $p_j/b\le1/2+p_i/(2b)$ by $c_j\ge0$,
with the same consequence. There is at least one
attachment by irreducibility.
Set $t=\min(2/3,p_i/b)$. The bounds on the $X_k$
give negative image for
\[
       z(t)=r+(1-t/2)i+(1/2+t/2)j+(t/2)s .
\]
For $X_i$ use $p_j\ge b-p_i$ before truncation and
$X_i\ge2/3$ afterwards. For $X_s$ use $c_{is}\ge1/2$.

In the diagram with just the edges $ri,rj,ij,is$,
all labelled three, apply $r,i,j,r,i$ in that order
to $6z(1/3)$ and $r,j,i,s,r,i$ to $6z(2/3)$.
Both sequences give $2r+2i+2j+s$.
The image has all simple pairings nonpositive.
Thus both endpoints are excluded, also in the
original diagram by the comparison above. Their
whole segment is excluded by linearity. This proves
$H=\alpha_r$.

Write $\alpha=a r$ and $\beta=w\alpha=b r$,
where $a,b\in W_D$. Neither reduced word can use
both $i,j$. Indeed the resulting root would dominate
$r+i+j$ with the same $r$ coordinate, by the growth
calculation of Lemma~\ref{lem:grammotion}. This is impossible
since $r+i+j$ has all simple pairings nonpositive.
The stabilizer of $r$ in $W_D$ is $W_E$. Hence
$w=b v a^{-1}$ with $v\in W_E$, and both $i,j$
must occur between the two words. Interchanging $i,j$
if necessary, we have
\[
        a\in W_{E\cup\{j\}},\qquad b\in W_{E\cup\{i\}}.
\]
The product expression for $w$ gives a reduced expression
with all occurrences of $i$ before all occurrences of $j$,
by the deletion condition. This order persists under
braid moves. A first braid mixing $i,j$ would require
an alternating subword of length at least three.

This fixes the orientation of $i,j$ for every common
pair. For two factorizations $b v a^{-1}=b' v'(a')^{-1}$
with this orientation we obtain
\[
    a^{-1}a',\, b^{-1}b'\in
    W_{E\cup\{j\}}\cap W_{E\cup\{i\}}=W_E .
\]
Thus both roots are uniquely determined.

If $\beta=r+i$, we can take $b=i$, giving
$w\in i W_{E\cup\{j\}}$. Then $i$ is a left descent
and the order of the letters excludes it as a right descent.
Likewise $\alpha=r+j$ makes $j$ a right descent
and not a left descent. It remains to consider the
case in which both roots require a further effective move.
After the first $i$ on the $\beta$ side, the next
effective move is by some $s\in E$ joined to $i$.
Likewise on the $\alpha$ side there is a $u\in E$
joined to $j$. Put $d=c_{is}$ and $f=c_{ju}$.
Coordinatewise we have
\[
      \beta\ge r+i+2d s,\qquad
      \alpha\ge r+j+2f u .
\]
Here and below, decreasing any of the $D$ coordinates
of a convex combination of $\alpha,\beta$ to a
nonnegative number preserves negativity under $y^{-1}$.

If $s$ is joined to $j$, their average dominates
$r+(i+j+s)/2$. Reflecting this vector by $r$ gives
$(i+j+s)/2$, with all simple pairings nonpositive.
This is impossible. Likewise $u$ commutes with $i$.
In particular $s\ne u$. If $s,u$ are joined, the
same argument with $r+(i+j+s+u)/2$ gives a contradiction,
since each vertex of the four-cycle has two neighbours
there. Thus these four vertices form the path $s,i,j,u$.

If that path is nonspherical, the standard form gives
$(1-d^2)(1-f^2)\le c^2$, where $c=c_{ij}$.
Indeed eliminate the two orthogonal endpoints, leaving
diagonal entries $1-d^2,1-f^2$ and off-diagonal entries
$-c$. Choose $0<\theta<1$ such that
\[
    (1-d^2)\theta\le c(1-\theta),\qquad
    (1-f^2)(1-\theta)\le c\theta .
\]
From $\theta\beta+(1-\theta)\alpha$ retain the vector
\[
           r+\theta(i+d s)+(1-\theta)(j+f u).
\]
Reflection by $r$ removes the $r$ coordinate. Both
endpoint pairings of the resulting vector are zero,
and the two inequalities give nonpositive pairings
at $i,j$. All other pairings are nonpositive as well.
This final contradiction proves the assertion on the
descents. Since the unique $\alpha$ is conjugate to
$r$ and $L(i)=L(j)=L(r)$, the left side
of~\eqref{eq:gramsaving} is at most $\delta_L(w)$.
\end{proof}

\subsection{Adding a vertex with large incident labels}
\label{sub:gramstarfamily}

At a step of Theorem~\ref{th:gramtest} suppose
$x=U\cdot y$ is a shortest counterexample with parabolic
prefix $U$ on $D$, where $W_D$ satisfies {\rm(T)} and
the finite factor formula.

\begin{corollary}\label{lem:gramsuffix}
If $U=V\cdot h\cdot Z$ with a simple $h\in D$ and
$\ba_D(U)=L(h)$, then $V=1$. In particular if $W_D$ is
finite dihedral and $U$ has full support, $U$ is the
longest word, the active proper alternating word, or
a word of length two with its heavier letter first.
\end{corollary}
\begin{proof}
Use Theorem~3.33 of~\cite{SeriesV} with $F=\{h\}$.
In a finite dihedral group the remaining cases have
the value of the heaviest letter. Apply the first
assertion at its last occurrence.
\end{proof}

\begin{theorem}\label{th:gramstarfamily}
Let $S=\{s\}\sqcup K$ be finite and $2$-spherical. Suppose
$m_{si}\ge3$ for every $i\in K$, at most one
$m_{si}$ equals three, and if $m_{si}=3$ then $m_{ij}\ge4$ for every
$j\in K\setminus\{i\}$. Suppose in addition that
\[
  i,j\in K,\quad m_{ij}=2
       \quad\Longrightarrow\quad m_{si},m_{sj}\ge5 .
\]
At a positive integral weight assume that $W_K$ satisfies
{\rm(T)} and the finite factor formula. Then $W$ satisfies
the finite factor formula, {\rm(T)} and P15. If the
finite length test of Theorem~3.6 of~\cite{SeriesV}
holds with $B=\ell$ on the spherical subsets of $K$,
then P1--P15
hold in $W$.

In particular, when $K$ is a commuting set and all
$m_{si}\ge5$, the finite factor formula and P1--P15
hold for every positive integral weight. In this case
the factor formula and {\rm(H1)--(H4)} hold at all
nonnegative ordered weights.
\end{theorem}

\begin{proof}
We may assume $|K|\ge2$. Put $d_i=c_{si}$
for $i\in K$ and write letters for the simple roots.
If $i,j\in K$ do not commute, the vector
\begin{equation}\label{eq:apextriple}
                s+d_i i+d_j j
\end{equation}
has nonpositive squared norm. Indeed
$1-d_i^2-d_j^2-2c_{ij}d_i d_j<0$ since one of
$d_i,d_j$ is at least $1/\sqrt2$ and the other
is at least $1/2$. If $i,j$ commute, both $d_i,d_j$
are at least $\cos(\pi/5)$, so the same conclusion
holds. In particular no spherical triple contains $s$.

Fix a shortest counterexample $x$ at a step of
Theorem~\ref{th:gramtest}. A word supported on at most
two letters cannot be such a counterexample, by applying
Lemma~\ref{lem:gramcut} on that support.
The word $x$ cannot start with two letters from $K$.
Indeed, take its parabolic prefix on $K$, of support
$A$, and denote the remaining suffix by $y$. Apply
Lemma~\ref{lem:gramcut} on $A$, then
Lemma~\ref{lem:grammotion}. Here $W_A$ satisfies the
required assumptions by restriction from $W_K$.
The vector $H+\sum_{i\in A}c_i i$ has negative image
under $y^{-1}$. Since $y$ is shortest on the left for
$K$, its inversions lie outside $K$, and $H_s>0$.
For distinct $i,j\in A$ the vector dominates
$H_s(s+d_i i+d_j j)$ with differences supported on $K$.
This contradicts~\eqref{eq:apextriple} and the positivity
observation for a triple in Section~5.2 of~\cite{SeriesV}.

Thus take $D=\{s,i\}$ from the first two letters
and write $x=U\cdot y$ for this parabolic factorization.
For a full-support $w\in W_D$ with $y^{-1}w y$
not length-additive take $\alpha,\beta,H$ as in
Lemma~\ref{lem:grammotion}. Let $\lambda$ sum the
coordinates after application of $y^{-1}$. It is
positive on $s,i$ and negative on
\[
 \nu=H+c_s s+c_i i
   =\sum_{j\in K\setminus\{i\}}
            H_j(j+d_j s+c_{ij} i)+d_i(H_i s+H_s i).
\]
Some $q\in K\setminus\{i\}$ has $H_q>0$ and
$\lambda(q+d_q s+c_{iq}i)<0$. This forces $m_{iq}=2$.
Otherwise at least one of $d_q,c_{iq}$ is at least
$1/\sqrt2$ and the other is at least $1/2$, by the
condition on the edge of label three. Thus
$1-d_q^2-c_{iq}^2-2d_i d_q c_{iq}\le0$. The same triple
test contradicts the strict negativity under $\lambda$.
In particular
\[
                    d_i,d_q\ge\cos(\pi/5).
\]

Put $a_0=-\lambda(q+d_q s)>0$. For any
$j\in K\setminus\{i,q\}$ set $k=\max(1,2c_{qj})$.
Then
\begin{equation}\label{eq:apexcomp}
                \lambda(j+d_j s)\ge k a_0 .
\end{equation}
In fact $j+d_j s+k(q+d_q s)$ has all simple
pairings nonpositive. The pairing at $s$ is zero.
If $q,j$ commute, then $k=1$ and $d_q,d_j$
are at least $\cos(\pi/5)$. Otherwise the pairings
at $q,j$ respectively are
\[
   c_{qj}(1-2d_q^2)-d_q d_j,\qquad
   1-d_j^2-2c_{qj}(c_{qj}+d_qd_j),
\]
both negative by $d_j\ge1/2$ and $d_q\ge\cos(\pi/5)$.
This proves~\eqref{eq:apexcomp} and uniqueness of $q$.

If $H\ne\alpha_q$, reflection by $q$ gives a positive
root. Hence
\[
             H_q\le2d_q H_s+
                  \sum_{j\in K\setminus\{i,q\}}2c_{qj}H_j .
\]
By~\eqref{eq:apexcomp} we deduce
\[
     0>\lambda(\nu)\ge H_s\big(d_i\lambda(i)-2d_q a_0\big).
\]
In particular $H_s>0$ and
\[
             \lambda\left(q+d_q s+\frac{d_i}{2d_q}i\right)<0 .
\]
This is impossible. The vector is supported on a
triple of pairwise finite exponents and its squared
norm is
\[
       1-d_q^2-d_i^2+\frac{d_i^2}{4d_q^2}
       \le\frac54-2\cos^2(\pi/5)<0.
\]
Use the triple test of Section~5.2 of~\cite{SeriesV}.
Thus $H=\alpha_q$. The first effective move from
this root gives $s\alpha_q=q+2d_q s$. A further
effective move would add $4d_i d_q i$. The average
of the two roots would then dominate the same
excluded vector with all changes in $D$.
Consequently $\alpha,\beta$ belong to
$\{\alpha_q,s\alpha_q\}$. Their stabilizers in
$W_D$ are generated by $i,s i s$ respectively,
so the only full-support possibilities are
\[
                            w=s i,\ i s,\ s i s .
\]
For each such $w$ there is only one possible pair
of inversions, as $q$ was unique. In particular
\begin{equation}\label{eq:gramstarone}
        \deg g(T_w)\le a=L(q),\qquad
        \{s,q\}\subseteq\mathcal L(s y).
\end{equation}
Here the degree follows from Lemma~5.5 of~\cite{SeriesV},
and the descent assertion from inversion of $s\alpha_q$
by $y^{-1}$ and minimality of $y$. In particular $y$
begins in $q$ and $s y$ begins in the longest word
on $\{s,q\}$.

It remains to bound the coefficients of these three
indices in the surviving standard lift of
$h=T_{U^{-1}}T_U$ from the proof of
Lemma~\ref{lem:gramexclude}. Put $b=L(s)$, $c=L(i)$,
$w_0=w_D$, and $\xi_t=v^{L(t)}-v^{-L(t)}$ for a
letter $t$. In the ordinary square the coefficients
of $T_{si},T_{is}$ both equal
$\mathbf1_{U=w_0}\xi_s\xi_i$. The coefficient of
$T_{sis}$ is
\[
       \xi_i\big(\mathbf1_{i\in\mathcal R(Us)}
                     +\mathbf1_{U=w_0}\xi_s^2\big).
\]
Indeed use standard orthogonality to compute
$\tau(T_U T_{w^{-1}} T_{U^{-1}})$. For the last
coefficient expand $T_U T_s$ as $T_{Us}$ plus
the descent term. The mixed terms vanish since
$U i\ne U s$. Compare \cite[Lemma~4.9]{XieComplete}
for the length-two coefficients.

We check the cases of Corollary~\ref{lem:gramsuffix}.
If $U=w_0$, no term is discarded and the degrees
are at most $2b+c$. Since $U$ ends in $s$ we have
\[
     N> f(x)\ge \tfrac52\max\{b+c,\,b+a\}\ge 2b+c+a
\]
by \eqref{eq:gramstarone}. For the length-two case
no term is discarded either. The square has standard
indices of length at most three, all of intrinsic
value at most $\max(b,c)<N$. The only possible
nonzero coefficient occurs for $U=i s$ at $T_{sis}$,
with degree $c$. Here $x=i s y$ begins in $i q$
by \eqref{eq:gramstarone}, so $N>f(x)\ge c+a$.

Finally let $U$ be the active alternating word of
length $m_{si}-1$. Only the longest term can be
discarded. The correction at $T_w$ is then the
coefficient of $T_{w_0}$ in $h$ multiplied by
$v^{L(w)-L(w_0)}$. Its degree is at most
\[
                     L(w)-2\min(b,c).
\]
Indeed the first coefficient has degree at most
$2L(U)-L(w_0)$ since each degree gained in
successive simple products costs at least the same
amount in final weight. Also
$L(U)=L(w_0)-\min(b,c)$. If $b>c$ the corrected
coefficients have degrees at most $2b-c$ and
$N> f(x)\ge\tfrac52(b+a)$ since $U$ ends in $s$.
If $c>b$ they have degrees at most $c$ and
$N>f(x)\ge c+a$ since $U$ ends in $i$ and $y$
begins in $q$.

In every case the degrees are strictly below $N-a$.
Together with \eqref{eq:gramstarone} this contradicts
Lemma~\ref{lem:gramcut} in its surviving standard
form. Apply Theorem~\ref{th:gramtest} for the first assertion.
Since a spherical subset containing $s$ has size at most
two, Theorem~3.6 of~\cite{SeriesV} gives the second assertion,
with P12 following by restriction. For commuting $K$
the finite input is immediate. The ordered statement
in that case follows by \cite[Corollaries~3.30 and~3.7]{SeriesV}.
\end{proof}

\begin{example}\label{ex:starwall}
Take three commuting generators $K=\{i,j,k\}$ and let $m_{si}=m_{sj}=m_{sk}=6$.
Put $L(i)=L(j)=L(k)=1$ and $L(s)=b\ge0$.
First take the word $i j k s i s i s$. Permuting the
three leaves at the start gives alternating parts on
$\{s,i\}$ of length at most six, with six attained
when $i$ ends the first block. Thus a braid of
length six is available in this case. It gives
$j k s i s i s i$, which has no further such move
except the reverse. In particular the only
rank-two longest factors containing $s$ are
those on $\{s,i\}$. Here the maximum is $3(1+b)$,
always at least the weight of $i j k$.

Instead take $w=i j k s i s$. All expressions
differ only by permuting the three leaves, and the
longest alternating string has length four. Thus
$\ba_L(w)=\max\{3,b\}$. For $b>3$ the first four
letters already attain the value. For $b<3$ the
prefix $i j k$ attains it, so $i j k$ and $w$ are
right equivalent there and on the wall $b=3$.
For $b>3$ their values separate them.
\end{example}

\begin{theorem}\label{th:gramadjoin}
Let $S$ be finite and $K\subseteq S$ such that every $2$-spherical
subset of $K$ is spherical. Allow $K$ to have arbitrary
rank and finite components of arbitrary type.
Order the remaining generators as $s_1,\ldots,s_l$.
For $s=s_a$ let $D=K\cup\{s_1,\ldots,s_{a-1}\}$.
Suppose $m_{si}\ge3$ for $i\in D$, and for each pair
$i,j\in D$ for which the three exponents on $s,i,j$
are finite impose the following two conditions.
\begin{enumerate}
\item If $m_{ij}=2$ then $m_{si},m_{sj}\ge5$.
\item Otherwise at most one of $m_{si},m_{sj},m_{ij}$
is three.
\end{enumerate}
Then $\ba_L=m_L$ and {\rm(H1)--(H4)} hold at all
nonnegative ordered weights, with P1--P15 at positive
integral weights. In particular A{\rm(a)}, refinement
and the integral filtrations hold. It suffices, for
example, to take every new exponent at least five.
\end{theorem}

\begin{proof}
Restrict to a $2$-spherical subset $T$. Start with the
finite subgroup on $T\cap K$ and adjoin the remaining
generators in the specified order. Each step satisfies
Theorem~\ref{th:gramstarfamily}. By induction we have
the finite factor formula, {\rm(T)} and P15 at every
positive integral weight. On $T$ no spherical triple
can contain a new letter, by considering the last such
letter of the triple. Thus every maximal spherical
subset of size at least three is $T\cap K$.
Every external letter is joined to all its vertices.
This verifies~(3.11) of~\cite{SeriesV}.
Theorem~3.26 of~\cite{SeriesV} gives P2 and
the integral properties. The argument of
Theorem~4.1 of~\cite{SeriesVI} gives P1--P15. For nonnegative
ordered weights on $T$ use Corollary~3.30 of~\cite{SeriesV}
and Theorem~3.26 of~\cite{SeriesV}.

To reassemble the system apply Theorem~4.8 of~\cite{SeriesV}
at integral weights. In particular the factor formula
holds there, so Corollary~3.30 of~\cite{SeriesV} gives it
at ordered weights as well. The integral properties
extend to ordered weights by Theorem~3.1 of~\cite{SeriesII}. Refinement and
the filtrations follow.
\end{proof}

\begin{example}\label{ex:gramadjoin}
Take $W_K$ of type $B_n$, $n\ge3$, and adjoin two
generators $s,t$ with exponent six between them
and to every member of $K$. Let $b$ be the weight
on the exceptional generator of $B_n$, $a$ the
common weight on the others, $c=L(s)$ and $d=L(t)$.
For nonnegative weights one has
\[
               \ba_L(w_K s t)=
                   \max\{nb+n(n-1)a,c,d\}.
\]
Indeed no braid across the two last positions is
possible. The finite longest element contains $n$
occurrences of the exceptional generator and $n(n-1)$
ordinary ones, as one sees by changing each sign
in turn. Thus $w_K$ and $w_Kst$ are right equivalent
precisely when both new weights are at most
$nb+n(n-1)a$. This is a comparison with the whole
finite parabolic, including when one of its original
weights vanishes.
\end{example}

\subsection{Two commuting generators with common neighbours}
\label{sub:gramhubs}

The descent test alone gives no saving when the two
descent sets agree. We give an example where the
parabolic square still rules out that case.
Suppose
\[
 S=\{r,s\}\sqcup K,\quad m_{rs}=2,\quad
 m_{ij}=2\quad(i,j\in K,\ i\ne j),\quad m_{ri}=3
                      \quad(i\in K).
\]
Write $p=|K|$, $a=L(r)=L(i)$ for $i\in K$, and $b=L(s)$.
For $A\subseteq K$ put $d_A=\prod_{i\in A} i$.

\begin{proposition}\label{prop:gramhubs}
Take $D=S\setminus\{r\}$ and $p\in\{2,3\}$. For $i\in K$
assume $m_{si}$ is finite and $1/p+1/m_{si}\le 2/3$.
At a positive integral weight assume the step hypotheses
of Theorem~\ref{th:gramtest} and assume P1--P15 and
the finite factor formula on $W_D$.
No shortest counterexample to \eqref{eq:gramtest} has a
parabolic prefix on $D$ of full support there.
\end{proposition}

\begin{proof}
Write such a counterexample as $x=U\cdot y$. Use
Lemma~\ref{lem:gramcut} and the surviving standard lift
$h''$ of $h=T_{U^{-1}}T_U$ in the proof of
Lemma~\ref{lem:gramexclude}. We must have a full-support
$w\in W_D$ for which
\begin{equation}\label{eq:gramhubsw}
    \deg[T_w]h''+\deg g(T_w)\ge N,
    \qquad g(T_w)=\mathsf T_{y^{-1}}\mathsf T_w\mathsf T_y .
\end{equation}
In particular $y^{-1}w y$ is not length-additive.

First determine the common inversions. Use the letters
for roots and put $c=\sqrt3/2$ if $p=2$ and $c=1/2$
if $p=3$. Then
\[
                  r+\frac12\sum_{i\in K} i + c s
\]
cannot have negative image under $y^{-1}$. Its reflection
by $r$ pairs nonpositively with every simple root.
In fact the new $r$ coordinate is zero for $p=2$
and $1/2$ for $p=3$, and $c_{si}\ge c$ throughout.
If $H$ in Lemma~\ref{lem:grammotion} differs from
$\alpha_r$, reflecting $H$ by $r$ gives a positive
root. Thus $\sum_{i\in K}H_i\ge H_r$. In
(5.3) of~\cite{SeriesV} the $s$ coordinate after
division by $H_r$ is at least $c$, while all the
coordinates on $K$ are at least $1/2$. This contradicts
the preceding observation. Hence $H=\alpha_r$.

In building either inversion from $\alpha_r$, a first
effective use of $s$ would add at least $2c$ in its
coordinate, since one of the neighbours must already
have acted. The average in \eqref{eq:grammotion} would
give the same contradiction. Thus the two roots are
$d_B\alpha_r,d_A\alpha_r$ for subsets $A,B\subseteq K$.
The stabilizer in $W_D$ of $\alpha_r$ is $\langle s\rangle$,
so full support gives
\[
                      w=d_A\cdot s\cdot d_B,\qquad A\cup B=K.
\]
This expression is unique by the parabolic double coset
factorization, since $K\cap s K s=\varnothing$.
Thus there is just one common inversion, and
$\deg g(T_w)\le a$ by Lemma~5.5 of~\cite{SeriesV}.

The left and right descents of $w$ in $K$ are $A$ and
$B$ respectively, again by the double coset description.
In the proof of \cite[Lemma~5.6]{SeriesV} both descent
indicators at each $i\in K$ must agree with that of
$i\in\mathcal R(U)$ for a coefficient of degree at least
$N-a$. Hence $A=B=K$ and $U=V\cdot d_K$.
Now $d_K y$ has all the left descents in $K$, and
also $r$ since $d_K\alpha_r$ is an inversion of $y$.
It follows that $x$ has the longest factor on
$K\cup\{r\}$, of type $A_3$ or $D_4$. In particular
\begin{equation}\label{eq:gramhubslow}
             N>f(x)\ge
             \begin{cases}6a,&p=2,\\12a,&p=3.\end{cases}
\end{equation}

For $w=d_K s d_K$ put $M=\sup_{u\in W_D}\deg(T_u T_w)$.
We have
\begin{equation}\label{eq:gramhubsupper}
                     \deg[T_w]h''\le M .
\end{equation}
Indeed, every canonical coefficient of $h''$ at $z$
has degree at most $\ba_D(z)$, as the coefficients
at surviving indices agree with those of $h$ and
the others have degree below $N<\ba_D(z)$. By P4
each canonical index of $C_z T_{w^{-1}}$ has value
at least $\ba_D(z)$, and all coefficients have degree
at most $M$, since $w=w^{-1}$. By P1,
\[
       \deg [T_w]C_z=\deg\tau(C_z T_{w^{-1}})
                                 \le M-\ba_D(z).
\]
This proves \eqref{eq:gramhubsupper}.

If $b\le a$ then $M\le 2pa+b$, and $M+a<N$ by
\eqref{eq:gramhubslow}. If $b>a$ all $m_{si}$ are
even and at least four. Then
\[
                  M\le\max\{2pa,b+2a\}.
\]
To see this, in the successive simple multiplications
only a step keeping the same index on a descent can
add positive degree. If this does not happen at $s$,
the bound $2pa$ suffices. Otherwise let $v$ be the
index at that step. Any letter contributing degree
on either side in $d_K$ must be a right descent of
$v$, since the letters in $K$ commute and occur once
on each side. At most one member of $K$ can be such
a descent along with $s$, since the corresponding
triples are nonspherical. This proves the estimate.

Thus \eqref{eq:gramhubsw} requires $N\le b+3a$,
forcing $b>3a$ for $p=2$ and $b>9a$ for $p=3$.
In particular $f(U)=b$. Indeed $s$ occurs in $U$,
while any larger finite value on $D$ must come
from a pair $\{s,i\}$. It would be at least
$3b-2a$ for $p=2$ and $2b-a$ for $p=3$, both
greater than $N$ in the respective ranges.

As $V$ has no right descent in $K$,
write $U=V'\cdot s\cdot d_K$.
By Corollary~\ref{lem:gramsuffix}, using $L(d_K)=pa<b$,
we have $V'=1$.
Finally for $U=s d_K$ the ordinary square
$T_{d_K}T_s^2 T_{d_K}$ has degree at most $b$,
since $d_K s d_K$ is reduced and $pa<b$.
Consequently $\deg h''\le b$ by triangularity.
But $x=s d_K y$ has $s r$ as a prefix, so
$N>f(x)\ge a+b$. This contradicts
\eqref{eq:gramhubsw} and proves the proposition.
\end{proof}

\begin{corollary}\label{cor:gramhubs}
Consider the diagram in Proposition~\ref{prop:gramhubs}
with $p=2$ or $3$ and all $m_{si}\ge6$ finite.
For every positive integral weight the finite factor
formula and P1--P15 hold. At all nonnegative ordered
weights $\ba=m_L$ and {\rm(H1)--(H4)} hold.
\end{corollary}
\begin{proof}
First let $p=2$. All proper standard parabolics are
finite or of rank at most three, so the required
assertions there follow from the finite inputs and
the dimension-two result. A shortest counterexample
to the diagonal test has full support by
Lemma~\ref{lem:gramcut} on its support, as otherwise
$y=1$ in that lemma. The last new letter cannot be
$s$ or a member of $K$, by Proposition~\ref{prop:laststar}.
Indeed each such vertex has two commuting neighbours
with nonspherical triple. Proposition~\ref{prop:gramhubs}
excludes $r$. Now apply Theorem~\ref{th:gramtest}
and Corollary~3.7 of~\cite{SeriesV}, since the only
spherical triple is of type $A_3$. The restriction
of the factor formula gives P12.

For $p=3$ deleting a leaf gives the case $p=2$.
Deleting $s$ gives a finite parabolic of type $D_4$,
and deleting $r$ gives Theorem~\ref{th:gramstarfamily}.
Again a shortest counterexample has full support.
The last new letter cannot be $s$ since its three
incident labels exceed three. Each leaf has two
commuting neighbours with nonspherical triple.
Thus Proposition~\ref{prop:laststar} leaves only $r$,
excluded by Proposition~\ref{prop:gramhubs}.
Apply Theorem~\ref{th:gramtest}. The maximal spherical
subsets are the $D_4$ and pairs by
Example~3.23 of~\cite{SeriesV}. Theorem~3.22 of~\cite{SeriesV}
supplies the integral properties, with the remaining
assertions as in Theorem~4.1 of~\cite{SeriesVI}. At ordered
weights use Corollary~3.30 of~\cite{SeriesV} and
Theorem~3.22 of~\cite{SeriesV} in both cases.
\end{proof}

\subsection{Common inversions in a four-cycle}
\label{sub:gramcycle}

Let $S=\{r,s,i,j\}$ with $m_{rs}=m_{ij}=2$ and all
other exponents finite and at least three, at least
one of them greater than three. Put $D=\{s,i,j\}$.
Assume that $R(r)$ is spherical. After interchanging
$i,j$ if necessary, write
\[
  m_{ri}=3,\quad 3\le m_{rj}\le5,\quad
  c=c_{rj},\quad d=c_{si},\quad e=c_{sj}.
\]
Here letters in root expressions denote simple roots
or reflections, according to their position.

\begin{lemma}\label{lem:cyclesmall}
Let $y$ be shortest in $W_D y$ and $w\in W_D$ have
full support there. For every $\alpha\in P(w,y)$ the
root $H$ of Lemma~\ref{lem:grammotion} is $r$.
The two roots $\alpha,w\alpha$ lie in
\[
                       \{r,ir,jr,ijr\},
\]
with the possible additional roots $sir,sjr$ only if
$m_{rj}=3$ and $\min(m_{si},m_{sj})=3$.
\end{lemma}

\begin{proof}
Write
\[
 H=P r+Q s+I i+J j,\qquad
 u=-(H,i),\quad v=-(H,j),\quad t=-(H,s).
\]
All these numbers are nonnegative and $P>0$.
The roots $H,iH,jH,sH$ belong to $\operatorname{Inv}(y)$.
Indeed for each $k\in D$ one of the reduced expressions
used for the pair in Lemma~\ref{lem:grammotion} uses
$k$, so the corresponding root dominates $kH$ with
difference supported in $D$. By the two-root argument of
Lemma~5.2 of~\cite{SeriesV} their pairings exceed
$-1$. Thus
\begin{equation}\label{eq:cyclepairs}
 u^2+v^2<1,\qquad
 t^2+u^2+2dtu<1,\qquad t^2+v^2+2etv<1 .
\end{equation}

Set
\[
 A=\tfrac34-c^2,\qquad B=1-d^2-e^2,\qquad C=d/2+ce .
\]
Projection off the orthonormal pair $i,j$ gives
\[
 H=P(r+i/2+cj)+Q(s+di+ej)-u i-v j ,
\]
and therefore
\begin{equation}\label{eq:cycleproject}
 AP^2-2CPQ+BQ^2=1-u^2-v^2>0,\qquad
 CP-BQ=t+du+ev .
\end{equation}
In particular $AP>CQ$. By \eqref{eq:cyclepairs} we have
$t+du<1$ and $t+ev<1$, whence
\[
             CP-BQ<1+\min(du,ev)\le1+1/\sqrt2 .
\]
We show $Q=0$. Recall that every positive coordinate
of a positive root is at least one. Indeed build the
root from a simple one by reflections increasing its
coordinates, reversing successive reflections at
positive pairings. A coordinate first becomes positive
by adding a sum of multiples $2c_{kl}\ge1$ of
previously positive coordinates. Thus $Q>0$ would
give $Q\ge1$ and $P/Q$ would exceed the larger
zero of $A X^2-2CX+B$.

If $c\ge1/\sqrt2$, then $A\le1/4$,
$C\ge1/4+1/(2\sqrt2)$ and $B\le1/2$. The quadratic
is negative at $4$, so $CP-BQ>(4C-B)Q>1+1/\sqrt2$.
For $c=1/2$ take $d\ge e$ by symmetry.
If $e\ge1/\sqrt2$ then $B\le0$ and $C\ge1/\sqrt2$,
so $P/Q>4C$ gives $CP-BQ>2$.
If $e=1/2$ and $d\ge\cos(\pi/5)$ the quadratic is
negative at $5/2$ and
$CP-BQ>(5C/2-B)Q>3/2$, contrary to $ev<1/2$.

The remaining case is $c=e=1/2$, $d=1/\sqrt2$.
Here $t,u,v$ belong to $\{0,1/2,1/\sqrt2\}$.
Indeed each is less than one by~\eqref{eq:cyclepairs}.
The two reflections in question generate a finite
subgroup, as in Lemma~5.2 of~\cite{SeriesV}.
By \cite[Proposition~29]{Cass} it is conjugate into
a spherical standard parabolic. The only maximal
ones are of type $A_3$ or $B_3$, giving the asserted
list by the ordinary root systems of these types.
Consequently $u^2+v^2\le3/4$ and
$t+du+ev\le3/4+1/(2\sqrt2)$.
For this latter estimate use \eqref{eq:cyclepairs}
in turn for $t=1/\sqrt2,1/2,0$.
On the other hand for $\Delta=C^2-AB>0$,
\eqref{eq:cycleproject} gives
\[
 CP-BQ\ \ge\
 \frac{\Delta Q+C\sqrt{\Delta Q^2+A/4}}{A}
 \ \ge\ 4C^2-1/4>3/4+1/(2\sqrt2),
\]
where the second inequality uses $Q\ge1$,
$A=1/2$ and $B=1/4$. This proves $Q=0$.

Now $t=dI+eJ<1$ gives $I=0$ or $J=0$.
The dihedral positive roots on $r,i$ or $r,j$
with nonpositive pairing against $i,j$ give $H=r$
except possibly $H=2cr+j$ for $m_{rj}=4,5$.
In this case $u=c\ge1/\sqrt2$, $t=e\ge1/2$,
contrary to~\eqref{eq:cyclepairs}.

To finish, both roots in the given pair have
$r$-coordinate one, and $ir,jr$ are inversions.
Neither root can have full support in $S$, since
$r+s+i+j$ pairs nonpositively with every simple root,
and the difference from this vector would be
nonnegative and supported in $D$. Thus any effective
use of $s$ in forming a root from $r$ gives a root
on just one of the two paths through $i$ or $j$.
The first such move gives $sir$ or $sjr$, necessarily
an inversion as well. Pairing this root with $jr$
or $ir$, respectively, gives
\[
              \tfrac12-2c^2-4cde>-1 .
\]
This requires $c=1/2$ and $\min(d,e)=1/2$.
A further move on the first branch would give
$isir=r+4d^2 i+2d s$. For $d=1/2$ this move is
ineffective, while for $d\ge1/\sqrt2$ the pairing
with $jr$ is $1/2-2d^2-2de<-1$. The other branch
is symmetric. Without an effective use of $s$
the assertion follows from the commutativity of $i,j$.
\end{proof}

\begin{lemma}\label{lem:cyclelift}
In the situation of Lemma~\ref{lem:gramexclude}
put $E=\ba_D(U)$. There are $z,w\in W_D$ with
$\operatorname{supp}(w)=D$,
$\ba_D(z)=E$, $\mathcal L(z)=\mathcal R(z)=\mathcal R(U)$
and
\begin{equation}\label{eq:cyclelift}
          E+\deg[T_w]C_z+
             \sum_{\alpha\in P(w,y)}l_L(\alpha)\ge N .
\end{equation}
\end{lemma}
\begin{proof}
In the proof of \cite[Lemma~3.31]{SeriesV} replace the
ordinary square $h=T_{U^{-1}}T_U$ by
\[
              h_0=v^E\sum_{\ba_D(z)=E}
                    ([v^E][C_z]h)\, C_z .
\]
By triangularity and P8, each canonical coefficient
in $h-h_0$ has degree strictly below the intrinsic
value of its index. Thus (3.19) of~\cite{SeriesV} preserves
the calculation at degree $N$ for every projection.
By P8 the surviving indices $z$ have both descent sets
equal to $\mathcal R(U)$. The full-support standard
part of $h_0$ contributes at degree $N$, so
Lemma~5.5 of~\cite{SeriesV} proves the assertion.
\end{proof}

\begin{lemma}\label{lem:cycleequal}
Suppose $m_{ri}=m_{rj}=m_{sj}=3$ and $m_{si}\ge4$.
Under the step hypotheses of Theorem~\ref{th:gramtest},
no shortest counterexample has a parabolic prefix
on $D$ of full support there.
\end{lemma}

\begin{proof}
All weights are equal. Use their common value as
unit, so that the relevant exponents, including
$N$ in a counterexample, are integers in this unit.
As before write $x=U\cdot y$, $E=\ba_D(U)$.
Use the leading canonical lift $h_0$ in the proof of
Lemma~\ref{lem:cyclelift}. Thus some $z$ with
\[
     \ba_D(z)=E,\qquad
     \mathcal L(z)=\mathcal R(z)=\mathcal R(U)=:J
\]
and some $w$ of full support in $D$ satisfy
\begin{equation}\label{eq:cycleequal}
        E+\deg[T_w]C_z+|P(w,y)|\ \ge\ N>f(x)\ge E
\end{equation}
by Lemma~5.5 of~\cite{SeriesV}. In particular there is
a common pair. Both $ir,jr$ are inversions, as is $r$.
Writing $y=r\cdot y'$ shows that $y'$ begins in $ij$.
Thus $f(x)\ge3$ if $J$ contains $i$ or $j$.
If $ijr$ is inverted and $J$ contains both $i,j$,
then $ij y$ begins in the longest element of type
$A_3$ on $i,r,j$, so $f(x)\ge6$.

By Lemma~\ref{lem:cyclesmall} a pair $(gr,hr)$
requires $g,h\in\{1,i,j,ij,si,sj\}$. The stabilizer
of $r$ in $W_D$ is $\langle s\rangle$, so the only
products to consider are $h g^{-1}$ and $h s g^{-1}$.
The pair involving both $ij$ and $si$ is impossible
since $(ijr,sir)=1/2-2d^2-d<-1$. To check multiplicities, form the two products for each of
the $36$ ordered choices of $g,h$, cancel equal neighbours and
apply $ij=ji$ and $jsj=sjs$. Drop the words of smaller support
and read the possible initial and final letters after these
moves. Up to inversion this leaves
$ijs,isj,ijsi,ijsj,jsis,sijs,ijsij,jsijs$. Only
$ijs,isj,ijsj,sijs$ can have two simultaneous pairs, and
each then needs $sjr$. Indeed $ijs$ has the three formal
pairs $(sj,i),(si,j),(1,ij)$ in the notation $(g,h)$,
and the last two are incompatible. No other full-support
word has more than two formal pairs.

Two consequences will be used. Whenever $sjr$ is
inverted and $s\in J$, the element $s y'$ has
left descents $s,j$ since $r(sjr)=s\alpha_j$
in root notation and $s$ is not a left descent of
$y'$. Thus $f(x)\ge3$ from $s y=r s y'$.
If $sir$ is inverted as well, then $s y'$ also
has left descent $i$, so $D$ is spherical and
$f(x)\ge L(w_D)$. Here $w_D$ denotes the longest
element of $W_D$. Two simultaneous pairs require
$sjr$, so $f(x)\ge3$ whenever both occur.

For clarity we recall the equal-parameter rules
needed in applying \eqref{eq:cycleequal}. For $w<z$
put $\mu(w,z)=[v^{-1}][T_w]C_z$ in the common unit.
If this is nonzero and $k\in\mathcal L(z)\setminus
\mathcal L(w)$ then $z=kw$, by the eigenrelation
for $T_k$. The right version also holds. Conversely
if $k\in\mathcal L(w)\setminus\mathcal L(z)$,
nonzero $\mu(w,z)$ gives $w\le_L z$ by the simple
multiplication formula. In particular a Bruhat
cover with such a descent gives this comparison,
since the coefficient on a cover is one.
We obtain
\[
              \ba_D(sijs)=\ba_D(ij)=2,\qquad
              \ba_D(ijsj)=\ba_D(jsj)=3.
\]
For the first identity delete the first $s$ and
then the last $s$, using a new descent on each
corresponding side. For the second delete the
initial $i$, using the new left descent $s$.
The reverse inequalities follow from the reduced
factors by P4.

If $z=w$, the equal descent sets leave only $ijsij$
and $sijs$. The former gives $E\le5$ by P1 and
the general bound $\ba_D(w)\le L(w)$, whereas
$N>f(x)\ge6$. The latter gives $E=2$, while both
$sir,sjr$ are inverted and $s\in J$, so
$N>f(x)\ge L(w_D)\ge9$. Both contradict
\eqref{eq:cycleequal}.

It remains that $w<z$, there are two pairs,
$\mu(w,z)\ne0$ and $E=f(x)=N-1$. In particular
$E\ge3$. If $J$ is not contained in
$\mathcal L(w)\cap\mathcal R(w)$, then $z$ is
obtained by prepending or appending one missing
descent to $w$. For the four possibilities
$ijs,isj,ijsj,sijs$, retaining only equal left
and right descent sets gives respectively
$sijs$, no element, $ijsij$, no element.
These short products use only the relations above.
But $sijs$ has value two, and in the case $ijsij$
we have $ijr$ inverted and $J=\{i,j\}$, so
$E=f(x)\ge6> L(ijsij)$.

Otherwise $J$ is nonempty and contained in both
descent sets. For $w=sijs$ we have $J=\{s\}$
and $E=f(x)\ge L(w_D)$, impossible since $U$
is not the longest element of this finite group.
For $w=ijsj$ we have $J=\{j\}$. Its extra left
descent $i$ gives $w\le_L z$. Hence $E\le3$ by
P4, and equality would imply $w\sim_L z$ by P9,
contrary to their different right descent sets.
This proves the lemma.
\end{proof}

\subsection{The degree estimate for a four-cycle}
\label{sub:gramcycletrace}

Continue with the diagram in Section~\ref{sub:gramcycle}.
Put $K=\{i,j\}$, $R=\{r,i,j\}$, $a=L(r)=L(i)$,
$b=L(s)$, $h=L(j)$, $q=\max(a,h)$ and
$p=\min(a,h)$. Recall $d_A=\prod_{k\in A} k$
for $A\subseteq K$.

\begin{lemma}\label{lem:cycletrace}
Suppose $W_D$ is infinite. For $z\in W_D$ with
$\ba_D(z)=E$ and $w=d_A s d_B$ one has
\[
 E+\deg[T_w]C_z\le
 \begin{cases}
  3q,& b\le q,\\
  \max\{2q+p,b,E-b\},& b>q .
 \end{cases}
\]
\end{lemma}

\begin{proof}
Compute $\tau(C_z T_{w^{-1}})$ by standard products
$T_u T_{w^{-1}}$ with coefficients of degree at most
zero. By P4 only canonical indices of value at least
$E$ occur in the total product. Thus for the trace
we may project every summand onto these canonical
indices, after which P1 saves at least $E$ in degree.
The expansion into canonical indices costs no degree.

In the successive simple multiplications call keeping
an index at a descent a fold. Without a fold at $s$,
at most three leaf letters can fold. Indeed four would
require all of $K$ as right descents immediately before
and after multiplication by $s$, giving an index with
all of $D$ as right descents. Thus the gain is at most
$2q+p$. At a fold at $s$ let $v_0$ be the index there.
Any leaf folded on either side also belongs to
$\mathcal R(v_0)$ by commutativity of the two leaves.
At most one leaf belongs to this set. The gain is at
most $b+2q$, which proves the first bound.

Now suppose $b>q$. At a fold at $s$ with no leaf
in $\mathcal R(v_0)$ the bound $b$ suffices.
Otherwise let $k$ denote the unique such leaf,
$u_k=L(k)$, $F=\{s,k\}$ and $v_0=v_1\cdot w_F$
the parabolic factorization. The degree gained up to
and including the fold at $s$ is at most $b+u_k$.
For the remaining factor substitute
\[
      T_{v_0}T_{d_A}
       =T_{v_1} C_{w_F} T_{d_A}
        -\sum_{t<w_F}v^{L(t)-L(w_F)}
                   T_{v_1t} T_{d_A}.
\]
The summand for $t=w_F k$ has degree at most $-u_k$.
Indeed $v_0 k$ has no right descents in $K$.
All other terms in the sum have degree at most
$-b+a+h$, since deleting at least two letters from
a longest alternating word to obtain a reduced
alternating subword costs at least $b$, as does
deleting the last $s$. Thus the sum, with the
earlier gain, contributes at most
$\max(b,2q+p)$ after the trace saving of $E$
and adding $E$ back.

The term containing $C_{w_F}$ has degree at most
$u_k$. In fact the left side has this bound, and
so does each term of the sum since $b>q$.
All its canonical indices have value at least
$L(w_F)\ge2(b+u_k)$ by P4, as $m_{sk}$ is even.
By P1 this part contributes at most
$E+b+2u_k-2(b+u_k)=E-b$, proving the estimate.
\end{proof}

We record the finite comparison that is needed when
the edge of label four meets a lighter endpoint.

\begin{lemma}\label{lem:cycleB}
Let $m_{ri}=3$, $m_{rj}=4$, $h<a$.
Then $\ba_R(j w_R)=6a-2h$.
If $W_D$ is finite and $U\in W_D$ satisfies
$\mathcal R(U)=\{i\}$, then
\[
                      \ba_D(U)\le5a-2h .
\]
In case $m_{si}=4$, $m_{sj}=3$, every element
of $W_D$ distinct from $w_D$ has value at most $3a+h$.
\end{lemma}

\begin{proof}
For $R$ the largest value below the longest one in
Section~\ref{sub:dom} is $6a-2h$. It is attained
at $j w_R=w_R j$. Indeed all shorter elements are
suffixes of coatoms. For adjacent generators $k,l$
with $L(k)\ge L(l)$ the coatom $w_R l$ has value
at least that of $w_R k$. The cover
$w_R k l<w_R k$ has the new right descent $k$,
so \eqref{eq:covercoef} gives $w_R k l\le_R w_R k$.
Now use $w_R l=k\cdot(w_R k l)$ since $w_R$ is central.
Apply this along the path from $j$ to $i$.
The longest element alone attains $L(w_R)$, as
$\ba_R(u)\le L(u)$ for every $u$. This last bound
also follows from P1 and P4 by applying the trace
argument of Lemma~\ref{lem:cycletrace} to
$\tau(C_u T_{u^{-1}})=1$.

The only finite possibilities for $D$ have
$(m_{si},m_{sj})=(3,4)$ or $(4,3)$, by the unequal
end weights. In the latter case
Section~\ref{sub:dom} at ratio $a/h>1$ gives
$3a+h$ as the largest value below the longest one,
including at $a=2h$ by specialization.
For $\mathcal R(U)=\{i\}$ we may bound the value
by that of $w_D w_{\{s,j\}}$, since $U$ is a suffix
of this element. Indeed $U w_{\{s,j\}}$ is reduced
and is a suffix of $w_D$.

In the two cases $w_D w_{\{s,j\}}$ has respective
expressions $isjsi$ and $isijsi$, of equal-parameter
values one and two in the common unit. For the first,
delete successive initial letters down to the last
letter using new left descents. For the second, use
\[
        isijsi,\quad sijsi,\quad ijsi,\quad ijs,\quad ij .
\]
Each deletion gives a return by~\eqref{eq:covercoef}
at equal weights, using the same side as the deletion.
On each open finite chamber a fixed cell has a fixed
character by the finite cell-module description in
Section~\ref{sub:affinput}. A constituent therefore gives
the same linear Schur degree throughout the chamber.
Compare with equality by first refining the equal ray
lexicographically towards this chamber and then
projecting. In the first case the forms on $0<h/a<1$ specializing
to one give the bound $2a-h$ by
Section~\ref{sub:dom} and Theorem~4.5 of~\cite{SeriesII}.
In the second case $3a+h\le5a-2h$ if $h\le2a/3$.
For $h>2a/3$ use $1<a/h<2$. The only form
specializing to two there is $a+h$.
This proves the claim.
\end{proof}

\begin{proposition}\label{prop:cyclestep}
In the four-cycle of Section~\ref{sub:gramcycle},
assume the step hypotheses of Theorem~\ref{th:gramtest}.
There is no shortest counterexample whose parabolic
prefix on $D$ has full support there.
\end{proposition}

\begin{proof}
Write $x=U\cdot y$ and put $J=\mathcal R(U)$,
$E=\ba_D(U)$. All the required intrinsic properties
hold on $D$, by finiteness or Theorem~4.1 of~\cite{SeriesVI}.
We may exclude the case of Lemma~\ref{lem:cycleequal},
allowing interchange of $i,j$. By
Lemma~\ref{lem:cyclesmall} each full-support $w$
with $P(w,y)\ne\varnothing$ has the form
\[
               w=d_A s d_B,\qquad A\cup B=K .
\]
Indeed $\langle s\rangle$ is the stabilizer of $r$
in $W_D$. The expression is unique by parabolic
double coset factorization, with respective descent
sets in $K$ equal to $A,B$. Thus there is just
one common pair, $(d_B r,d_A r)$, of weight $a$.
Also $s$ cannot be both a left and a right descent
of $w$. Otherwise $A,B$ are both proper, since
a simultaneous descent in all of $D$ would require
$w=w_D$ of length greater than five. The only
remaining words $isj,jsi$ have no such descent.

Apply the comparison of the two diagonal indicators
in the proof of \cite[Lemma~5.6]{SeriesV}. Some
such $w$ must have coefficient of degree at least
$N-a$ in $h''$, so at every letter of weight at least
$a$ both of its descent indicators must agree with
membership in $J$. In particular $i$ belongs to both
$A,B$ and to $J$. Thus $ijr$ is inverted by $y^{-1}$
in root notation, since one of $A,B$ contains $j$.
It follows that $ij y$ begins in $w_R$.
If $h\ge a$ we have $K\subseteq J$, and if
$b\ge a$ then $s\notin J$.

For $K\subseteq J$ we obtain $f(x)\ge L(w_R)$.
If $j\notin J$, then $h<a$ forces $m_{rj}=4$.
In this case $i y$ begins in $j w_R$, so
Lemma~\ref{lem:cycleB} applies. We have proved
\begin{equation}\label{eq:cyclefloor}
 N>f(x)\ge
 \begin{cases}
 6a & m_{rj}=3,\\
 15a & m_{rj}=5,\\
 6a+3h & m_{rj}=4,\ j\in J,\\
 6a-2h & m_{rj}=4,\ j\notin J .
 \end{cases}
\end{equation}
In all cases the lower bound exceeds $3q+a$.

Use now the possibly different indices $w,z$ of
Lemma~\ref{lem:cyclelift}. Still $w=d_A s d_B$ and
\begin{equation}\label{eq:cyclecost}
       N\le E+\deg[T_w]C_z+a\le E+a .
\end{equation}
If $W_D$ is infinite, Lemma~\ref{lem:cycletrace} and
\eqref{eq:cyclefloor} require $b>q$ and
$N\le b+a$, since $E-b+a<E$. In particular $b>3q$.
The only possible value $E$ in $[b,b+a)$ is $b$.
Indeed the letters in $K$ together have weight below
$b$, and every larger dihedral value is at least
$2b-q$ by the dihedral formula. Now write
$U=V\cdot s\cdot d_C$ using the final $s$.
By Corollary~\ref{lem:gramsuffix} we have $V=1$,
and full support gives $C=K$. Hence $x=s ij y$
begins in $s r$, and $f(x)\ge b+a$, a contradiction.

Suppose $W_D$ is finite. The ordinary trace bound
in the proof of Lemma~\ref{lem:cycletrace} gives
$E+\deg[T_w]C_z\le L(w)\le2a+2h+b$.
Here $b\le q$ since one edge at $s$ has label three.
This contradicts~\eqref{eq:cyclefloor} if $j\in J$.
Otherwise $h<a$. For $J=\{i\}$ we have $E\le5a-2h$
by Lemma~\ref{lem:cycleB}, contrary to
\eqref{eq:cyclecost}. For $J=\{i,s\}$ we have $b<a$,
so $m_{si}=4$, $m_{sj}=3$, $b=h$.
By Lemma~\ref{lem:cycleB} we have $E\le3a+h$.
Since $s$ is missing from at least one descent set
of $w$ and belongs to both descent sets of $z$,
the corresponding eigenrelation gives
$\deg[T_w]C_z\le-h$. Thus $N\le4a$, again impossible.
\end{proof}

\begin{theorem}\label{th:gramcycle}
Let $S$ consist of the four vertices of a cycle,
with the opposite pairs commuting, all cycle labels
at least three, allowing infinite labels.
Then $\ba=m_L$ and {\rm(H1)--(H4)} hold at all
nonnegative ordered weights, and P1--P15 hold
at positive integral weights.
\end{theorem}

\begin{proof}
By Theorem~4.8 of~\cite{SeriesV} it suffices to consider
finite labels, since all proper standard parabolics
are finite or covered by Theorem~4.1 of~\cite{SeriesVI}.
If all four labels are three we are in
$\widetilde A_3$. Use the affine input and the
consequence of Shi's results in
Section~\ref{sub:affinput}. In every other case
a shortest counterexample to the diagonal test
has full support by Lemma~\ref{lem:gramcut}.
Take $r$ last to occur for the first time.
Its neighbours commute, so Proposition~\ref{prop:laststar}
forces $R(r)$ to be spherical.
Proposition~\ref{prop:cyclestep} excludes this case
as well. Apply Theorem~\ref{th:gramtest}.
No spherical subset has four elements. Thus
Theorem~3.20 of~\cite{SeriesV} supplies P2 and
the integral properties. The factor formula gives
P12, and the remaining properties follow as in
Theorem~4.1 of~\cite{SeriesVI}. This also justifies the
initial reduction. For the ordered extension apply
Corollary~3.30 of~\cite{SeriesV} and
Theorem~3.20 of~\cite{SeriesV} again.
\end{proof}

\subsection{Diagrams with irreducible spherical triples}
\label{sub:grammatching}

\begin{theorem}\label{th:grammatching}
Let $S$ be finite. Suppose that every spherical triple of simple reflections
is irreducible. At all positive integral weights P1--P15
hold. At every nonnegative ordered weight we have
$\ba_L=m_L$ and {\rm(H1)--(H4)}.
Consequently A{\rm(a)}, refinement and the integral
filtrations hold on the whole parameter space.
\end{theorem}

\begin{proof}
In a $2$-spherical subset no generator can commute with
two others. Indeed it would give a spherical triple
which is a direct product. Thus the commuting pairs
form a matching, that is, no two have a common
endpoint. Conversely this matching condition on each
$2$-spherical subset suffices. No spherical subset
has four elements. In fact a finite Coxeter diagram
is a forest, whereas on four such vertices each vertex
has at least two neighbours.

First work in a $2$-spherical system at a positive
integral weight and use induction on rank. Ranks at
most three follow from finite type and
Theorem~4.1 of~\cite{SeriesVI}. Suppose the rank is at least
four. The diagram is connected. At a step of
Theorem~\ref{th:gramtest} suppose there is a shortest
counterexample $x$. As in Theorem~4.1 of~\cite{SeriesVI} it
has full support. Let $r$ occur last for the first time
and put $D=S\setminus\{r\}$. Apply
Lemmas~\ref{lem:gramcut} and~\ref{lem:gramexclude}
to the parabolic prefix on $D$.

At least $|S|-2$ vertices are joined to $r$.
Proposition~\ref{prop:laststar} excludes three or more
since no four vertices are spherical. Thus $|S|=4$
and $r$ has exactly two neighbours. If they do not
commute, Proposition~\ref{prop:laststar} requires both
incident labels to be three. Proposition~\ref{prop:lasttriangle}
then contradicts~\eqref{eq:gramsaving}. If the neighbours
commute, the diagram is a four-cycle and the assertion
is already Theorem~\ref{th:gramcycle}. This proves
the required degree bound and $\ba=m_L$.
Theorem~3.20 of~\cite{SeriesV} gives P2 and the
integral properties. Restriction of $m_L$ gives P12.
The other properties follow as in the proof of
Theorem~4.1 of~\cite{SeriesVI}.

For arbitrary exponents use Theorem~4.8 of~\cite{SeriesV}.
The iterated maximum in~(4.13) of~\cite{SeriesV} is $m_L$,
since each spherical subset belongs to a maximal
$2$-spherical subset. Corollary~3.30 of~\cite{SeriesV}
and Theorem~3.20 of~\cite{SeriesV} extend the
assertions to ordered weights, including on the
coordinate faces. The remaining conclusions follow from
\cite[Theorem~4.3]{SeriesIII} and \cite[Theorem~6.3]{SeriesIV}.
\end{proof}

\begin{example}\label{ex:grammatching}
Consider $m_{01}=m_{03}=m_{13}=4$, $m_{12}=m_{23}=3$, and $m_{02}=2$. The two spherical triples are $012$ and $023$, both of type $B_3$. The simple weights are $L(0)=b$ and $L(1)=L(2)=L(3)=a$. At $a=b>0$, every adjacent chamber partition refines the wall partition, and each wall cell module has an integral filtration by the chamber modules. Adjoining any number of generators having exponent four with each earlier generator does not change the unique commuting pair. A triple containing that pair and a new generator has labels $2,4,4$ and is affine, so Theorem~\ref{th:grammatching} still applies.
\end{example}

\begin{example}\label{ex:grammatchingH}
Take six generators $s_i,t_i$ for $1\le i\le3$.
Let $s_i,t_i$ commute for each $i$, let
$m_{s_1s_2}=3$, $m_{t_1s_2}=5$ and take all remaining
exponents to be six. The three omitted edges are
disjoint and the triple on $s_1,s_2,t_1$ is of type
$H_3$. For the word
\[
          t_2\, w_{\{s_1,s_2,t_1\}}\,s_3
\]
the largest value is the maximum of
$15L(s_1),L(t_2),L(s_3)$ and $L(t_2)+L(s_2)$.
Indeed the outside letters occur only once and
are separated by the entire middle factor, except
that $t_2$ may commute with an initial $s_2$ of that
factor. The other outside bonds have exponent six.
No braid of length six can be the first to involve
either outside letter. The formula exhibits a
comparison between a spherical triple and a commuting
pair even though one letter belongs to both.
\end{example}

\subsection{An order of first appearances}\label{sub:gramorder}

We can apply the restriction on the last new letter
at every prefix, with neighbours counted only among
the preceding letters. This gives a rank reduction.

\begin{lemma}\label{lem:gramorder}
Let $S$ be $2$-spherical and suppose that at a positive
integral weight every proper standard parabolic satisfies
P4, P8 and the finite factor formula. Let $x$ be a
shortest counterexample at a step of
Theorem~\ref{th:gramtest}. There is a reduced expression
of $x$ with the following property. List its letters
in order of first appearance. For each new letter $h$,
let $A$ be the set listed before it and let $J$ be its
neighbours in $A$. Then either
\begin{enumerate}
\item $\{h\}\cup J$ is spherical, or
\item $J$ consists of two noncommuting generators
and both labels at $h$ on this triple are three.
\end{enumerate}
In particular, at most three earlier generators are
joined to $h$, and three are possible only in a
spherical $D_4$. Any reduced prefix of $x$ whose order already satisfies
the conditions can be retained. In particular any
first letter of $x$ may be prescribed.
\end{lemma}

\begin{proof}
As before, $x$ has full support. Suppose a reduced
prefix has been chosen with support $A\subsetneq S$.
Extend this prefix to the parabolic prefix $U$ on $A$
and write $x=U\cdot y$. This is possible by taking
the parabolic prefix of the remaining suffix. If
$A$ is empty, choose any initial letter. Otherwise
Lemma~\ref{lem:gramcut} gives $w$ supported on all of
$A$ for which $y^{-1}wy$ loses length.

Use Lemma~\ref{lem:grammotion} on $A$ and write the
root $H$ there as $\sum_{j\in S}H_j\alpha_j$.
Expanding the simple pairings gives
\[
 H+\sum_{i\in A}c_i\alpha_i
 =\sum_{h\notin A}H_h
       \left(\alpha_h+\sum_{i\in A}c_{hi}\alpha_i\right)
   +\sum_{j\in A}H_j\!
           \sum_{i\in A\setminus\{j\}}c_{ji}\alpha_i .
\]
Let $\lambda$ be the sum of the coordinates after
applying $y^{-1}$. It is negative on the left side
by~\eqref{eq:grammotion} and strictly positive on each
simple root in $A$. For some $h\notin A$ we therefore
have
\[
        \lambda\left(\alpha_h+
                  \sum_{i\in A}c_{hi}\alpha_i\right)<0.
\]
In particular $\lambda(\alpha_h)<0$, so $h$ is a
left descent of $y$. The proof of
Proposition~\ref{prop:laststar} applies on $\{h\}\cup A$.
Indeed in each excluded case the displayed vector
stays nonnegative under every word of that subgroup,
hence under all of $W$ by parabolic factorization.
Thus $h$ satisfies one of the two alternatives.
Append $h$ after $U$ and repeat.
\end{proof}

\begin{lemma}\label{lem:gramcommutingprefix}
Assume the hypotheses of Lemma~\ref{lem:gramorder}.
Suppose $x$ starts with the product $d_A$ of a
nonempty set $A$ of commuting generators, with $A\subsetneq S$.
There is a choice of next letter $k$ as in the
proof of that lemma such that for each $g\in A$
with $m_{gk}\ge4$, the element $x$ starts with
$d_A k g$.
\end{lemma}

\begin{proof}
Write $x=d_A\cdot y$ and take $k$ as in the proof of
Lemma~\ref{lem:gramorder}. Let $\lambda$ be the sum
of the coordinates after applying $x^{-1}$.
In root notation the vector
$\nu=k+\sum_{h\in A}c_{kh}h$ is fixed by $d_A$,
so $\lambda(\nu)<0$. For $g$ as stated put
$c=c_{gk}\ge1/\sqrt2$. We have
\[
  \frac{d_A k\alpha_g}{2c}
    =k+\left(2c-\frac1{2c}\right)g
                +2\sum_{h\in A\setminus\{g\}}c_{kh}h .
\]
All coefficients on $A$ are at least the corresponding
ones in $\nu$, and $\lambda$ is negative on every
member of $A$. Hence $y^{-1}k\alpha_g$ is negative.
As $y$ starts with $k$, it starts with $kg$.
\end{proof}

\subsection{A restriction at the first two letters}
\label{sub:gramfirstpair}

\begin{lemma}\label{lem:gramfirstpair}
Assume the hypotheses of Lemma~\ref{lem:gramorder},
$|S|\ge4$ and that every spherical subset has size
at most three. Suppose a shortest counterexample
starts in $a,b$ with $m_{ab}\ge3$ and write
$x=U\cdot y$ for the parabolic factorization on
$\{a,b\}$. Some left descent of $y$ commutes with
at least one of $a,b$.
\end{lemma}

\begin{proof}
Suppose all the left descents are common neighbours.
Write simple letters also for roots and let $\lambda$
sum the coordinates after applying $y^{-1}$. By the
proof of Lemma~\ref{lem:gramorder} some common neighbour
$j$ has $m_{aj}=m_{bj}=3$ and
\[
                 \lambda\big(j+(a+b)/2\big)<0.
\]
Hence $a,b,j$ have a common weight $l$, and $U$
is the longest element on $a,b$ by
Corollary~\ref{lem:gramsuffix}.

Suppose first $m_{ab}=3$. One of $j+a,j+b$ has
negative image, so $y$ begins in $ja$ or $jb$.
Take the parabolic prefix on $a,b,j$. In this
affine triangle every nonidentity value is $l$
or $3l$ by Theorem~4.1 of~\cite{SeriesVI}. The prefix has
value $3l$ and a proper suffix already contains
$aja$ or $bjb$, as $U$ can end in either letter.
This contradicts Theorem~3.33 of~\cite{SeriesV}.
Here the triangle is a proper parabolic and the
integral hypotheses on it hold by the same
two-dimensional theorem.

Now $d=c_{ab}\ge1/\sqrt2$.
For each common neighbour $j$ of $a,b$ the vector
\[
             j+(1/2+x')a+(1/2+y')b,\qquad
             x',y'\ge1/8,\quad x'+y'=1/2
\]
has norm squared at most $21/32-d<0$. Indeed
$(x')^2+(y')^2\le5/32$. It stays nonnegative
by the triple observation in Section~5.2 of~\cite{SeriesV}.

Take a full-support $w$ in the parabolic giving
a common pair and write $H=P a+Q b+\sum H_k k$
as in Lemma~\ref{lem:grammotion}. Let $B$ be the
set of common neighbours and $T=\sum_{j\in B}H_j$.
Then $T\ge1$, since the only simple roots inverted
by $y^{-1}$ belong to $B$ and every positive
coordinate of a root is at least one.
The vector $H+c_a a+c_b b$ has negative image.
Write its two coordinates on $a,b$ as
\[
  T/2+X=dQ+\sum H_k c_{ak},\qquad
  T/2+Y=dP+\sum H_k c_{bk}.
\]
Thus $X\ge dQ$, $Y\ge dP$. Since $aH,bH$ are
inversions by full support,
$c_a^2+c_b^2+2d c_a c_b<1$, as in the proof of
Lemma~\ref{lem:cyclesmall}. In particular
$c_a,c_b<1$ and $c_a+c_b<\sqrt{2/(1+d)}$.

We claim $P=Q=0$. If just one is positive, say
$P\ge1$ and $Q=0$, then $c_b\ge1/2+d>1$.
If both are positive, then $X,Y\ge T/8$.
For instance $X<T/8$ would give $Q<T/(8d)$
and hence $c_b\ge T/2+dP-Q>1$.
Also $X+Y>T/2$. Indeed the reverse inequality
would give $T\ge2d(P+Q)$ and
\[
    c_a+c_b\ge T-(1-d)(P+Q)
                   \ge (3d-1)(P+Q)>2 .
\]
Consequently we can choose $x',y'$ as above with
$Tx'\le X$ and $Ty'\le Y$. The sum of the
displayed triple vectors with coefficients $H_j$
for $j\in B$ then differs from $H+c_a a+c_b b$
only by nonnegative terms on vertices outside $B$.
This contradicts its negative image under $y^{-1}$.

Now $c_a+c_b=T+X+Y<6/5$. Exactly one common neighbour
$j$ occurs, and no vertex joined to just one of
$a,b$ occurs, as its contribution to the excess
would be at least $1/2$. Thus $H$ lies on $j$
and vertices commuting with both $a,b$.
There is at most one such further vertex $k$, as
two would give a spherical product with $a,b$.
Since $T<6/5$, the dihedral root list leaves only
$H=j$ or $H=kj$, the latter in reflection notation.
Indeed the nonzero coefficients at $j$ are
$\sin(t\pi/m_{jk})/\sin(\pi/m_{jk})$, and a value
above one is at least $\sqrt2$.

The pair inequality forces $c_{aj}=c_{bj}=1/2$.
The stabilizer of $H$ on the pair $a,b$ is trivial.
After a first move by $a$ or $b$, a second move
would give $H+a+(1+2d)b$ or its symmetric version.
This dominates the excluded triple vector with
$x'=y'=1/4$, with difference supported outside the
left descents of $y$. Thus full support requires
the two roots $aH,bH$ in one order or the other,
and $w=ab$ or $ba$. For fixed $w$ there is at most
one pair for each $H$.

Two different common neighbours $j,j'$ cannot
contribute, since for $H$ from $j$ and $H'$ from
$j'$ we have $(H,H')\le0$. Indeed the additional
reflection $k$ occurs in both roots, in neither,
or in just one, when it adds a nonpositive term.
Thus $(aH,bH')\le-1-d$. It follows that the gain
for $ab,ba$ is at most $2l$ by
Lemma~5.5 of~\cite{SeriesV}. In the ordinary square
$T_{U^{-1}}T_U$ each of their coefficients has
degree at most $2l$, by standard orthogonality
and multiplication by the two letters.
Since $N>f(x)\ge m_{ab}l\ge4l$, the square needs
no truncation. All other full-support terms have
degree less than $N$ and gain no degree, in
contradiction to Lemma~\ref{lem:gramcut}.
\end{proof}

\begin{corollary}\label{cor:gramfirstthree}
Under the assumptions of Lemma~\ref{lem:gramfirstpair}
on the system and the weight, one may choose the
order of Lemma~\ref{lem:gramorder} so the first
three vertices do not form a triangle. Any prescribed
reduced prefix using just two letters can be retained.
\end{corollary}
\begin{proof}
For a commuting first pair there is nothing to prove.
For an adjacent pair use the lemma. The third vertex
so obtained has at most one earlier neighbour and
hence admits a completion by Lemma~\ref{lem:gramorder}.
\end{proof}

\subsection{Orders of length six}
\label{sub:gramordersix}

Say that a vertex can be removed if it satisfies one
of the two conditions of Lemma~\ref{lem:gramorder}
relative to all other vertices still present.
When spherical subsets have size at most three,
a vertex of degree greater than two cannot be removed.
For degree two with commuting neighbours the incident
labels must be $3,k$ with $3\le k\le5$. With adjacent
neighbours they must both be three.

We will use two elementary observations on four
vertices. In a complete graph with one edge omitted
only its two endpoints can be removed. The first
removal needs two incident labels three and the
remaining triangle needs at least two more labels
three. In a triangle with a leaf attached, at least
two triangle labels must be three, whether the leaf
is removed first or later.

\begin{proposition}\label{prop:gramordersix}
Assume the hypotheses of Lemma~\ref{lem:gramorder},
$|S|=6$, and that every spherical subset has size
at most three. No order for a shortest counterexample
can end in a vertex $r$ having two neighbours $i,j$
with $R=\{r,i,j\}$ spherical.
\end{proposition}

\begin{proof}
Let $F=S\setminus R$. The three vertices of $F$
form a nonspherical triple, so at most one pair there
commutes. If a pair commutes and one of the remaining
labels is three, the other is at least six.
The vertices $i,j$ commute and the two labels at $r$
are $3,k$ with $3\le k\le5$. Each member of $F$ joins
at least one of $i,j$, and at most one misses each
of them, by the spherical rank bound applied to $R$
and to products of dihedral groups. Call a member
of $F$ single if it joins just one of $i,j$.
If a single $f$ joins $j$ by label three,
then $m_{rj}=5$ and $m_{ri}=3$. Indeed the path
$i,r,j,f$ would otherwise be spherical.
If a single $f$ misses $i$ and commutes with
$g\in F$ joining $i$, then $m_{ig}>3$.
Otherwise $r,i,g$ would be spherical with $f$
commuting with the triple.

Remove $r$. If there are no single vertices, all
remaining degrees exceed two. Suppose next that
$f$ is the only single vertex, joining $j$.
Write $F=\{f,g,h\}$. Only $i,f$ can be removed.

If $f$ is removed it commutes with one of $g,h$,
say $g$. Since $j,h$ are adjacent we have
$m_{jf}=m_{fh}=3$. Now $m_{gh}\ge6$ and $m_{ig}>3$.
This excludes the remaining four vertices by the
first observation above.
If $i$ is removed, the four remaining vertices
cannot form a complete graph, so some pair of $F$
commutes. If $g,h$ are adjacent then
$m_{ig}=m_{ih}=3$, contrary to the commutation of
$f$ with one of them. Thus $g,h$ commute and
the first four-vertex observation applies again,
with $g,h$ as the two possible removals.
After interchanging them, $g$ is removed with
$m_{gj}=m_{gf}=3$. This forces $m_{fh}\ge6$,
so the remaining triangle has $m_{jf}=m_{jh}=3$.
In particular $m_{rj}=5$ and $m_{ri}=3$.
Removal of $i$ required $3,k$ at $i$ towards $g,h$,
with $k\le5$. The path $r,i,g,f$ excludes $m_{ig}=3,4$
by types $A_4,F_4$. Thus necessarily
\begin{equation}\label{eq:gramsixdiagram}
 \begin{gathered}
 m_{ri}=3,\quad m_{rj}=5,\quad m_{ig}=5,\quad m_{ih}=3,\\
 m_{jf}=m_{jg}=m_{jh}=m_{fg}=3,\qquad m_{fh}\ge6
 \end{gathered}
\end{equation}
with all omitted pairs commuting.

Finally suppose $f$ joins only $i$, $g$ only $j$,
and $h$ both. The vertices $f,g$ cannot commute
by the bound on spherical products. If all of $F$
are adjacent, only $i,j$ can be removed. Say $i$
is removed. Then $m_{if}=m_{ih}=3$, forcing
$m_{ri}=5$ and $m_{rj}=3$. Thus $m_{jg}>3$.
In the remaining four vertices only the edge
$j,f$ is missing. The first observation forces
all other labels except $m_{jg}$ to be three.
The path $r,j,h,f$ is then of type $A_4$,
a contradiction.

Otherwise say $f,h$ commute. Now $m_{jh}>3$,
so $j$ cannot be removed. Only $i,f$ remain
possible. In either case a triangle on $j,g,h$
with one leaf is left. Thus $m_{jg}=m_{gh}=3$,
forcing $m_{rj}=5$, $m_{ri}=3$. Thus
$m_{if}>3$ and $m_{fg}\ge6$ by the commuting pair
$f,h$ in $F$. Also $m_{ih}>3$, since $r,i,h,g$
would otherwise form a path of type $A_4$.
Neither $i$ nor $f$ can be removed.

For the sole remaining diagram~\eqref{eq:gramsixdiagram}
the successive removals are forced to be
$r,i,g,j$, followed by $f,h$ in either order.
Indeed these are the only removable vertices at the
first four stages. Take the expression provided by
Lemma~\ref{lem:gramorder} and the parabolic prefix
on $\{f,h\}$. In the remaining suffix $y$ the only
possible left descent is $j$. Otherwise the first
three letters in order of appearance would admit
a different completion. Here every choice at the third
place in this diagram satisfies the local order test
and hence admits a completion by Lemma~\ref{lem:gramorder}.
This contradicts Lemma~\ref{lem:gramfirstpair}.
\end{proof}

\subsection{A reduction to rank five}\label{sub:gramfive}

\begin{theorem}\label{th:gramfive}
Let $S$ be finite. Suppose every spherical subset has size at most three.
At a positive integral weight, the formula $\ba=m_L$
is equivalent to its validity on the $2$-spherical
standard parabolics of rank at most five. In that case
P1--P15 hold. If the formula holds on these parabolics
for a dense set of positive integral directions, then
A{\rm(a)}, refinement and the integral filtrations
hold on the whole parameter space.
\end{theorem}

\begin{proof}
First suppose $\ba=m_L$ on $W$. For each standard
parabolic the intrinsic function is bounded above by
the ambient one, and the intrinsic lower bound of
Theorem~3.4 of~\cite{SeriesV} agrees with the ambient
maximum there. This proves necessity.

Conversely, consider $2$-spherical subsets and induct
on their size. The formula on each subset where it is
known gives {\rm(T)} and P15 by Theorem~\ref{th:gramtest},
then the integral properties by
Theorem~3.20 of~\cite{SeriesV} and P1--P15 by restriction
and the proof of Theorem~4.1 of~\cite{SeriesVI}. It remains to
handle a $2$-spherical system of rank at least six,
assuming the result for all its proper subsets.
A shortest failure of the diagonal test gives an
order as in Lemma~\ref{lem:gramorder}. Every letter
has at most two earlier neighbours.

Write $r$ for the last letter and $K$ for the set
of letters commuting with $r$. Thus $|K|\ge3$.
No triple of $K$ is spherical, since adjoining $r$
would give a spherical four-set. Each member of $K$
therefore commutes with at most one other member of
$K$. Moreover every neighbour of $r$ commutes with
at most one member of $K$. Otherwise the two members
of $K$ together with $r$ and this neighbour would give a spherical
direct product of two finite dihedral groups.

If $|K|\ge5$, every member of $K$ has at least
$|K|-2\ge3$ neighbours already in $K$, and each
neighbour of $r$ has at least $|K|-1$ neighbours
there. None can be penultimate. If $r$ has two
neighbours, they form a spherical triple with $r$
in an irreducible system by
Proposition~\ref{prop:lasttriangle} and
Lemma~\ref{lem:gramexclude}. For $|K|=3$ the rank
is then six, contrary to
Proposition~\ref{prop:gramordersix}. For $|K|=4$
the rank is seven. A member
of $K$ already has at least two neighbours in $K$.
To be penultimate it would have to commute with
both neighbours of $r$, again giving a spherical
four-set.

It remains to consider a last letter $r$ of degree one
in rank six. Write $i$ for its sole neighbour. Here
$|K|=4$, and $i$ has at least three neighbours in $K$.
The penultimate letter $h$ must belong to $K$, commute
with $i$ and with one other member $t$ of $K$, and
be joined to both remaining members $j,k$. The letter
$i$ is joined to $t,j,k$, and $t$ is joined to $j,k$.
Consequently the first four vertices $i,t,j,k$ form a
complete graph with at most one edge missing. The
fourth vertex can have only two earlier neighbours.
Thus $j,k$ commute and we may take $j$ fourth, with
$m_{ji}=m_{jt}=3$. Since $h,t$ commute, the nonspherical
triple $h,t,j$ requires $m_{hj}\ge6$. This contradicts
the condition at $h$, whose earlier neighbours $j,k$
commute.

For the irreducibility used here one may first
separate a direct product. In a reducible system the
factor formula follows from that on the components,
since finite factors attaining the component maxima
can be placed together using commutations. The
reverse bound is Theorem~3.4 of~\cite{SeriesV}. Thus the
induction is complete.

Apply Theorem~4.8 of~\cite{SeriesV} and~(4.13) of~\cite{SeriesV}
to return to arbitrary systems. Finally use
Corollary~3.30 of~\cite{SeriesV},
Theorem~3.20 of~\cite{SeriesV} and the refinement and
filtration theorems for the assertion on all weights.
\end{proof}

\subsection{Eliminating triangles in ranks four and five}
\label{sub:gramtrianglefive}

\begin{proposition}\label{prop:gramtrianglefive}
Assume the hypotheses of Lemma~\ref{lem:gramorder}.
Let $S$ be irreducible of rank four or five, with
every spherical subset of size at most three.
If the diagram contains a triangle, there is no
shortest counterexample.
\end{proposition}

\begin{proof}
Choose the order in Corollary~\ref{cor:gramfirstthree}.
The last vertex $r$ cannot belong to a triangle, by
Propositions~\ref{prop:laststar} and~\ref{prop:lasttriangle}
and Lemma~\ref{lem:gramexclude}. In particular it has
at most two neighbours and $R(r)$ is spherical.
This already treats rank four.

In rank five the fourth vertex $h$ must complete a
triangle on $a,b,h$. Write $A=\{a,b,t\}$ for the
first three vertices. We have
\[
        m_{ha}=m_{hb}=3,\quad m_{ab}\ge3,\quad
        m_{ht}=2 .
\]
The vertex $t$ joins exactly one of $a,b$, say $a$.
It cannot join both by the choice of the first
three vertices. If it joins neither, connectedness
forces $r$ to join $t$ and one vertex of the
triangle. The two remaining vertices of the triangle
would give a spherical product with $r,t$.
Thus the induced diagram on the first four vertices
is a triangle with a leaf.

Write $x=U\cdot y$ on $A$. The only left descent
of $y$ is $h$, since starting with $r$ instead
would make $h$ the last new vertex of a reduced
expression. This is impossible by the same two
propositions. Use letters for roots. We claim that
for every common pair for $w\in W_A$ of full support
the root $H$ in Lemma~\ref{lem:grammotion} equals $h$.

Write
\[
 \begin{gathered}
 H=P h+I a+J b+T t+Q r,\qquad c=c_{ab},\quad d=c_{at},\\
 u=-(H,a),\quad v=-(H,b),\quad z=-(H,t).
 \end{gathered}
\]
Then $P>0$ and $u,v,z\ge0$. The roots $H,aH,bH,tH$
are inversions of $y$ by full support and the
coordinate increase in Lemma~\ref{lem:grammotion}.
In particular
\begin{equation}\label{eq:gramtrianglefive}
   u^2+v^2+2cuv<1,\qquad u^2+z^2+2duz<1,
   \qquad u+v<\sqrt{2/(1+c)} .
\end{equation}
The vector $H+ua+vb+zt$ has negative image under
$y^{-1}$. We may decrease any of its coordinates
other than $P$ to a nonnegative value.

First $I+J<P$. Otherwise, after division by $P$,
the coefficients $X_a,X_b,X_t$ in that vector satisfy
\[
 X_a\ge\max\{I/P,1/2+cJ/P\},\quad
 X_b\ge\max\{J/P,1/2+cI/P\},\quad X_t\ge I/(2P).
\]
For $c\ge1/\sqrt2$ the first two bounds give the
excluded vector $h+(a+b)/\sqrt2$ of
Proposition~\ref{prop:lasttriangle}. For $c=1/2$
we have $I/P\ge1/3$. Indeed
$u\ge P/2+J/2-I\ge P-3I/2$, so $I=0$ is impossible
and $I/P<1/3$ would give $u>P/2>1$ since $I\ge1$.
With $\theta=\min\{2/3,I/P\}$ the bounds therefore
give the excluded vector
\[
        h+(1-\theta/2)a+(1/2+\theta/2)b+(\theta/2)t
\]
from the same proof. This proves the strict inequality.

If $H\ne h$, positivity of its reflection by $h$
now requires $Q>0$ and $r$ joined to $h$.
Thus $r$ commutes with both $a,b$. We have
\[
       u+v=P-(1-c)(I+J)+dT>cP+dT .
\]
If just one of $I,J$ is positive, the opposite
pairing $v$ or $u$ is at least $P/2+c\ge1$.
If both are positive, then $P>2$ and
\eqref{eq:gramtrianglefive} forces $c=1/2$, $T=0$
and $P<4/\sqrt3$. If $r$ joins $t$, we get
$z=dI+c_{rt}Q\ge1$. Otherwise $r$ is isolated
from $A$, so $A$ cannot be spherical. Since
$m_{ab}=3$, we have $m_{at}\ge6$. It follows that
\[
             z\ge\sqrt3/2,\qquad
             u=P/2+J/2-I>3/2-P/2>1/3 ,
\]
again contrary to~\eqref{eq:gramtrianglefive}.

It remains that $I=J=0$, and then $T=0$ by
$P+dT<\sqrt{2/(1+c)}$. The dihedral root list
with $P<\sqrt{2/(1+c)}$ leaves only $H=rh$ besides
$h$. Put $e=c_{rh}$. If $r$ is a leaf, $m_{rh}\ge6$,
since $r,h,b$ with the isolated $t$ cannot be
spherical. But $aH=h+2er+a$ and $h$ are both
inversions and their pairing is $1/2-2e^2\le-1$.
If $r$ joins $t$, the spherical path $t,r,h$
has labels $3,k$ in some order, $3\le k\le5$.
The extended path $t,r,h,b$ cannot be spherical,
so $m_{rt}=3$ and $m_{rh}=5$ by the finite diagrams.
Now $z=e$, $u=1/2$, contradicting the second
inequality of~\eqref{eq:gramtrianglefive}. This
proves the claim.

In particular every common pair lies on $A\cup\{h\}$.
Replace $y$ by its parabolic prefix there. This
preserves its inversions on that subsystem, and it
remains shortest on the left for $A$. Apply
Proposition~\ref{prop:lasttriangle} to this
four-vertex diagram. The common pair is unique
when it exists, and the symmetric difference of
the two descent sets contains $a$ or $b$. The
gain is thus at most $L(h)=L(a)=L(b)$, contradicting
Lemma~\ref{lem:gramexclude} for the prefix on $A$.
\end{proof}

\begin{corollary}\label{cor:gramtriangleclass}
Let $S$ be finite. Suppose every spherical subset has at most three
vertices. At a positive integral weight, to prove
$\ba=m_L$ it suffices to consider induced
$2$-spherical diagrams whose underlying graph is a
four-vertex tree, a five-cycle, a four-cycle with a
leaf, or the complete bipartite graph $K_{2,3}$.
Consequently
the formula, P1--P15 at positive integral weights
and the conclusions on the full parameter space
of Theorem~\ref{th:gramfive} hold without further
conditions when none of these diagrams occurs.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{th:gramfive} in order of increasing
rank and separate direct products. As in that proof,
the formula gives the required properties on all
smaller parabolics. In ranks at most three use the
finite results and Theorem~4.1 of~\cite{SeriesVI}. By
Proposition~\ref{prop:gramtrianglefive} it remains
to consider connected triangle-free graphs.
In rank four the four-cycle is covered by
Theorem~\ref{th:grammatching}, leaving the two trees.

In rank five let $r$ be the last new vertex.
If $r$ has just one neighbour $i$, then $i$ joins
at least two of the other three vertices. Otherwise
a pair on those vertices gives a spherical product
with $r,i$. These three vertices form a nonspherical
triple, as they commute with $r$. They must therefore
form a path, since there are no triangles. The two
joined to $i$ are its endpoints, giving a four-cycle
with a leaf.
If $r$ has two neighbours $i,j$, these commute and
form a spherical triple with $r$. Each remaining
vertex joins at least one of $i,j$, and neither $i$
nor $j$ misses both, by the spherical rank bound.
If the two remaining vertices are adjacent they
cannot share a neighbour, giving a five-cycle.
If they commute, they give $K_{2,3}$ when they
both join $i$ and $j$, and a four-cycle with a
leaf when just one does. Joining one each gives
a spherical product of two dihedral groups and is
impossible.
\end{proof}

\begin{example}\label{ex:gramtriangleclass}
Take a triangle with labels $3,4,6$ and
adjoin a leaf at an endpoint of the edge labelled
three. Give the new edge label four and take
exponent two from the leaf to the other two
vertices. The diagram contains both a spherical
triple of type $B_3$ and a reducible spherical
triple. It passes the test of the corollary.
More generally take a complete graph of any finite
size at least three, with arbitrary finite labels
at least three, and adjoin a single leaf of arbitrary
finite label at least three. Every induced subgraph
on at least four vertices contains a triangle.
Thus the conclusions hold for this family.
\end{example}

\section{Systems with no irreducible spherical triple}
\label{sec:paircomponents}

The restriction on spherical rank in Theorem~\ref{th:gramfive}
is unnecessary when the irreducible components of
spherical diagrams have size at most two. In this
section such components may occur in arbitrary
numbers. We first establish the estimates for
three successive edges of a path. We then show
why the same estimates apply to the first edge
of a possible counterexample in arbitrary rank.
Throughout, $\Phi_D$ denotes the root system of
the standard parabolic on $D$.

\subsection{Paths with three labels at least four}
\label{sub:path4}

The following elementary observation allows a degree estimate
on a parabolic to be used in the ambient group.

\begin{lemma}\label{lem:commontransfer}
Suppose all common inversions of $A,B$ belong to the
root system of $W_D$. Write their left parabolic
factorizations $A=U\cdot A_0$, $B=V\cdot B_0$ on $D$.
If $T_{U^{-1}}T_V=\sum_z b_z T_z$, then
\[
             T_{A^{-1}}T_B=\sum_z b_z T_{A_0^{-1} z B_0},
 \qquad A_0^{-1} z B_0=A_0^{-1}\cdot z\cdot B_0
                 \quad(b_z\ne0).
\]
\end{lemma}
\begin{proof}
Strip a first letter $i$ of $U$ and multiply $T_i$
into $T_B$. The branch $(iA,iB)$ still has all common
inversions in $\Phi_D$, by the simple inversion formula.
The other branch $(i A,B)$ occurs only if both $A,B$
invert $\alpha_i$. For any common inversion $\gamma$
of $i A,B$ we have $i\gamma\in\operatorname{Inv}(A)$.
If $(\gamma,\alpha_i)\le0$, then $i\gamma$ is a
nonnegative combination of $\gamma,\alpha_i$ and
hence also inverted by $B$. Otherwise $\gamma$
is a nonnegative combination of $i\gamma,\alpha_i$
and is inverted by $A$. In either case $\gamma$
belongs to $\Phi_D$. At the end the first word
is $A_0$, which inverts no root of $\Phi_D$, so
each remaining product is reduced.
\end{proof}

\begin{lemma}[Common directions]\label{lem:commonparallel}
For an affine reflection group and positive integral
weights, consider the common inversion walls of $A,B$.
For each parallel class occurring among these walls
take the largest weight occurring in that class.
The degree of $T_{A^{-1}}T_B$ in the ordinary standard
basis is at most the sum of these maxima.
\end{lemma}
\begin{proof}
Two distinct parallel walls have roots with absolute
pairing one. Hence $\mathcal R$ in~(5.5) of~\cite{SeriesV}
takes at most one root from each class.
\end{proof}

\begin{lemma}\label{lem:path4local}
Suppose that the diagram is a path on four vertices
and that its three edge labels are finite and at least
four. Let $F=\{r,s\}$ be an edge and let $y$ be shortest
in $W_F y$. If $F$ is an end edge, assume that the
opposite endpoint is not a left descent of $y$.
Consider all $w\in W_F$ with support $F$. If some
$P(w,y)$ is nonempty, then after interchanging $r,s$
if necessary there is a vertex $t$ joined to $s$ such
that every root of every $P(w,y)$ belongs to the
subsystem on $M=\{r,s,t\}$. Writing $y=Y\cdot y_0$
for its parabolic decomposition on $M$, we have
\[
  \deg(T_{y^{-1}}T_w T_y)=\deg(T_{Y^{-1}}T_w T_Y)
                  \qquad(\operatorname{supp}(w)=F).
\]
\end{lemma}

\begin{proof}
Put $A=c_{rs}$ and $\Delta=1-A^2$. Write $t,u$
for the outside vertices with $t$ joined to $s$,
and $B=c_{st}$. Put $C=c_{tu}$ on an end edge,
$C=c_{ru}$ on the middle edge. The three cosines
$A,B,C$ are at least $1/\sqrt2$.
Use letters for the simple roots and let $\lambda$
sum the coordinates after application of $y^{-1}$.
For a common pair write
\[
  H=Tt+Ru+P s+Q r,\qquad
  e_s=-(H,s),\qquad e_r=-(H,r)
\]
as in Lemma~\ref{lem:grammotion}. Then
\[
   E=e_s^2+e_r^2+2A e_s e_r<1,\qquad
   \lambda(H+e_s s+e_r r)<0 .
\]
Indeed $H,sH,rH$ are inversions by full support, and
$(sH,rH)=1-2E>-1$. Orthogonal projection to the span
of $F$ gives
\[
 E=\begin{cases}
 \Delta+(B^2-\Delta)T^2+\Delta R(2CT-R)
                  &\text{on an end edge},\\
 \Delta+(B^2-\Delta)T^2+(C^2-\Delta)R^2+2ABC T R
                  &\text{on the middle edge}.
 \end{cases}
\]
For example $E/\Delta$ is the squared norm of the
projection of $H$, and the complementary projection
is that of $Tt+Ru$.

On an end edge $T>0$ since $y$ is shortest on the left
for $F\cup\{u\}$. We have $R<CT$. Otherwise
$H+e_s s+e_r r$ dominates $T(t+B s+C u)$, with
differences on $F\cup\{u\}$, whereas $t+B s+C u$
has all simple pairings nonpositive.
Suppose $R>0$. Then $T\ge\sqrt2$.
Indeed, if $P>0$, the only possible positive simple
pairing of $H$ is at $t$, giving
$T>BP+CR\ge\sqrt2$ since positive root coordinates
are at least one. If $P=0$ also $Q=0$, and the
dihedral root list gives $T\ge\sqrt2$ since
$T>R/C>1$. Thus
\[
         E>\Delta+2(B^2-\Delta)+\Delta=2B^2\ge1,
\]
a contradiction. This proves $R=0$.

On the middle edge a pair with $TR>0$ gives
$E\ge B^2+C^2-\Delta+2ABC>1$.
Suppose there are pairs on opposite sides, the first
with $T>0$ and the second with $R>0$. The second pair
gives $\lambda(u+C r)<0$. If the first $H$ differs
from $t$, reflection by $t$ gives $P\ge T/(2B)$,
whence
\[
          \lambda\big(t+B s+A r/(2B)\big)<0 .
\]
Add $\eta C$ times the inequality for the second pair,
where $\eta=1/(2AB)$. Using $2B^2\ge1$ and
$A^2+C^2\ge1$ and decreasing coefficients on $F$
gives
\[
                \lambda\big(t+\eta(A s+r+C u)\big)<0 .
\]
Reflection by $t$ removes the $t$ coordinate and leaves
a vector with all simple pairings nonpositive. This is
impossible, so the first $H$ is $t$ and likewise the
second is $u$. But the two inversions $s(t)$ and $r(u)$
have pairing $-4ABC<-1$. Thus only one side occurs.

The assertion on the degrees now follows from
Lemma~\ref{lem:commontransfer} with the two words
$w^{-1}y,y$, whose common inversions are $P(w,y)$.
\end{proof}

\begin{lemma}\label{lem:path4short}
On a three-vertex path $r,s,t$ with edge labels
$p=m_{rs}\ge4$, $q=m_{st}\ge4$ finite, let
$Y\ne1$ be shortest in $W_{\{r,s\}}Y$. Put
$a=L(r)$, $b=L(s)$, $c=L(t)$ and
$d_w=\deg(T_{Y^{-1}}T_wT_Y)$.
Put $M=\max(a,c)$. Among the words using both $r,s$
and no other letters, only $rs,sr,srs,rsr$ can have
positive degree, and
\[
  d_{rs}=d_{sr}\le b+M,\qquad d_{srs}\le M,\qquad d_{rsr}\le b.
\]
If $d_{rs}>b$ or $d_{srs}>0$, then $sY$ begins in
$w_{\{s,t\}}$. If $d_{rsr}>0$, then $srY$ contains
$w_{\{r,s\}}$.
If $d_{srs}>c$, then $rsY$ contains $w_{\{r,s\}}$.
If $d_{rs}>\max(a,b+c)$, then $srY$ contains
$w_{\{r,s\}}$.
All factors in the implications are length-additive.
\end{lemma}
\begin{proof}
If $(p,q)\ne(4,4)$, these are direct consequences
of \cite[Lemma~5.6(1),(2),(4)]{GaoXie}, with both
outside words given by $Y$ up to inversion.
In (1) the degree is at most $c$. In (2) the prefix
of $Y$ is $t\cdot(rw_{\{r,s\}})$, so $srY$ begins
in $st\cdot w_{\{r,s\}}$ by commutation. In (4)
the two-letter products have degree at most
$\max\{b+c,b+a\}$, and the subcase not requiring
the prefix $(s w_{\{s,t\}})$ on one of the two sides
has degree at most $b$. Only subcase~2 of (4)
can give $d_{rs}>\max(a,b+c)$, and in that case
$Y$ again has prefix $t\cdot(rw_{\{r,s\}})$.

For $(p,q)=(4,4)$ take the fundamental alcove
$0<Y_2<Y_1<1$, with $r$ changing the sign of the
second coordinate, $s$ interchanging the coordinates
and $t$ reflecting the first coordinate about one.
The walls have equations $Y_j=k$ and
$Y_1\pm Y_2=2k$ for $k\in\mathbb Z$, as is also
seen by applying the three generators. The diagonal
walls have weight $b$. A coordinate wall has weight
$a$ at even $k$ and $c$ at odd $k$.
Write $(X,Z)$ for a point in the alcove of $Y$,
so $X>Z>0$. Compare this point and $w^{-1}(X,Z)$
with the fundamental alcove. For $srs$ the only
possible common walls are horizontal, at positive
integers below $Z$. For $rsr$ they have equation
$Y_1-Y_2=2k$ with $0<2k<X-Z$. For $rs$ the
possible directions are horizontal and diagonal,
with horizontal walls again at positive integers
below $Z$ and diagonals $Y_1+Y_2=2k$ for
$0<2k<X-Z$. Inversion gives the same degree for
$sr$. The longest word gives no common walls.
Lemma~\ref{lem:commonparallel} proves the degree
bounds. If $Z>1$ then $sY$ has both left descents
$s,t$.

For completeness the two further conditions are
$Z>2$ for $d_{srs}>c$ and $X-Z>2$ for $d_{rsr}>0$
or $d_{rs}>\max(a,b+c)$. In the last case a diagonal
must occur since the horizontal walls alone contribute
at most $\max(a,c)$.
In the first case $(Z,-X)$, in the alcove of $rsY$,
is separated from the fundamental alcove by all
four walls through $(2,-2)$. In the second case
$(-Z,X)$, in the alcove of $srY$, is separated by
all four walls through $(0,2)$. Both points of
intersection are translates of the origin by the
group. The alcoves incident with such a point
form a residue of type $\{r,s\}$. The projections
of the two alcoves to it are opposite, so joining
through these projections yields a reduced gallery
with factor $w_{\{r,s\}}$. Indeed the four walls
through the point are crossed once, and every other wall
is parallel to one of those four. Hence it cannot
separate both given alcoves from the point, so no
wall is crossed twice.
\end{proof}

\begin{theorem}\label{th:path4}
Let the diagram be a path on four vertices with
three finite labels at least four. At positive integral
weights the finite factor formula and P1--P15 hold.
The factor formula and {\rm(H1)--(H4)} hold at every
nonnegative ordered weight.
\end{theorem}
\begin{proof}
All proper standard parabolics satisfy the hypotheses
of Lemma~\ref{lem:gramorder} by finite type or
Theorem~4.1 of~\cite{SeriesVI}. Take a shortest counterexample $x$
at a step $N$ of the diagonal test. In the order of
that lemma the vertices appear along successive
intervals in the path. Indeed no new vertex can have
two previous neighbours, since such a triple has
nonpositive determinant. Adding a vertex can therefore
never join two earlier components. Since the final
diagram is connected, every nonempty initial set is
connected. Thus the first pair $F$ is an edge.
Write $x=U\cdot y$ with $U\in W_F$ and $y$ shortest
in $W_F y$. When $F$ is an end edge, the opposite
endpoint cannot be a left descent of $y$, since it
would make an interior vertex last new in a reduced
expression, excluded by Proposition~\ref{prop:laststar}.

By Lemma~\ref{lem:gramcut} there is a full-support
index $w\in W_F$ with nonempty $P(w,y)$.
Use Lemma~\ref{lem:path4local} and its notation
$F=\{r,s\}$, $M=\{r,s,t\}$, $y=Y\cdot y_0$.
In particular $Y\ne1$ begins in $t$.
Write $a,b,c,p,q$ as in Lemma~\ref{lem:path4short},
and put
\[
       W_1=p(a+b)/2,\qquad W_2=q(b+c)/2 .
\]
These are the weights of the two adjacent longest
words, also for odd labels. By
Corollary~\ref{lem:gramsuffix} there are three cases.
If $U$ is longest or the active proper alternating
word, put $E=\ba_F(U)$. Use the lift $h_0$ in the proof
of Lemma~\ref{lem:cyclelift}. The cell of $U$ is a
singleton in $W_F$, so $h_0$ is an integral multiple
of $v^E C_U$. By \cite[Lemma~4.2]{XieComplete},
as recalled in Section~\ref{sub:crit}, for $w\le U$ we have
\begin{equation}\label{eq:pathsigned}
  E+\deg[T_w]C_U=
  \begin{cases}
    L(w)&U=w_F,\\
    L'(w)&U\ne w_F ,
  \end{cases}
\end{equation}
where $L'$ reverses the sign of the lighter weight.
Hence the sum of the right side and $d_w$ must be
at least $N$ for some $w$ with support $F$. Only
positive $d_w$ need to be considered, since $N>E$.

For $U=w_F$ Lemma~\ref{lem:path4short} gives
$L(w)+d_w\le2(a+b)\le W_1$ unless
$sY$ begins in $w_{\{s,t\}}$, in which case the
bound is $\max\{2(a+b),a+2b+c\}$.
Then $f(x)\ge W_2$ as well, and
$a+2b+c\le\max(W_1,W_2)$.

Suppose $U$ is the active proper word. Here $p=2k$
and $E=k\max(a,b)-(k-1)\min(a,b)$.
If $a>b$, then $U$ ends in $sr$ and $f(x)\ge a+c$
by the factor $rt$. For $w=rsr$ with $d_w>0$
or $w=rs,sr$ with $d_w>\max(a,b+c)$, the word $x$
contains $w_F$ and $L'(w)+d_w\le2a\le W_1\le f(x)$.
In the latter case $a>c$ by the degree bound on $d_w$.
For $w=rs,sr$ with $d_w\le\max(a,b+c)$ the bound is
$\max(2a-b,a+c)\le f(x)$, which works also for
$srs$ since $L'(srs)=a-2b$.
If $b>a$, the bound for $rsr$ is $2b-2a\le E$.
For $rs,sr$ it is $2b-a\le E$ when $d_{rs}\le b$.
In the remaining cases $sY$ starts in $w_{\{s,t\}}$
and $U$ ends in $s$. Thus
$L'(w)+d_w\le2b-a+\max(a,c)\le W_2\le f(x)$.
All these bounds contradict $N>f(x)$.

For a word $U$ of length two, the heavier letter comes
first. Use the standard square
$T_{U^{-1}}T_U$ as in Lemma~\ref{lem:gramcut}.
No correction is needed, since the length-three
word in the square begins and ends in the lighter letter
and has the value of the heavier one. If $U=rs$ the
only full-support term is at $srs$ and its coefficient
has degree $a$. When $0<d_{srs}\le c$, the prefix $w_{\{s,t\}}$
of $sY$ exposes the factor $rt$, giving $a+c\le f(x)$. If $d_{srs}>c$ then $x$ contains the
longest word on $F$ by Lemma~\ref{lem:path4short},
and $a+d_{srs}\le2a\le W_1$. If $U=sr$ the only
such term is at $rsr$, with coefficient of degree $b$.
A positive $d_{rsr}$ gives the same longest factor,
and $b+d_{rsr}\le2b\le W_1$. This completes the
contradiction to Lemma~\ref{lem:gramcut}.

Apply Theorem~\ref{th:gramtest} and the finite test
for spherical subsets of size at most three, with
P12 by restriction. Corollary~3.30 of~\cite{SeriesV} and
Theorem~3.20 of~\cite{SeriesV} give the ordered
assertions.
\end{proof}

\subsection{Paths without spherical consecutive triples}
\label{sub:path3}

We extend Theorem~\ref{th:path4} to the case where an
edge has label three. Here and below every edge label
is finite. We first record a quantitative variant
of Lemma~\ref{lem:commontransfer}. In its notation,
without the condition on the common inversions, one has
\begin{equation}\label{eq:path3transfer}
   \deg T_{A^{-1}}T_B\le \deg T_{U^{-1}}T_V+
   \sum_{\gamma\in(\operatorname{Inv}(A)\cap
             \operatorname{Inv}(B))\setminus\Phi_D}l_L(\gamma).
\end{equation}
In fact the set $\mathcal R$ in~(5.5) of~\cite{SeriesV}
can be chosen so that
\begin{equation}\label{eq:path3nested}
 \sum_{\gamma\in\mathcal R\cap\Phi_D}l_L(\gamma)
                         \le\deg T_{U^{-1}}T_V,
\end{equation}
simultaneously for any fixed chain of standard
parabolics, with $U,V$ taken in each one. Choose a
reduced expression of $A$ beginning with each of the
nested parabolic prefixes, by successive parabolic
decomposition. In the proof of Lemma~5.5 of~\cite{SeriesV}
expand $T_{z^{-1}}T_{A^{-1}}$ along the reversed
expression and take an attaining term ending at
$B^{-1}$. At the cut $A^{-1}=A_0^{-1}\cdot U^{-1}$
let the intermediate index be $h$. The root set up to
that point lies in $\operatorname{Inv}(A_0)$, disjoint
from $\Phi_D$. During the remaining steps all old
outside roots stay outside, and each fold adds a root
of $\Phi_D$ which stays in that subsystem. Thus the sum
in~\eqref{eq:path3nested} is exactly the fold weight
of this last segment, bounded by the degree of
\[
       [T_{B^{-1}}]T_hT_{U^{-1}}
                    =[T_{h^{-1}}]T_{U^{-1}}T_B .
\]
Since $B=V\cdot B_0$ with $B_0$ minimal on the left
for $D$, multiplying the parabolic product
$T_{U^{-1}}T_V$ by $T_{B_0}$ preserves its degree.
This proves~\eqref{eq:path3nested} and hence
\eqref{eq:path3transfer}.

Consider a path on four vertices with both consecutive
triples nonspherical. Let $x$ be a shortest counterexample
at a step $N$, take the first edge $F=\{r,s\}$ and write
$x=U\cdot y$ as in the proof of Theorem~\ref{th:path4}.
The same argument applies since neither interior
vertex can be last new. Use the notation of
Lemma~\ref{lem:path4local}. Thus $t$ is joined to $s$,
and the fourth vertex $u$ is joined either to $t$
or to $r$. We allow reversal of the notation for a
middle edge. Put
\[
  p=m_{rs},\quad q=m_{st},\quad
  A=c_{rs},\ B=c_{st},\quad
  C=\begin{cases}c_{tu}&\text{on an end edge},\\
                  c_{ru}&\text{on the middle edge}.
      \end{cases}
\]
In particular $A^2+B^2\ge1$. In every applicable
three-vertex subsystem $M=\{r,s,t\}$ write
$y=Y\cdot y_0$ with $Y$ the parabolic prefix on $M$.
It is shortest in $W_F Y$. The prefix on $M$ of $x$
is $U Y$ and every proper suffix of it has smaller
value by Theorem~3.33 of~\cite{SeriesV}.
Write $a=L(r)$, $b=L(s)$, $c=L(t)$ and $d=L(u)$.

We use two elementary coordinate facts. On a path
of three vertices with one edge labelled three and
the other labelled $k\ge6$, each coordinate of a
positive root is zero, one or at least $2\cos(\pi/k)$.
Indeed build a root by increasing coordinates from a
simple root. Until the large edge is used with a
positive coordinate on the other side, the positive
coordinates are ones. A first appearance across that
edge has size at least $2\cos(\pi/k)$. If a coordinate
one then increases, the large-edge contribution at a
previously occupied endpoint is at least
$4\cos^2(\pi/k)$, giving a new coordinate at least two
after subtracting one. For the third vertex, linked
only by the edge labelled three, a coordinate initially
one can increase only after the middle coordinate has
reached at least $4\cos^2(\pi/k)$, since the old one
also contributes to the middle reflection. If the
construction starts at the endpoint of the large edge
away from the middle, the other two coordinates first
become positive with size at least $2\cos(\pi/k)$.
These observations prove the claim. When $k=6$, in
the order of vertices with labels $6,3$, root coordinates
belong to one of the two lattices
\[
       \mathbb Z\times\sqrt3\mathbb Z\times\sqrt3\mathbb Z,
       \qquad
       \sqrt3\mathbb Z\times\mathbb Z\times\mathbb Z ,
\]
as is seen by reflecting the simple roots.

\begin{lemma}\label{lem:path3support}
For $w\in W_F$ with full support, write $H=Tt+Ru+P s+Q r$
for the root of a common pair as in Lemma~\ref{lem:path4local}.
The following alternatives hold.
\begin{enumerate}
\item On an end edge, $R=0$ except possibly when
$q=3$, in which case the only additional possibility is
$H=u+2C t$.
\item On the middle edge, $TR=0$. If pairs from both
sides occur for the same $w$, both outside labels are
three and $L(w)+\sum_{\alpha\in P(w,y)}l_L(\alpha)\le3(a+b)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Use $\Delta,E,\lambda$ and the two identities for $E$
in Lemma~\ref{lem:path4local}. On an end edge again
$T>0$ and $R<CT$, since $B^2+C^2\ge1$.
If $B\ge1/\sqrt2$ and $R>0$, the same argument gives
$T\ge\sqrt2$. Indeed either $C<1/\sqrt2$, when
$T>1/C$ suffices, or both $B,C$ are at least
$1/\sqrt2$. Thus
$E>2B^2\ge1$ as before.

Suppose $B=1/2$ and $R>0$. Then $A,C\ge\sqrt3/2$.
We have $R<2C$, for otherwise $T>2$ and
\[
   E>\Delta+4(1/4-\Delta)+4C^2\Delta\ge1 .
\]
Consequently a construction of $H$ by increasing
coordinates must start at $u$. A first appearance
of $u$ from $t$ would give $R\ge2C$, and an increase
from the initial one would give $R\ge4C^2-1>2C$.
Thus $R=1$. The first $t$ coordinate is $2C$.
For it to increase, $P$ must first increase from $2C$
by using $r$, giving $P\ge 8A^2 C$ and then
$T\ge 8A^2 C\ge6C$. This is impossible since
\[
      E=(1/4-\Delta)T^2+2\Delta C T
                  \ge \min(T^2/4,CT/2).
\]
Therefore $T=2C$. If $P>0$ then $P\ge2C$ and the
pairing at $t$ is $T-P/2-C\le0$. All other simple
pairings are nonpositive, contradicting $(H,H)=1$.
Thus $P=Q=0$, as required.

For the middle edge, $TR>0$ gives $E>1$ as in
Lemma~\ref{lem:path4local} unless $B=C=1/2$.
Indeed when exactly one is $1/2$, $A\ge\sqrt3/2$
and $E\ge B^2+C^2-\Delta+2ABC>1$.
If both are $1/2$, a root using both endpoints
satisfies $TR\ge2A$. To see this, use increasing
coordinates and follow the first crossing of the
edge $rs$. A coordinate on the far side starts at
least at $2A$, and the endpoint there must also
reach this bound. But then
$E\ge\Delta+(A/2)TR\ge1$.

Suppose there are pairs from both sides.
If $B\ge1/\sqrt2$, the argument with $\eta=1/(2AB)$
in Lemma~\ref{lem:path4local} gives $H=t$ on this
side since $A^2+C^2\ge1$. In particular $s(t)$
is an inversion. If $B=1/2$, $s(t)$ is still an
inversion. For $H\ne t$, reflection by $t$ gives
$P\ge T$, so $H$ dominates $T(t+s)$ with
differences on $F$. The same applies on the opposite
side. Thus $-4ABC>-1$ and necessarily $B=C=1/2$.

Here $A\ge\sqrt3/2$. Since $s(t),r(u)$ and $t,u$
are inversions, $y$ begins in $tu w_F$. Indeed
$t,u$ commute, and stripping them leaves both
$r,s$ as left descents. Suppose some $H$ on the
$t$ side differs from $t$. We have $P\ge T$,
$Q\le AP$ and $Q>0$, the last by the pairing at $s$.
In the inversion set of $(tu)^{-1}y$ we have
$utH$ and every positive root on $F$. Pairing
$utH$ first with $r$, then with $s+2Ar$, gives
\[
       1>AP-Q/2,\qquad
       1> 2A^2P-(P+T)/2\ge(2A^2-1)P .
\]
If $Q=1$ then $P>1$, so $P\ge2A$ by the coordinate
observation and the first inequality is impossible.
Otherwise $Q\ge2A$, giving $P\ge2$ and contradicting
the second one. Thus only $H=t,u$ occur.

In forming a pair from $t$ at most two effective moves
are possible. The third would reflect the root
$rs(t)=t+s+2A r$ at a pairing $1/2-2A^2\le-1$.
For such a move from a root $\rho$ by $j\in F$
one would have $\rho+ j$ negative under $y^{-1}$,
since $j(\rho)$ is inverted while $j$ is not,
contrary to the two-root argument in
Lemma~5.2 of~\cite{SeriesV}. The analogous two
second moves on opposite sides are incompatible,
since $(rs(t),sr(u))=A-4A^3<-1$.
After interchanging the sides if necessary the possible
roots are therefore
\[
            t,\ s(t),\ rs(t)\qquad\text{and}\qquad u,\ r(u).
\]
The stabilizers of $t,u$ in $W_F$ are generated by
$r,s$ respectively. The second list forces
$w\in\{rs,sr,rsr\}$ with just one common root on
that side. For each of these words at most two
roots of the first list can be mapped into the same
list, by applying the word or using the cosets of
$\langle r\rangle$. Thus the sum of the weights is
at most $2b+a$, proving the asserted bound.
\end{proof}

\begin{lemma}\label{lem:path3first}
The first edge cannot have label three.
\end{lemma}
\begin{proof}
Otherwise $A=1/2$, $a=b$ and $U=w_F$ by
Corollary~\ref{lem:gramsuffix}. Take a common pair
for a full word from Lemma~\ref{lem:gramcut}.
By Lemma~\ref{lem:path3support} we may name the
vertices so that $H=Tt+P s+Q r$ and $B\ge\sqrt3/2$.
Consider the parabolic prefix $U Y$ on $M$.
It has value $3b$. Indeed every proper suffix has
smaller value, so by Theorem~3.17 of~\cite{SeriesVI} in
the two-dimensional system $W_M$ it starts in an
active word of its value. Such a prefix has the
same left descents, namely $r,s$, and the only
possibility is $w_F$.

Two roots that cannot be inverted by $Y$ are
\[
                t+2B s,\qquad r+s+2B t .
\]
The first inversion would give both $s,t$ as left
descents of $sY$, producing the longest word of
weight $q(b+c)/2>3b$ in $U Y$. The second would
force $Y$ to start in $tsr$. In fact $t$ and
$s+2B t$ are then inverted as well, by minimality
on $F$, and these three inversions give the stated
prefix. But $U$ can end in $r$, so commuting
$r,t$ would give a factor $rsr$ in a proper suffix
of $U Y$. Thus neither root is inverted.

Every inversion under consideration on $M$ is
inverted by $Y$, including $H,rH,sH$. If $H=t$
the first forbidden root already occurs.
Otherwise reflection by $t$ gives $2B P\ge T$.
Put $e_s=BT+Q/2-P$. The root
\[
                    rH=Tt+P s+(P-Q)r
\]
dominates a nonnegative combination of the two
forbidden roots, with the same $t$ coordinate.
To check this, if $P-Q\ge T/(2B)$ use just
$T/(2B)$ times the second. This includes $Q=0$.
Otherwise use $P-Q$ times the second and
$T-2B(P-Q)$ times the first. The required
inequality on the $s$ coordinate becomes
\[
                     (2B^2-1)(P-Q)\ge e_s .
\]
Here $P\ge2Q$ by $e_r\ge0$. If $Q\ge2B$ then
$P-Q\ge2B$. For $q\ge7$ we have
$(2B^2-1)2B>1>e_s$. For $q=6$ we have
$e_s\le\sqrt3/2$ by the two coordinate lattices
and $e_s<1$, so the inequality again holds.
The only other positive possibility is $Q=1$.
In a construction by increasing coordinates,
the $r$ coordinate must then be present before
the $s$ coordinate increases from one. Otherwise
its first appearance would be at least two.
At the increase of the $s$ coordinate the $t$
coordinate is at least $2B$, so
$P\ge4B^2\ge3$. Thus $P-Q\ge2$, as required.
This proves the claimed domination. As the two
forbidden roots and the simple roots of $F$ have
positive images under $Y^{-1}$, we have a contradiction.
\end{proof}

\begin{lemma}\label{lem:path3mixed}
Suppose $F$ is an end edge and some pair for $w$
has $H=u+2C t$. Then
\[
         w\in\{rs,sr,srs\},\qquad
              \deg(T_{y^{-1}}T_wT_y)\le b+d.
\]
Moreover $s y$ contains $w_{\{t,u\}}$ and $y$
contains the alternating word on $\{t,u\}$ one
letter shorter than this longest word, starting at $u$.
\end{lemma}
\begin{proof}
Here $q=3$ and $A,C\ge\sqrt3/2$. Only the first
move by $s$ is possible from $H$. A further move
would be at pairing $-2AC<-1$, excluded as in
Lemma~\ref{lem:path3support}. The stabilizer in
$W_F$ is generated by $r$, so the only words
using both letters are those displayed, each
with at most one common root from this orbit.
That root has weight $d$.

Suppose there is also a pair with root
$H'=Tt+P s+Q r$. If $H'\ne t$, reflection by $t$
gives $P\ge T$ and the nonnegative pairings
$e_r,e_s$ give $Q\le AP$, $Q>0$.
Since $sH$ and $rH'$ are both inversions,
\[
               C\big((4A^2-1)P-2A Q\big)<1.
\]
Indeed the negative of this expression is their
inner product. If $Q=1$, then $P>1$ implies
$P\ge2A$, making the left hand side at least
$2AC(4A^2-2)>1$. Otherwise $Q\ge2A$, so $P\ge2$.
Consequently $C(2A^2-1)P<1$, impossible for
$p\ge7$. For $p=6$ we have
$2\le P<4/\sqrt3$, and the coordinate lattices
give $P=2$, $Q=\sqrt3$ since $Q\le AP$.
The norm of $H'$ then forces $T=2$. Hence
$H'=t+\delta$, with $\delta=t+2s+\sqrt3r$
the null root of the affine subsystem.

For $H'=t$ and for this additional affine possibility,
only $H',sH'$ can occur. Indeed the next root would
be $rsH'$. Its pairing with $sH$ is at most
$C(1-4A^2)<-1$, since $(sH,\delta)=-C$ in the
affine case. Thus for fixed $w$ there is just one
possible root on $M$, or two parallel roots in the
affine case, all of weight $b$. By
Lemma~5.5 of~\cite{SeriesV} or
Lemma~\ref{lem:commonparallel} the local degree is
at most $b$. Use~\eqref{eq:path3transfer} for the
remaining root of weight $d$.

Finally $sH=u+2C(t+s)$ is inverted while $u$ is
not. Thus $t+s$ is inverted and $y=t\cdot s\cdot Z$.
Inversion of $H=t(u)$ gives $u\in\mathcal L(sZ)$,
hence $u\in\mathcal L(Z)$ since $s,u$ commute.
Inversion of $sH=st(u)$ gives
$u\in\mathcal L(tsy)=\mathcal L(stZ)$,
hence $u\in\mathcal L(tZ)$. As
$sy=t\cdot s\cdot t\cdot Z$, the word $tZ$
begins in $w_{\{t,u\}}$, giving both assertions.
\end{proof}

\paragraph{A degree bound on the hyperbolic triple.}
We give the local estimate for $F=\{r,s\}$ on the path
$r,s,t$ with $m_{rs}=p\ge7$, $m_{st}=3$ and
weights $a,b,b$.
Compare \cite[Lemma~5.8 and Corollary~5.9]{GaoXie}.
We will need a stronger bound in the absence of a
specified prefix. Write $Y\in W_{\{r,s,t\}}$ with no left
descent in $F$ and put
\[
             d_w=\deg(T_{Y^{-1}}T_w T_Y)
             \qquad(w\in W_F,\ \operatorname{supp}(w)=F).
\]
We claim
\[
 \begin{aligned}
 d_{sr}=d_{rs}&\le 2(a+b),&
 d_{rsr}&\le a+2b,& d_{srs}&\le\max(2a,b),\\
 d_{srsr}=d_{rsrs}&\le b,& d_{rsrsr}&\le b .
 \end{aligned}
\]
All remaining $d_w$ vanish. For $p\ge8$ one has
$d_{sr}\le a+b+\max(a,b)$ and $d_{srs}\le\max(a,b)$.
If in addition $Y$ has no prefix $t\cdot(rs w_F)$, then
only $sr,rs,srs$ can give positive degree and all three
degrees are at most $\max(a,b)$.

Here is a proof using the inversion bound of
\cite[Lemma~5.5]{SeriesV}. Put $\alpha=\pi/p$,
$[i]=\sin(i\alpha)/\sin\alpha$ and
\[
       \rho=[2]=2\cos\alpha,\qquad
       \sigma=[3]=\rho^2-1,\qquad
       \kappa=[4]=\rho(\sigma-1).
\]
First consider the root $H=Qr+Ps+zt$ of
Lemma~\ref{lem:grammotion} for a pair in $P(w,Y)$.
It lies outside $F$ and has nonpositive pairings with $r,s$.
With $\Delta=1-\rho^2/4$ the projection calculation in
Lemma~\ref{lem:path4local} gives
\[
 \Delta+(1/4-\Delta)z^2<1,\qquad
          0<z<B:=\rho/\sqrt{\rho^2-3}.
\]
The calculation uses only the two inversions $rH,sH$,
so it applies with the second edge label three.
The possible representatives are
\[
 H_1=t,\quad H_2=r+\rho(s+t),\quad
 H_3=\rho r+\sigma(s+t),\quad H_4=\sigma r+\kappa(s+t).
\]
Here $H_3$ is needed only for $p=7,8,9$, and $H_4$
only for $p=8$. 
To prove completeness, take any root $H$ with these
pairing conditions and $0<z<B$. Since
$1=(H,H)\le z(z-P/2)$, reflection in $t$ decreases
the $t$-coordinate to $z'=P-z\le z-2/z$. The only negative
image comes from $H=t$. If $z'=0$, the root $tH$
belongs to the finite subsystem $F$. Its $s$-coordinate
is $[i]$ with $1\le i\le\lfloor p/2\rfloor$.
The two possible $r$-coordinates $[i-1],[i+1]$
are interchanged by $r$, so take the smaller.
For $i=1$ this gives $s+t$ in the orbit of $H_1$.
For $i\ge2$ the inequality $[i]<B$ leaves just the
indices above. Indeed $B$ decreases with $p$, whereas
$[i]$ increases for $p\ge2i$, and
$[3]>B$ at $p=10$, $[4]>B$ at $p=9$.

If $z'>0$, move $tH$ to the representative of its
$W_F$-orbit. We may use induction since each such
decrease is at least $2/B$. For $p=7,8,9$ the upper
bounds $B-2/B$ for $z'$ are respectively less than
$31/10,11/5,37/20$, and for $p\ge10$ less than $8/5$.
Thus $tH$ belongs to the orbit of $H_1$, possibly $H_2$
for $p=7,8$, or $H_3$ for $p=7$.
It must have $s$-coordinate $2z'<P<z'+B$.
In each orbit read the $s$-coordinate after applications
of $s$ along the alternating strings out of the representative.
The coordinates increase by Lemma~\ref{lem:grammotion}
and its following observation.
For $H_1$ the list starts $0,1,\rho^2,\sigma^2$.
Only $\rho^2$ can qualify. For $H_2$ it starts
$\rho,\rho\sigma,\rho(\sigma^2-\sigma+1)$.
Only $\rho\sigma$ can qualify. In the two cases
$(Q,P)$ must be $(\rho,\rho^2)$ or
$(\sigma,\rho\sigma)$, taking the smaller $Q$
since $(H,r)\le0$. Both violate $P+z'\le\rho Q$,
which is $(H,s)\le0$. For $H_3$ at $p=7$ the two
strings start
\[
 \sigma,\ \rho^2,\ \sigma+\rho^2(\sigma-1)
 \quad\text{and}\quad
 \sigma,\ \rho\kappa,\ \sigma+\rho\kappa(\sigma-1).
\]
In both strings the second entry is less than $2\sigma$
and the third exceeds $\sigma+B$. This proves the list.
All the comparisons here follow by substitution, using
$\kappa=\sigma$ for $p=7$ and
$1.8019<2\cos(\pi/7)<1.8020$,
$1.8793<2\cos(\pi/9)<1.8794$. These intervals follow
by evaluating $x^3-x^2-2x+1$ and $x^3-3x-1$ respectively
at the stated rational endpoints and using monotonicity
for $x>\sqrt3$.

We next determine which members of these orbits can
be inverted by $Y$. For such a root $\gamma$ one has
$(\gamma,i)<1$ for $i=r,s$. Indeed, otherwise
$\gamma-(\gamma,i)i$ is nonzero, nonnegative and has
nonpositive squared norm. Its image under $Y^{-1}$ is
negative, contradicting the observation following
Lemma~\ref{lem:grammotion}. Since $Y^{-1}r,Y^{-1}s$
are positive, excluding one term excludes every larger
term along the same string. The possible multipliers
$g$ in $\gamma=gH_j$, with $e$ the identity, are
\[
 \begin{aligned}
 H_1 &: e,s,rs, & H_2 &: e,r,\\
 H_3 &: e,r,s\ \text{and also }sr\text{ if }p=7,
                      & H_4 &: e,s .
 \end{aligned}
\]
In fact $srsH_1,srH_2$ have pairings
$\sigma/2,\kappa/2$ with $s$. For $H_3$, the pairings
of $rsH_3$ with $r$ and of $srH_3$ with $s$ are
$\kappa/2$ and $[5]/2$. Only the latter at $p=7$
can be less than one, and then $rsrH_3$ pairs with
$r$ by $\kappa(\sigma-1)/2>1$. Finally $rsH_4$ pairs
with $r$ by $\sigma(\sigma-1)/2>1$.

If both $gH_j$ and $g'H_j=w gH_j$ occur, then
$w=g' h g^{-1}$ where $h$ fixes $H_j$. The stabilizers
in order are $\langle r\rangle,\langle s\rangle,
\{e\},\langle r\rangle$. We can use
$d_w=d_{w^{-1}}$ by inversion. For $w=sr$ the first
orbit gives at most $t,rs(t)$ and the second at most
$rH_2$. The third gives $rH_3$ and possibly $H_3$
for $p=7$. The fourth gives $H_4$. The root $t$
cannot be counted together with any candidate from
the last two orbits, since its pairing is $\sigma/2$
or $\kappa/2$, greater than one. Further, at $p=8$,
$rH_3$ and $H_4$ cannot both occur, since then
$rH_3$ and $srH_4=sH_4$ would be inverted and
$(rH_3,sH_4)=-\kappa/2<-1$. The orbit weights are
$b,a,b,a$ respectively, with $a=b$ for odd $p$.
This proves both bounds for $sr$.

For $rsr$ only $t,rs(t),rH_2$ can occur.
For $srs$ the possibilities are $s(t)$ and, at $p=7$,
$sH_3,srH_3$, or at $p=8$, $sH_4$. The first root
cannot be counted with any of the others, by applying
$s$ to the pairing comparison for $t$. At lengths
at least four only $srsr$ and $rsrsr$ up to inversion
remain, each requiring $rs(t)$. This proves the
unrestricted bounds.

Finally let $p\ge8$. If either $rs(t)$ or $rH_2$
is inverted, $Y=t\cdot Z$ and $Z$ has no left descent
$r$, since $r,t$ commute. The corresponding root
inverted by $Z$ is $r(s)$ or $rs(r)$, respectively.
In the alternating inversion list beginning with $s$
these occupy positions $p-1,p-2$. The prefix on $F$
therefore begins with $rs w_F$. In the absence of
$t\cdot(rs w_F)$ this excludes both roots. For $rsr$
even $t$ then disappears, since $rsr(t)=rs(t)$.
For $sr$ the surviving alternatives are mutually
exclusive in the degree bound as proved above.
This proves the stronger assertion.

\begin{theorem}\label{th:path3}
Let the four-vertex path have finite edge labels and
both consecutive triples nonspherical. Then the
conclusions of Theorem~\ref{th:path4} hold.
\end{theorem}
\begin{proof}
Continue with the shortest counterexample and choose
a full-support $w$ on $F$ whose term can contribute
at $N$ in Lemma~\ref{lem:gramcut}. Use the ordinary
square $h$ if $\ell(U)=2$ and the leading lift $h_0$
of~\eqref{eq:pathsigned} otherwise. Denote the chosen
lift by $h_*$. Thus
\begin{equation}\label{eq:path3need}
      \deg[T_w]h_*+\deg(T_{y^{-1}}T_wT_y)\ge N .
\end{equation}
In particular $P(w,y)$ is nonempty. By
Lemma~\ref{lem:path3first}, $p\ge4$. If all pairs are
on one side $M$ with $q\ge4$, apply
Lemma~\ref{lem:commontransfer} and repeat the proof
of Theorem~\ref{th:path4} from its application of
Lemma~\ref{lem:path4short}. Thus we may choose
a side $M$ with $q=3$ and $p\ge6$, including
the mixed possibility of Lemma~\ref{lem:path3mixed}.
In each case $Y$ begins in $t$.

First treat the length-two possibilities for $U$.
For $U=sr$, we have $b>a$. If $t$ is a left descent
of $srY$, then $srY$ begins in $sts$, so writing
$Y=t\cdot Z$ shows that $rZ$ begins in $s$.
Indeed $rY=t\cdot r\cdot Z$ begins in $ts$.
Thus $rZ$ begins in $w_F$, which is impossible as a
proper suffix factor of $U Y$ since $L(w_F)$ is a
global bound in $W_M$. Otherwise the only left descent
of $U Y$ is $s$. By Theorem~3.17 of~\cite{SeriesVI} as in
Lemma~\ref{lem:path3first}, $U Y$ starts in an active
word of its own value. The only possibility is $s$,
since the prefix on $F$ has length two and $q=3$.
But $U Y$ contains the commuting factor $rt$ of
weight $a+b>b$.

For $U=rs$ we have $a>b$. Only $srs$ can occur in
\eqref{eq:path3need}, with coefficient of degree $a$.
Pairs on both sides of the middle edge are impossible
by the preceding case applied with $r,s$ interchanged.
A mixed pair on an end edge would give $x=rs y$
beginning in $rt s w_{\{t,u\}}$ by the proof of
Lemma~\ref{lem:path3mixed}. Commuting $u$ across $s$
would make $s$ last new, which is impossible.
It remains to consider the pairs on $M$ alone.
We must have $Y\ne t$ since $srs$ does not stabilize
$t$. Therefore $Y$ begins in $ts$, giving $U Y$
both left descents $r,t$ and hence value $a+b$ by
the active prefix property. A third letter of $Y$
could only be $r$. But $rs tsr=rt str$ would then
give $tr$ in a proper suffix, contrary to
Theorem~3.33 of~\cite{SeriesV}. Thus $Y=ts$.
The only common root for $srs$ is then $s(t)$,
so the total degree is at most $a+b<N$.

We are left with $U=w_F$ or the active proper
alternating word. Put $W_1=p(a+b)/2$ and
$E=\ba_F(U)$. In either case the coefficient
in~\eqref{eq:path3need} has degree at most $L(w)$
by~\eqref{eq:pathsigned}. If pairs occur on both sides
of the middle edge, Lemma~\ref{lem:path3support}
and its proof give $3(a+b)$ as an upper bound
in~\eqref{eq:path3need} and $tu w_F$ as a prefix
of $y$, so $f(x)\ge W_1\ge3(a+b)$.

If the pairs are confined to $M$, we have
\begin{equation}\label{eq:path3six}
     \deg(T_{Y^{-1}}T_w T_Y)\le W_1-L(w).
\end{equation}
For $p\ge7$ use the bound on the hyperbolic triple
just proved. Here $d_w=\deg(T_{Y^{-1}}T_wT_Y)$.
If $\ell(w)\le5$ and $d_w>0$, adding $L(w)$ to
the indicated bound on $d_w$ gives at most $3(a+b)$.
For all other $w$ we have $d_w=0$ and $L(w)\le W_1$.
For $p=6$ use the affine group of type
$\widetilde G_2$, with finite simple roots $r,s$.
The alcove of $Y$ lies in the dominant sector.
A wall common to $Y,w^{-1}Y$ has positive finite
normal $\rho$ with $w\rho$ also positive, by comparing
both alcoves with the fundamental alcove. The sum
of weights of these directions is $W_1-L(w)$ by
the finite inversion formula. Parallel walls have
the same weight, since this affine root system has
two root lengths and the affine node $t$ is conjugate
to $s$. Apply Lemma~\ref{lem:commonparallel}.
This proves~\eqref{eq:path3six}, and
Lemma~\ref{lem:commontransfer} gives a contradiction
if $x$ contains $w_F$. In particular the case
$U=w_F$ is settled.

Continue with the pairs confined to $M$ and assume
that $U$ is active proper and $x$ has no factor $w_F$.
We have $p=2k$ with $k\ge3$. Write $d_w$ for the
left side of~\eqref{eq:path3six}. It suffices to prove
\[
                    L'(w)+d_w\le f(x).
\]
We have $Y$ beginning in $ts$. Indeed $s(t)=t+s$
is inverted when $H=t$ by full support, and
otherwise the coefficient of $s$ in $H$ is at least
the coefficient of $t$, as in the proof of
Lemma~\ref{lem:path3support}. This also gives inversion
of $t+s$ by minimality.

Suppose first $p\ge8$. If $b>a$, the end $s$ of
$U$ gives $f(x)\ge L(sts)=3b$. For $w=sr,rs,rsr,srs$
the respective upper bounds on $d_w$ just proved are
$a+2b,a+2b,a+2b,b$. Adding $L'(w)$ gives at most $3b$.
At lengths four and five we need only consider $srsr,rsrs$
and $rsrsr$, with $d_w\le b$ and $L'(w)\le 2b$.

If $a>b$, then $Y$ cannot begin in
$t\cdot(rs w_F)$. Indeed after commuting the final
$r$ of $U$ past $t$ one sees $U=r\cdot(rs w_F)$
as a proper suffix factor of $U Y$. Its value
would force $\ba_M(UY)>E$ by
Theorem~3.33 of~\cite{SeriesV}. By the active prefix
property of Theorem~3.17 of~\cite{SeriesVI}, an active
prefix attaining this value must have $r$ as a left
descent. The only possibility besides $r,U$ is $rt$,
and $rt$ itself occurs in a proper suffix.
This proves the exclusion. By the stronger bound on the
hyperbolic triple only $srs,rs,sr$ can have $d_w>0$,
and $d_w\le a$. Thus $L'(w)+d_w\le2a-b\le E$.

For $p=6$, the case $b>a$ is impossible since
$E=3b-2a<3b$ and $sts$ is a proper suffix factor.
Indeed an active prefix attaining $\ba_M(UY)$
must have $s$ as a left descent, leaving only
$s,U,sts$, all of value at most $3b$.
When $a>b$, the same proper suffix argument as
above excludes the prefix $t\cdot(rs w_F)=tsrsr$.
The possible $Y$ are then
\[
                  ts,\qquad tsr,\qquad tsrs,\qquad tsrst .
\]
Indeed $tst,tsrt$ can start in $s$. Also $tsrstr$
can start in $tsrsr$, and $tsrsts=tstrst$ can
start in $s$. These cover all extensions.
With $\delta=t+2s+\sqrt3r$ the inversion list
of $tsrst$ is
\[
                  t,\ s(t),\ r+\sqrt3(s+t),\ t+\delta,\ s(t)+\delta .
\]
Applying $W_F$ to this list gives the following
possible common roots for full-support words (each
entry also allows its translate by $\delta$):
$t$ for $sr$, $s(t)$ for $rs$ and $srs$, and none
otherwise. Indeed $\delta$ is fixed by $W_F$, and the
stabilizer of $t$ is generated by $r$. The third
root is alone at $t$ coordinate $\sqrt3$ and has
pairings $-1/2,0$ with $r,s$, respectively, so
its stabilizer is generated by $s$.
Lemma~\ref{lem:commonparallel} gives $d_w\le b$
in the three cases, and $L'(w)+d_w\le E$ follows.

Finally suppose the mixed case occurs. By
Lemma~\ref{lem:path3mixed} only $rs,sr,srs$
can occur and the additional degree is at most
$b+d$. When $U=w_F$ the total is at most
$a+3b+d$. For $d\le2a$ this is at most
$3(a+b)\le W_1$. For $d>2a$ use the factor
$w_{\{t,u\}}$ in $sy$ of weight at least $3(b+d)$.
When $U$ is active proper and $b>a$, this factor
again occurs, and $L'(w)+b+d\le3b+d$ suffices.
When $a>b$, the proof of Lemma~\ref{lem:path3mixed}
gives $y$ beginning in $tsu$. The factor
$rtsu=trus$ therefore gives $f(x)\ge a+d$,
and $L'(w)+b+d\le a+d$. This finishes the degree test.

The conclusions now follow as in Theorem~\ref{th:path4}.
\end{proof}

\subsection{Restriction to a path}\label{sub:pairpath}

\begin{lemma}\label{lem:pairpath}
Under the hypotheses of Lemma~\ref{lem:gramorder}
suppose that no reduced expression for the shortest
counterexample $x$ begins with two commuting letters.
Write $x=U\cdot y$ for its parabolic factorization on
the first edge $F=\{r,s\}$, with both letters present
in $U$. Let $D$ be a three- or four-vertex path
containing the edge $F$ and having no spherical
consecutive triple. Suppose all roots in $P(w,y)$
for full-support $w\in W_F$ lie in $\Phi_D$. If $F$
is an end edge of a four-vertex path, require also
that the opposite endpoint is not a left descent of
$y$. These conditions are incompatible.
\end{lemma}
\begin{proof}
Write $y=Y_D\cdot y_0$ on $D$. By
Lemma~\ref{lem:commontransfer} applied to $w^{-1}y,y$,
the ordinary standard degree in~\eqref{eq:path3need}
is precisely that for $Y_D$. On every consecutive
triple $M$ containing $F$, its further prefix $Y$
gives the entire parabolic prefix $U Y$ of $x$.
Every proper suffix of $U Y$ has smaller value
by Theorem~3.33 of~\cite{SeriesV}, since the group
on $M$ is two-dimensional. Every factor used as
a lower bound on $f(x)$ in the preceding proofs
is a factor of $U Y_D$.

For four vertices we can therefore apply the
inequalities of Theorems~\ref{th:path4} and~\ref{th:path3}
with the original $N$ and $f(x)$ throughout. In the
mixed case of the length-two prefix argument in
Theorem~\ref{th:path3}, the prefix $rt$ itself
contradicts the hypothesis about commuting letters.
For three vertices there is only one side and no
mixed pair. Use Lemma~\ref{lem:path3first} if the
first edge has label three, Lemma~\ref{lem:path4short}
and the proof of Theorem~\ref{th:path4} if both
labels are at least four, and the estimates starting
at~\eqref{eq:path3need} for the remaining case.
These are all single-triple arguments once the
support of the pairs is given. In each case
\eqref{eq:path3need} is impossible.
\end{proof}

\subsection{Removing the vertices commuting with an initial edge}
\label{sub:pairouter}

Consider a $2$-spherical diagram and an edge
$F=\{r,s\}$. Put
\[
     A=c_{rs},\qquad \Delta=1-A^2,\qquad
     P=\{k\notin F:m_{kr}=m_{ks}=2\},\qquad
     B=S\setminus(F\cup P).
\]
Use letters for simple roots. Let $y$ be shortest on the
left for $F\cup P$. For $w\in W_F$ of full support and
a common pair let $H$ be the root of
Lemma~\ref{lem:grammotion} on $F$. Both $sH,rH$
are inversions of $y$ by full support. Reflect $H$
at positive simple pairings on $P$ until all these
pairings are nonpositive. Denote the result by $H_0$.
Only coordinates in $P$ have decreased, so $H_0$ and
$sH_0,rH_0$ are still inversions. The process stops
by finiteness of the inversion set, and the pairings
on $F$ are unchanged. Write
\[
 H_0=\sum_{t\in B}T_t t+\sum_{k\in P}Q_k k+I s+J r,
 \qquad
 X=\sum_{t\in B} c_{st}T_t,\quad Y=\sum_{t\in B}c_{rt}T_t.
\]
Some $T_t>0$ since $y$ inverts no root on $F\cup P$.
Put $u=-(H_0,s)$ and $v=-(H_0,r)$. Orthogonal
projection off $F$ gives
\begin{equation}\label{eq:pairouter}
\begin{aligned}
 1> E&=u^2+v^2+2Auv\\
     &=\Delta+X^2+Y^2+2AXY
       -\Delta\left\|\sum_{t\in B}T_t t\right\|^2+\Delta Z,\\
 Z&=\sum_{k\in P}Q_k
       \left(\sum_{t\in B}c_{kt}T_t-(H_0,k)\right)
       \ \ge\sum_{k\in P,\,t\in B} Q_k c_{kt}T_t .
\end{aligned}
\end{equation}
Here $\|\cdot\|^2$ means the quadratic form, of
either sign. Indeed the projection of $H_0$ onto
$F$ has squared norm $E/\Delta$, and its orthogonal
component is that of the first two sums in $H_0$.
The strict inequality follows by pairing $sH_0,rH_0$.
With $\lambda$ the sum of the coordinates after
application of $y^{-1}$ we also have
\begin{equation}\label{eq:pairouterlambda}
 \lambda(H+us+vr)<0,\qquad
 \lambda(H_0+us+vr)<0 .
\end{equation}
All simple roots on $F\cup P$ have strictly
positive $\lambda$.

\begin{lemma}\label{lem:pairtail}
Suppose just one $T_t$ is positive and $t$ is
joined only to $s$ in $F$. Put $T=T_t$ and $B_t=c_{st}$.
Assume $A^2+B_t^2\ge1$ and
\[
                 B_t^2+c_{tk}^2\ge1
           \quad\text{for } k\in P\text{ joined to }t.
\]
Then $H$ lies on $F\cup\{t\}$, with the sole possible
exception
\[
        m_{st}=3,\quad m_{tk}\ge6,\quad H=k+2c_{tk}t
                   \qquad(k\in P).
\]
\end{lemma}

\begin{proof}
For each $k\in P$ joined to $t$ put $C=c_{tk}$.
The vector $t+B_t s+C k$ has all simple pairings
nonpositive. In both roots $H_0,H$ the coefficient
of $s$ after adding $us$ is at least $B_t T$.
Consequently the $k$ coordinate of either root is
strictly less than $CT$, by~\eqref{eq:pairouterlambda}.
If $H_0$ has no coordinate in $P$, neither does $H$,
since a first effective reflection there would
add $2CT$.

Suppose $H_0$ uses $P$. By connectedness at least one
of the indicated $Q_k$ is positive. We have $T\ge\sqrt2$.
In fact $T(H_0,t)\ge1$ by the other pairings, so
$T<\sqrt2$ would give a negative coordinate after
reflection by $t$, forcing $H_0=t$. Now
\[
      1>\Delta+(B_t^2-\Delta)T^2+\Delta Z,\qquad
                    Z\ge CT Q_k>Q_k^2\ge1 .
\]
For $B_t\ge1/\sqrt2$ the right side is greater
than or equal to $2B_t^2$, impossible.

We have $B_t=1/2$, $A,C\ge\sqrt3/2$ and
$\Delta\le1/4$. We cannot have both $T\ge2$ and
$Z\ge3$. It follows that $Q_k<2C$ for each $k$
as above. Indeed $Q_k\ge2C$ would give $T>2$
and $Z>4C^2\ge3$.

Build $H_0$ by reflections increasing coordinates
from a simple root. Every positive coordinate on
a neighbour $k$ of $t$ in $P$ must already be positive
before the first appearance of $t$. Otherwise it
starts at least at $2C$. Thus the construction
starts in $P$ and reaches $t$ from a root $\rho$
on $P$, before using $r,s$. If two such neighbours
are present, the first $t$ coordinate is at least
$2\sqrt3$ and $Z\ge\sqrt3 T$, impossible.
Let $k$ be the unique one. Its coordinate cannot
increase after $t$ first occurs. Such an increase
would give at least $(4C^2-1)\rho_k\ge2$ there.
No other coordinate in $P$ can increase afterwards
either. The last such increase would leave a strictly
positive pairing at that vertex, since subsequent
changes can occur only outside $P$ and this vertex
is joined to none of the other letters present
outside $P$.

Thus $\rho$ pairs nonpositively with $P\setminus\{k\}$.
If $\rho_k\ge\sqrt2$, then $T\ge2C\rho_k>2$ and
$Z\ge 2C^2\rho_k^2\ge3$. Otherwise reflection
by $k$ as above shows that $\rho=k$. This leaves
exactly the end-edge situation of
Lemma~\ref{lem:path3support} on $r,s,t,k$.
Use the parabolic prefix of $y$ on these letters
and the pair obtained by the same decreasing
reflections on $P$ as for $H_0$. These reflections
commute with $W_F$ and decrease both roots of the
pair. The lemma gives $H_0=k+2Ct$.

Finally a first increase from $H_0$ in $P$ cannot
occur at $k$, since $4C^2-1\ge 2C^2=CT$. At another
neighbour of $t$ it would again exceed the coordinate
bound. The remaining possibility is a vertex $l$
joined to $k$ and commuting with $t$, with $D=c_{kl}$.
It would follow from~\eqref{eq:pairouterlambda} that
\[
                2Ct+C s+k+D l
\]
has negative $\lambda$. Reflecting this vector by $t$
and then by $s$ leaves $Ct+k+D l$. The pairings at
$t,l$ vanish, that at $k$ is $1-C^2-D^2\le0$, and
all others are nonpositive. This contradiction
proves the lemma.
\end{proof}

\subsection{The initial edge in arbitrary rank}\label{sub:paircomponents}

\begin{theorem}\label{th:paircomponents}
Let $(W,S)$ have finite rank. Suppose every irreducible
spherical standard parabolic has rank at most two.
At positive integral weights the finite factor formula
and P1--P15 hold. At all nonnegative ordered weights
the formula and {\rm(H1)--(H4)} hold. In particular
A{\rm(a)}, refinement and the integral filtrations
hold on the full parameter space.
\end{theorem}

\begin{proof}
Work first on $2$-spherical subsets and induct on
rank at a positive integral weight. The rank-three
case follows from finite type, Theorem~4.1 of~\cite{SeriesVI}
and direct products. Indeed every irreducible
nonspherical rank-three system is two-dimensional.
Suppose $S$ is irreducible, $2$-spherical and has
at least four vertices. Assume there is a shortest
counterexample $x$ to the diagonal test at some step.

In the order of Lemma~\ref{lem:gramorder} the earlier
neighbours of a new vertex form a clique of size
at most two. In fact two nonadjacent neighbours
would give an irreducible spherical triple.
Hence the diagram has no induced cycle of length
at least four, by considering its last vertex.
Moreover every nonempty initial set in this order
is connected, since two components could never be
joined later. As every reduced prefix of two letters
can be retained, $x$ cannot start in commuting letters.

Take the first edge $F=\{r,s\}$ and write $x=U\cdot y$
on $F$. Use $A,\Delta,P,B$ of Section~\ref{sub:pairouter}.
No $k\in P$ is a left descent of $y$, since a
prefix $U k$ would satisfy the order condition
but be disconnected. Thus~\eqref{eq:pairouter}
applies to every common pair on $F$.

We first show that just one of the $T_t$ is positive.
For $t\in B$ write
\[
   D_t=c_{st}^2+c_{rt}^2+2A c_{st}c_{rt}.
\]
If $t$ joins only $s$ then $D_t\ge\Delta$ by the
hypothesis on spherical triples, and likewise on
the other side. If $t$ joins both, then
$D_t\ge(1+A)/2\ge\Delta$. Thus all coefficients
of the $T_t^2$ and $T_t T_l$ in~\eqref{eq:pairouter}
are nonnegative. For two positive coordinates,
each at least one, we have
\begin{equation}\label{eq:pairtwolower}
 E\ge D_t+D_l-\Delta
    +2\big(c_{st}c_{sl}+c_{rt}c_{rl}
        +A(c_{st}c_{rl}+c_{rt}c_{sl})+\Delta c_{tl}\big)
    +\Delta Z .
\end{equation}
If $t$ joins both members of $F$ this gives
$E\ge (1+A)/2+(1+A)/2>1$.
If $t,l$ join only $s$ and commute, use
$c_{st}^2+c_{sl}^2\ge1$ and $2c_{st}c_{sl}\ge\sqrt3/2$.
If they do not commute the lower bound is at least
$(c_{st}+c_{sl})^2\ge1$. Both are impossible.

It remains to consider opposite sides, $t$ joined
only to $s$ in $F$, and $l$ only to $r$. There
is no path from $t$ to $l$ with internal vertices
in $P$, including a single edge. A shortest such
path would give an induced cycle with $F$.
By the preceding exclusions there are no other
neighbours of $F$ present in $H_0$. In particular
every path from $t$ to $l$ in the support of $H_0$
crosses $rs$. Put $B_t=c_{st}$ and $B_l=c_{rl}$.
If both are at least $1/\sqrt2$, or if one equals
$1/2$ and the other is at least $1/\sqrt2$, then
\[
         E\ge B_t^2+B_l^2-\Delta+2A B_t B_l\ge1.
\]
For the first case use $A\ge1/2$ and
$B_t^2,B_l^2\ge\Delta$, separating $A\ge1/\sqrt2$
from $A=1/2$. In the second case $A\ge\sqrt3/2$.
If both equal $1/2$ then $A\ge\sqrt3/2$ and
$T_t T_l\ge2A$. Indeed in a construction of $H_0$
by increasing coordinates the first crossing of
$rs$ gives a coordinate at least $2A$ on the
far side, and every coordinate first reached there
is at least as large. Thus
$E\ge\Delta+(A/2)T_t T_l\ge1$.
This proves uniqueness within a root.

If the one vertex $t$ joins both $r,s$, we have
$E\ge D_t$ and hence both labels at $t$ are three.
For $m_{rs}=3$ the inequality
$\lambda(t+(s+r)/2)<0$ from~\eqref{eq:pairouterlambda}
contradicts the affine-triangle argument of
Lemma~\ref{lem:gramfirstpair}. That argument only
uses the proper parabolic on $r,s,t$ and the displayed
inequality. When $A\ge1/\sqrt2$, we have
\[
       1>\Delta+\big((1+A)/2-\Delta\big)T_t^2 .
\]
It follows that $T_t<\sqrt2$, since
$1+A-\Delta>1$. The reflection argument in
Lemma~\ref{lem:pairtail} gives $H_0=t$. A first
effective reflection on $P$ at $k$ would add
$2c_{tk}$ to the $k$ coordinate, but
$t+s/2+c_{tk}k$ has all simple pairings nonpositive.
Here $m_{tk}\ge6$ since the path $s,t,k$ cannot
be spherical. Thus $H=t$.

We next compare common pairs for all full-support
$w\in W_F$ at once. Each vertex $t$ that occurs gives
\[
                    \lambda(t+c_{st}s+c_{rt}r)<0
\]
by~\eqref{eq:pairouterlambda}. Two distinct such
vertices $t,l$ cannot both join $s$. If they
commute, use $B_t=c_{st},B_l=c_{sl}$ and
$B_t^2+B_l^2\ge1$. Then
\[
             B_t(t+B_t s)+B_l(l+B_l s)
\]
has all simple pairings nonpositive but negative
$\lambda$. If they do not commute, use instead
$t+l+(B_t+B_l)s$, with the same properties.
The argument at $r$ is identical. In particular
a vertex $t$ joined to both precludes every other
one. In that case $H=t$, and only the roots
$t,s(t),r(t)$ can occur, since one more effective
move gives a root dominating $t+s+r$. Thus only
$sr,rs$ have full support and a common pair, with
gain at most $L(t)=L(r)=L(s)$. This contradicts
Lemma~\ref{lem:gramexclude} if it occurs for the
word selected there.

For all other pairs use Lemma~\ref{lem:pairtail}.
We check that an exceptional root $H=k+2C t$,
$C=c_{tk}\ge\sqrt3/2$, attached on the $s$ side
precludes every other exception and also precludes
the opposite side. Two different exceptions on
this side are impossible. Indeed for $H'=k'+2C't$
the inversions $sH,H'$ have pairing
$(k,k')-2CC'<-1$. An exception on the other side,
with vertex $l$ and extra letter $k'$, would give
\[
             (sH,rH')\le -4ACC'<-1 .
\]
Here the two tails have disjoint supports and no
joining edge, by the absence of paths through $P$.
If a pair on that side lies entirely on $r,s,l$,
then $r(l)$ is an inversion. To see this put
$B_l=c_{rl}$. If $B_l=1/2$, use $H'=l$ or
the reflection by $l$ as in the middle-edge proof
of Lemma~\ref{lem:path3support}. If $B_l\ge1/\sqrt2$,
the same proof, using $\lambda(t+s/2)<0$ for
the other side and $A^2+1/4\ge1$, gives $H'=l$.
Now $(sH,r(l))=-4ACB_l<-1$, also impossible.

By Lemma~\ref{lem:gramexclude} at least one pair
occurs and the common-neighbour case is excluded.
All pairs for full-support indices therefore lie
on a single path of three or four vertices, on
both sides of $F$ or with one additional vertex
on just one side. Every consecutive triple is
nonspherical, and in the latter case the additional
vertex belongs to $P$. This contradicts
Lemma~\ref{lem:pairpath} and proves the diagonal test.

Theorem~\ref{th:gramtest} now gives the formula,
{\rm(T)} and P15. Corollary~3.7 of~\cite{SeriesV}
applies to every spherical subset, giving the
integral properties. As in Theorem~4.1 of~\cite{SeriesVI}
we get P1--P15 with P12 by restriction.
Use Theorem~4.8 of~\cite{SeriesV} to reassemble the
system and~(4.13) of~\cite{SeriesV} to obtain the formula.
The ordered extension in \cite[Corollaries~3.30 and~3.7]{SeriesV}
and the incidence results in \cite[Theorem~4.3]{SeriesIII}
and \cite[Theorem~6.3]{SeriesIV}
finish the proof.
\end{proof}

\begin{example}\label{ex:paircomponents}
Take a tree on any finite number of vertices with
all edge labels at least four. The theorem applies,
since every connected triple is a path whose two
labels have reciprocal sum at most $1/2$. For
example in a star with centre $s$ and $p\ge3$
leaves $i_1,\ldots,i_p$ put $m_{s i_j}=4$,
$L(s)=b>0$ and $L(i_j)=a>0$. Then
\[
       \ba_L(i_1 i_2\cdots i_p\,s\,i_p)
                    =\max\{pa,b,2a-b\}.
\]
Indeed the only braid moves are commutations of
the initial leaves. The factor $i_p s i_p$ has
value $2a-b$ for $a>b$, and $b$ otherwise. The
comparison $pa=b$ therefore changes the value of
this element from the sum on an arbitrarily large
commuting set to a single simple weight.
\end{example}

\subsection{A five-cycle with at most one spherical path on three vertices}
\label{sub:pairpentagon}

\begin{proposition}\label{prop:pairpentagon}
Suppose the diagram is a five-cycle with all edge
labels finite, no spherical four-set and at most
one spherical consecutive triple. If the finite
factor formula holds at a positive integral weight
on its proper parabolics, then it holds at that
weight on the entire group, with P1--P15.
\end{proposition}
\begin{proof}
On the proper parabolics we may use the integral
properties as in the proof of Theorem~\ref{th:gramfive}.
For a shortest counterexample the order in
Lemma~\ref{lem:gramorder} must end at the centre $h$
of a spherical consecutive triple. Thus such a
triple exists. The first four vertices form a path
$D$ with both consecutive triples nonspherical.
Each initial segment on this path is connected,
since no later vertex of the path can join two
earlier components. This holds for every order
given by that lemma. In particular no expression
can start in commuting letters.

Take the first edge $F=\{r,s\}$ and write $x=U\cdot y$
on $F$. Name the vertices in cyclic order $r,s,t,k,l$.
The opposite vertex $k$ cannot be a left descent of
$y$, since $U k$ would give an admissible disconnected
prefix. The vertex $h$ cannot be a left descent
either. Indeed $U h$ would extend to an expression
with last new vertex different from $h$, contrary
to Proposition~\ref{prop:laststar}.

Use~\eqref{eq:pairouter} with $P=\{k\}$ and put
\[
 B_t=c_{st},\qquad B_l=c_{rl},\qquad
 C=c_{tk},\qquad G=c_{kl}.
\]
We have $B_t^2,B_l^2\ge\Delta$, since $r,s$ are
different from $h$. Suppose $T_t,T_l>0$. As in
the opposite-side estimate of
Theorem~\ref{th:paircomponents}, the only possibility
is $B_t=B_l=1/2$, $A\ge\sqrt3/2$.
If $Q_k=0$, every path in the support of $H_0$
between $t,l$ crosses $rs$. Thus $T_tT_l\ge2A$
and $E\ge1$ as before. Otherwise at least one of
$t,l$ is different from $h$, so
$C+G\ge(1+\sqrt3)/2$. Now $Z\ge C+G$ and
\[
   E\ge (1+A)/2+\Delta(\sqrt3-1)/2>1,
\]
since $(1+A)(\sqrt3-1)>1$.
Thus just one outside neighbour occurs, say $t$.
It cannot be $h$, since it is a left descent by
\eqref{eq:pairouterlambda}. Lemma~\ref{lem:pairtail}
applies. In its exceptional case $C\ge\sqrt3/2$,
so $k\ne h$ as well. Thus every common pair lies
on $D$. When $F$ is an end edge of $D$, its opposite
endpoint there is $k$, already excluded as a left
descent. Lemma~\ref{lem:pairpath} gives the required
contradiction. Finish as in Theorem~\ref{th:gramfive}.
\end{proof}

\begin{example}\label{ex:pairpentagon}
Give the edges of the cycle $h,r,s,t,l,h$ the
successive labels $3,6,4,6,3$. Its only spherical
consecutive triple is $l,h,r$ of type $A_3$.
Three independent weights are possible. The paths
on four vertices have no spherical consecutive
triple unless they contain $l,h,r$. In the latter
case their labels are $3,3,6$ up to reversal.
Each of these paths must be treated at its own
weights in the parabolic hypothesis.
\end{example}

\section{Spherical triples in ranks four and five}
\label{sec:threefive}

We return to the mixed case of Corollary~\ref{cor:gramtriangleclass}
where reducible and irreducible spherical triples
are both allowed. For a last vertex with two neighbours
we first control the possible inversions. We use
the control of both ends of a common pair to prove
the formula in the complete bipartite diagram on
two and three vertices, with all positive integral
weights. The ordinary degree of a product in a
parabolic of rank four will give the required estimate
even when one weight is much larger than the others.
We keep the notation $f(x)$ for the finite factor
maximum when one of the vertices is denoted by $f$.

\subsection{Two neighbours in spherical rank three}
\label{sub:gramtwoneighbour}

Suppose $S$ is $2$-spherical and no spherical subset
has cardinality four. Let $r$ have just two neighbours
$i,j$, with $R=\{r,i,j\}$ spherical. Thus $i,j$ commute
and we may take $m_{ri}=3$, $3\le m_{rj}\le5$.
Put $F=S\setminus R$, $D=S\setminus\{r\}$ and suppose
$|F|\ge2$. Write
\[
 c=c_{rj},\qquad d_f=c_{if},\qquad e_f=c_{jf}
                         \qquad(f\in F).
\]
Each $f\in F$ joins at least one of $i,j$, since
otherwise $R\cup\{f\}$ would be spherical.
At most one $f$ misses $i$ and at most one misses $j$.
Indeed two missing the same vertex would give a
spherical product of two dihedral groups, using
$r$ and that vertex for the other factor.
Call $f$ single if it joins just one of $i,j$.

\begin{lemma}\label{lem:gramtwoH}
Let $y$ be shortest in $W_D y$, $w\in W_D$ of support
$D$ and $\alpha\in P(w,y)$. The root $H$ in
Lemma~\ref{lem:grammotion} is $\alpha_r$.
\end{lemma}

\begin{proof}
Use the root notation of Lemma~\ref{lem:cyclesmall}.
Write $H=P r+I i+J j+\sum Q_f f$ and
\[
       u=-(H,i),\qquad v=-(H,j),\qquad t_f=-(H,f).
\]
All these numbers are nonnegative, and $P>0$.
For any two distinct indices $k,l\in D$ we have
\begin{equation}\label{eq:gramtwoHpair}
          c_k^2+c_l^2+2c_{kl}c_k c_l<1,
          \qquad c_k=-(H,k),
\end{equation}
by applying the two-root argument to the inversions
$kH,lH$ as in Lemma~\ref{lem:cyclesmall}.
In particular all $c_k<1$. Put
\[
 A=3/4-c^2,\quad C_f=d_f/2+c e_f,\quad
 B_{ff}=1-d_f^2-e_f^2,\quad
 B_{fg}=-c_{fg}-d_f d_g-e_f e_g\quad(f\ne g).
\]
Then $A>0$, $C_f>0$ and
$\lambda_f^2:=C_f^2/A\ge B_{ff}$, where $\lambda_f>0$.
Indeed the restriction of the form to $R\cup\{f\}$
is not positive definite. Projecting off the
orthonormal pair $i,j$ gives the last inequality
and the following identities, with $X=\sum C_fQ_f$,
\begin{align*}
     AP^2-2PX+Q^{\rm tr}BQ &=1-u^2-v^2>0,\\
     R_f:=C_fP-(BQ)_f
          &=t_f+d_fu+e_fv
           <1+\min(d_fu,e_fv).
\end{align*}
The last bound follows from~\eqref{eq:gramtwoHpair}.
In particular $AP>X$ by the first identity and
$PX-Q^{\rm tr}BQ=\sum Q_f R_f\ge0$.
For a single $f$, the inequality $\lambda_f^2\ge B_{ff}$
forces its edge label to be at least six if $m_{rj}=3$
and at least four otherwise, except that an edge to $j$
can have label three when $m_{rj}=5$.
Hence $\lambda_f^2\ge3/8$ in all cases, and
$\lambda_f^2\ge1/2$ unless $m_{rj}=3$ and $f$ is single.

There cannot be two positive coordinates $Q_f,Q_g$.
Each would be at least one, and
\[
   (AP-X)^2>X^2-AQ^{\rm tr}BQ\ge 2C_fC_g Q_fQ_g
\]
would imply
\[
 R_f>
 \lambda_f^2-B_{ff}+\lambda_f\lambda_g+
          \lambda_f\sqrt{2\lambda_f\lambda_g}-B_{fg}.
\]
If $f$ is single and $m_{rj}=3$, the right side is at
least $1/8+3(1+\sqrt2)/8>1$. If $f$ is single and
$m_{rj}>3$, it is at least $(1+\sqrt2)/2>1$.
The same argument applies to $g$. If neither is single,
then $B_{fg}\le-1/2$ gives $R_f>1+1/\sqrt2$,
again impossible.

Suppose $Q_f=Q>0$ is the only such coordinate.
The root lies in the subsystem on $R\cup\{f\}$.
If $f$ joins both $i,j$ and this four-cycle has a
label greater than three, the proof of
Lemma~\ref{lem:cyclesmall} excluding $Q>0$ applies
word for word, using only the pair inequalities on
these four vertices and the roots of this subsystem.
For the cycle with all labels three the coordinates
are integers and $P>Q$. Then
$I=(P+Q)/2-u\ge1$ and $J=(P+Q)/2-v\ge1$.
Every other $g\in F$ must be single since $t_g<1$.
If it joins $i$ then $d_g\ge\sqrt3/2$ and
$1>t_g+d_g u\ge d_g(P+Q)/2>1$. The case of $j$
is the same.

Now let $f$ be single. We have
\begin{equation}\label{eq:gramtwoHsingle}
 \frac P Q>
     \frac{\lambda_f+\sqrt{\lambda_f^2-B_{ff}}}{\sqrt A},
 \qquad
 1>R_f>
  Q\left(\lambda_f^2-B_{ff}
       +\lambda_f\sqrt{\lambda_f^2-B_{ff}}\right).
\end{equation}
For $m_{rj}=5$, the last parenthesis exceeds one.
Indeed for an edge to $i$ we have $\lambda_f^2>1$,
$B_{ff}\le1/2$, and for an edge to $j$ we have
$\lambda_f^2>3/2$, $B_{ff}\le3/4$.
For $m_{rj}=4$ and an edge to $j$ we have
$\lambda_f^2\ge1$, $B_{ff}\le1/2$, again impossible.

Let $m_{rj}=4$ and $f$ join $i$. Then $P>\sqrt2 Q$
and $J=P/\sqrt2-v>0$, while $I\ge Q/d_f>0$.
A second vertex $g$ of $F$ must join $j$ and cannot
join $i$ as well. Hence $e_g\ge1/\sqrt2$ and
$1>t_g+e_g v\ge e_gP/\sqrt2$ gives $P<2$.
If $d_f\ge\cos(\pi/5)$ then the first inequality in
\eqref{eq:gramtwoHsingle} gives $P>2$.
For $d_f=1/\sqrt2$ the four-vertex reflections preserve
each of the two lattices
\[
    P,I\in\mathbb Z,\quad Q,J\in\sqrt2\mathbb Z,
    \qquad\text{or}\qquad
    P,I\in\sqrt2\mathbb Z,\quad Q,J\in\mathbb Z.
\]
Together they contain all simple roots, contradicting
$\sqrt2<P<2$.

When $m_{rj}=3$ we may assume $f$ joins $i$,
so $d_f\ge\sqrt3/2$. As $f$ is a leaf in this
subsystem, either $Q=1$ or $Q\ge2d_f$. Indeed in an
increasing construction of a root its first positive
$f$ coordinate is at least $2d_f$ unless the construction
starts at $f$. In that case the first increase at
$f$ gives at least $4d_f^2-1\ge2d_f$.
If $Q\ge2d_f$ then \eqref{eq:gramtwoHsingle} gives
$P>(3+\sqrt3)/2$, so $J=P/2-v>0$ and $I>0$.
Again a second vertex $g$ joins just $j$.
This gives $1>t_g+e_gv\ge\sqrt3 P/4>1$.
For $Q=1$ the positive root $rH$ has $r$ coordinate
$I+J-P=d_f-u-v<1$, hence zero. It must be a root
on $i,f$ since $j$ is isolated there. Its
$f$ coordinate one and $I\ge1/d_f$ give
$rH=2d_f i+f$ from the dihedral list. But now
$v=d_f$ and $t_f=2d_f^2-1$ violate
\eqref{eq:gramtwoHpair}. This proves $Q_f=0$
for every $f$.

It remains to treat $H$ on $R$. If $I,J>0$, all
vertices of $F$ must be single. There must be
exactly two, say $f$ joining $i$ and $g$ joining $j$.
For $m_{rj}=3,4$ their two pairings already violate
\eqref{eq:gramtwoHpair}. For $m_{rj}=5$ we have
$t_f\ge1/\sqrt2$, $t_g\ge J/2$, so $J<\sqrt2$.
Thus $J=1$. Indeed the first positive $j$ coordinate
in a root construction in $R$ is at least $2c$
unless one starts at $j$, and in that case its
first increase gives at least $4c^2-1=2c$.
Hence $H\in W_{\{r,i\}}j$, giving $P\le2c<2$,
contrary to $P\ge2I$.

Finally the dihedral list leaves only $H=r$ or
$H=2cr+j$ with $m_{rj}=4,5$. In the latter case
choose $g\in F$ joining $j$. We have $u=c$,
$t_g=e_g$, so~\eqref{eq:gramtwoHpair} requires
$d_g=0$, $m_{rj}=5$ and $e_g=1/2$. Put $\varphi=2c$.
Then $y^{-1}$ sends
\[
 H+u i+v j+t_g g
      =\varphi r+\tfrac{\varphi}{2}i
                   +\tfrac{\varphi^2}{2}j+\tfrac12 g
\]
to a negative vector by~\eqref{eq:grammotion}.
Reflecting it first by $r$ and then by $i$ gives
$\varphi^2(r+j)/2+(i+g)/2$, which has all simple
pairings nonpositive. This contradiction proves the lemma.
\end{proof}

\begin{proposition}\label{prop:gramtwosplit}
Under the hypotheses of Lemma~\ref{lem:gramtwoH} put
$K=\{i,j\}$ and $d_A=\prod_{k\in A} k$ for $A\subseteq K$.
Every root in the common pair has one of the forms
\[
                      d_A r,\qquad f d_A r,\quad f\in F .
\]
In the second case $f$ joins a member of $A$.
If $f$ joins both $i,j$, then $m_{rj}=3$,
$|A|=1$ and $\min(m_{if},m_{jf})=3$.
There is a reduced factorization
\begin{equation}\label{eq:gramtwosplit}
       w=q\cdot d_A\cdot v\cdot d_B\cdot p,
       \qquad v\in W_F,\quad p,q\in F\cup\{1\},
       \quad A\cup B=K,
\end{equation}
where $p d_B r,q d_A r$ form a common pair, possibly
different from the original pair.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:gramtwoH} the roots are obtained
from $r$ by shortest representatives modulo $W_F$.
Evaluate one such word from the right. Every step
strictly increases a coordinate, since each suffix
is again shortest and the stabilizer of $r$ in
$W_D$ is $W_F$. All intermediate roots are inversions
of $y$, since the differences are supported in $D$.
Also $ir,jr$ are inversions by full support.

If $i$ occurs just once and $j$ is absent, pair
$r+i+\sum Z_f f$ with $jr$ to get
$\sum e_f Z_f <(3/4-c^2)/c$. If $j$ occurs once and
$i$ is absent, pairing $r+2c j+\sum Z_f f$ with $ir$
gives $\sum d_f Z_f <2(3/4-c^2)$.
For $m_{rj}>3$ this leaves only a single vertex
missing the other neighbour, using the lower bound
one on positive coordinates.

For $m_{rj}=3$ consider the first inequality by symmetry.
At most one vertex with $e_f>0$ is present, and
at most one with $e_g=0$. If both occur, then
$d_g\ge\sqrt3/2$. For $d_f>0$ the two inversions
$fir,gir$ have pairing
\[
           1-2d_f^2-2d_g^2-4c_{fg}d_fd_g\le-1.
\]
They are inversions because the first moves at
$f,g$ give at least $2d_f,2d_g$ respectively.
For $d_f=0$ one has $e_f\ge\sqrt3/2$. To make
the $f$ coordinate positive one needs $g$ first,
$m_{fg}\ge3$ and $Z_f\ge2d_g$, contradicting the
first inequality. This proves that only one $F$ vertex
can act. If it joins both neighbours, the first
inequality now gives $2d_fe_f<1$, as required.

We verify that neither $i$ nor $j$ can act twice.
Before a second $i$ with $j$ absent the root must
be $fir$. The new $i$ coordinate is $4d_f^2$.
For a single $f$ the pairing with $jr$ would be
$1-2d_f^2-2c^2\le-1$, by the label bounds in the proof of
Lemma~\ref{lem:gramtwoH}. For a vertex joining both
neighbours we have $c=1/2$. Either $d_f=1/2$
and the move is ineffective, or $d_f\ge1/\sqrt2$
and the pairing is $1/2-2d_f^2-2d_fe_f<-1$.
For a repeat of $j$ use symmetry when $c=1/2$.
Otherwise only a single $f$ joining $j$ is possible.
The new $j$ coordinate is $8c e_f^2$, giving
pairing $1/2-8c^2 e_f^2$ with $ir$. For
$e_f\ge1/\sqrt2$ this is less than $-1$, and
for $e_f=1/2$ the move is ineffective.

Once both $i,j$ have acted, no vertex joining
both may occur. Indeed $r+i+j+f$ would have a
negative image under $y^{-1}$ although all its
simple pairings are nonpositive. The only two
possible single vertices join different neighbours.
They cannot commute, as then together with $i,j$
they would give a spherical product of dihedral groups.
But if both occur the sum of the five simple roots
on this cycle again pairs nonpositively with every
simple root, which is impossible. Thus at most one
$f$ occurs and it commutes with the other neighbour.
A repeat of the neighbour joined to $f$ is excluded
by the same pairings just computed, now with $r$
in place of the other inversion. This proves the
asserted forms, since the other neighbour may be
commuted past $f$.

The stabilizer of $r$ gives an expression as in
\eqref{eq:gramtwosplit}, initially without asserting
length additivity. Choose the two representatives
of the permitted forms with least total length,
and take $v$ reduced. If this expression for $w$
is not reduced, deletion gives a reduced subword.
At least one letter outside the middle block must
be lost, since the middle word was reduced.
The two remaining end words still give inversions.
Indeed any subword of $f d_A$ acts on $r$ to give
a vector dominated by $f d_A r$, with difference
supported on $D$, directly by the reflection formula.
An ineffective $F$ letter can be dropped from a
representative of the resulting root. The two new
roots therefore form a common pair with shorter total
representative length, a contradiction. Finally full
support requires $A\cup B=K$.
\end{proof}

\begin{lemma}\label{lem:gramtwounique}
In Proposition~\ref{prop:gramtwosplit}, if $|P(w,y)|>1$
then $|F|=2$. Either the diagram is a five-cycle,
or $m_{rj}=3$ and exactly one $f\in F$ joins both
$i,j$, with $\min(m_{if},m_{jf})=3$.
In particular for $|S|\ge6$ the gain in degree in
$T_{y^{-1}}T_wT_y$ is at most $L(r)$.
\end{lemma}

\begin{proof}
Take two distinct pairs
\[
       (\alpha,\beta)=(u r,v r),\qquad
       (\alpha',\beta')=(u' r,v' r)
\]
with the representatives of Proposition~\ref{prop:gramtwosplit}.
Then $w=v z u^{-1}$ for some $z\in W_F$, and
\[
       \rho=u^{-1}\alpha',\qquad
       \sigma=v^{-1}\beta'=z\rho
\]
have the same $i,j$ coordinates. At least one is
positive since $\rho$ is a root distinct from $r$
with $r$ coordinate one, and $r$ commutes with $F$.

Every member of $F$ absent from the four roots must
commute with each of $i,j$ having positive coordinate
in $\rho$. Indeed it occurs in $z$ by full support,
and is absent from $\rho,\sigma$. Choose an
antidominant root for $W_F$ in their orbit as in
the proof of Lemma~\ref{lem:grammotion}, which uses
only the positive coordinate outside $F$ for this choice.
Write $\rho=aH$ and $\sigma=zaH$ for this root $H$.
The missing letter occurs in $a$ or $za$ since it occurs
in $z$. By coordinate increase its coordinate in $H$ is
zero and its simple pairing with $H$ must vanish, since a
first use in either word would otherwise add a positive
coordinate. As the $i,j$ coordinates of $H$ agree with
those of $\rho$, this proves the claim.
Thus each vertex of $F$ joining both neighbours
must occur in one of the four roots.

If none joins both, there are precisely two single
vertices. They join opposite neighbours and cannot
commute by the spherical rank bound, giving a
five-cycle. Otherwise we have $m_{rj}=3$, and after
exchanging the pairs, inverting $w$ and interchanging
$i,j$ if needed, we may assume $\alpha=fir$, with
$f$ joining both neighbours. No other vertex $g\ne f$
joining $i$ can occur through $gjr$ if $g$ joins
both neighbours, since
\[
         (fir,gjr)=-2d_fe_f-2d_ge_g
                     -4d_fe_g c_{fg}\le-1.
\]
Also no single vertex $k$ joining $i$ can occur
through $kir$, since $d_k\ge\sqrt3/2$ gives
$(fir,kir)\le-1$. Occurrence through $kijr$
would force $kir$ to be an inversion as well.

Suppose a second vertex $g$ joining both occurs.
It must occur through $gir$. The two roots of any
one pair must together contain $i,j$ by full support.
If $\alpha'=gir$ then $\beta,\beta'$ both contain
$j$. Neither can use a vertex joining both, by
the preceding pairing applied to $f$ or $g$.
The only possibilities are obtained from $jr,ijr$
by optionally applying the single vertex joining
$j$, if one exists. Thus the $i$ coordinate of
$\sigma$ is at most one. But $\rho=i f g i r$
has $i$ coordinate
$4(d_f^2+d_g^2+2d_fd_g c_{fg})\ge2$.
The other possibility is $\beta'=gir$, in which
case both $\alpha',\beta$ contain $j$. The
$j$ coordinate of $\rho$ is one. That of $\sigma$
is at least $1+4e_g d_g$, since $v$ contains $j$
and its optional initial letter in $F$ is not $g$.
Both cases are impossible.

Finally $\rho=i f\alpha'$ has positive $i$ coordinate.
Indeed if $\alpha'$ lacks $i$ this follows from the
last reflection. Otherwise $f\alpha'$ has positive
$f$ coordinate, since $\alpha'\ne fir$ and the only
other possibility involving $f$ is $fjr$.
Thus a single vertex joining $i$ could not be absent
from all four roots, and we have already excluded
its occurrence. Only a single vertex joining $j$
can remain besides $f$. This proves the lemma by
Lemma~5.5 of~\cite{SeriesV}.
\end{proof}

\subsection{A heavy vertex in a four-cycle}
\label{sub:gramKtrace}

For this estimate write $D=\{i,j,f,g\}$, where
$i,j$ commute, $f,g$ commute, and all four cross
labels are finite and exceed two. Assume
$L(i)=L(j)=L(f)=1$, $L(g)=b>1$, allowing a common
rescaling of the integral weight. Put $K=\{i,j\}$.
Thus $m_{gi},m_{gj}$ are even and at least four.

\begin{lemma}\label{lem:gramKtrace}
Assume P1, P4 in $W_D$ and write $E=\ba_D(z)$.
For the following indices and their inverses one has
\[
        E+\deg[T_w]C_z\le\max(5,b+1,E-b):
\]
\[
   w=ij g f ij,\qquad
   w=f i g j f\ \text{ or }\ f i f g j f
             \quad\text{with }m_{if}=3 .
\]
In the second and third cases assume the displayed
words are reduced.
\end{lemma}

\begin{proof}
Use the trace calculation of Lemma~\ref{lem:cycletrace}
on $C_{z^{-1}}T_w$. Only canonical indices of value
at least $E$ need be retained in any summand, so a
bound on its degree bounds its contribution to
$E+\deg[T_w]C_z$. A term in the canonical ideal of
values at least $B$ also admits the bound
$E+\deg(\text{term})-B$ by P1.
Without a fold at $g$ the gain is at most five.

Write $w=l\cdot g\cdot t$ and group paths by the
index $v_0$ at a fold at $g$. The gain before this
fold is at most $\deg(T_{v_0}T_{l^{-1}})$ by
standard orthogonality. For estimates on the
remaining product we use the following substitution
when $v_0=p\cdot w_M\cdot q$ for a spherical $M$:
\begin{equation}\label{eq:gramKsub}
 T_{v_0} T_t
  = T_p C_{w_M}T_q T_t
     -\sum_{1\ne u\in W_M}v^{-L(u)}
                     T_{p w_M u}T_q T_t .
\end{equation}
The terms $T_{p w_M u}$ are single standard elements
by parabolic minimality. The first term on the right
belongs to the ideal at $L(w_M)$ or above. Its degree
is at most the maximum of the degrees on the left and
in the sum. The same substitution can be made at
any index before the final factor $T_t$.

First let $l=ij$ and $t=fij$. An index with right
descent $g$ has at most one right descent in $K$,
since $K\cup\{g\}$ is nonspherical. Multiplying its
index by $f$ preserves the descent $g$. Thus the
gain before $g$ is at most one, and that in $T_t$
at most two. If $v_0$ has no right descent in $K$
the two bounds improve to zero and one respectively.
This gives $b+1$. Otherwise take $i$ to be the
descent in $K$, by symmetry.

If $f$ is not a descent of $v_0$, the last gain is
at most one, so only $b>3$ needs attention. Use
\eqref{eq:gramKsub} with $M=\{g,i\}$ and $q=1$.
The term $u=i$ costs one and the new index $v_0i$
has no descent in $K$, hence gains at most one.
All other terms cost at least $b$ and gain at most
three. Thus the sum has degree at most zero, and
the first term has degree at most one. Its trace
bound including the earlier gain is
$E+b+2-2(b+1)=E-b$.

If $f$ is also a descent, only $b>2$ needs attention.
Use $M=\{i,f,g\}$ of type $B_3$, $q=1$.
For $u=i$ or $f$ the last gain is at most one,
since $v_0 i$ has no descent in $K$ and $v_0 f$
has no descent at $f$. For the other $u$ on $i,f$
the last gain is at most two, since $v_0 u$ still
has descent $g$. Terms using $g$ cost at least $b$
and gain at most three. Hence the sum has degree
at most $\max(0,3-b)$ and the first term degree
at most two, at intrinsic value at least $3b+6$.
This suffices.

For the remaining cases take $l=fi$ or $fif$,
$t=jf$, and $m_{if}=3$. Write $v_0=v_1\cdot v_2$
for its right parabolic factorization on $\{i,f\}$.
The gain before $g$ is at most $m=\ell(v_2)$,
by the product estimate in that parabolic.

If $v_2$ contains $i$, then for every
$u\in W_{\{i,f\}}$ the product $(v_0u)\cdot j\cdot f$
is reduced. To see this, the inversions of $v_0^{-1}$
include $g$ and a root $\rho=i$ or $i+f$
in simple-root notation. We show that $u j$ and
$u(j f)$, now denoting roots, are not inversions.
Each is a positive root $\sigma$ supported on
$i,j,f$ with $j$ coordinate at least one.
A positive $i$ coordinate would give
$(g,\sigma)\le-\sqrt2$. If it is zero, the
dihedral roots on $j,f$ give either
$(g,\sigma)\le-1$ or $\sigma=j, f j$.
Indeed a $j$ coordinate greater than one in this
dihedral system is at least $\sqrt2$ for $m_{jf}\ge4$.
For the last two roots we have
$(\rho,\sigma)\le0$ and
$(g,\rho),(g,\sigma)\le-1/\sqrt2$.
If all three were inversions, reflecting $g$
successively by $\rho,\sigma$ would give a positive
combination of inversions pairing at most $-1$ with
$g$. This is impossible. This proves the assertion.

Thus if $v_2=i$ the bound follows immediately.
If $m=2$ the uncorrected bound is $b+2$, so suppose
$b>3$. For $v_2=fi$ use $M=\{g,i\}$, $q=1$.
For $v_2=if$ use the same $M$ and $q=f$,
since $v_0 f$ then ends in $w_M$. In either case
$u=i$ in~\eqref{eq:gramKsub} costs one and gains
nothing. For $q=f$ the letter $f$ is an ascent
after $v_0 f i$, and the preceding assertion handles
the tail $jf$ in both cases. All other terms cost
at least $b$ and gain at most three. With the earlier
gain $b+2$ this gives at most $\max(b+1,5)$.
The first term has degree at most zero and the
trace estimate there gives $E-b$.

If $m=3$ we may suppose $b>2$. We have the full
right descent set $\{i,f,g\}$ on this triple,
necessarily of type $B_3$. Substitute at its
longest word with $q=1$. The first term has
degree at most zero, at value $3b+6$ or above.
All terms using $g$ in the sum cost at least $b$
and gain at most two, giving the bound five
with the earlier gain $b+3$. The other terms
gain nothing by the assertion above. This suffices
unless $b>3$ and $u=i$ or $f$.
For these two indices $v_0 i,v_0 f$ make the
second substitution of the preceding paragraph.
Indeed $v_0 f$ ends in $w_{\{g,i\}}$, while the
identity
\[
       w_{\{i,f,g\}} i
                      =g i f\cdot w_{\{g,i\}}\cdot f
\]
in type $B_3$ gives the other factorization.
After removing the displayed final $f$ and then
$i$ one has $v_0 i f i$, minimal on the right for
$\{i,f\}$. The same estimates apply with earlier
gain $b+2$.

Finally, for $v_2=1$ the last gain is at most one.
For $v_2=f$, a gain at the tail requires $j$ or
the root $j f$ inverted by $v_0^{-1}$. In the
first case $M=\{j,f,g\}$ is spherical of type
$B_3$. Only $b>2$ needs attention. Substitute with
$q=1$. For $u=j$ or $f$ the tail gains at most one
by the multiplication in the pair $\{j,f\}$.
All other terms cost at least two, so the sum has
degree at most zero. The first term has degree
at most two, at value at least $3b+6$.

If $j$ is not a descent but the root $j f$ is
inverted, its pairing with $g$ forces $m_{jf}=3$.
Then $v_0$ ends in $jf$ and the tail gains at
most one, so only $b>3$ needs attention.
Use $M=\{j,g\}$ with $q=f$ as $v_0 f$ ends in
$w_M$. The $u=j$ term costs one and gains nothing,
since $v_0 f j$ is minimal on the right for $j,f$.
All other terms cost at least $b$ and gain at
most three. The first term has degree at most one,
at value at least $2(b+1)$.
This proves the estimate in every case.
\end{proof}

\begin{lemma}\label{lem:gramKlight}
Suppose $S$ is the complete bipartite graph on
$\{i,j\}$ and $\{f,g,r\}$, with finite edge labels,
\[
   m_{if}=n\ge6,\quad m_{jf}=3,\quad m_{jg}=4,
      \quad m_{ig}\ge4\text{ even}.
\]
Take $L(g)=b>4$ and all other weights one.
Use the hypotheses of Lemma~\ref{lem:gramorder}
and {\rm(H1)--(H4)} on $D=S\setminus\{r\}$.
Suppose $N\le b+2$ and in a shortest counterexample
$x$ the prefix $U$ on $D$ has value $n$.
Then $x$ cannot start in $w_{\{i,f\}}$.
\end{lemma}

\begin{proof}
Write $x=w_{\{i,f\}}\cdot z$. The only left descent
of $z$ is $g$. Indeed only $r$ can be terminal in a completion
by the proof of Lemma~\ref{lem:gramorder}.
With $r$ removed, $g$ still cannot be terminal,
so a prefix on $i,f,j$ is impossible as well.
Also $f(x)<N\le b+2$ forbids both $g j g$ and,
when $m_{ig}=4$, $g i g$ by their value $2b-1$.

Use Lemma~\ref{lem:gramcut} at $\{i,f\}$ and take
a common pair with root $H$ as in
Lemma~\ref{lem:grammotion}. Write
\[
  H=Q g+P i+S' f+J j+R' r,\quad
  c=c_{ig},\quad d=c_{if},\quad e=c_{ir},
\]
\[
          u=cQ+dS'+eR'-P,\qquad
          v=dP+J/2-S'.
\]
The roots $H,iH,fH$ are inversions of $z$,
so $Q\ge1$ and $u,v\ge0$ satisfy
$u^2+v^2+2duv<1$. If $H=g$ then $iz$ begins
in $w_{\{i,g\}}$ since $ig$ is inverted in
root notation. This contradicts $f(x)<N$.
Otherwise positivity of $gH$ gives
$Q\le2cP+\sqrt2 J$.

If $c\ge\sqrt3/2$, then
$dP+J/2\ge Q/(2\sqrt2)$.
Thus the vector $H+u i+v f$ in
\eqref{eq:grammotion} dominates
$Q(g+c i+f/(2\sqrt2))$, with the difference
supported off $g$. But the latter vector stays
nonnegative under every word by the triple
observation, since
\[
      1-c^2+1/8-cd/\sqrt2<0.
\]
This is a contradiction.

It remains that $c=1/\sqrt2$. Write $z=g\cdot z'$.
For $k=i,j$ the root $g+\sqrt2 k=k\alpha_g$
has positive image under $(z')^{-1}$.
Otherwise $z'$ begins $kg$, since it does not
begin in $g$, and we get the forbidden $gkg$.
Reflecting the displayed root by $g$ fixes it
in this case. Thus if $\lambda$ sums coordinates
after applying $z^{-1}$, we have
$\lambda(k)>-\lambda(g)/\sqrt2$. Apply this to
$\lambda(iH)<0$ to obtain
\[
      \sqrt2 Q>P+2u+J,\qquad P>2dS'+2eR'+J.
\]
Now
\[
      1>v>
        (d-1/(2d))P+(1/2+1/(2d))J,\qquad
      v>(2d^2-1)S'.
\]
Consequently $J=0$ and $S'<2$.

Put $Q'=\sqrt2P-Q$, the nonnegative $g$
coordinate of $gH$. The root $g f H$ is an
inversion of $z'$ and equals
\[
                 P i+(2dP-S') f+Q'g+R'r .
\]
Here $f,r,g$ all have positive image under
$(z')^{-1}$, since $f,r$ commute with $g$.
Write $B>0$ for minus the sum of the coordinates
of $(z')^{-1}i$. The corresponding coordinate
sum for $g$ is greater than $\sqrt2 B$ by the
exclusion of $g i g$. For $f$ it is greater
than $B/(2d)$. Otherwise $z'$ inverts $f\alpha_i$,
so $f z'$ begins in $w_{\{i,f\}}$.
Writing $x=(w_{\{i,f\}} f)\cdot g\cdot(f z')$
would then give a proper suffix of $U$ of value
$n$, contrary to Theorem~3.33 of~\cite{SeriesV}.
Taking coordinate sums for $g f H$ therefore gives
\[
        P>\frac{2dP-S'}{2d}+\sqrt2 Q'.
\]
Thus $S'>2\sqrt2 dQ'$. This forces $Q'=0$
and $S'>0$. But now $Q=\sqrt2 P$ gives
$u=dS'+eR'\ge d$, while
$v>(2d^2-1)S'\ge1/2$, contrary to
$u^2+v^2+2duv<1$.
\end{proof}

\begin{proposition}\label{prop:gramKequal}
Suppose $S$ is the complete bipartite graph on
$K=\{i,j\}$ and $\{r,f,g\}$ with finite edge labels,
and every spherical subset has size at most three.
Assume the proper parabolics satisfy {\rm(H1)--(H4)}
and the finite factor formula at a positive integral
weight with $L(i)=L(j)$. Then $\ba=m_L$, {\rm(T)}
and P15 hold.
\end{proposition}

\begin{proof}
Take an order from Lemma~\ref{lem:gramorder} for a
shortest counterexample. The last vertex belongs to
$\{r,f,g\}$, say it is $r$, and $R=K\cup\{r\}$
is spherical.
The fourth vertex is removable in the remaining
four-cycle, so some label there is three.
Relabel $f,g$ and use the common weight as unit so
that $L(i)=L(j)=L(r)=L(f)=1$. Write $b=L(g)$.
Put $D=S\setminus\{r\}$ and write $x=U\cdot y$
on $D$, with $E=\ba_D(U)$, $J=\mathcal R(U)$.

Every full-support index $w$ giving a common pair
has the form in~\eqref{eq:gramtwosplit},
\[
           w=q d_A v d_B p,\qquad A\cup B=K,
              \quad v\in W_{\{f,g\}} .
\]
The expression is reduced and the pair is unique
by Lemma~\ref{lem:gramtwounique}. Each end block has
length at most two, since an initial or final letter
from $\{f,g\}$ outside $v$ requires a singleton in
$K$. Such a letter has weight one, as does the root
in the pair.

We first show
\begin{equation}\label{eq:gramKfloor}
     N>f(x)\ge6,\qquad
     K\subseteq J\quad\text{or}\quad
     J\text{ contains a vertex of weight one in }\{f,g\}.
\end{equation}
Use the surviving standard lift in the proof of
Lemma~\ref{lem:gramexclude}. At some contributing
index $w$ the two descent indicators at each
letter of weight at least one must equal the
indicator for $J$, since the gain is at most one.
If $p=q=1$, then $v=fg$ and the two descent sets
in $K$ are $A,B$. This follows from parabolic
double coset factorization since
$K\cap fg K gf=\varnothing$. Hence $A=B=K$ and
$K\subseteq J$. The root $ijr$ is inverted by
$y^{-1}$, so $ij y$ begins in $w_R$.

If just one of $p,q$ is nontrivial, say $q$,
then $q$ is a left descent but not a right descent.
Indeed $A$ is a singleton, so $B$ contains a member
of $K$ absent from $A$, whose coordinate in
$w\alpha_q$ is positive. If both are nontrivial,
then $m_{ri}=m_{rj}=3$ and they must be the same
letter since $(fir,gjr)\le-1$. Write $q=p=h$.
We have $h\in J$. The two inversions $hir,hjr$
force $h y$ to begin in $r w_{K\cup\{h\}}$, as
in the proof of Lemma~\ref{lem:cycleequal}.
This proves~\eqref{eq:gramKfloor}.

Now apply Lemma~\ref{lem:cyclelift} to obtain $w,z$
with
\[
          N\le E+\deg[T_w]C_z+1\le E+1,\qquad
          \mathcal L(z)=\mathcal R(z)=J.
\]
If $b\le1$ the ordinary standard-product estimate
in the proof of Lemma~\ref{lem:cycletrace} gives
$E+\deg[T_w]C_z\le5$. Indeed $\ell(w)\le6$ and
a fold at every letter would require all of $D$
as simultaneous descents. This is impossible
by~\eqref{eq:gramKfloor}.

Suppose $b>1$. Every letter in $J$ must be in both
descent sets of $w$, by the eigenrelation for
$C_z$ and the strict inequality $\deg[T_w]C_z>-1$.
The only possible nontrivial end letters $q,p$ are
now $f$, so $v$ contains $g$. If $K\subseteq J$,
neither end can have such a letter. For instance
if $q=f$ and $A=\{i\}$, the $j$ coordinate in
$w^{-1}\alpha_j$ stays positive. Before the
application of $d_B$ the $g$ coordinate is at least
$2c_{jg}$, whence the $j$ coordinate after it is
at least $4c_{jg}^2-1>0$. Thus $w=ij g f ij$.
If $f\in J$ then both ends must use $f$.
The one-end case was excluded above. With neither
end using it, $d_A g f d_B$ cannot have $f$ as
a left descent when $A\ne\varnothing$, since
$g d_A\alpha_f$ has a positive $g$ coordinate.
Use inversion when $B\ne\varnothing$.
Thus the other possibilities, up to inversion and
interchange of $i,j$, are $w=f i g j f$ or
$f i f g j f$ with $m_{if}=3$. Applying
Lemma~\ref{lem:gramKtrace} gives
\[
                       b>4,\qquad b\le E<N\le b+2 .
\]

An attaining spherical factor of $U$ must be a
prefix, and no proper suffix of $U$ has value $E$,
by Theorem~3.33 of~\cite{SeriesV}. Consider first
an attaining factor containing $g$. The dihedral
formula and Section~\ref{sub:dom} give only the
values $b,b+1$ in this interval. The only possible
spherical triples here have type $B_3$ with
exceptional end $g$, centre $k\in K$ and remaining
end $f$. At value $b+1$ the factor contains $gf$.
Indeed without $gf$, two successive occurrences
of $g$ would have between them either $k$, giving
value $2b-1$, or $kfk=fkf$, giving the excluded
commuting factor. A single occurrence without $gf$
gives a word $p g q$ with $p,q^{-1}\in\{1,k,fk\}$,
of value $b$. Delete the outer letters down to $g$
using the new descents $k,g$ as appropriate in
\eqref{eq:covercoef}.

If $E=b$, then $U$ starts in $g$ and contains no
second $g$ by the strict suffix condition. No
letter commuting with $g$ can be a left descent of
$x$, since $N\le b+1$. Lemma~\ref{lem:gramcommutingprefix}
at $g$ forces a prefix $gkg$ with $k\in K$,
a contradiction. If $E=b+1$ and $gf$ occurs,
then $U$ starts in $gf$. The letter $r$ cannot
follow this prefix, since $gfr$ has value $b+2$.
The next choice from Lemma~\ref{lem:gramcommutingprefix}
must be $k\in K$ with $m_{gk}=4$ and $m_{fk}=3$,
by the order condition. But $gfkg$ contains $gkg$
of value $2b-1>N$, again impossible.

Finally an attaining factor not containing $g$
cannot have support $K\cup\{f\}$. A prefix on that
support would leave $g,r$, and $g$ cannot be
appended before or after $r$ by the proof of
Lemma~\ref{lem:gramorder}. As $E>5$, the only
remaining possibility is a longest factor on
$\{i,f\}$ of label $n\ge6$, after interchanging
$i,j$. The four-cycle on $D$ then has just one
possible removable vertex, namely $j$, requiring
$m_{jf}=3$ and $m_{jg}=4$. This contradicts
Lemma~\ref{lem:gramKlight}. The proposition follows
by Theorem~\ref{th:gramtest}.
\end{proof}

\subsection{The unmarked terms of a four-cycle}
\label{sub:gramKunequaltrace}

Let $D$ be the four-cycle on $K=\{i,j\}$ and $F=\{f,g\}$
with all cross labels finite. Put
$q=\max(L(i),L(j))$, $p=\min(L(i),L(j))$ and
$b=L(g)\ge L(f)$. Write $d_A=\prod_{k\in A}k$
for $A\subseteq K$.

\begin{lemma}\leavevmode\label{lem:gramKunequaltrace}
Assume P1, P4 in $W_D$. For $w=d_A fg d_B$
and $z$ of intrinsic value $E$, suppose $L(f)\le q$. Then
\[
          E+\deg[T_w]C_z\le\max(3q,b+q,E-q).
\]
\end{lemma}

\begin{proof}
Use the trace of $C_{z^{-1}}T_w$ as in
Lemma~\ref{lem:gramKtrace}, retaining only canonical
indices of value at least $E$ in each summand.
Recall that we may substitute the longest element
as in~\eqref{eq:gramKsub} at any stage. The current
index is denoted by $v_0$.

In a successive standard product by $w$, four or
more folds require both $f,g$ to fold and one vertex
$k\in K$ to fold on both sides. To see this, recall
that three positive roots with all mutual pairings
at most $-1/2$ cannot be inversions together.
Reflecting one in a second would give a positive
combination of inversions pairing at most $-1$
with the third. If neither $f$ nor $g$ folds, four
folds require the two descents $i,j$ both before
and after multiplication by $fg$. This is impossible
since $(i,fg j)=-2(c_{if}c_{jf}+c_{ig}c_{jg})\le-1$.
If only $f$ folds and three leaf letters fold,
one endpoint of the middle step has right descents
$f,g,k$, and after removing $g$ the other leaf $l$
is a right descent. This would give $f,k,g l$
as simultaneous inversions, with the three forbidden
pairings. The argument with $g$ folded is identical.
If both fold, at most one member of $K$ is a right
descent there.

First suppose $b\le q$. We need only treat indices
$v_0$ at which both middle letters fold and
$M=\{k,f,g\}$ consists of right descents.
Take $t=L(k)$. One of $f,g$ has weight $t$ by the
finite triple, and denote the other's weight by $s$.
The raw bound is $3t+s$, so suppose $3t+s>3q$.
Before the last block $d_B$ the gain is at most
$2t+s$. Substitute at $w_M$ in $T_{v_0}T_{d_B}$.
For a simple deletion in $M$, at most one leaf can
fold after substitution. For deletion of $k$ this
uses commutativity of $i,j$, and for $f$ or $g$ it
uses the forbidden triple of inversions above.
Every other deletion costs at least $t+\min(t,s)$.
Hence all correction degrees are at most $q-\min(t,s)$
including the tail, giving at most $3q$ overall.
The term containing $C_{w_M}$ has degree at most $q$
before the earlier gain is included. Since
$L(w_M)\ge2(2t+s)$ and $2t+s>2q$, the trace bound
for this part is at most $E-q$.

Now suppose $b>q$ and $L(f)\le q$.
Write the middle block as $gf$. Without a fold at
$g$ at most three letters fold by the first paragraph.
At a fold at $g$ the index $v_0$ has at most one
right descent in $K$ since both labels there are even
and at least four. Changing the index by $f$ preserves
its descent at $g$. If $v_0$ has no descent in $K$
there is no earlier gain and at most $q$ is gained
in the tail $f d_B$. Otherwise let $k$ be the descent
and put $t=L(k)$. The gain up to the fold is at most
$b+t$.

If $f$ is not a descent the tail gains at most $q$.
We may suppose $b+t>2q$. Substitute at
$M=\{g,k\}$. Deleting $k$ costs $t$ and leaves
an index with descent $g$ and none in $K$, giving
at most $q-t$ including the tail.
Deleting $g$ costs $b$ and leaves $f$ an ascent,
so the tail gains at most $p+q$. Other deletions
cost at least $b+t$ and gain at most $p+q+L(f)$.
These give the bounds $b+q$ or $3q$ overall.
The term containing $C_{w_M}$ has degree at most
$q$ before the earlier gain is included. Its trace
bound is $E+b+t+q-2(b+t)<E-q$.

If $f$ is a descent, $M=\{g,k,f\}$ is spherical
of type $B_3$, with $L(f)=t$. Substitute at this
triple. Deleting $k$ or $f$ costs $t$ and leaves
at most $q$ for the tail. Other deletions on $k,f$
leave the descent $g$, cost at least $2t$ and gain
at most $q+t$. Deleting just $g$ costs $b$ and
leaves at most $2q$ for the tail, since $v_0 g$
cannot have both descents in $K$ by the forbidden
triple argument. The other deletions using $g$
cost at least $b+t$ and gain at most $p+q+t$.
The corrections thus give at most $b+q$ or $3q$
overall. The term containing $C_{w_M}$ has degree
at most $q+t$ before including the earlier gain,
and $L(w_M)=3b+6t$ gives the required trace bound.
\end{proof}

\subsection{A prefix on an edge of label four}
\label{sub:gramKactive}

Let $S$ be the complete bipartite diagram on $K=\{i,j\}$
and $\{f,g,r\}$ with finite cross labels. Assume no
spherical subset has cardinality four. Suppose
$L(i)\ne L(j)$, put $q=\max(L(i),L(j))$, and
suppose $b=L(g)>2q$. Use the step hypotheses of
Theorem~\ref{th:gramtest} and assume {\rm(H1)--(H4)}
and the finite factor formula on all proper parabolics.

\begin{lemma}\label{lem:gramKactive}
If $N\le b+2q$ then a shortest counterexample
cannot start in $gkg$ with $k\in K$ and $m_{gk}=4$.
\end{lemma}

\begin{proof}
Suppose $x=gkg\cdot z$. This is the parabolic
factorization on $\{g,k\}$, since the longest
word there has value greater than $N$.
Put $Y=g z$ and let $l$ be the other vertex of $K$.
The element $Y$ has neither $k$ nor $l$ as a left
descent. Either would force a dihedral longest
prefix with $g$ of value greater than $N$.

For $t=f,r$ write $e_t=c_{kt}$. If $m_{kt}=3$ then
$Y$ cannot start in $t$. Indeed $t$ commutes with
$g$, so $x$ would have a prefix on $\{g,k,t\}$
of full support there. In any completion as in the
proof of Lemma~\ref{lem:gramorder}, the letter $l$
is already joined to $g,t$ by even labels at least
four, since $L(t)=L(k)\ne L(l)$. This is impossible.
If $m_{kt}\ge4$ we have $Y^{-1}t\alpha_k>0$.
Otherwise $Y$ must start in $t$, as it has no
descent at $k$. Then $tY$ would have both $k,g$
as left descents, giving the same forbidden
longest factor.

Let $\lambda$ sum the coordinates after applying
$Y^{-1}$ and put $A=\lambda(k)>0$. The preceding
observations give
\[
        \lambda(t)+e_t A>0\quad (t=f,r),
        \qquad \lambda(g)+A/\sqrt2>0 .
\]
For the first inequalities use $2e_t^2\ge1$
when $m_{kt}\ge4$. For the last, $z$ is minimal
on $g,k$ so $Y^{-1}g\alpha_k>0$.

We claim $z^{-1}gkg z$ is length-additive.
Otherwise take $H$ as in Lemma~\ref{lem:grammotion}
on $g,k$. The root $gkH$ must be inverted by $z^{-1}$.
To see this, write the two roots as $u H,v H$,
and express $gkg=v t u^{-1}$ with $t$ in the
stabilizer of $H$. Deletion gives a reduced
subword for $gkg$, whose only expression is the
displayed one. If $k$ fixes $H$, then $gkH=gH$
and full support suffices. Otherwise $t$ is $1$
or $g$, so $gk$ occurs as a subword of $u$ or $v$.
For an antidominant vector, Bruhat comparison implies
coordinatewise comparison of its images. Indeed
a Bruhat cover by reflection in a positive root adds
a nonnegative multiple of that root by the root
criterion for the cover. Thus $gkH$ is dominated
by one of the given inversions, with difference
supported on $g,k$.

Consequently $Y^{-1}kH<0$. But writing
$H=P g+Q k+J l+\sum_{t=f,r}H_t t$ and
$u_0=-(H,k)\ge0$ gives
\[
 \lambda(kH)
   =P(\lambda(g)+A/\sqrt2)+J\lambda(l)
             +\sum_{t=f,r} H_t(\lambda(t)+e_t A)+u_0 A>0 .
\]
This proves the claim.

On $\{g,k\}$ the value $E=2b-L(k)$ of $gkg$
occurs only there. Use the leading canonical lift
in the proof of Lemma~\ref{lem:cyclelift}.
It is a scalar multiple of $v^E C_{gkg}$.
Besides $gkg$, the full-support terms have indices
$gk,kg$, with coefficients before scaling $v^{-b}$.
The term $gkg$ gains no degree. For $gk$ we have
\[
 (v^b-v^{-b})\mathsf T_{Y^{-1}}\mathsf T_{k z}
 =\mathsf T_{Y^{-1}}\mathsf T_{gk z}
                   -\mathsf T_{z^{-1}}\mathsf T_{kz}
\]
by the simple multiplication rule.
The right side has degree below $N$ because $Y,z$
are proper suffixes of $x$. The same estimate holds
for the inverse term by the involution.
Since $E<2b$, the full-support part contributes
strictly below $N$, contrary to the lift calculation.
\end{proof}

\begin{lemma}\label{lem:gramKunequallight}
Keep these hypotheses and suppose $N\le b+2q$.
Let $D=S\setminus\{r\}$, and let $x=U\cdot y$
be a shortest counterexample with $U$ of full
support on $D$ and $E=\ba_D(U)$. If some edge
of the four-cycle on $D$ has label three, then
an attaining factor of $U$ cannot lie on $\{k,f\}$
for $k\in K$.
\end{lemma}

\begin{proof}
Suppose such a factor exists. Then $E\ge b>2q$
since $g$ occurs in $U$. The two edges at $g$ have
even labels, since $b$ differs from both weights on $K$.
Thus a label three on the four-cycle joins $f$ to a vertex
of $K$, giving $L(f)\le q$. An attaining factor on
$\{k,f\}$ must use both letters. It is a prefix by
Theorem~3.33 of~\cite{SeriesV}, since otherwise a proper
suffix of $U$ would have the same value.

Write $l$ for the other vertex of $K$. Complete a prefix
using $k,f$ as in Lemma~\ref{lem:gramorder}.
The last new letter cannot be $g$, whose two incident
labels are at least four, or $l$, with three neighbours.
Thus $r$ is last. Among $g,l$ the fourth letter must be
$l$, since $g$ still cannot follow both $k,l$.
The neighbours $f,g$ of $l$ already present commute.
Consequently the triple on $f,l,g$ is spherical.
As $m_{lg}$ is even and at least four, this forces
$m_{lg}=4$ and $m_{lf}=3$. Now $L(f)=L(l)\ne L(k)$,
so $m_{kf}=n\ge4$ is even.

The attaining prefix $d_0$ is either $w_{\{k,f\}}$ or
the active word of length $n-1$ starting and ending in
the heavier letter. In the latter case $n\ge6$, since
at $n=4$ its value would be at most $2q$.
In either case $x=d_0\cdot z$ is the parabolic
factorization on $k,f$. A proper extension in that
parabolic would raise the value above $E$, whereas its
prefix in $x$ is also a prefix of $U$. The only left
descent of $z$ is $g$. Indeed either $l$ or $r$ as
third letter would have just one earlier neighbour,
so this choice could be retained in a completion.
We have just seen that every such completion puts
$g$ third.

Take a common pair for a full-support index on $k,f$
and write, as in Lemma~\ref{lem:gramKlight},
\[
 \begin{gathered}
 H=Q g+P k+S' f+J l+R' r,\quad
 c=c_{kg},\quad d=c_{kf},\quad e=c_{kr},\\
 u=cQ+dS'+eR'-P,\quad v=dP+J/2-S'.
 \end{gathered}
\]
Again $H,kH,fH$ are inverted by $z^{-1}$,
$Q\ge1$, $u,v\ge0$ and
$u^2+v^2+2duv<1$. Suppose first that $H\ne g$.
Positivity of $gH$ gives $Q\le2cP+\sqrt2 J$.
As in Lemma~\ref{lem:gramKlight}, if
$c\ge\sqrt3/2$ the negative-image vector dominates
$Q(g+c k+f/(2\sqrt2))$. For $d\ge1/\sqrt2$
the same triple test applies, since
$1-c^2+1/8-cd/\sqrt2<0$.
Hence $c=1/\sqrt2$.

Write $z=g\cdot z'$. Then $(z')^{-1}f\alpha_k>0$.
Indeed otherwise $f z'$ starts in $w_{\{k,f\}}$.
If $d_0$ ends in $f$ we may transfer this final
letter across $g$, giving a proper suffix of $U$
with value at least $E$. If $d_0$ is active ending
in $k$, then $z'$ itself begins in $d_0$, again
contrary to Theorem~3.33 of~\cite{SeriesV}.

Suppose $d\ge\sqrt3/2$. If $S'>0$ then $P>0$
since $u<1$. The two pairings give
\[
 Q<\sqrt2(P+1-dS'),\qquad P<(1+S')/d .
\]
It follows that $dS'/Q>1/4$ and $dP/Q>1/2$,
using $S',P\ge1$. Hence $H+u k+v f$ dominates
\[
               Q\big(g+(c+1/4)k+f/2\big),
\]
whose norm squared after division by $Q^2$ is
$1-c^2+1/16+1/4-d(c+1/4)<0$. This is impossible.
If $P=0$ as well, $u\ge1/\sqrt2$ excludes $J>0$
by the pair inequality, leaving $H=g$.
Otherwise $S'=0$ and $v<1$ force $J=0$ and
$P<1/d$. The $g$ coordinate
$Q'=\sqrt2P-Q$ of $gH$ is less than one and thus
zero. Then $u=eR'$ and $v\ge d$, so $R'=0$
as well. Now $gH=k$ and the inversion $fH$ forces
$(z')^{-1}f\alpha_k<0$, already excluded.

It remains to exclude $H\ne g$ when
$c=d=1/\sqrt2$. Now $d_0$ is longest.
The word $z$ cannot start in $gkg$, since $x$
would contain $w_{\{g,k\}}$ of value above $N$.
Thus $(z')^{-1}k\alpha_g>0$ and $z^{-1}k\alpha_g>0$
as in Lemma~\ref{lem:gramKlight}. Put
$G>0$ equal to the coordinate sum of $(z')^{-1}g$,
and let $B$ be minus that of $(z')^{-1}k$.
Then $G>\sqrt2 B$. The coordinate sum $F'$ for
$(z')^{-1}f$ is positive and exceeds $B/\sqrt2$.
Summing the coordinates of $z^{-1}kH$,
we get
\[
              P>2d S'+2eR',\qquad v>J/2.
\]
If $J>0$ then $S'>0$, since otherwise
$v\ge d+1/2$. Also $u<1/\sqrt2$ by the pair
inequality. The inversion $fH$ and the positivity
of $z^{-1}l,z^{-1}r$ now give
\[
        (S'+\sqrt2 eR'-\sqrt2 u)G
                        +(\sqrt2P+J-S')F' < P B .
\]
The first coefficient is positive, so $B>0$.
The displayed bounds on $G,F'$ imply
$2\sqrt2 u>S'+J$, contradicting $S',J\ge1$.
Therefore $J=0$.

As in Lemma~\ref{lem:gramKlight}, put
$Q'=\sqrt2P-Q=S'+\sqrt2 eR'-\sqrt2u\ge0$.
The inversion $g f H$ of $z'$ gives
$B>0$ and $S'>2Q'$. If $Q'>0$ then
\[
                  2<S'<2\sqrt2(1-eR').
\]
Hence $R'=0$ and $2<S'<2\sqrt2$. On the path
$g,k,f$ with labels $4,4$, every root has
$f$ coordinate in $\mathbb Z$ or $\sqrt2\mathbb Z$.
Indeed the two lattices with integral middle
coordinate and outer coordinates in $\sqrt2\mathbb Z$,
or vice versa, are preserved by the reflections.
Neither gives an allowed coordinate.
If $Q'=0$, reflecting the positive root $gH$
in $k$ gives a negative $k$ coordinate and leaves
$S'>0$ unchanged, also impossible.

We conclude that $H=g$. The root $kg$ in root
notation is inverted by $z^{-1}$, so $k z$ begins
in $w_{\{k,g\}}$. If $d_0$ ends in $k$ this
contradicts $f(x)<N$. In the remaining case
$d_0$ is active ending in $f$, $n\ge6$ and
$L(f)>L(k)$. If $m_{kg}\ge6$ then $z$ begins
in the active word on $g,k$ of value at least
$3b-2q>N$. Hence $m_{kg}=4$.
A further move from $kg$ in the orbit of $g$
would give $fkg=g+\sqrt2(k+2df)$, fixed by
$g$ and impossible as an inversion of $z$
since $(z')^{-1}f\alpha_k>0$.
Thus the only common roots are $g,kg$, with
stabilizer of $g$ generated by $f$. The only
full-support indices are $kf,fk,kfk$, each giving
a unique pair of weight $b$.

Use the surviving standard lift of the square
on $k,f$. Its three coefficients have degrees
at most $L(f)$ by the dihedral calculation in
the proof of Theorem~\ref{th:gramstarfamily}.
Indeed the ordinary coefficients at $kf,fk$ vanish
and that at $kfk$ has degree at most $L(f)$.
Only the longest word may be discarded, giving
a correction of degree at most $L(w)-2L(k)$ at
each of the three indices $w$. Therefore
$N\le b+L(f)$. Yet $z$ begins $gkg$, giving
$N>f(x)\ge 2b-L(k)>b+L(f)$. This contradiction
proves the lemma.
\end{proof}

\begin{proposition}\label{prop:gramKunequal}
Under the hypotheses of Proposition~\ref{prop:gramKequal}
the conclusion also holds when $L(i)\ne L(j)$.
\end{proposition}

\begin{proof}
Take a shortest counterexample and choose the order
of Lemma~\ref{lem:gramorder}. Again only a member
of $\{r,f,g\}$ can be last, say $r$, with
$K\cup\{r\}$ spherical. As the weights on $K$ differ,
we may take $m_{ri}=3$, $m_{rj}=4$. Put
\[
     a=L(r)=L(i),\qquad h=L(j),\qquad
     q=\max(a,h),\qquad b=L(g)\ge L(f).
\]
There is at least one label three in the four-cycle
on $D=S\setminus\{r\}$ by the condition at the
fourth letter. In particular $L(f)\le q$.
Write $x=U\cdot y$ on $D$ and $E=\ba_D(U)$.

By Proposition~\ref{prop:gramtwosplit} and
Lemma~\ref{lem:gramtwounique}, each full-support
index with a common pair has a unique such pair
of weight $a$ and is of the form
$w=d_A fg d_B$, $A\cup B=K$.
Its two descent sets in $K$ are $A,B$ as before.
Applying the comparison of descent indicators in
the proof of \cite[Lemma~5.6]{SeriesV} to the
surviving standard lift gives an index of this
form with $i\in A\cap B\cap\mathcal R(U)$, and
also $j\in A\cap B\cap\mathcal R(U)$ if $h\ge a$.
Thus $ijr$ is inverted by $y^{-1}$ in root notation.
As in~\eqref{eq:cyclefloor}, using Lemma~\ref{lem:cycleB},
\[
  N>f(x)\ge
   \begin{cases}
        6a+3h,& j\in\mathcal R(U),\\
        6a-2h,& j\notin\mathcal R(U),\quad h<a .
   \end{cases}
\]
Either lower bound exceeds $3q+a$. For the index
supplied by Lemma~\ref{lem:cyclelift}, apply
Lemma~\ref{lem:gramKunequaltrace}. It follows that
\[
          N\le E+a,\qquad N\le b+q+a,\qquad
          b>2q,\qquad b\le E<N .
\]

Take an attaining spherical prefix of $U$ by
Theorem~3.33 of~\cite{SeriesV}. No such prefix
can have support $K\cup\{f\}$, since the remaining
$g$ cannot be appended either before or after $r$.
Nor can it contain $g,f,k$ for $k\in K$. Such a
spherical triple would require $m_{gk}=4$ and
$m_{fk}=3$, so the other member of $K$ would
already be joined to $f,g$ by two even labels
at least four. This also prevents a completion.
The triple on $K\cup\{g\}$ is nonspherical.
Here we used only the completion argument in the
proof of Lemma~\ref{lem:gramorder}, which applies
to any prefix independently of the order within it.

A prefix on either light pair $\{k,f\}$,
$k\in K$, is excluded by
Lemma~\ref{lem:gramKunequallight}. Since $E\ge b>2q$,
the attaining prefix must therefore use $g$.
The dihedral formula leaves $E=b$, a prefix $gf$,
or an active prefix $gkg$ with $m_{gk}=4$.
Indeed all the other larger values on $\{g,k\}$
are at least $\min(2b+2L(k),3b-2L(k))>b+2q$.
The active case was excluded in
Lemma~\ref{lem:gramKactive}.

If $E=b$ then the strict suffix condition forces
$U$ to start with $g$ and contain just one $g$.
No other leaf can be a left descent of $x$. Indeed,
for $f$ this follows from $E=b$, and $r$ would
give $f(x)\ge b+a\ge N$. Thus
Lemma~\ref{lem:gramcommutingprefix} at $g$ forces
a prefix $gkg$ with $k\in K$, impossible.
For an attaining prefix $gf$ the letter $r$ cannot
follow, since $gfr$ has value $E+a$.
Lemma~\ref{lem:gramcommutingprefix} and the order
condition give a prefix $gfkg$ with
$m_{gk}=4$, $m_{fk}=3$. But $fgkg$ then exhibits
a proper suffix of $U$ with value at least
$2b-L(k)>b+L(f)=E$. This is again impossible.
The result follows by Theorem~\ref{th:gramtest}.
\end{proof}

\begin{corollary}\label{cor:gramKfull}
Let the diagram be $K_{2,3}$ with finite labels.
Suppose neither vertex of degree three has all
three incident labels equal to three. At a positive
integral weight $\ba=m_L$ holds if and only if
it holds on each of the two stars with three leaves.
In that case P1--P15 hold. If the formula holds
on both stars on a dense set of positive integral
directions, then A{\rm(a)}, refinement and the
integral filtrations hold on the full parameter space.
\end{corollary}
\begin{proof}
Every four-set gives a star or a four-cycle. The
hypothesis excludes a spherical star, and for
four-cycles use Theorem~\ref{th:grammatching}.
The assertions follow from Propositions~\ref{prop:gramKequal}
and~\ref{prop:gramKunequal} as in the proof of
Theorem~\ref{th:gramfive}, including necessity
by restriction.
\end{proof}

\begin{example}\label{ex:gramKfull}
Put $K=\{i,j\}$. The edge labels from $i$ to
$r,f,g$ are $(3,6,6)$, and those from $j$ to the
same vertices are $(4,4,6)$.
Here the two stars have no irreducible spherical
triple, so the corollary is unconditional by
Theorem~\ref{th:paircomponents}. On $K\cup\{r\}$
the diagram has type $B_3$, whereas the three
generators $r,f,g$ commute. In particular, at
$L(i)=L(r)=a$, $L(j)=b$, $L(f)=c$, $L(g)=d$
and positive parameters,
\[
                 \ba_L(rfg\, w_{\{i,j\}})
                   =\max\{a+c+d,a+b\}.
\]
Indeed the first three letters can be permuted
and the two final letters commute. Each letter
in the first block is joined to both letters in
the second. A factor meeting both blocks with
just one letter from each has value at most the
larger of their weights. The only longer spherical
factor meeting both blocks is $rij$ up to commutation.
Deleting $r$ preserves its value by~\eqref{eq:covercoef},
since $i$ becomes a left descent and $L(i)=L(r)$.
\end{example}

\subsection{A star with a spherical triple and a long edge}
\label{sub:starlarge}

We first bound the two parabolic lifts for the edge of
label four. Use $D=\{r,s,t\}$ of type $B_3$ with
$m_{rs}=4$, $m_{st}=3$, and write
$a=L(r)$, $b=L(s)=L(t)$. For $U\in W_D$ let
$E=\ba_D(U)$, $J=\mathcal R(U)$ and
\[
                  \mathcal B=\{srt,rts,srts\}.
\]
Use $h_0$ and $h''$ for the leading and surviving
standard lifts of $T_{U^{-1}}T_U$ in
Lemmas~\ref{lem:cyclelift} and~\ref{lem:gramexclude},
respectively, at $N>E$.

\begin{lemma}\label{lem:starBthree}
Assume $U$ has full support and every proper suffix
has smaller intrinsic value.
\begin{enumerate}
\item If $s\notin J$, one of these lifts has coefficients
of degrees at most $L(w_J)$ throughout $\mathcal B$.
\item If $J=\{s\}$, or if $J=\{s,t\}$ and $a>2b$,
the coefficients of $h_0$ on $\mathcal B$ have
degrees at most $a+b$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $p_{w,z}=[T_w]C_z$. Enumerate the eight words on $r,s$
followed by one of $1,t,ts,tsr,tsrs,tsrst$, the shortest left
coset representatives. Form columns starting at $C_1=T_1$.
For $zi>z$ start with $C_z C_i$, whose coefficient at $T_w$ is
$p_{wi,z}+v^{\epsilon L(i)}p_{w,z}$ with $\epsilon=1$ on
$wi<w$ and $-1$ otherwise. At shorter indices in decreasing
length subtract the current canonical column times the bar
completion of the nonnegative part of its coefficient.
Read the cells by mutual reachability of the simple arrows
and the value by minimizing $-\deg\tau(C_z)$ on a cell,
using P1 and P13. This rule works on each open sector cut out
by $a=b,2b$, keeping exponents as linear forms and testing
both endpoints, and separately on the two rays.

For (2) recall that the columns in $h_0$ have value $E$
and both descent sets equal to $J$. Only full-support
columns can contribute on $\mathcal B$.
The coefficients at $srt,rts$ are $v^{-b}p_{srts,z}$.
For $J=\{s\}$ the possible $z$ are $srts,srstsrs$.
For the first, $-\deg\tau(C_z)=a+b$. For the second the
pairs $(-\deg\tau(C_z),\deg p_{srts,z})$ below, on and above
$a=2b$ are $(3b,a-2b),(5b,-2b),(2a-b,2b-a)$.
For $J=\{s,t\}$ and $a>2b$ one obtains $(a+b,-2b)$
and $(2a+2b,-a-b)$ at $stsrst,srstsrst$ respectively.
P1 gives the asserted sum bound.

For (1) retain $U$ of full support with $s\notin J$ and
$\ba_D(iU)<E$ at every left descent. Begin with the ordinary
square, multiplying $T_{U^{-1}}$ by the successive letters of
$U$. For the degrees $D_z$ of its standard coordinates perform
the updates
\[
  D_w\gets\max(D_w,D_z+\deg p_{w,z})\qquad(w<z)
\]
in decreasing length over $z$ of value above $E$. Retaining
the old degree in this maximum bounds every cutoff $N>E$,
since $h''$ eliminates only indices of value strictly above
$N$. On a cone it suffices to perform the update whenever
$\ba_D(z)>E$ at either bounding ray.
The $48$ normal forms leave nine possible $U$ over all the
sectors. Except for $U=rsrtsr$ at $a>2b$, the maximum
on $\mathcal B$ is at most $L(w_J)$. To detail the comparison,
the original three entries are zero. Apart from the longest
word and its coatom $w_Dr$, the only higher terms of these
ordinary squares affecting $srt$ or its inverse are, up to
inversion, $rstsr,rtsrst,stsr$. The first two
lose $a+b,a+2b$ respectively down to $srt$, also through
intermediate columns. Neither contains $srts$. For the two
prefixes $rsrstsr,srtsrst$ requiring the longest columns,
at $a\ge b$ only $w_D$ is higher. Its degree is at most
$3a+2b$ and the loss to $srts$ is $2a+3b$. For $a<b$
the two degrees are bounded by $a+4b,4b$ after the first
update, and $w_Dr$ loses $3b-a$ down to $srts$.
In both columns the loss to $srt$ is one $b$ more.
For the exception use $h_0$. Its sole full-support column
with both descents $\{r\}$ is $rsrtsr$, with trace degree
$-(3a-3b)$ and coefficients of degrees $-2a,b-2a$ at
$srts,srt$, so P1 suffices.
\end{proof}

We next exclude a full prefix on the spherical triple.
Let $S=D\cup\{u\}$ be a star with centre $s$,
\[
       m_{st}=3,\quad p=m_{sr}\in\{3,4,5\},\quad
       q=m_{su}\ge6,
       \qquad A=c_{sr},\ B=c_{st},\ C=c_{su}.
\]
Use weights $a=L(r)$, $b=L(s)=L(t)$, $c=L(u)$.
We record a sign observation for this diagram.
The norm of $v=P s+\sum_i T_i i$, summing over leaves
with $d_i=c_{si}$, is
\[
         \sum_i(T_i-d_iP)^2-(\sum_i d_i^2-1)P^2 .
\]
A nonzero vector of nonpositive squared norm has
$P\ne0$, and its sign at $s$ is invariant under $W$.
Indeed a leaf reflection preserves $P$, and a reflection
at $s$ replaces $P$ by $2\sum_i d_iT_i-P$ of the same
sign by Cauchy's inequality. In particular such a
vector with $P>0$ cannot have negative image.

\begin{lemma}\label{lem:starfiniteprefix}
At a step of Theorem~\ref{th:gramtest} a shortest
counterexample cannot have a full parabolic prefix on $D$.
\end{lemma}
\begin{proof}
Suppose $x=U\cdot y$ is such a factorization.
For any full-support common pair on $D$ let $H$
be as in Lemma~\ref{lem:grammotion}. If $H\ne u$,
its coordinates satisfy $H_s\ge H_u/(2C)$ by
reflection at $u$. By~(5.3) of~\cite{SeriesV}
and positivity on $D$, the vector
\[
                    u+C s+(A r+B t)/(2C)
\]
has negative image under $y^{-1}$. Its squared norm is
$1-C^2-(A^2+B^2)(1-1/(4C^2))<0$, impossible.
Thus $H=u$. The first effective move gives
$s(u)=u+2C s$. A second one, at a leaf $i\in D$,
would add $4Cd_i i$. Such an inversion is impossible
since it dominates $u+P(s+d_i i)$ with differences
on $D$, where
\[
      P=\min\{2C,C/(1-d_i^2)\}.
\]
The latter vector has nonpositive squared norm by
$C^2+d_i^2\ge1$ if $d_i^2\le1/2$ and by
$4C^2d_i^2\ge1$ otherwise.

The stabilizer of $u$ in $W_D$ is generated by $r,t$.
Hence only $w\in\mathcal B$ can occur, each with
a single common root of weight $c$. In every case
$s(u)$ is inverted. Therefore $s y$ begins with
$w_{\{s,u\}}$ and $y$ begins with $u$.
In the notation of Lemma~\ref{lem:starBthree}, also
used when $p=3,5$, some coefficient on $\mathcal B$
in each lift must have degree at least $N-c$.
Every such coefficient has degree at most $L(w)$,
by the trace argument of~\eqref{eq:gramhubsupper}
with the elementary bound $L(w)$ on the degree of
multiplication by $T_{w^{-1}}$.

First suppose $s\in J$. Then $f(x)\ge3(b+c)$,
so $a+3b+c\ge N$ requires $a>2c$. The descent
comparison in the proof of \cite[Lemma~5.6]{SeriesV}
for $h''$ excludes $srt,rts$ because of the mismatch
at $r$ on one side. For $srts$ it requires $r\notin J$
and, if $t\in J$, also $c>b$. Thus $J=\{s\}$, or
$J=\{s,t\}$ with $a>2b$.

For $p=3,5$ we have $a=b>2c$. In $h_0$ a contributing
column must have $z=w$ since every strictly lower
coefficient loses at least $b$. The equal descent sets
force $z=srts$, of value at most $2b$ by P1 and
$\tau(C_{srts})=v^{-4b}+v^{-2b}$. This contradicts
$N\le 2b+c$. For $p=4$ use Lemma~\ref{lem:starBthree}(2).
We obtain $N\le a+b+c$, whence $a>2b+2c$.
Consequently $E<2a-b$. A word containing two
occurrences of $r$ has a reduced factor $rsr$
after braid moves. Indeed the intervening word on
$s,t$ can have its initial and final $t$ moved past
$r$, leaving $s$, using $sts=tst$ if needed.
As $\ba_D(rsr)=2a-b$, $U$ contains only one $r$.

Write $U=P r Q$ with $P,Q$ on $s,t$ and $P$ shortest
on the right for $\{t\}$. Thus $P=1,s,ts$. For each of
these three choices, the finite column rule in the proof of Lemma~\ref{lem:starBthree} gives value $a$ for
$Q=1,s,st$ and $a+b$ for $Q=t,ts,sts$ when $a>2b$.
In particular $rQ$ has the same value as $U$, so strictness
on proper suffixes gives $P=1$. Full support and $s\in J$
leave $U=rts,rsts$, both of value $E=a+b$.
Every ordinary term in
$T_{Q^{-1}}T_r^2 T_Q$ has at most one $r$, hence
value at most $a+b=E$ since $3b<a+b$ and the
full-support possibilities here have $E=a+b$.
No correction is needed. A nonzero coefficient
at $srts$ now requires $r,t\in\mathcal R(Us)$.
Then $x$ has the commuting factor $rtu$, giving
$f(x)\ge a+b+c$, a contradiction.

Now suppose $s\notin J$. For $p=4$,
Lemma~\ref{lem:starBthree}(1) suffices since $x$
has the commuting factor $w_J u$. For $p=3,5$
we have $a=b$. The descent comparison at $s$ for
$h''$ requires $c>b$. Thus $q$ is even and $y$
starts with the active alternating word on $s,u$,
giving $f(x)\ge 3c-2b$. Hence $4b+c\ge N$ requires
$c<3b$.

Take a contributing column $z$ and $w$ in $h_0$.
We have $\mathcal L(z)=\mathcal R(z)=J$, a nonempty
subset of $\{r,t\}$. Up to inversion $w=srt$ or
$srts$. The descent rule gives
\[
               p_{w,z}=v^{-L(w_J)}p_{w_Jw,z}.
\]
If $J$ is a singleton, then $w_J w$ has a right
descent outside $J$ and cannot be $z$. Thus the
loss is at least $2b$ in all cases. Since $E<N$ and
$c<3b$, it must be exactly $2b$ and
\[
                   E\ge N-c+2b>2c>4b .
\]
For $J=\{r,t\}$ equality in the loss forces
$z=rtw$. For $w=srts$ this has right descent $s$.
For $w=srt$ we have $\tau(C_{rtsrt})=v^{-5b}+v^{-3b}$
by the simple multiplication rule, so P1 excludes it.
For a singleton $J$ the coefficient at $w_Jw$ in
$C_z$ has a nonzero term in degree $-b$. The extra
right descent gives $w_Jw\le_R z$ by the equal-parameter
simple multiplication formula. Thus
$E\le\ba_D(w_Jw)\le L(w_Jw)\le5b$.
Equality at $5b$ would require $w=srts$ and
$w_Jw$ distinguished by P1, since
$-\deg\tau(C_{w_Jw})\le L(w_Jw)$. But neither
$r(srts)$ nor $t(srts)$ is an involution.
This final contradiction proves the lemma.
\end{proof}

\begin{lemma}\label{lem:starboth}
With the same labels take $F=\{s,u\}$ and $y$ shortest
in $W_Fy$. Suppose that for a word $w$ of full support
on $F$ common pairs occur on both $F\cup\{r\}$ and
$F\cup\{t\}$. Then
\[
       w\in\{su,us,sus\},\quad
       \deg(T_{y^{-1}}T_w T_y)\le a+b,\quad
       w_D\text{ is a prefix of }s y .
\]
\end{lemma}
\begin{proof}
Use the projection in~\eqref{eq:pairouter}
with $\Delta=1-C^2$. For a root
$H=R r+Tt+P s+Q u$ of a common pair the projection
quantity is
\[
      E_F=\Delta+(A^2-\Delta)R^2+(B^2-\Delta)T^2
                    +2ABRT<1.
\]
If $RT>0$ then $E_F\ge(A+B)^2-\Delta$, forcing
$p=3$ and $RT<2$. We exclude this case. Here
$P\ge R,T$ by the two leaf reflections. If $Q=0$
then $P\le(R+T)/2$ forces equality throughout,
contrary to the unit norm. In a construction of $H$
by increasing coordinates, starting at $u$ gives
$R,T\ge2C$. Otherwise $u$ is added when the
$s$ coordinate is $P_0\ge1$, giving
$Q\ge2CP_0$ and hence $P\ge2$ by $Q\le CP$.
Before this addition the root is on $A_3$, with
coordinates zero or one. At the first subsequent
increase of the $s$ coordinate its new value is at
least $(4C^2-1)P_0+R_0+T_0$ where $R_0,T_0$
are the leaf coordinates at that time. A subsequent
change in either leaf therefore gives a coordinate
at least two. Thus $RT<2$ forces $R=T=1$.
But then both outside simple pairings are nonpositive
as well, impossible.

Consider now a pair on $F\cup\{t\}$ with
$H=Tt+P s+Q u$. In every case $s(t)$ is inverted
by $y$, since for $H\ne t$ we have $P\ge T$
by reflection in $t$. The same holds for $s(r)$
when $p=3$. For $p\ge4$ write
$H'=Rr+P' s+Q' u$ on the $r$ side. Then
\[
            \Delta+(A^2-\Delta)R^2<1,\qquad
                       R>A P'.
\]
The last inequality holds since the only possible
positive pairing is at $r$. We show $H'=r$.
If $Q'>0$, build the positive root by increasing
coordinates. If $u$ is added after $s$, then
$Q'\ge2C$, hence $P'\ge2$ by $Q'\le CP'$.
If $s$ is added after $u$, the outside coordinate
is at least $4AC$. In the second case the projection
bound is impossible since $R<\sqrt3$. In the first,
$R>\sqrt2$ but $R<\sqrt3$. For $p=5$ the
projection bound already gives $R<\sqrt2$.
For $p=4$, before the addition of $u$ the dihedral
root coordinates are zero, one or $\sqrt2$. At the
first subsequent increase of the $s$ coordinate
its new value is at least
$(4C^2-1)P_0+2A R_0$, with $P_0\ge1$ and
$R_0$ the preceding coordinates. The next increase
at $r$ would give a coordinate at least
$4A+(4A^2-1)R_0>\sqrt3$. Thus $Q'=0$. The positive
dihedral list on $r,s$, with nonpositive pairing at
$s$ and the same bound on $R$, leaves only $r$
and, for $p=4$, $\sqrt2 r+s$. The latter would make
$u(\sqrt2 r+s)$ an inversion of $y$ by full support,
but its pairing with $s(t)$ is $-1/2-2C^2<-1$.
Thus $s(r)$ is inverted in all cases.

Return to $H=Tt+P s+Q u\ne t$. We have $P\ge T$,
$0<Q\le CP$. Pairing $uH$ with $s(r)$ gives
\[
              1>A((4C^2-1)P-2C Q+T)
                   \ge A((2C^2-1)P+T).
\]
This forces $P<2$, so $Q<2C$. In increasing
coordinates the root must start at $u$, giving
$P,T\ge2C$, again impossible in this inequality.
Thus $H=t$. When $p=3$ the same argument on the
other side gives $H'=r$.

A second move from $t$ would give $us(t)$, whose
pairing with $s(r)$ is $-4AC^2<-1$. From $r$
the corresponding pairing is $-4AC^2$ as well.
Hence on each side only the simple root and its
image under $s$ occur. The stabilizer of either
simple root in $W_F$ is generated by $u$.
This proves the list and gives at most one pair on
each side, proving the degree bound. Finally
$s y$ has the three left descents $r,s,t$.
\end{proof}

\begin{theorem}\label{th:starlarge}
Let a star on four vertices have three finite edge
labels with at least one label at least six. Then
the conclusions of Theorem~\ref{th:path4} hold.
\end{theorem}
\begin{proof}
By Theorem~\ref{th:paircomponents} only the labels of
Lemma~\ref{lem:starfiniteprefix} remain. Every proper
parabolic is finite or is covered by Theorem~4.1 of~\cite{SeriesVI}.
Suppose there is a shortest counterexample $x$ at
a step $N$ of Theorem~\ref{th:gramtest}. It has full
support. In the order of Lemma~\ref{lem:gramorder}
the first pair must be an edge. Indeed two initial
leaves would have to be $r,t$ followed by $s$, which
is excluded by Lemma~\ref{lem:starfiniteprefix}.
Write $x=U\cdot y$ on the first edge $F$.

First suppose $F\subset D$. Rename the inner leaves
if necessary so $F=\{r,s\}$, allowing $A,B$ to be
interchanged. Now $y$ is shortest on the left for
$D$ by Lemma~\ref{lem:starfiniteprefix}. Thus every
root $H=T t+R u+P s+Q r$ of a common pair for
a full-support word has $R>0$. We show $T=0$.
If $T>0$ then $P\ge R/(2C)$ by reflection at $u$,
and $T\ge BR/(2C)$ as well. Indeed, otherwise
the projection formula~\eqref{eq:pairouter}
with $\Delta=1-A^2$ gives
\[
    1>E_F\ge C^2+
      \left(2BC-(\Delta-B^2)\frac B{2C}\right)RT>1 ,
\]
using $\Delta\le3/4$, $1/2\le B<1$ and
$C\ge\sqrt3/2$. But now $H+e_s s+e_r r$ dominates
$R(u+C s+(A r+B t)/(2C))$ with differences supported
on $D$, impossible by the sign argument of
Lemma~\ref{lem:starfiniteprefix}. Thus $T=0$.
By Lemma~\ref{lem:commontransfer} all the degrees
needed in Lemma~\ref{lem:gramcut} are the ones
on the nonspherical triple $F\cup\{u\}$. As in
Lemma~\ref{lem:pairpath}, the single-subsystem
proofs of Theorems~\ref{th:path4} and~\ref{th:path3}
apply to this edge and triple, a contradiction.

Finally let $F=\{s,u\}$, restoring the original notation.
Choose a contributing word $w$ in the lifts used in
Theorem~\ref{th:path3}, the ordinary square for
$\ell(U)=2$ and the leading lift otherwise.
By the projection argument in Lemma~\ref{lem:starboth}
every pair lies on one of $F\cup\{r\},F\cup\{t\}$.
If the pairs for this $w$ occur only on one side,
the same single-subsystem argument applies there.
Otherwise Lemma~\ref{lem:starboth} gives
$w\in\{su,us,sus\}$, gain at most $a+b$ and the
prefix $w_D$ of $s y$. In particular $y$ begins
in $rt$, since $s w_D$ has both left descents
$r,t$.

If $U$ is longest, the full degree is at most
$a+3b+c$. This is bounded by
\[
        \max\{3(b+c),L(w_D)\}\le f(x),
\]
since $L(w_D)\ge3(a+b)$ and $U$ can end in $s$.
For an active proper $U$ ending in $s$ the signed
weight of~\eqref{eq:pathsigned} gives an upper
bound $a+3b$ for the full degree, again sufficient.
If $U$ ends in $u$ instead, the signed weight of
$w$ is at most $c$, and $x$ contains the commuting
factor $urt$ of weight $a+b+c$. For $\ell(U)=2$
only $U=us$ can contribute, at $w=sus$ with
coefficient degree $c$. Again $urt$ is a factor
since $s y$ begins with $w_D$. This proves the
required strict inequality with $N$ in every case.

Apply Theorem~\ref{th:gramtest}, then
Theorem~3.20 of~\cite{SeriesV} since every spherical
subset has at most three vertices. As in
Theorem~\ref{th:path4}, use restriction for P12 and
Corollary~3.30 of~\cite{SeriesV} for ordered parameters.
\end{proof}

\subsection{Stars with a label three and no label above five}
\label{sub:starsmall}

Retain the star notation of Section~\ref{sub:starlarge}.
In this subsection let
\[
     (p,q)\in\{(3,5),(5,3),(4,4),(4,5),(5,4),(5,5)\}.
\]
Thus $m_{sr}=p$, $m_{st}=3$, $m_{su}=q$, and
$D=\{r,s,t\}$ is spherical. As before
$A=c_{sr}$, $B=1/2$, $C=c_{su}$, and
$a=L(r)$, $b=L(s)=L(t)$, $c=L(u)$.
Put $\varphi=(1+\sqrt5)/2$.

\begin{lemma}\label{lem:starorbits}
Let $y$ be shortest on the left for $D$, and consider
common pairs on $D$ for words of full support.
Both inversions in such a pair have the form $gH$.
The possible $H$ of Lemma~\ref{lem:grammotion} and their
translates satisfy the following restrictions.
For $(p,q)=(3,5)$ one has $H=u$ with $g\in\{1,s,rs,ts\}$,
or $H=s+\varphi u$ with $g\in\{1,r,s,t,rs,rt,ts\}$.
For $(5,3)$ one has $H=u$ with
$g\in\{1,s,rs,ts,rts,srs,rsrs\}$, or $H=r+\varphi s+\varphi u$
with $g\in\{1,r,t,rt\}$. For $p,q\ge4$ use $H=u$ and
$g\in\{1,s,ts\}$, allowing also $H=s+\sqrt2u$ with
$g\in\{1,r,t,rt\}$ when $q=4$.
For $q\ne3$ each full-support word has at most one
common pair. When $p,q\ge4$ a pair from $H=u$
requires $w\in\mathcal B_0\cup\mathcal B_1$ up to inversion,
where
\[
   \mathcal B_0=\{rts,srts\},\qquad
   \mathcal B_1=\{rst,rsts,srst,srsts,tsrst,stsrst\}.
\]
A word in $\mathcal B_1$ requires $ts(u)$ inverted.
A pair from $H=s+\sqrt2u$ has weight $b$ and
requires $w=d_I s d_{I'}$ with $I\cup I'=\{r,t\}$.
Here $d_I$ denotes the product of the commuting
letters in $I$.
\end{lemma}

\begin{proof}
Write $H=X r+P s+T t+R u$, $R>0$ and
$e_i=-(H,i)$ for $i\in D$. Put
$D_0=1-A^2-B^2$, $\lambda=e_s+A e_r+B e_t$.
The vector $H+\sum e_i i$ must have positive squared
norm by the sign observation of
Section~\ref{sub:starlarge}. It has positive middle
coordinate and negative image under $y^{-1}$.
Thus
\[
        e_r^2+e_s^2+e_t^2+2e_s(Ae_r+Be_t)<1.
\]
Each $e_i$ belongs to
$\{0,1/(2\varphi),1/2,1/\sqrt2,\varphi/2\}$.
In fact the two reflections in $H,i$ generate a finite
group since $e_i<1$, by the discreteness argument of
Lemma~5.2 of~\cite{SeriesV}. Such a group lies
in a conjugate of a spherical standard parabolic.
The list is the union of the possible nonnegative
pairings in the finite systems $A_3,B_3,H_3$ between
distinct nonparallel roots.

We first determine $H$. The unit norm and three simple pairings
determine
\[
 R^2=\frac{\lambda^2+D_0(e_r^2+e_t^2-1)}{C^2-D_0},
 \qquad P=\frac{CR-\lambda}{D_0},\quad
 X=AP-e_r,\quad T=BP-e_t .
\]
For $H\ne u$, require $R,P\ge1$, $R>CP$, and
$X,T,2CP-R$ each zero or at least one, using
reflection by $u$ for the last coordinate.
Substituting the five choices first for $e_r,e_t$,
then $0\le e_s<\sqrt{1-e_r^2-e_t^2}$ subject
to the displayed strict inequality, leaves just one triple $(e_r,e_t,e_s)$ for $(3,5)$,
namely $(1/2,1/2,1/(2\varphi))$, and one for $(5,3)$,
namely $(1/(2\varphi),\varphi/2,0)$. For $p,q\ge4$ the only
possibility is $(A,1/2,0)$ when $q=4$.

For the translates use increasing coordinates as in
Lemma~\ref{lem:grammotion}. In particular the three
roots $iH$ for $i\in D$ are inverted, and every root
reached on the way to either member of the pair must be
inverted as well. For $H=u$ a move $is$ with
$c_{si}^2+C^2\ge1$ is excluded by the vector
$u+P(s+c_{si}i)$ used in
Lemma~\ref{lem:starfiniteprefix}. When $(p,q)=(3,5)$
the further move $rt s$ is excluded since its root
has pairing $-\varphi$ with $s(u)$. When $(p,q)=(5,3)$
the possible exits from the indicated list are
$srts,tsrs,trsrs$. Their roots all dominate
\[
                   v=(\varphi r+3s+t+2u)/2,
                    \qquad (v,v)<0
\]
with differences on $D$. The same comparison with
the average shows that $srs(u)$ and $ts(u)$ cannot
both be inverted.

For the other roots $H$, an exit from the list
has pairing at most $-1$ with some $iH$.
Explicitly, for $(3,5)$ the exits $sr,srs$ pair
with $tH$, and $trs,srt$ pair with $sH,rH$
respectively, with their images under the interchange
of $r,t$ also allowed. For $(5,3)$ and for $q=4$
the exits $sr,st$ pair with $tH,rH$ respectively,
and $srt$ pairs with $rH$ or $tH$. These assertions
follow by applying $j(v)=v-2(v,j)j$. This proves the restrictions on translates.

For any two entries $g,h$ for a fixed $H$, the possible
words are $h d g^{-1}$, where $d$ runs through
the subgroup on the letters with $e_i=0$.
This gives the lists in the statement. For $(p,q)=(3,5)$ and $H=u$, $rs(u),ts(u)$ cannot
coexist since their pairing is $-\varphi$.
For $H=s+\varphi u$, $rs(H),ts(H)$ are likewise
incompatible. Thus each orbit gives at most one
pair per full-support word when $q\ne3$.
For clarity, for $H=s+\varphi u$ the full-support
possibilities up to inversion are $rst,rts,rsrt,rsts$.
The only one with two formal pairs is $rst$,
with $(tH,rsH)$ and $(tsH,rH)$.
For $p,q\ge4$ each orbit gives
at most one pair directly.

If a pair with $H\ne u$ occurs for $q\ne3$, both
$rH,tH$ are inverted. This excludes $ts(u)$ and
also $rs(u)$ in the case $p=3$, by pairing with
$rH,tH$ respectively. The remaining first-orbit
possibilities up to inversion are $rts,srts$.
Only $rts$ can also come from the other orbit and
would then require $rtH$. But $(s(u),rtH)<-1$.
This proves the asserted uniqueness.
\end{proof}

For $J\subseteq D$ and $w\in W_D$ put
\[
     M_J(w)=\max_z\{\ba_D(z)+\deg[T_w]C_z\},
       \qquad \mathcal L(z)=\mathcal R(z)=J
\]
where the displayed condition restricts the maximum.
In type $H_3$ we take the common weight as unit.
Use the ten alternating words on $r,s$ followed by
one of the twelve shortest representatives on the left for $\{r,s\}$.
In conditions on descent sets a string of distinct letters
denotes the set of those letters. We take the maximum of the
empty set to be $-\infty$. Inversion preserves the maxima,
since $z^{-1}$ has the same two descent sets as $z$ here.
A computer calculation by the column rule in
Lemma~\ref{lem:starBthree} gives, for $J=r,s,t,rs,rt,st,rst$
in this order, $3,7,2,2,8,4,1$ full-support columns.
Writing $M_J(\mathcal B)=\max_{w\in\mathcal B}M_J(w)$ gives
\[
 (M_J(\mathcal B_0))_J=(0,2,-1,0,1,2,4),\qquad
 (M_J(\mathcal B_1))_J=(0,2,1,1,3,4,6).
\]
The coatom argument of Section~\ref{sub:properties} gives
$\ba_D(s w_D)=6$. The words $st w_D,ts w_D$ have the same
value by the new descents on the covers of $s w_D,t w_D$.

\begin{proposition}\label{prop:star335}
For the star with labels $3,3,5$ the conclusions of
Theorem~\ref{th:path4} hold.
\end{proposition}
\begin{proof}
All proper parabolics are finite. Normalize the common
weight to one. For a shortest counterexample $x$ at a
step $N$, the support is full and the last new letter
must be a leaf by Proposition~\ref{prop:laststar}.
Call it $u$, so $x=U\cdot y$ has a full parabolic
prefix on $D$. Set $J=\mathcal R(U)$, $E=\ba_D(U)$.
Apply Lemma~\ref{lem:cyclelift}, obtaining $w,z$
with both descent sets of $z$ equal to $J$ and
\[
       E+\deg[T_w] C_z+|P(w,y)|\ge N>f(x)\ge E .
\]
If there is just one pair, then $z=w$ by triangularity.

First let $q=5$, so $D$ is of type $A_3$.
By Lemma~\ref{lem:starorbits} the pair is unique.
Keeping equal left and right descent sets in the
two orbits for $(3,5)$ leaves $srts,rstsr,w_D$,
of respective values $2,3,6$, by insertion.
For the first, $s\in J$ and $s(u)$ is inverted,
so $f(x)\ge5$. In the last two cases $rs(u)$
or $ts(u)$ must be inverted. Take $rs(u)$ by
symmetry. The word $w_{\{r,s\}}y$ then has all
three left descents $r,s,u$, since
$w_{\{r,s\}}(u)=rs(u)$. Thus $y$ starts with
$w_{\{r,s\}}w_{\{r,s,u\}}$. For $J=\{r,t\}$
the suffix $r y$ begins with an element of value six in this $H_3$ by the coatom calculation above.
For $J=D$ we have the longest factor of value
fifteen. This proves the contradiction when $q=5$.

Now $q=3$ and $p=5$. Write $h=r+\varphi s+\varphi u$.
Among the orbits for $(5,3)$ in Lemma~\ref{lem:starorbits}, $srs(u)$ is incompatible
with $ts(u)$, hence also with $t(h)$ since
$t(h)$ dominates $\varphi\,ts(u)$.
If $srs(u)$ is inverted, only the list
$u,s(u),rs(u),srs(u),rsrs(u)$ can contribute.
Each full-support word maps at most one root of
this list into the list. This follows at once by
using $h_2 d h_1^{-1}$ for the indicated representatives
$h_i$ and $d\in\{1,r,t,rt\}$, omitting words supported
on $r,s$.

Otherwise write $y=u\cdot Y\cdot y_0$ with $Y$ the
parabolic prefix of $u y$ on $D$. It has no left
descent $r,t$, since those commute with $u$.
All the remaining candidates except $u$ have equal
$s$ and $u$ coordinates. Applying $u$ therefore
puts them on $D$. Hence they are inverted by $y$
precisely when their images by $u$ are inverted by $Y$.
In particular, with $I=J\cap\{r,t\}$,
\begin{equation}\label{eq:smallY}
                   f(x)\ge\ba_D(d_I Y)
\end{equation}
by commuting $u$ past the suffix $d_I$ of $U$.

For multiple pairs the only candidates up to inversion are
$rst,rts,rsrt,rsts,rstsr$. In addition to
$u,s(u)$ write $R,T,K$ for the indicators of
$rs(u),ts(u),rts(u)$ being inverted, and
$R',T',K'$ for those of $r(h),t(h),rt(h)$.
For $Y\ne1$ both $u,s(u)$ are inverted. Counting
by the two stabilizers $\langle r,t\rangle,\langle s\rangle$
gives the five entries
\[
 (R+K+T+R'T',\
    K+1+RT+K',\
    R+2K+K',\
    K+R+T+K',\
    2K+R+K').
\]
For example, for $rst$ the pairs are
$(u,rs(u)),(s(u),rts(u)),(ts(u),u),(t(h),r(h))$
when both entries are inverted.
For $Y=1$ there is no multiple pair. A computer calculation
over the $30$ elements $Y$ with no left descent $r,t$ and the
seven nonempty sets $J$ gives, for each count $k>1$ at $w$,
\[
 M_J(w)+k\le\max\{\ba_D(d_IY),L(w_J)\}\le f(x).
\]
Here $w_J$ is a suffix of $U$.

With one pair, $w=z$. Form the products of the two orbit
representatives and a stabilizer element as above, keeping full
support and both descent sets equal to $J$. A computer calculation
in the same $120$ columns gives the following necessary inversions
and bounds. For $J=s$ one needs $s(u)$ with $E\le2$ or
$srs(u)$ with $E\le3$. For $J=t,st$ one needs $ts(u)$ with
$E=1,3$ respectively. For $J=r$ one needs $rs(u)$ with
$E\le3$, and for $J=rs$ one needs $rsrs(u)$ with $E=6$.
For $J=rt$ the alternatives are $rs(u)$ or $rt(h)$ with
$E=3$, or $rts(u)$ with $E\le5$.

For $J=\{s\}$ inversion of $s(u)$ gives the factor
$sus$, and inversion of $srs(u)$ gives $f(x)\ge6$.
Indeed the parabolic prefix of $y$ on $r,s,u$
must then be one of the last two representatives
of lengths $9,10$ for the left parabolic on $r,s$ with $t$ replaced by $u$,
and prepending $s$ gives value six in both cases.
For $J=\{t\}$ the commuting factor $tu$ suffices.
For $J=\{s,t\}$ the inversion of $ts(u)$ gives
the longest factor on $s,t,u$, of value six.
Whenever $r\in J$ and $rs(u)$ is inverted,
$r(u y)$ has left descents $r,s$ since
$u(rs(u))=r(s)$, giving a factor of value five.
If $r,s\in J$ and $rsrs(u)$ is inverted then
$w_{\{r,s\}} y$ begins in the longest word on
$r,s,u$ of value fifteen. Finally for $J=\{r,t\}$
the inversion of $rts(u)$ gives $rt(u y)$ all
three left descents in $D$. Inversion of $rt(h)$
gives $\ba_D(rt Y)\ge6$ by the same finite list. Here
the possible $Y$ are
$srstsrsrtsr,srsrtsrsrtsr,srsrtsrsrtsrs$.
All cases contradict $f(x)=E$.

Apply Theorem~\ref{th:gramtest},
Theorem~3.20 of~\cite{SeriesV}, restriction for
P12 and Corollary~3.30 of~\cite{SeriesV} as before.
\end{proof}

\begin{lemma}\label{lem:starsmallB}
In type $B_3$ use the maximum defining $M_J$ above
restricted to $\ba_D(z)=E$. Write $D_0$ for the maximum
over $\mathcal B_0$ and $D_*$ for that over
$\mathcal B_0\cup\mathcal B_1$. For each contributing
column one has $\deg[T_{rst}]C_z\le-b$. In the exceptional case $J=st$, $a>2b$, $E=a+b$ one has
\[
             D_0=a-b,\qquad D_*=a+b.
\]
In all other cases the following bounds hold.
For $J=s$ and $J=rs$ one has $D_0\le a+b$ and
$D_0\le\max(a,b)$ respectively. For $J=st$ one has
$D_0\le\max(2b,E/2)$, and for $J=rst$ one has
$D_0\le E/2$. In addition
\[
 \begin{aligned}
 D_*&\le\max(a,b-a) &&(J=r),\\
 D_*&\le\max(a,2b) &&(J=t,rs),\\
 D_*&\le\max(a+b,3b) &&(J=s),\\
 D_*&\le\max(3b,a+b,E/2+b) &&(J=rt),\\
 D_*&\le\max(5b,E/2+2b) &&(J=st),\\
 D_*&\le E/2+2b &&(J=rst).
 \end{aligned}
\]
\end{lemma}
\begin{proof}
Use the eight by six normal forms and the column rule in
Lemma~\ref{lem:starBthree}, including the separate rays $a=b,2b$.
Keep the full-support columns with both descent sets equal to
$J$. There are $1,2,1,1,3,2,1$ for $J=r,s,t,rs,rt,st,rst$
respectively. Add the intrinsic value to the largest degree at
the specified words, taking both orientations. To detail the
comparison for $J=rt$, the columns $rstsr,rtsrst,rsrtsrst$
give respective bounds for $D_*$ of $3b,a+2b,3b$ for $a\le b$,
and $\max(2b,a),a+2b,a+2b$ for $a>b$.
For $J=st$ the columns $stsrst,srstsrst$ give $4b,5b$ for
$a\le b$, and $\max(4b,a+b),a+3b$ for $a>b$.
For $a>b$ both $rtsrst$ and $srstsrst$ have value $2a+2b$.
In the exceptional case the only contributing column is
$C_{stsrst}$. Its entries at $rts,srts$ are $v^{-3b},v^{-2b}$,
respectively, with the same entries at the inverses. The
diagonal entry belongs to $\mathcal B_1$, proving both
exceptional equalities.
The coatom $rsrtsrst=s w_D$ has value $\max(a+3b,3a+b)$.
The same holds for $st w_D,ts w_D$ by the covers used above
in type $H_3$.

For $stsrst$ the maximum $D_0$ for this column is
at most $\ba_D(stsrst)-2b$ and its value is at most
$4b$ when $a\le2b$, and $a+b$ otherwise.
For $srstsrst$ the maximum over $\mathcal B_0$
is at most half its value. The bounds follow by
using the finite values in the indicated
columns, including the merged classes at $a=b,2b$.
For example the only column for $J=r$ has
degrees $-2a$ at $srts$ and at most $-b$ at $rst$,
with the latter at most $b-2a$ when $a>2b$.
The column rule gives $D_*\le\max(a,b-a)$
using respectively $E=a+b$ for $a\le2b$ and
$E=3a-3b$ for $a>2b$.
\end{proof}

\begin{lemma}\label{lem:starsmallprefix}
Suppose $p,q\in\{4,5\}$. A shortest counterexample
at a step $N$ cannot have a full parabolic prefix
on $D$.
\end{lemma}
\begin{proof}
Write $x=U\cdot y$ on $D$, $J=\mathcal R(U)$
and $E=\ba_D(U)$. All proper suffixes of $U$ have
smaller value. Put $F=f(x)$. Each of the lifts
$h'',h_0$ must have a full-support coefficient which
can contribute at $N$. By Lemma~\ref{lem:starorbits}
an index for a pair from $H=u$ gains at most $c$,
and one from $H=s+\sqrt2u$ at most $b$.
In the latter case $q=4$.

First dispose of pairs from $H=s+\sqrt2u$.
For the lift $h''$ both descents at $s,t$ must
agree with those of $U$ on the right, by the proof
of Lemma~\ref{lem:gramexclude}. In the list
$d_I s d_{I'}$ of Lemma~\ref{lem:starorbits},
the only word with the same left and right
descent indicators at both $s,t$ is $rtsrt$.
Indeed the other possibilities up to inversion
are $rst,rts,rsrt,rsts$, with a mismatch at
$t,s,t,s$ respectively. Thus $t\in J$, $s\notin J$, and $rtH$
is inverted. This excludes inversion of $s(u)$,
so no pair from $u$ occurs. Write $y=u\cdot Z$.
The word $Z$ has no left descents $r,t$ and inverts
$rt(s)$. If $r\in J$, commuting $u$ leftward
exhibits the factor $rt Z$ beginning with $w_D$.
Then $F\ge L(w_D)\ge2a+4b$, sufficient by the
bound $L(rtsrt)+b$. Otherwise $J=\{t\}$ and $a<b$
by the descent comparison at $r$. In this $B_3$
case use $h_0$. Its only possible full-support
column is $tsrst$, and each coefficient of this
column at $d_I s d_{I'}$ has degree at most $-b$
by the column rule. This is again impossible.

Consequently the lift $h''$ must contribute via a
pair from $u$, so $s(u)$ is inverted. If a pair
from $H=s+\sqrt2u$ is present as well, $rtH$
is not inverted. Only $rst$ and its inverse remain
from this orbit. They cannot contribute in $h_0$
either, by Lemma~\ref{lem:starsmallB} for $p=4$
or by equal weights on $D$ and the unequal descent
sets of $rst$ for $p=5$. We may therefore use either
lift in what follows.

For every $J$ we have $F\ge E$ and
\[
     F\ge c+L(d_{J\cap\{r,t\}}),\qquad
     F\ge2(b+c)\quad\text{if }s\in J,
\]
since $s y$ begins with $w_{\{s,u\}}$.
If $ts(u)$ is inverted as well then $w_{\{s,t\}}y$
begins with the longest word on $\{s,t,u\}$.
Consequently
\begin{equation}\label{eq:starshortlower}
 \begin{aligned}
 F&\ge\max(3b+c,b+3c) &&(J\cap\{s,t\}\ne\varnothing),\\
 F&\ge 6b+3c &&(\{s,t\}\subseteq J).
 \end{aligned}
\end{equation}
Indeed $y$ begins with $Y=w_{\{s,t\}}w_{\{s,t,u\}}$.
In the finite group on $u,s,t$ the two words
$sY,tY$ have value $\max(3b+c,b+3c)$ for $q=4$
and $6b$ for $q=5$, by the coatom calculations in
Lemma~\ref{lem:starsmallB} and the calculation preceding Proposition~\ref{prop:star335},
respectively.
In particular $st y$ starts in $w_{\{s,u\}}$
when $ts(u)$ is inverted, also directly by descents.

It remains to bound the coefficient degree plus $c$ by
$F$. If $ts(u)$ is not inverted, only $\mathcal B_0$
is needed. Otherwise use both sets of words and the
stronger lower bounds in~\eqref{eq:starshortlower}.
For $p=5$ substitute the two vectors of maxima preceding
Proposition~\ref{prop:star335}, multiplied by $b$, in $h_0$.
The preceding bounds suffice, using also $E=15b$ for $J=D$.

Let $p=4$. Filter the $48$ words by full support and the test
$\ba_D(iU)<E$ for every left descent $i$, using the three
sectors and two rays of Lemma~\ref{lem:starBthree}.
A computer calculation gives the following restrictions.
For $J=s$, $U$ ends in $rts$. For $a>2b$, one has $U=rsts$
if $J=st$ and $E=a+b$, and $U=rst$ if $J=t$.
For $J=r$ and $a<b/2$ one has $U=rtsr$.

If $ts(u)$ is not inverted, use Lemma~\ref{lem:starBthree}(1)
for $s\notin J$ and the bounds on $D_0$ of
Lemma~\ref{lem:starsmallB} otherwise. For $J=s$ we have
$F\ge a+b+c$ by commuting $u$ past $rt$ in $rt\cdot sy$.
For $J=rs$ we have $F\ge\max(a+c,2b+2c)$, and for $J=st,rst$
we have $F\ge\max(E,2b+2c)\ge E/2+c$. In the exceptional case
$J=st$, $a>2b$, $E=a+b$ use the ordinary square for $U=rsts$.
Writing $\xi_i=v^{L(i)}-v^{-L(i)}$, we have
\[
 T_{U^{-1}}T_U=T_{sts}^2+
             \xi_r(T_{tsrst}+\xi_t T_{stsrst})
\]
by $sts=tst$ and $rt=tr$. The first summand has
values at most $3b<E$. The other two indices have
value at most $\ba_D(stsrst)\le a+b=E$ by P4
and Lemma~\ref{lem:starsmallB}. Thus no correction
is needed and the coefficients on $\mathcal B_0$
vanish.

If $ts(u)$ is inverted use $D_*$ and~\eqref{eq:starshortlower}.
The preceding factors suffice for $J=s,rs$. For $J=rt$ the
commuting factor $rtu$ gives $F\ge a+b+c$, while
\eqref{eq:starshortlower} gives $F\ge3b+c$ and
$F\ge2b+2c$ by averaging. Thus also
$F\ge\max(E,2b+2c)\ge E/2+b+c$. For $J=st,rst$ use
$F\ge\max(E,6b+3c)\ge E/2+2b+c$. In the exceptional
$st$ case $U=rsts=rtst$ gives the commuting factor $rtu$
since $st y$ starts with $w_{\{s,u\}}$. For $J=t$ only $a>2b$
needs this prefix, giving $ru$ from $U=rst$.
For $J=r$ use $F\ge a+c$ unless $a<b/2$. In this last case
a computer calculation on the ordinary square for $U=rtsr$
gives support
\[
 1,\ r,\ rsr,\ rstsr,\ srs,\ rsrs,\ rsrtsr .
\]
To form $h''$, eliminate standard coordinates of value
strictly greater than $N$ by subtracting the corresponding
canonical columns in decreasing length. Among the displayed
indices only $rstsr$ above $E$ can affect full support.
For $3b\le N$ it is retained and the entries on both lists
vanish. For $3b>N$ its coefficient has degree $b$ and the
loss to $rst,rts$ and their inverses is $a+b$. The two
intermediate indices $rsts,stsr$ have value $3b$ as well,
so both are eliminated. The loss through either of them
is again $a+b$, first $a$ and then $b$. Thus the degrees
on both lists and their inverses are at most $a$, which
suffices since $F\ge a+c$.
\end{proof}

\begin{theorem}\label{th:starsmall}
For a star with labels $3,4,4$, $3,4,5$ or $3,5,5$
the conclusions of Theorem~\ref{th:path4} hold.
\end{theorem}
\begin{proof}
All proper standard parabolics satisfy the required
hypotheses by finite type or Theorem~4.1 of~\cite{SeriesVI}.
Take a shortest counterexample at a step $N$.
By Lemma~\ref{lem:starsmallprefix} applied in both
orientations, no reduced expression begins with a
part supported on all of either spherical triple
through the centre. In the order of
Lemma~\ref{lem:gramorder} the first pair must
therefore be an edge, since two preceding leaves
would require a spherical triple with the centre.
The first edge cannot involve $t$ for the same
reason. Rename $r,u$ so it is $F=\{s,r\}$.
Write $x=U\cdot y$ on $F$. Now $y$ is shortest
on the left for $D$, again by
Lemma~\ref{lem:starsmallprefix}.

Let $H=T t+R u+P s+Q r$ be the root of any common
pair on $F$ for a full-support word. We have $R>0$.
Suppose $T>0$. The projection inequality
\eqref{eq:pairouter} with $\Delta=1-A^2$ gives
\[
       1>\Delta+(C^2-\Delta)R^2+
                      (B^2-\Delta)T^2+2BC RT .
\]
Consequently $T\ge BR/(2C)$. Otherwise the right
side is at least
$C^2+(2BC-(\Delta-B^2)B/(2C))RT>1$
since $\Delta\le1/2$ and $C\ge1/\sqrt2$.
Also $P\ge R/(2C)$ by reflection at $u$.
Lemma~\ref{lem:grammotion} now gives negative
image under $y^{-1}$ for
\[
        u+\left(C+\frac{B^2}{2C}\right)s+
                               \frac{A r+B t}{2C}.
\]
Indeed multiply by $R$ and compare with
$H+e_s s+e_r r$. The differences are on $D$.
Put $S_0=A^2+B^2\ge3/4$. The squared norm is
\[
    1-C^2-S_0+\frac{(1-2B^2)S_0+B^4}{4C^2}
                       \le -1/32,
\]
contrary to the sign observation of
Section~\ref{sub:starlarge}. This proves $T=0$.

All common pairs are thus confined to the
nonspherical triple on $s,r,u$. Apply
Lemma~\ref{lem:commontransfer} and the degree
comparison of Theorem~\ref{th:path4} beginning
with Lemma~\ref{lem:path4short}. The contradiction
proves the degree test. The conclusions follow as
in Proposition~\ref{prop:star335}.
\end{proof}

\subsection{A bound for individual standard coefficients}
\label{sub:individualcut}

Let $x=U\cdot y$ be a parabolic decomposition on a spherical
$D$, with $\operatorname{supp}(U)=D$. Write $V(w)=\ba_D(w)$,
$E=V(U)$ and $p_{z,w}=[T_z]C_w$ in $\HH_D$.
The following estimate also applies when the ambient values
are already known to satisfy {\rm(T)} but have yet to be
compared with the factor maximum.

\begin{lemma}\label{lem:individualcut}
Use one of the following two settings at a positive integral
weight.
\begin{enumerate}
\item Take a shortest counterexample at a step $N$ of
Theorem~\ref{th:gramtest}.
\item Assume {\rm(T)} and take a shortest word $x$ with
$\ba(x)>f(x)$, putting $N=\ba(x)$ and taking the quotient by
the canonical span of the actual values $>N$.
\end{enumerate}
In each case $V(iU)<E$ for every left descent $i$ of $U$.
In $h=T_{U^{-1}}T_U$ delete the canonical terms of intrinsic
value $>E$ and denote the resulting element by $h_E$.
For each $w\in W_D$ of full support take any upper bound
$b_w$ for $\deg(T_{y^{-1}}T_wT_y)$ in the ordinary standard
basis. In increasing order of length set
\begin{equation}\label{eq:individualcut}
 c_w=\min\left\{b_w,\,
    \max\left(N-V(w),
       \max_{\substack{z<w\\\operatorname{supp}(z)=D}}
                       \{c_z+\deg p_{z,w}\}\right)\right\}.
\end{equation}
Then
\begin{equation}\label{eq:individualmax}
       N\le\max_{\operatorname{supp}(w)=D}
                       \{\deg[T_w]h_E+c_w\}.
\end{equation}
\end{lemma}

\begin{proof}
In the first case apply Theorem~3.33 of~\cite{SeriesV}.
In the second, equality for $iU$ would give
$iU\sim_{L,D}U$ by finite P9. This lifts to $ix\sim_L x$ by
the coset filtration of Section~\ref{sub:parind}, whereas
$\ba(ix)=f(ix)\le f(x)<N$. Here the lift uses the fixed
right representative $y$ and left multiplication in $\HH_D$.
In either case $E\le f(x)<N$.

In the second setting the proof of \cite[Lemma~3.31]{SeriesV}
still applies. Indeed, degree $N$ in the quotient product
is the leading table at $N$, extended by zero at smaller
input values, by {\rm(T)} and the two triangular changes of
basis. The square of $x$ in that proof contributes since
$t_x^*t_x\ne0$, whereas every proper suffix has actual
value less than $N$ by minimality. These are the only
properties of the chosen word used in the cut.

Write $g$ and $\Pi_K$ as in that lemma and put
$G=\sum_{K\subseteq D}(-1)^{|D|-|K|}g\Pi_K$. This map
annihilates all proper-support standard vectors. By
(3.19) of~\cite{SeriesV}, $\deg G(C_w)\le N-V(w)$. The same
strict estimate for the deleted contributions as in that
lemma applies already above $E$, since finite P8 forces
$V(w)=E$ for any intrinsic leading coefficient of $h$.
Thus $\deg G(h_E)=N$. On full-support $T_w$ one has
$G(T_w)=g(T_w)$, of degree at most $b_w$ since passing to
the quotient cannot raise a standard degree. Expanding
$C_w$ now gives~\eqref{eq:individualcut} as a second
bound by induction. This proves~\eqref{eq:individualmax}.
\end{proof}

We also use the standard representative $h'_E$ in place
of $h_E$. For $V(z)>E$, in decreasing length, subtract
the current coefficient at $T_z$ times $C_z$.
The resulting column is supported in $V\le E$ and is
unique modulo the canonical span of $V>E$ by triangularity.
Thus starting with $h$ or with $h_E$ gives the same $h'_E$.
Starting with $h_E$, all subtractions have coefficient
degree at most $E$, since $\deg h_E\le E$ and the
canonical columns have nonpositive degree. As $V(z)>E$,
each subtraction has image of degree strictly below
$N$ under $G$. Consequently~\eqref{eq:individualmax}
holds also for $h'_E$.

\subsection{The finite columns in type \texorpdfstring{$B_3$}{B3}}
\label{sub:aabthree}

For the two affine calculations we need the individual
values in type $B_3$. The assertion about P1--P15 is
known by Section~\ref{sub:affinput}. We give a direct
calculation of the columns. Here the leaf incident with
the edge labelled four has weight $a$. Thus in
\eqref{eq:schur} interchange $a$ and $b$ to compare the
character values with the word values below.

\begin{lemma}\label{lem:aabthree}
For $B_3$ with simple weights $a,b,b$ in that order along
the diagram $4,3$, P1--P15 hold at positive integral weights.
The values at individual words are linear and the cells
are constant in each open interval cut out by $a=b,2b$.
The sets of values on those intervals are
\[
  0,\ a,\ b,\ a+b,\ 3b,\ 2a+2b,\ 3a+6b
\]
together with the following three values, where
$M=\max(a,b)$,
\[
 M+|a-b|,\qquad \max(6b-2a,5b-a,3a-3b),\qquad a+b+2M .
\]
At the walls the individual values are obtained by continuity.
\end{lemma}

\begin{proof}

Use the signed permutations of $1,2,3$, with right generators
negating the first entry and interchanging consecutive
entries. Take the first reduced word in lexicographic order
for the generators in this order, by listing successive
right extensions in increasing length and retaining the
first occurrence of each permutation. There are $48$ words
of lengths zero through nine.

For the three open cones use the consecutive boundary
rays in the list
\[
              (0,1),\quad(1,1),\quad(2,1),\quad(1,0)
\]
in $(a,b)$ coordinates. Keep an exponent as a linear
form $D$ and order the forms lexicographically by the
two evaluations at the bounding rays in the listed
order. For the two interior rays themselves specialize
first and keep only the single evaluation. Combine equal
exponents throughout. Write $D\preceq0$ when both
evaluations are nonpositive, or the single one is
nonpositive on a ray.

Let $K_x$ be the standard column of $C_x$ and $B_s$
the right multiplication matrix of $C_s$ in canonical
coordinates. Start $K_1=T_1$. For a descent of $x$ set
$B_s[x]=(v^{L(s)}+v^{-L(s)})\mathbf e_x$, where brackets
indicate the input column. For an ascent put
\[
 U=\sum_w [T_w]K_x\big(T_{ws}
       +v^{\epsilon_w L(s)}T_w\big),\qquad
        \epsilon_w=\begin{cases}1&ws<w,\\-1&ws>w.\end{cases}
\]
Initially put $B_s[x]=\mathbf e_{xs}$. For $z$ shorter
than $xs$ in decreasing length take
\[
 q=\sum_{D\ge0}[v^D T_z]U
                 (v^D+\mathbf 1_{D>0}v^{-D}),\qquad
 U\gets U-qK_z,\qquad B_s[x]\gets B_s[x]+q\mathbf e_z ,
\]
where the comparison in this sum is lexicographic.
This gives $K_{xs}=U$ by the bar construction.
To obtain the matrices $H_y$ of right multiplication by
$C_y$ start with $H_1=1$ and use the last letter of each
chosen word, writing it as $ys$ with $ys>y$,
\[
     H_{ys}=B_sH_y-\sum_{z\ne ys}(B_s)_{z,y}H_z.
\]
For each output $z$ take $V(z)$ to be the lexicographically
largest power in its rows of all the $H_y$.
Write $\mathcal D=\{z:[v^{-V(z)}T_1]K_z\ne0\}$.

This recurrence determines the highest exponent at each
output. To use it simultaneously throughout a cone one
must check the signs of every difference of exponents
used in taking the highest terms. It suffices to check
both bounding rays, since these differences are linear.
A computer calculation on the $48$ columns, taking the
three open cones and the two intervening rays in increasing
order of $a/b$, gives
$128,200,128,184,128$ leading triples and respectively
$20,14,20,16,20$ distinguished indices. More precisely,
every exponent $D$ with nonzero coefficient off the diagonal
in $K_x$ satisfies $D\preceq0$ and $D\ne0$. Every exponent
$D$ occurring in row $z$ of $H_y$ satisfies $D-V(z)\preceq0$. The comparisons use the two ray evaluations
on each cone, so a strict comparison of forms remains strict
in the interior. In order of the seven displayed forms followed
by the three additional forms, the multiplicity vectors on
the three open intervals are
\[
\begin{gathered}
 (1,1,9,9,9,4,1,4,1,9),\qquad(1,9,4,9,9,9,1,1,1,4),\\
 (1,9,4,9,1,9,1,9,1,4).
\end{gathered}
\]
Coincident numerical values are counted by adding their
multiplicities. For each nonzero entry of $B_s[x]$ at $z$,
$V(x)-V(z)\preceq0$. Thus two forms coinciding at an interior
point give no arrows between distinct form levels, since
equality in this last comparison forces identical forms.
Moreover every nonzero difference $D-V(z)$ in the product
matrices is strictly negative in the interior, by its two
boundary evaluations. Thus the leading coefficients and the
left and right multiplication graphs of the leading ring
are constant on each open cone. At positive integral weights
P1--P15 give the hypotheses of \cite[Proposition~4.9]{SeriesII},
so the components are the corresponding cells. For ordered
weights apply Lemma~\ref{lem:sign} to all products in this
finite group and to the inequalities defining the cone.
The limiting values on the two rays agree with the separate
one-variable computations.
\end{proof}

\subsection{Spectral degrees in affine root rank three}
\label{sub:affaltspec}

We prove the two unequal-parameter affine cases of root rank
three using the Plancherel theorem and the finite parabolic
calculations. The idea of separating real central exponents by
integral Bernstein elements is due to Tang
\cite[Proposition~3.7]{TangAff}. For the related arguments
on a fixed parameter ray see also \cite[(3.1)--(3.3),
Lemmas~3.2, 3.6, 4.1 and~4.2]{TangAff}. We give the
separation argument with varying parameters. We will use the resulting coordinates
only to bound degrees in a based quotient. In particular the
proof below requires no result about affine cells, finite
attainment in the tempered dual, or a limiting Fourier isomorphism.

At positive integral weights in types $\widetilde B_3$ and
$\widetilde C_3$, the assertion that every two-sided cell meets
a spherical parabolic also follows from the finite parabolic
sources of \cite[Theorem~6.1, Propositions~4.3 and~4.5,
and (4.7)]{TangAff}. Indeed the finite parabolic idempotents
generate the complex leading algebra at each level as a
two-sided ideal, so some such idempotent has nonzero projection
to each cell summand. We obtain the intersection below together
with a formula for the value at every element.

We retain the notation and hypotheses of
Section~\ref{sub:opdamprelim}, in particular those of
\eqref{eq:aastate}. A ray means that the simple weights
$L(s)$ are fixed while the real number $v>1$ varies.

We need only a finite list of possible real parts as $L$
varies. There are rational linear maps $r_j$ on weight
space such that every $r_B$ equals some $r_j(L)$. Include
all Weyl translates and the zero map in this list.
In fact the essential pole roots on $B$ span a space of
dimension $\operatorname{codim} B$ by
\cite[Proposition~7.3(i)--(iii)]{OpdamSpectral}.
Choose a basis from them. Their equations (7.1) prescribe
the evaluations on $r_B$ by taking logarithms of absolute
values to base $v$. The results are rational linear in the
weights by (2.11)--(2.12) there. Together with orthogonality
to the direction space these equations determine $r_B$.
There are finitely many choices, and we need no assertion
that a given candidate remains realized on nearby rays.

For $r=r_B$ let $W_0r$ be the real exponent orbit. We
record the exponent of the density on this orbit.
Write $q_{\alpha^\vee}^{1/2}=v^{u_\alpha}$,
$q_{2\alpha^\vee}=v^{b_\alpha}$, using $1$ for a missing
second label, and put $r_\alpha=\langle\alpha,r\rangle$,
$x_+=\max(x,0)$. Define $A=A(L,r)$ by
\begin{equation}\label{eq:aaplan}
 -2A=\deg_v q(w_0)+\sum_{\alpha\in R_1}
 \big((r_\alpha)_+-(u_\alpha+r_\alpha/2)_+
                -(u_\alpha+b_\alpha+r_\alpha/2)_+\big).
\end{equation}
Here $w_0$ is the finite longest element. In particular $A$
is invariant under $W_0$ in $r$ and continuous jointly in
$L,r$. To see the formula, the three binomials for $\alpha$
in the density are
\[
   \frac{\alpha(t)-1}
        {(q_{\alpha^\vee}^{1/2}\alpha(t)^{1/2}+1)
         (q_{\alpha^\vee}^{1/2}q_{2\alpha^\vee}
                               \alpha(t)^{1/2}-1)},\qquad
                  t=\zeta_B z v^r.
\]
The product uses both root signs and has prefactor $q(w_0)$.
If $\alpha/2\notin R_0$ the two denominator factors
combine into $q_{\alpha^\vee}\alpha(t)-1$ before any
omission. Otherwise $\alpha(t)^{1/2}$ means $(\alpha/2)(t)$,
as in \cite[Remark~3.1]{OpdamSpectral}. The prime product in
(3.47) omits factors identically zero on $B$. Each such
factor has exponent zero and hence contributes zero to
\eqref{eq:aaplan}, even at a singular parameter.

For the two diagrams one can check the normalization
explicitly. Use the orthogonal coordinates $e_i$ for the
signed permutations in the alcove models below. Let the
middle weight be $b$ and write $r=(x_1,x_2,x_3)$ in the
dual coordinates. The contribution to $A$ of the direction
pairs represented by $e_i\pm e_j$ in
both diagrams is
\[
         \sum_{i<j}\sum_{\pm}
                     (b-|x_i\pm x_j|/2)_+ .
\]
Here and in the next two expressions the corresponding
part of $\deg_v q(w_0)$ is included, using
\cite[(2.13)]{OpdamSpectral}.
For the star $\widetilde B_3$, $R_0=C_3$ and $X$ is the
even-sum lattice. There is no doubling, and the remaining
contribution from $2e_i$ at the weight $a$ of the
sign-change generator is
\[
                         \sum_i(a-|x_i|)_+ .
\]
For the chain $\widetilde C_3$, $R_0=B_3$ and $X=\Z^3$.
Write the weights in order as $a,b,b,c$, with $a$ on the
affine end. Then $q_{2e_i}=v^{2a}$ and
$q_{1+2e_i}=v^{2c}$, because the affine labels in (2.11)
are shifted by one. Indeed the finite sign change is attached to $2e_3$ and
the affine one to $1-2e_1$ before this shift. The doubled
roots $\alpha=2e_i$
therefore have $u_\alpha=c-a$, $b_\alpha=2a$. Their
remaining contribution is
\[
              \tfrac12\sum_i\big((|a-c|-|x_i|)_+
                                    +(a+c-|x_i|)_+\big).
\]
These expressions follow by pairing opposite signs in
\eqref{eq:aaplan} using
$(u+x)_++(u-x)_+=u+\max(|u|,|x|)$.
In particular the expression for the chain also applies
when $a=c$.

At fixed $L$ and $B$ we have uniformly on $T^B_u$
\begin{equation}\label{eq:aadensity}
        v^{2A}\rho_{B,v}(z)\longrightarrow\rho_{B,\infty}(z),
       \qquad \rho_{B,\infty}\ge0,\quad
                        \rho_{B,\infty}\not\equiv0 .
\end{equation}
Indeed each binomial with nonzero exponent, divided by
its leading power of $v$, converges uniformly to a
nonvanishing function of modulus one. For finite $v>1$
these factors have no zeros on the compact torus.
The quotient of all stationary factors is independent of
$v$. It extends continuously across their zeros by taking
one fixed $v>1$ in the smooth density of Theorem~3.25 and
dividing out the nonvanishing factors, including the
nonzero scalar. This identity holds on the dense set away
from their proper zero sets and hence everywhere by
continuity. This also shows that the limiting function is
nonzero on some open set. Thus for the central projection
$P_A$ summing the real exponent orbits of any occurring
degree $A$,
\begin{equation}\label{eq:aatrace}
          v^{2A}\tau(P_A)\ \longrightarrow\ c_A>0 .
\end{equation}
In particular $A\ge0$. All estimates in
\eqref{eq:aadensity} and~\eqref{eq:aatrace} are along a
single fixed ray.

\begin{lemma}\label{lem:aamatrix}
At fixed $L$ and $w$, the matrix of $T_w$ in every family
of degree $A$ has operator norm $O(v^A)$ uniformly on the
compact induction torus. For fixed $x,y$ it follows that
\[
       \|P_A T_xT_y\|_2\le C_{x,y,L}v^A
                 \min\{\|P_A T_x\|_2,\|P_A T_y\|_2\}
\]
for all sufficiently large $v$.
\end{lemma}
\begin{proof}
Fix $B$ and an inducing module $\delta$ at a given $v$.
The function
\[
       g_v(z)=\operatorname{Tr}
                   \pi_{B,\delta,z}(T_{w^{-1}}T_w)
\]
is nonnegative and is the square of the Hilbert--Schmidt
norm by unitarity. It belongs to a fixed finite span of
characters on $T^B_u$, independent of $v,\delta$. To see
this, take the finite coset basis of
\cite[Propositions~4.16 and~4.19, Definition~4.17]{OpdamSpectral}.
For each coset representative $u$ expand
$T_{w^{-1}}T_w T_u$ in that basis over the inducing algebra.
Reduce its coefficients to finite parabolic words times
Bernstein monomials. This involves only a fixed finite
number of applications of the Bernstein relations (4.22)
there. Each difference quotient is a finite geometric
sum, so the translation supports lie in a fixed finite
set. The twist replaces $\theta_\lambda$ by
$z(\lambda)\theta_{\bar\lambda}$, giving the asserted
frequency bound on the trace.

Choose a nonempty open set $U\subseteq T_u^B$ on which the
limit in~\eqref{eq:aadensity} is bounded below by a positive
constant. By~\eqref{eq:aastate} and positivity,
\[
  1=\tau(T_{w^{-1}}T_w)
     \ \ge\ \frac{d_{B,\delta}}{n_B}
                    \int_U g_v(z)\rho_{B,v}(z)\,dz
     \ \ge\ c\,v^{-2A}\int_U g_v(z)\,dz
\]
with $c>0$ independent of $v,\delta$. The integral of the
absolute value over $U$ is a norm on the finite span,
because a trigonometric polynomial vanishing on an open
set vanishes identically. Equivalence with the supremum
norm gives $\sup g_v=O(v^{2A})$, also for a point torus.
There are only finitely many cosets. Apply the resulting
matrix norm bound on either side of the product and
integrate using~\eqref{eq:aastate}.
\end{proof}

\smallskip
\noindent\emph{The projections as the weight varies.}
Fix a positive real weight $L^0$. Group our finite list of
candidate maps $r_j$ according to the $W_0$-orbit of
$r_j(L^0)$. Near $L^0$ the orbits from different groups
remain disjoint. For a group $G$ let $E_G(v,L)$ be the sum
of the projections of the actual orbits belonging to it,
counting an orbit only once. A group with no actual orbit
has projection zero. In this varying-weight argument we
use only the list of possible real exponents and the
operator norm bound for central multipliers. In particular
no estimate for the densities or induced representations
is used across different rays.

\begin{lemma}\label{lem:aaproj}
There is a neighbourhood of $L^0$ on which, for every $G$,
$E_G(v,L)$ tends in operator norm to a fixed standard
coordinate projection as $v$ tends to infinity.
At an integral $L^0$, on that ray each $E_G$ can be
approximated to error $O(v^{-K})$, for any prescribed $K$,
by the action of a central Hecke element of finite support
with coefficients in $\Z[v,v^{-1}]$.
\end{lemma}

\begin{proof}
Let $i$ index the independent simple weights. Express the
parameters as
\[
 v^{L_i}=v^{L_i^0}u_i,\qquad
 u_i=v^{\omega_i},\qquad \omega=L-L^0,\qquad
                     \epsilon=\max_i|\omega_i|.
\]
A finite product of standard elements or Bernstein
elements acts by a finite sum of powers of $v$ with
integer Laurent polynomials in $u=(u_i)$ as coefficients
of bounded integral matrices. Indeed the simple matrices
are sums of a permutation and a scalar multiple of a
diagonal projection. The same description applies to the
inverses of the simple matrices. The powers of $v$ here
are real, and will be integers when $L^0$ is integral.
All approximations below are by such finite sums acting
by central elements. We first attain error
$O(v^{-\delta+C\epsilon})$ for some $\delta>0$, uniformly
for sufficiently small $\epsilon$. This can be improved
to $O(v^{-K+C_K\epsilon})$ by iteration of
$h\mapsto3h^2-2h^3$, since all the operators commute with
the target projection, and the errors on its range and
kernel then vanish to second order.

Order the groups by decreasing norm of their representative
at $L^0$ for a rational $W_0$-invariant inner product.
Suppose the sum $E$ of the preceding projections already
admits the indicated approximations. For the next nonzero
representative $r^0$, choose $\lambda\in X$ fixed by the
stabilizer of $r^0$ such that
\[
 d=\langle\lambda,r^0\rangle>0,\qquad
 \langle\lambda,r'\rangle<d
\]
for every distinct candidate vector $r'$ at $L^0$ in
the remaining groups, including all Weyl translates.
The metric dual of $r^0$ strictly exposes it by the
norm ordering. Approximate this dual within the rational
fixed space and clear denominators. Enlarge the multiple
so that all linear forms
$\langle\lambda,r_j(\cdot)\rangle$ have integral
coefficients. Thus $d$ is integral for integral $L^0$.
Use the central Bernstein element and operator
\[
 Z=\sum_{\mu\in W_0\lambda}\theta_\mu,\qquad
                   B=(1-E)v^{-2d}Z^*Z ,
\]
where $\theta_\mu$ now denotes the Bernstein monomial.
The sum uses distinct orbit points. On the central
spectrum $Z^*Z$ acts by $|Z(t)|^2$, since the fibres are
Hilbert algebras and $Z$ acts by a scalar. This does not
require the individual $\theta_\mu$ to be normal.

On $G$ choose the representative $r_j(L)$ with
$r_j(L^0)=r^0$, using the inclusion of all Weyl translates.
In $Z(t)=\sum_{\mu\in W_0\lambda}t(\mu)$ the summand
indexed by $\lambda$ then has uniquely largest exponent
at $L^0$. Indeed equality for $w\lambda$ would imply
$w^{-1}r^0=r^0$ and hence $w\lambda=\lambda$. Its unitary
factor has modulus one. On this part of the spectrum $B$
therefore acts by
\[
 U_j(u)+O(v^{-\delta+C\epsilon}),\qquad
 U_j(u)=\prod_i u_i^{2\langle\lambda,r_j(e_i)\rangle},
\]
where $e_i$ are the parameter coordinate vectors.
On the remaining groups outside $G$ it is
$O(v^{-\delta+C\epsilon})$, and on $E$ it is zero.
Indeed the finitely many strict gaps at $L^0$ have positive
minimum when present, and each exponent changes by
$O(\epsilon)$. These estimates are uniform in the unitary
phases. We may replace $E$ in $B$ by a sufficiently accurate
previous approximation. The norm of $v^{-2d}Z^*Z$ is
$O(v^{M+C'\epsilon})$ for some fixed $M$ by its finite
expansion, so we choose the earlier accuracy greater
than $M+\delta$.

For this replacement $B'$ take
\[
             1-\prod_{j:\ r_j(L^0)=r^0}
                                      (1-B'/U_j(u)).
\]
It approximates $E_G$ with the stated first error bound,
increasing $C$ if necessary. On $G$ at least one factor is
small, and off $G$ each factor differs from one by a small
term. Here $U_j^{\pm1}=O(v^{C''\epsilon})$ and all estimates
use finite products. In particular it is harmless to include
unrealized candidates or repeated monomials in the product.
This proves the approximation by induction. For the group
at zero take the complement of all preceding projections.
Only finitely many groups and iterations are needed at
any prescribed accuracy, so we may shrink the common
neighbourhood to keep all error exponents negative.
At an integral $L^0$ setting $u_i=1$ proves the last
assertion.

Finally fix any tuple of positive numbers $u_i$ independently
of $v$. The weight is then $L^0+(\log_v u_i)_i$ and is
eventually positive and in the above neighbourhood. The
approximation has norm at most $1+o(1)$, so each positive
power of $v$ in its finite expansion has zero matrix
coefficient at this $u$. This holds for all positive $u$.
Every entry at power zero is an integer Laurent polynomial
bounded by one on the whole positive orthant. Such a
polynomial is constant, as one sees by varying one variable
at a time. Thus the constant matrix is independent of $u$.
The remaining finitely many strictly negative powers tend
to zero in operator norm even for $u_i=v^{\omega_i}$ with
all $|\omega_i|$ sufficiently small. So does the approximation
error. The constant matrix is an integral orthogonal
projection. Its diagonal entries are zero or one, and each
is the squared norm of the corresponding column. This forces
a coordinate projection.
\end{proof}

At each positive $L$ take $L^0=L$ in the lemma. Every standard
coordinate belongs to exactly one of the resulting projections.
Write $\sigma_L(x)$ for the degree $A$ of this projection at
$T_x$. In particular
\begin{equation}\label{eq:aacoord}
 \|P_A T_x\|_2\longrightarrow
             \begin{cases}1&\sigma_L(x)=A,\\0&\text{otherwise}.\end{cases}
\end{equation}
The map $L\mapsto\sigma_L(x)$ is continuous. Indeed near
$L^0$ the chosen coordinate stays in its group by the lemma,
and the degrees of all candidates in that group converge to
the same number by~\eqref{eq:aaplan}. It is homogeneous by
changing the base $v$. Inversion preserves $\sigma_L$ by the
tracial property and centrality.

The degrees are also invariant under isomorphisms of
weighted Coxeter diagrams. If $x$ corresponds to $x'$,
put $A=\sigma_L(x)$ and $A'=\sigma_{L'}(x')$. Transport
the bounded operator $P_{A'}T_{x'}$ to the first regular
representation by the unitary identification of standard
bases and denote it by $h_v$. The identification preserves
the trace. By~\eqref{eq:aacoord} and
Lemma~\ref{lem:aamatrix} we have
$\|h_v-T_x\|_2=o(1)$ and $\|h_v\|_{\rm op}=O(v^{A'})$.
Consequently
\[
   1+o(1)=\|P_A h_v\|_2
       \le \tau(P_A)^{1/2}\|h_v\|_{\rm op}
       = O(v^{A'-A}).
\]
Thus $A\le A'$, and the inverse isomorphism gives equality.

\begin{lemma}\label{lem:aafinite}
At positive integral weights $\sigma_L$ restricts on each
finite standard parabolic to its intrinsic function $V$.
Moreover the matrix of $C_k$ for a finite parabolic element
$k$ vanishes in each family of degree less than $V(k)$ for
all sufficiently large $v$. If $U,V'$ belong to the same
left cell of a finite standard parabolic $W_D$ and $y$ is
shortest in $W_Dy$, then
$\sigma_L(Uy)=\sigma_L(V'y)$.
\end{lemma}

\begin{proof}
Put $e=V(k)$. The finite ideal unit in~(3.5) of~\cite{SeriesV}
is a linear combination of a fixed finite list of standard
elements with coefficients $O(v^{-e})$. By
Lemma~\ref{lem:aamatrix} its operator in a family of
degree $A<e$ tends uniformly to zero. An idempotent of norm
less than one vanishes, and the unit acts identically on
$C_k$ by multiplication. This proves the annihilation
assertion and excludes $\sigma_L(k)<e$ by triangularity.

For the other inequality apply Theorem~4.11 of~\cite{SeriesII}
in the finite parabolic. There is a lift $T_k+O(v^{-1})$
in finite standard coordinates whose multiplication matrix
has degree at most $e$. On the full regular space its norm
is $O(v^e)$ by the decomposition into identical finite
coset blocks. The $P_A$-part of this lift has $2$-norm
at most $O(v^e)\tau(P_A)^{1/2}$, which tends to zero
for $A>e$. This proves the first assertion.

For the last assertion use the same theorem on an element
$j$ of intrinsic value $e$ and multiply its lift by $v^{-e}$.
Its bounded left multiplication has a constant matrix
which on the finite level $e$ is leading left multiplication
by $t_j$, by~(4.16) of~\cite{SeriesII}. This matrix is repeated
on every coset. Since it commutes with every limiting
coordinate projection, the latter is constant along each
edge of the finite leading left graph in a given coset.
The edges connect the left cell by
Proposition~4.9 of~\cite{SeriesII}.
\end{proof}

\begin{proposition}\label{prop:aavalues}
In $\widetilde B_3$ and $\widetilde C_3$ the degrees
$\sigma_L(x)$ at positive real weights belong to the
finite list of spherical parabolic values.
\end{proposition}
\begin{proof}
First take positive integral weights. We bound the number
of distinct spectral degrees directly. In the proof of
(3.2) of~\cite{SeriesIII} the upper bound $c_{\rm tor}(W)$ may
be replaced by the number of orbits of finite order
conjugacy classes under any group of weight-preserving
diagram symmetries. Indeed $F_p$ is unchanged by these
symmetries, and minimal representatives of the same class
have the same cocenter image.

For each degree $A$ approximate $P_A$ by a finite integral
Laurent polynomial element $h_A$ to operator norm error
$O(v^{-K})$ with $K>2\max A$, by Lemma~\ref{lem:aaproj}.
For every fixed $m\ge1$ the same order of error holds
for $h_A^m$, by telescoping and boundedness. Hence
\[
                 \tau(h_A^m)\sim c_A v^{-2A}
\]
by~\eqref{eq:aatrace}. Since the left side is an integral
Laurent polynomial, $2A$ and $c_A$ are integers. For each $m$ the leading coefficient is the same $c_A$.
Hence for any prime $p$ larger than every $c_A$ and $2A$,
taking $m=p$ gives degree $-2A$ after reduction of
$\tau(h_A^p)$ modulo $p$. No uniform estimate in $m$ is
needed. These degrees are distinct modulo $p$, giving linear independence over
$\mathbb F_p(v^p)$ as in Theorem~3.2 of~\cite{SeriesIII}. Only
the unconditional power-trace bound~(3.2) of~\cite{SeriesIII}
has been used.

In the coordinate models below,
$\widetilde C_3$ is $\Z^3\rtimes W_0$ for $W_0$ the signed
permutations. Finite order classes are indexed by triples
of partitions of total size three. Indeed decompose a signed
permutation into cycles, making all signs except possibly
the last one positive by coordinate sign changes.
Conjugation by translations changes the translation part
by $(1-w)\Z^3$ for signed part $w$. On a positive cycle
this leaves its coordinate sum, which must be zero for
finite order. On a negative cycle it leaves a residue
modulo two and there is no further order condition.
These descriptions follow by eliminating consecutive
coordinates around the cycle. Permutations of equal cycles
and rotations or sign changes within them preserve the
residues, so the positive cycles and the two kinds of
negative cycles give the three partitions. There are $22$
possibilities, with contributions $9,12,1$ from distributions
of sizes $3$, $2+1$, $1+1+1$.

The star $\widetilde B_3$ is the subgroup with even
coordinate sum of the translation part. Its finite group
at the origin is $W_0$, and the translation subgroup is
generated by the orbit of $(1,1,0)$. The transformation
$X_1\mapsto1-X_1$ fixing the other coordinates induces
the diagram symmetry of the two equal leaves and represents
the other coset. Thus after taking this symmetry the
classes are just the classes above with an even number
of odd negative cycles. With no such cycle there are ten
bipartitions. The odd negative cycles can also have sizes
$1,1$ with two choices for the remaining coordinate, or
sizes $2,1$. This gives $13$.

Both bounds are attained at generic integral directions by
the finite parabolics. To see this, let $\mathcal B(a,b)$
be the ten forms for a finite $B_3$ at weights $a,b,b$.
They are given in Lemma~\ref{lem:aabthree}.
The star adds $2b,6b,a+2b$. For the chain with weights
$a,b,b,c$, the two lists $\mathcal B(a,b),\mathcal B(c,b)$
share just the forms $0,b,3b$. Put
$\delta(t)=\max(2t-b,2b-t)$. The two other triples supply
five further forms
\[
 a+c,\quad 2a+2b+c,\quad a+2b+2c,\quad
               \delta(a)+c,\quad a+\delta(c).
\]
Away from the coincidences of distinct forms these give
$13$ and $22$ distinct degrees by Lemma~\ref{lem:aafinite}.
The bounds just proved exclude any others. These integral
directions are dense after rescaling. Continuity of
$\sigma_L(x)$ and of the finitely many parabolic functions
proves the assertion everywhere.
\end{proof}

\subsection{An elementary star on the coefficient lattices}
\label{sub:elementarystar}

For the star operation \cite[\S4]{KL} we use Section~\ref{sec:pre}.
The signed cactus action in \cite[Assumptions~1.1, Theorem~3.12
and (3.10)]{DosSantosParkinson} assumes P1--P15 and finitely
many distinguished involutions. We derive the matrix for one
direction of the star directly, with all other columns zero,
on both bases and on based quotients.

\begin{lemma}\label{lem:starcut}
Let $s,t$ have exponent three and common positive weight
$b$. In the standard basis, left multiplication by
\[
             v^{-b}(C_{st}-v^{-b}C_{sts})
\]
has degree at most zero. Its constant matrix in each
left parabolic coset, with shortest representative $y$,
takes $T_{ty}$ to $T_{sty}$ and $T_{tsy}$ to $T_{sy}$,
annihilating the other four vectors. The same matrix
acts on canonical coordinates. This also holds in a
quotient by a based two-sided ideal with the discarded
indices read as zero.
\end{lemma}
\begin{proof}
Set $\delta=v^b+v^{-b}$. In type $A_2$ the left products
of $C_{st}$ on the ordered columns
$1,C_s,C_t,C_{st},C_{ts},C_{sts}$ are
\[
 C_{st},\quad C_{sts}+C_s,\quad \delta C_{st},\quad
 \delta C_{sts}+C_{st},\quad
 \delta(C_{sts}+C_s),\quad \delta^2 C_{sts}.
\]
Those of $C_{sts}$ are multiples of $C_{sts}$ by
$1,\delta,\delta,\delta^2,\delta^2,\delta^3-\delta$.
These formulas prove the assertion in the finite canonical
basis. The strictly negative triangular changes preserve
the bound and the constant matrix. In standard coordinates
right multiplication by $T_y$ transports the finite table
without changing it. Change back to canonical coordinates
in the full group and then pass to the quotient.
\end{proof}

\subsection{From spectral degrees to a test on squares}
\label{sub:aabridge}

For the affine star put $F=m_L$. For the chain of labels
$4,3,4$ number the letters $0,1,2,3$ in this order with
weights $a,b,b,c$. Write
\[
 \eta=0101210323,\qquad \iota(i)=3-i,\qquad
 d=01013=w_{\{0,1,3\}},\qquad p=012,\qquad q=232 .
\]
Use $F=m_L$ enlarged by the entry $2a+2b+c$ on words with
a reduced factor $\eta$ or $\eta^{-1}$, and by the
diagram reversal of this rule. The entries are spherical
values. In both cases $F$ is monotone under extending reduced
words at either end, is invariant under inversion, and
restricts to the intrinsic function on each proper standard
parabolic.

\begin{lemma}\label{lem:aainduct}
Fix a positive integral weight and a nonnegative integer $N$.
If $\sigma_L(x)\le F(x)$ for every $x$ with $\sigma_L(x)>N$,
then
\[
       \{\sigma_L>N\}=\{F>N\}=\{\ba>N\}
\]
with the three functions equal on this set. The step
hypotheses of Theorem~\ref{th:gramtest} hold there with
$F$ in place of $f$, and the discarded $C_x$ act by zero
in all families of degree at most $N$ for sufficiently
large $v$ (for each fixed $x$). In the resulting based
quotient, if $N$ is an occurring spectral degree, then
\begin{equation}\label{eq:aadiag}
      \deg(\mathsf T_{x^{-1}}\mathsf T_x)=N
                       \quad\Longleftrightarrow\quad
                       \sigma_L(x)=N .
\end{equation}
In particular $\sigma_L\le F$ everywhere implies
$\sigma_L=F=\ba$, {\rm(T)} and P15, and each two-sided
cell meets a spherical standard parabolic.
\end{lemma}
\begin{proof}
Descend through the integers from above all three functions.
Indeed Lemma~\ref{lem:aamatrix} already bounds every
standard product in $2$-norm by $O(v^{\max A})$ for its
fixed inputs, giving the same degree bound in canonical
coordinates. Use Proposition~\ref{prop:aavalues} for the
other functions.
Suppose the assertions strictly above a step $M$ have been
proved. Let $P_{\le M}=\sum_{A\le M}P_A$. For an element $h$
of fixed finite support with Laurent polynomial coefficients,
its surviving canonical coordinates in the quotient satisfy
\begin{equation}\label{eq:aagram}
 \|P_{\le M}h\|_2^2
   =(1+o(1))\sum_{z:\,F(z)\le M}|[C_z]h|^2 .
\end{equation}
Indeed the discarded terms vanish exactly by induction.
On the fixed finite set of surviving indices the Gram matrix
after projection tends to the identity
by~\eqref{eq:aacoord} and the strictly negative changes of
basis. All supports here can be fixed before letting $v$
grow. This applies equally to any fixed standard product.

Lemma~\ref{lem:aamatrix} now gives degree at most $M$ in
the quotient for every product of two standard elements.
The bound is strict if either input has $\sigma_L$ different
from $M$, by~\eqref{eq:aacoord}. If $\sigma_L(x)=M$, the
Cauchy--Schwarz inequality gives
\[
 \|P_M T_{x^{-1}}T_x\|_2\ \ge\
       \frac{\|P_M T_x\|_2^2}{\sqrt{\tau(P_M)}}
                   \ \sim\ c_M^{-1/2}v^M.
\]
Here the numerator is the trace of $P_M T_{x^{-1}}T_x$.
This proves~\eqref{eq:aadiag} at the current step, before
imposing any condition at $M$.

For $M>N$, the hypothesis therefore gives the square test
with $F$ at this step. We detail the passage to the next
step. The leading tables at degree $M$ agree in the two
bases by triangularity. For any three surviving indices
$x,y,z$ the Gram limit used in~\eqref{eq:aagram} gives
\[
 \lim_{v\to\infty}v^{-M}
        \tau(P_{\le M}C_xC_yC_{z^{-1}})
                         =[v^M]h_{x,y,z}.
\]
Indeed the finitely many surviving coefficients of
$v^{-M}C_xC_y$ are bounded, and pairing with the projected
$C_z$ extracts its coordinate up to $o(1)$. This gives
cyclicity, so every nonzero entry has all three spectral
degrees $M$ by the strict input bound. All three indices
therefore have $F$-value $M$ by the hypothesis and survival.

Use only the spherical middle sections at $M$ in
Lemma~3.1 of~\cite{SeriesV}. Higher middle terms are
discarded by induction. By~(3.6) of~\cite{SeriesV} each
initial product $T_u C_k T_{u'}$ with $u,(u')^{-1}\in W^D$,
$k\in W_D$ of value $M$, has quotient degree at most zero.
Its constant part is supported at $F=M$ and at actual
and spectral degree $M$, since it is a sum of leading
products. The corrected columns are bar fixed with the
same constant part and have no other terms, as in
Theorem~\ref{th:gramtest}. Their integral span in constant
coordinates is preserved by all left and right coefficient
operators by the intertwining property. Every column
is identically zero in each family of degree less than $M$,
by Lemma~\ref{lem:aafinite} applied to every middle lift
and by the inductive annihilation of discarded terms.

We claim that these columns span every index at $F=M$.
Induct on length. A reduced
factorization attaining $M$ on a spherical factor gives
the coordinate plus shorter terms, after absorbing the
parabolic ends. When a proper factor has $F$-value $M$,
remove one letter at an end preserving $M$ and use the
constant coefficient of the simple canonical multiplication
back. The remaining case up to inversion and diagram reversal
is $x=\eta$ and $M=L(d)$. The word identities
\[
          2\eta=p\cdot d\cdot q,\qquad
          \ell(2\eta)=11,\qquad
  U(\eta)=1,\qquad U(2\eta)=21
\]
use digits for simple reflections, where $U$ denotes the parabolic
prefix on $\{1,2\}$ and $1$ denotes the generator.
For example, act on $P=(3,2,1)/8$ in the alcove
$1/2>X_1>X_2>X_3>0$. Here $0$ sends $X_1$ to $1-X_1$,
$1,2$ interchange consecutive coordinates, and $3$ negates $X_3$.
Then
\[
 \eta P=(9,10,5)/8,\qquad (2\eta)P=(pdq)P=(9,5,10)/8 .
\]
Sorting in decreasing order gives the asserted prefixes.
The length is the sum of the absolute values of the floors
of $2X_i$ and $X_i\pm X_j$ for $i<j$, with all three
single-coordinate forms included. This gives lengths ten
and eleven. The point is interior, so equality of its
images determines the group element.
Thus $\eta$ and $2\eta$ are left equivalent by parabolic
induction of the elementary star in type $A_2$. The latter
word survives since the discarded span is a based ideal.
Its spherical column through $d$ gives the coordinate of
$2\eta$ plus terms of length at most nine in degree zero.
Indeed, a coatom of $d$ can yield length ten only by a
reduced product and has strictly negative coefficient degree.
The same holds after triangular change of basis. By length
induction the coordinate of $2\eta$ thus belongs to the
span. Apply the constant operator of Lemma~\ref{lem:starcut}
with $s=s_1,t=s_2$ to obtain the coordinate of $\eta$.
This proves the claim.

It follows that the three levels at $M$ coincide and the
canonical span of the new level is an ideal in the quotient.
The exact annihilation below $M$ transfers from the columns
to each new $C_x$. It also gives P1 immediately. Indeed
\[
 |\tau(C_x)|=|\tau(P_{\ge M}C_x)|
       \le \tau(P_{\ge M})^{1/2}\|C_x\|_2=O(v^{-M})
\]
by~\eqref{eq:aatrace}. Cyclicity gives the leading cell conditions by the
ordinary arrows and their inverses as in
Section~4.1 of~\cite{SeriesII}. Opposite coefficient
operators commute on this section by the joint surjectivity
and Lemma~3.1 of~\cite{SeriesV}. This completes the induction.

If the hypothesis holds on all levels we get {\rm(T)} and
P15. By Proposition~4.9 of~\cite{SeriesII} an attaining
factor is two-sided equivalent to the word. In the marked
case the star just used gives a word with a spherical
factor of the same value.
\end{proof}

Here and below a parabolic prefix denoted by the digit $1$
is a simple generator. The identity element is represented
by the empty word.

\begin{corollary}\label{cor:aaselect}
For either diagram use separate labels $e=(D,k)$ for all
elements of all maximal proper standard parabolics, and
write $V_e$ for their intrinsic values. If $\sigma_L>F$
somewhere at positive integral weights, choose such a pair
$(L,x)$ minimizing first the cardinality of
\[
            I=\{e:V_e\ge N\},\qquad N=\sigma_L(x),
\]
and then $\ell(x)$. Throughout the connected component
containing $L$ of the open set where all labels of $I$
strictly exceed all labels outside $I$, at each integral
direction we have
\[
          \sigma_L(x)=N=\min_{e\in I}V_e>F(x),\qquad
          \sigma_L(z)<N\quad\text{for every proper factor }z
                                      \text{ of }x .
\]
Here $N$ varies with the direction. The square cut
of Lemma~\ref{lem:gramcut} and both conclusions of
Lemma~\ref{lem:individualcut} apply to this $x$ with
$F$ in place of $f$.
\end{corollary}
\begin{proof}
Both $\sigma_L(x)$ and $F(x)$ continuously select values
of labels, so they stay in their respective lists by
strict separation. A larger choice within $I$ gives a
strictly smaller upper list. A proper factor with
$\sigma_L(z)\ge N$ contradicts one of the two minimalities,
since $F(z)\le F(x)$. In particular the same two minimalities
hold at all these integral directions.

There is no failure $\sigma_L(y)>F(y)$ at a larger spectral
degree, again by the first minimality. Thus
Lemma~\ref{lem:aainduct} supplies the step hypotheses.
Equation~\eqref{eq:aadiag} gives a nonzero degree-$N$
square at $x$ and zero degree-$N$ squares at every proper
suffix. In fact $x$ is a shortest counterexample to the
square test at this step. For a left descent $i$ of a
spherical prefix $U$, equality $V(iU)=V(U)$ would give
$iU\sim_L U$ by finite P9, and hence
$\sigma_L(ix)=\sigma_L(x)$ by Lemma~\ref{lem:aafinite}.
This proves the required strict prefix inequality.
The proofs of the two cuts now apply directly. In particular
the coefficient bounds use only the quotient product bound,
the squares of proper suffixes and the intrinsic finite
columns.
\end{proof}

\subsection{The affine star}\label{sub:star334}

\begin{proposition}\label{prop:star334}
Suppose $r,t,u$ commute and are joined to $s$ with exponents
$4,3,3$, respectively. Then $\ba=m_L$ for every positive
integral weight.
\end{proposition}

\begin{proof}
Normalize $L(s)=L(t)=L(u)=1$ and write $a=L(r)$.
Throughout, a rational direction means that all degrees are
rescaled by the same positive denominator. By
Lemma~\ref{lem:aainduct} it suffices to prove
$\sigma_L(x)\le f(x)$ for $f=m_L$.

\smallskip
\noindent\emph{Choosing the directions.}
Take the star list of Proposition~\ref{prop:aavalues},
using the maxima in Lemma~\ref{lem:aabthree}.
The individual values are linear on the three open
intervals cut out by $a=1,2$. The positive endpoints after also
separating the crossings of distinct forms are
\begin{equation}\label{eq:starbreak}
  \tfrac12,\ 1,\ \tfrac32,\ \tfrac53,\ 2,\ \tfrac52,\
         3,\ \tfrac72,\ 4,\ 5,\ 6 .
\end{equation}

Suppose there is a strict gap $\sigma_L(x)>f(x)$.
Choose $(L,x)$ as in Corollary~\ref{cor:aaselect}.
Each of the two functions selects a single form on
each open interval of~\eqref{eq:starbreak}, by continuity,
Proposition~\ref{prop:aavalues} and the absence of crossings.
The upper list $I$ remains separated on such an interval
if separated anywhere in it. An initial gap at a crossing
point persists on a neighbouring open interval with that
same list by strict separation and the corollary. Thus one
test direction in each open interval suffices.

\smallskip
\noindent\emph{Directions of the inversion walls.}
Use coordinates $X_1,X_2,X_3$. The reflections $t,s$ interchange
adjacent coordinates in that order, $r$ negates $X_3$, and
$u$ takes $(X_1,X_2)$ to $(1-X_2,1-X_1)$.
For a direction with the selected gap set $N=\sigma_L(x)>f(x)$.
The word $x$ has full support. Take its parabolic prefix on
the first three distinct letters, writing $x=U\cdot y$ there.
The triple cannot be $r,t,u$. Indeed its only full-support
element is central inversion about the vertex fixed by the
triple. The alcoves $y\mathfrak a$ and $rtu y\mathfrak a$
then have no common inversion wall. A wall through the vertex
cannot be an inversion of $y$ by minimality, and a wall away
from the vertex cannot separate both alcoves from it.
This contradicts Lemma~\ref{lem:gramcut} in the form used
in Lemma~\ref{lem:individualcut}.

After possibly interchanging $t,u$, either $D=\{r,s,t\}$
or $D=\{u,s,t\}$. In the first case put $j=0$ and $Z=X$.
In the second put $j=1$ and
$Z=(\tfrac12-X_3,\tfrac12-X_2,\tfrac12-X_1)$.
In both cases $W_D$ acts on $Z$ by signed permutations. At an interior
point of $y\mathfrak a$ we have $Z_1>Z_2>Z_3>0$ for $j=0$,
and $Z_1>Z_2>|Z_3|$ for $j=1$. In the latter case use the
symmetry exchanging $t,u$ to take $Z_3\ge0$. In these
coordinates let $K$ consist of the directions
\[
 Z_i>1-j/2,\qquad Z_i-Z_h>1,\qquad Z_i+Z_h>1
                                      \qquad(i<h)
\]
for which the indicated inequalities hold. We regard the
directions as linear forms in $Z$. They are precisely the
oriented directions of the inversions of $y$, since on
$\mathfrak a$ all $Z_i+j/2$ and $Z_i\pm Z_h$ lie between
zero and one. By Lemma~\ref{lem:commonparallel} we may use
\begin{equation}\label{eq:starbound}
 b_w=\sum_{\gamma\in K\cap wK}\mathrm{wt}(\gamma),
 \qquad
 \mathrm{wt}(Z_i)=a,\qquad \mathrm{wt}(Z_i\pm Z_h)=1
\end{equation}
in~\eqref{eq:individualcut}, using the common walls for
$y,w y$.

\smallskip
\noindent\emph{A lower bound from the same directions.}
Write $I_i,D_{ih},P_{ih}$ for the three sets of indicators
defining $K$. Start with lower bounds $n_i=I_i$,
$d_{ih}=D_{ih}$, $p_{ih}=P_{ih}$ for the integer parts of
$Z_i+j/2,Z_i-Z_h,Z_i+Z_h$. For the next display let
$b\gets c$ mean $b$ is replaced by $\max(b,c)$.
Superadditivity of the integer part gives the following
successive improvements.
\[
\begin{aligned}
 d_{13}&\gets d_{12}+d_{23},\qquad
 n_2\gets n_3+d_{23},\\
 n_1&\gets\max(n_2+d_{12},n_3+d_{13}),\\
 p_{23}&\gets n_2+n_3-j,\\
 p_{13}&\gets\max(n_1+n_3-j,p_{23}+d_{12}),\\
 p_{12}&\gets\max(n_1+n_2-j,p_{13}+d_{23},p_{23}+d_{13}).
\end{aligned}
\]
Take the first indicated numbers of walls in each direction,
starting at integer level one for the corresponding affine
form. They give a set $Q$ of positive roots inverted by $y$.
Then $Q'=\operatorname{Inv}(U)\cup U Q$ consists of positive
roots inverted by $x$.

For any finite subset $A$ of the inversions of a word $z$
the following number $F_{\rm inv}(A)$ is at most $f(z)$. Take the
maximum of the two lists
\begin{equation}\label{eq:starfloor}
 \begin{split}
 &\ba_H(k)\qquad(H\subsetneq S,\ k\in W_H,\
                                 \operatorname{Inv}(k)\subseteq A),\\
 &F_{\rm inv}\big(i(A\setminus\{\alpha_i\})\big)
                                      \qquad(\alpha_i\in A\text{ simple}).
 \end{split}
\end{equation}
Indeed the first list uses prefixes of $z$, and in the
second list $z=i\cdot iz$ with the new set contained in
the inversions of $iz$. This recursion decreases $|A|$.
In the first list one can equivalently take the longest
available prefix on each $H$ whenever the set consists of
all the inversions of a word.

\smallskip
\noindent\emph{The finite inequalities.}
The two necessary inequalities are
\eqref{eq:individualmax} and $F_{\rm inv}(Q')<N$.
For $I,P$ one needs only initial segments of $1,2,3$
and $12,13,23$, respectively, by the ordering of $Z$.
Either difference $12,23$ forces $13$, leaving five
possible difference sets. For example, the two together
give $d_{13}\ge2$, so $Q$ includes the first two walls
of that direction.
For each resulting set of indicators and each admissible
spherical prefix $U$, use $h'_E$ from
Section~\ref{sub:individualcut} with $E=V(U)$.
Retain $D_{ih}\le I_i$ and $D_{ih}\le P_{ih}$. For $j=0$
also require $I_i\le P_{ih}$, and for $j=1$ require
$I_h\le P_{ih}\le I_i$. These follow from the inequalities
defining $K$. They give, for $|I|=0,1,2,3$, respectively,
$4,6,5,5$ choices for $j=0$ and $1,5,9,5$ for $j=1$.
One can omit $K=\varnothing$ by the common-wall condition.

For the finite columns use the signed permutations on three
letters for $j=0$ and the even signed permutations for $j=1$.
In each finite group form $C_w$ starting with $T_w$ and,
in decreasing lengths below $w$, adding at $T_z$ the
negative-degree part of its coefficient in the bar of the
current column. The bar here replaces each simple factor
$T_i$ by $T_i-(v^{L(i)}-v^{-L(i)})$ and inverts the monomials.
In $C_{w^{-1}}C_w=\sum_z h_z C_z$ the unique term with
$[v^0](h_z[T_1]C_z)\ne0$ gives $V(w)=\deg h_z$ by finite
P1--P8. This also gives the list of forms by linearity on
the finite chambers. Retaining full support and
$V(iU)<V(U)$ for the left descents gives $13,11,11$
choices of $U$ on $rst$ in the three chambers, and
$uts,usut,stsu,usutsu$ on $ust$.

For each such $U$ start with $T_{U^{-1}}$ and multiply
by the letters of $U$ in succession. For $V(w)>E$ in decreasing length,
subtract the current coefficient at $T_w$ times $C_w$.
This gives the representative $h'_E$ of
Section~\ref{sub:individualcut}.

For each candidate $N>F_{\rm inv}(Q')$ take~\eqref{eq:starbound},
then~\eqref{eq:individualcut} in increasing lengths.

Take the sample ratios
\[
 \tfrac13,\ \tfrac47,\ \tfrac54,\ \tfrac85,\ \tfrac74,\ \tfrac73,\
 \tfrac83,\ \tfrac{10}3,\ \tfrac{11}3,\ \tfrac92,\ \tfrac{11}2,\ 8
\]
in order. The numbers of surviving pairs $(U,K)$ are
$0,0,6,18,8,4,2,0,0,0,5,0$, respectively.
This leaves only
$N=6$ on $(1,5/3)$, $N=3a+1$ on $(5/3,3)$ and
$N=3a-3$ on $(5,6)$, with the crossings in
\eqref{eq:starbreak} omitted.

Finally a gap with $N=6$ would extend to the left through
$a=1$, since $6$ is isolated from the other forms there
and throughout $1<a<5/3$. A gap with $N=3a+1$ would
extend to the right through $a=3$, since this form has no
crossing on $5/3<a\le3$. A gap with $N=3a-3$ would extend
to the right through $a=6$ for the same reason. In each
case continuity gives a strict gap on an interval where
the same inequalities exclude it, with the same separated upper list.
This proves the proposition.
By Theorem~\ref{th:gramtest} and \cite[Theorem~3.20]{SeriesV}
the integral properties also follow in this system.
\end{proof}

\subsection{The affine chain of labels \texorpdfstring{$4,3,4$}{4,3,4}}\label{sub:aff434}

Number the vertices $0,1,2,3$ from one end and write
$(a,b,b,c)$ for their weights. A digit in a word denotes a
simple reflection. Put
\[
 \eta=0101210323,\qquad \iota(i)=3-i,\qquad
 D_j=S\setminus\{j\}.
\]
For an element $h$ write $h\mid x$ if $h$ is a factor in a
length-additive product for $x$. In a maximum we include an
entry with a stated condition only when that condition holds.

\begin{theorem}\label{th:aff434}
In type $\widetilde C_3$ at every nonnegative ordered weight,
\begin{equation}\label{eq:aff434}
\begin{aligned}
 \ba(x)=\max\big\{&m_L(x),\\
 &2a+2b+c\quad\text{if }\eta\mid x\text{ or }\eta^{-1}\mid x,\\
 &a+2b+2c\quad\text{if }\iota(\eta)\mid x
                         \text{ or }\iota(\eta)^{-1}\mid x\big\}.
\end{aligned}
\end{equation}
The entry from $\eta$ can increase the spherical maximum
precisely when $c<a<b+c$ and $b<a+c$. In this region it
already does so at $\eta$.
At positive integral weights P1--P15 hold and every
two-sided cell meets a spherical standard parabolic.
\end{theorem}

\begin{proof}
We work first at positive integral weights. By
Lemma~\ref{lem:aainduct} it suffices to prove
$\sigma_L(x)\le F(x)$ for the right hand side
of~\eqref{eq:aff434}. We first check the assertion
about strictness.

The parabolic prefixes of all suffixes of $\eta$
exhaust the factors needed to compute $m_L(\eta)$ by
monotonicity. Start with $\eta$ and delete each possible left descent
in turn, repeating at the resulting words. For $j=0,1,2,3$
let $m_j$ be the largest intrinsic value among the
$D_j$-prefixes thus obtained. The finite column rule gives
\[
\begin{aligned}
 m_0&=\max(c+3b,2c+2b), & m_1&=a+2b+2c,\\
 m_2&=\max(2a+2b,c+a,c+b,c+2a-b), &m_3&=\max(a+3b,3a+b).
\end{aligned}
\]
For example $231232$, $32320$ and
$0101210$ give the first, second and fourth maxima. The finite
columns can be formed by the rule in
the proof of Proposition~\ref{prop:star334}. In taking the maximum,
$2a+2b$ is the average of $a+3b,3a+b$ and $c+2a-b$ is
bounded by the average of $a+2b+2c,3a+b$.
The other redundant entries are bounded by $a+2b+2c$. Hence
\begin{equation}\label{eq:etaordinary}
 m_L(\eta)=\max(a+2b+2c,a+3b,c+3b,3a+b).
\end{equation}
The stated inequalities follow, since $a>c$ and $a+c>b$
imply $2a>b$.

\subsubsection*{Separating the parabolic values}

We reduce the upper bound to finite inequalities. Label the elements of the four parabolics
separately, including the repetitions. Thus there are
$48+16+16+48=128$ labels $e=(j,h)$, with values
$V_e=V_j(h)$. The two additional entries of $F$ use the
labels $(2,w_{D_2})$ and $(1,w_{D_1})$. In particular the set
of labels used in forming $F(x)$ is independent of the
weight. By Proposition~\ref{prop:aavalues} the spectral
degree $\sigma_L(x)$ is also on the list.

Suppose that $\sigma_L(x)>F(x)$ and apply
Corollary~\ref{cor:aaselect}. Thus we first minimize
$|I|$ and then the length, over all positive integral
weights, where $I=\{e:V_e\ge \sigma_L(x)\}$. On the
connected component of strict separation of $I$ from
the other labels containing the given weight, every
integral direction gives
\begin{equation}\label{eq:affselected}
          \sigma_L(x)=N=\min_{e\in I}V_e>F(x).
\end{equation}
Here $N$ varies with the direction.

The regions of strict separation are connected for
each upper set $I$. Indeed the labels are linear on
each product of two intervals of linearity in $a/b,c/b$.
Within each such rectangle the strict inequalities
define a convex set. 

Split each of $a/b,c/b$ into $(0,1),(1,2),(2,\infty)$,
indexed by $0,1,2$ in this order. In each rectangle the
labels give 22 distinct linear forms by
Proposition~\ref{prop:aavalues}. Their coefficients can be read
off by taking differences at
$(4i+2,4,4j+2)$ and its translates by the three coordinate
vectors in the closure of the rectangle $(i,j)$, using
continuity on its boundary. We count open polygons after separating these forms, and
nonempty upper lists excluding the zero labels. Each list
retains distinct labels even when their values agree. Use the simplex $a+b+c=1$,
writing vertices by primitive homogeneous integer coordinates. Cut the
closed rectangles successively by the differences $d$ of
the forms. In retaining the side $d\ge0$ keep the vertices
on that side and for each crossed edge $P,Q$ insert
$|d(Q)|P+|d(P)|Q$. Use $-d$ for the other side, omitting
pieces of empty interior. At the sum of the vertices of
each piece take all nonempty initial segments of the
decreasing list of distinct positive values, with all their
labels. This gives all possible $I$, since strict separation
persists under a small perturbation.
In lexicographic order of $(i,j)$ with $i\le j$ this gives
$76,95,167,72,104,466$ open polygons and
$77,66,76,52,74,162$ lists, respectively. The other rectangles
follow by reversal.

In each rectangle the separating region for a fixed $I$
is convex. To join two rectangles with the same list,
take the sum of the vertices common to their two collections
of closed pieces for $I$. Join the rectangles if this sum
is positive in all three coordinates and separates the
two lists strictly. The sum lies on their common face.
Each group of rectangles with a fixed $I$ is connected
by these joins. The numbers of lists meeting exactly
$1,2,\ldots,9$ open rectangles are respectively
$222,102,46,23,6,2,1,0,2$.
Thus there are $404$ lists, or $220$ up to diagram reversal.
This also proves connectedness of each separating region,
since its points on the dividing lines are limits from
the adjacent open rectangles with the same strict separation. The same $x$ must satisfy
\eqref{eq:affselected} at every integral direction with
this list. Thus a single direction suffices to exclude
a list if the necessary conditions there are incompatible.

\subsubsection*{The two ends of the word}

Use the alcove $1/2>X_1>X_2>X_3>0$, with $0$ replacing
$X_1$ by $1-X_1$, $1,2$ interchanging adjacent coordinates,
and $3$ negating $X_3$. Use $P=(3,2,1)/8$ in the alcove.
For a point $Y$ off the walls let $l(Y)$ be the vector of
integer parts of
\begin{equation}\label{eq:affforms}
  2Y_1,\ 2Y_2,\ 2Y_3,\ 
   Y_1-Y_2,\ Y_1+Y_2,\ Y_1-Y_3,\ Y_1+Y_3,\ Y_2-Y_3,\ Y_2+Y_3 .
\end{equation}
All nine entries at $P$ are zero. Thus $\ell(g)$ is the sum
of the absolute entries at $gP$. An element $h$ is a prefix
of $g$ precisely when every entry at $hP$ is between zero
and the corresponding entry at $gP$, inclusive. These are
the gallery and inversion criteria of
Section~\ref{sub:affinput}.

At each end, that is for $g=x$ and $g=x^{-1}$, take
$g=U\cdot y$ on each $D_j$. The two ends have the same
properties by inversion. A proper factor $z$ of $g$ has
$\sigma_L(z)<N$ by Corollary~\ref{cor:aaselect}. In particular
$g$ has full support, and for every left descent $s$ of $U$
we require
\begin{equation}\label{eq:affprefix}
                       V_j(sU)<V_j(U).
\end{equation}
This follows by the prefix argument of that corollary,
also if $U$ has smaller
support. If $U$ has full support in $D_j$, require in addition
\begin{equation}\label{eq:afftest}
 N\le\max_{\operatorname{supp}(w)=D_j}\{d_w+c_w\},\qquad
               d_w=\deg[T_w]h'_E .
\end{equation}
Use $h'_E$ of Section~\ref{sub:individualcut}, with $E=V_j(U)$,
and $c_w$ of~\eqref{eq:individualcut}. These bounds
apply by the same corollary.

Here is the choice of $b_w$ in that bound. Compare $l(yP)$
and $l(wyP)$. Put $h_i=0$ if the two entries have different
signs or one is zero, and otherwise take the smaller absolute
entry. Sum over the directions with $h_i>0$, taking
the largest weight of a common wall in each. Thus an
off-coordinate direction contributes $b$. A coordinate
direction contributes $\max(a,c)$ if $h_i\ge2$.
For $h_i=1$ on that coordinate it contributes $a$ on
the positive side and $c$ on the negative side.
Indeed the coordinate walls at odd and even levels have
weights $a,c$, respectively, so this is
Lemma~\ref{lem:commonparallel} for $y,wy$.
Equivalently one may retain only the first two coordinate
walls and the first wall in each other direction for $y$,
and compare with their $w$-images. To see this, let $v_j$
be the vertex with first $j$ entries $1/2$ and the remaining
entries zero. The group $W_{D_j}$ fixes $v_j$. The inversions
of $y$ exclude all walls through this vertex by minimality.
In each oriented direction they begin with the nearest
wall strictly beyond the vertex, if any. This order is
transported by $w$, and the additional inversions of $w$
through the vertex do not contribute.

Write $x=t_\lambda\sigma$, with $\lambda\in\Z^3$ and $\sigma$
a signed permutation. Sort the absolute entries of $\lambda$
in decreasing order, say $m_1\ge m_2\ge m_3$, and put $m_4=0$.
Replace each $m_i-m_{i+1}$ by its minimum with three, keeping
the signs and the permutation of the coordinates. Write
$x_*=t_{\lambda_*}\sigma$ for the result. This gives a prefix
of $x$, and $(x_*)^{-1}$ is a prefix of $x^{-1}$. Indeed
each signed coordinate or signed sum of two distinct
coordinates of $\lambda$ has the same weak sign and no
greater absolute value after this change. If changed, its
new absolute value is at least three. The same assertion
holds for the translation part $-\sigma^{-1}\lambda$ of the
inverse. Apply the prefix criterion above, using that all
the forms in~\eqref{eq:affforms} at $\sigma P$ have absolute
value less than one.

Both tests~\eqref{eq:affprefix} and~\eqref{eq:afftest} are
unchanged. Indeed every parabolic prefix $U$ is determined
by the walls through $v_j$, whose levels in the nine forms
have absolute value at most one. For $yP=U^{-1}gP$ and
$wyP=wU^{-1}gP$, the affine signed permutations fixing
the vertex add at most two in absolute value to each signed
form. A changed coordinate form had translation
part of absolute value at least six after truncation, and
a changed pair form at least three. More precisely, a signed
affine permutation fixing $v_j$ preserves the two blocks of
coordinates modulo integers. Its translation coordinates
are zero or one. The additive shift of a difference is
therefore at least $-1$, and that of a sum is nonnegative.
A changed positive pair form still exceeds one. A changed
negative pair form stays strictly negative even with
shift two, so its integer part is at most $-1$.
Thus the sign tests and the levels retained in $b_w$ agree. We also require
\begin{equation}\label{eq:afffloor}
                            F(x_*)<N .
\end{equation}
This uses the prefix assertion and the monotonicity of $F$.

Together, \eqref{eq:affprefix}, \eqref{eq:afftest}
and~\eqref{eq:afffloor} restrict both ends of $x$.

\subsubsection*{Finite inequalities and their remaining words}

We give the complete finite recurrence for the comparisons.
It is convenient to use the following four families, with
$k\ge1$ and $Y_k=321(01321)^{k-1}$.
\begin{equation*}\tag{\theequation a}\label{eq:afffamilies}
\begin{aligned}
 A_k&=(232101)^k32101323,&
 B_k&=(232101)^k321323,\\
 C_k&=01021\,Y_k\,03210,&
 D'_k&=12101\,Y_k .
\end{aligned}
\end{equation*}
The prime distinguishes the last family from a parabolic
index set. In the formulas below strings of digits
are reduced words, as is also seen from~\eqref{eq:affforms}.

\begin{enumerate}
\item Form the points
\[
 Y=\lambda_*+\sigma P,\qquad
 Y'=\sigma^{-1}(P-\lambda_*).
\]
Use all signed arrangements of
$(u+v+w,v+w,w)$ with $u,v,w\in\{0,1,2,3\}$, ignoring
repetitions. This gives $2023$ translation vectors, each
with $48$ choices of $\sigma$. For $Y$ and $Y'$ find each
prefix $U$ by reflecting the point whenever it violates
one of the inequalities for $D_j$, until none is violated.
The successive letters give $U$ and the resulting point is
$yP$. Omit words supported in a proper parabolic. Indeed any
such word has translation entries of absolute value at
most one, so it could not result from a genuine truncation.
For the remaining
full-support prefixes on each triple, the numbers
of distinct vectors $l(yP)$ with entries limited in
absolute value to $2,2,2,1,1,1,1,1,1$ are, in order of $j$,
$34,74,74,34$.
\item Form the finite columns as in the proof of Proposition~\ref{prop:star334}
for $D_0,D_3$, and use the direct product of the dihedral
columns and the two columns in rank one for $D_1,D_2$.
For each $(a,b,c)$ below take all positive distinct entries
$N$ of the combined list. Apply~\eqref{eq:affprefix} and
then~\eqref{eq:afftest} on both ends. Explicitly, for
the latter comparison start with $T_{U^{-1}}T_U$ and
in decreasing length subtract the coefficient of $T_z$
times $C_z$ if $V_j(z)>E$. Take degrees on full support
in this column to obtain $d_w$. Starting with the shortest
full-support words, take
\[
 c_w=\min\left(b_w,
      \max\left(\{N-V_j(w)\}\cup
       \{c_z+\deg[T_z]C_w:z<w,\ \operatorname{supp}(z)=D_j\}\right)\right).
\]
Thus the two finite columns need be compared only once
for a given $U$, vector of retained entries, and $N$.
\item To impose~\eqref{eq:afffloor} at the point $Y$,
take the maximum of the four prefix values $V_j(U)$,
the two extra entries whose indicated words are prefixes
by~\eqref{eq:affforms}, and the results at $sY$ for all
violated simple inequalities. Take zero at $P$. This is
exactly $F(x_*)$, since every factor is a prefix of a
suffix. The recursion decreases the sum of the absolute
entries of $l(Y)$.
\end{enumerate}

Use the following finite collection of directions. For
each of the $1346$ polygons above, take the primitive sum of
its primitive homogeneous vertices, and also retain each vertex
with all coordinates positive. Here a primitive sum means
the sum divided by the gcd of its coordinates. This gives
$1346$ interior directions and $903$ distinct positive
vertex directions. For each $N$ the list being tested is
$I=\{e:V_e\ge N\}$. A single direction at which no point
survives excludes the whole orbit of $I$ under diagram reversal.

Set aside the eight orbits described next. For each of the
remaining $212$ orbits the recurrence gives an excluding
direction in this collection. For a shorter enumeration one
can discard a direction as soon as all its lists have already
been excluded or set aside. In fact $21$ vertex directions
and $26$ interior directions suffice for these exclusions and
the eight comparisons below. One of the eight has
$|I|=16$ and occurs with $N=87$ at both $(40,3,32)$ and
$(32,3,40)$, with the very same $I$. The eight remaining
words at the former direction have left descents $\{0,1\}$,
and the twelve at the latter have $\{2,3\}$. The word
$x_*$ is fixed, which excludes this list
by~\eqref{eq:affselected}. For the other seven orbits
we record the calculation as
a condition on $x_*$ in the indicated orientation. Write
$(a,b,c;N;m)$ for the data $(a,b,c)$, threshold $N$ and
cardinality $m=|I|$. The subscripts range from one to the upper limit
shown, and no other words remain.
\begin{equation*}\tag{\theequation b}\label{eq:afflast}
\begin{aligned}
 A_{1\le k\le4}&\colon (3,3,2;13;5),\ (7,6,4;27;9),\\
 B_{1\le k\le3}&\colon (11,5,2;19;21),\\
 C_{1\le k\le4}&\colon (9,4,3;15;30),\ (7,3,3;12;35),\ (9,4,5;15;36),\\
 D'_{1\le k\le7}&\colon (3,2,3;7;36).
\end{aligned}
\end{equation*}
The two lists of size $36$ are inequivalent. On $D_3$
the word $010210$ has value $15$ at $(9,4,5)$, and
its image under diagram reversal has value $9$ there.
At $(3,2,3)$ the list is symmetric, with both values $5$.

For example take $D'_1$ on $D_3$. Here $U=12101$,
$y=321$, $E=6$. For the six full-support terms
$021,0121,1021,01021,10121,1012101$ of $h'_E$, up to inversion,
the vectors of $d_w$ and $c_w$ are
$(-3,-1,5,2,1,6)$ and $(2,0,2,0,0,0)$, respectively.
Thus only $1021$ permits equality.

The possible original words for each entry of~\eqref{eq:afflast}
belong to the same family with $k\ge1$. Indeed the four
reflections give the following affine actions on $(u,v,z)$,
with $h\ge0$ for odd indices and $h\ge1$ for even indices.
\[
\begin{aligned}
 A_k(u,v,z)&=(u,-k-v,-1-z),&
 B_k(u,v,z)&=(-z,-k-v,-u),\\
 C_{2h+1}(u,v,z)&=(h+2-v,h+2-u,z),&
 C_{2h}(u,v,z)&=(h+2-u,h+1-v,z),\\
 D'_{2h+1}(u,v,z)&=(-h-u,v,h+1-z),&
 D'_{2h}(u,v,z)&=(-h+z,v,h+u).
\end{aligned}
\] Only a
difference equal to three in the truncated list can grow.
The formulas show directly that its growth preserves the
indicated family. In particular all four families consist of
involutions.

\subsubsection*{Equal-length substitutions}

For $A_k$ and $B_k$ in~\eqref{eq:afflast} replace the
$D_0$-prefix $U$ by an element $V$ of the same length. Take
$(U,V)=(323212,212321)$ for $A_k$ and $(3232123,2312321)$
for $B_k$. The resulting words $Z_k$ are respectively
\[
 1210132101(232101)^{k-1}2323,\qquad
 12132101(232101)^{k-1}2323 .
\]
Indeed $U,V$ are in the same left cell in type $B_3$ for
$0<c<b$. One way to see this is to use the finite columns
at $(c,b)=(1,2)$ and the constant partition on this interval.
In that calculation the distinguished column in
$C_{u^{-1}}C_u$ is $212321$ for both members of the first pair and
$32312321$ for both members of the second. The word identities follow at $k=1$ by the simple
reflections. In both cases $232101$ translates by $-e_2$,
where $e_i$ is the $i$th coordinate vector, and $VU^{-1}$
takes $e_2$ to $e_1$. Thus $Z_k=t_{-e_1}^{k-1}Z_1$.
The points
\[
       A_k P=(3/8,-k-1/4,-9/8),\qquad
       B_k P=(-1/8,-k-1/4,-3/8)
\]
have, within each family, the same coordinate signs and
the same strict ordering of absolute coordinates for
every $k\ge1$. Thus the full $D_0$-prefixes are unchanged,
since $W_{D_0}$ acts by signed permutations.
Lemma~\ref{lem:aafinite} gives $\sigma_L(Z_k)=N$.

We record why a fixed finite comparison suffices for $F(Z_k)$.
All factors relevant to $F$ occur already in $Z_6$, in the
sense that every such factor of any $Z_k$ is a factor of
$Z_6$. The vectors $l(Z_kP)$ in the two cases are
\[
\begin{aligned}
 &(-2k-1,0,2,-k-1,-k,-k-2,-k,-1,1),\\
 &(-2k-1,-1,0,-k-1,-k-1,-k-1,-k,-1,0).
\end{aligned}
\]
In particular the words increase in prefix order. Suppose
$k>6$ and $p\cdot h$ is a prefix of $Z_k$, with $h$ spherical
or one of the four marked words in~\eqref{eq:aff434}.
At $pP$ the last two coordinates have absolute values less
than $1/2$ and $3/2$, respectively. If the first coordinate
is less than $-2$, the translation $t_{-e_1}$ is a prefix
of $p$ by the nine forms. Cancelling it gives an occurrence
in $Z_{k-1}$. Otherwise each of the five entries involving the
first coordinate is at least $-4$ at $pP$. Each changes by
at most two from $pP$ to $phP$, since a spherical factor
crosses at most one wall in any parallel class and the four
marked words cross at most two by~\eqref{eq:affforms}.
Hence $ph$ is a prefix of $Z_6$. This proves the assertion
by induction.

Step (3) gives the four spherical maxima at $Z_6$,
in order of the omitted vertex. They are $(11,10,12,12)$
and $(22,20,26,26)$ for the two directions of $A_k$
in~\eqref{eq:afflast}, respectively, and $(17,16,13,16)$
for the direction of $B_k$. No marked word occurs in
either $Z_6$. Thus $F(Z_k)<N$. This gives another shortest failure with
the same upper list. Its left descent set is $\{1,2\}$,
whereas $A_k$ and $B_k$ in~\eqref{eq:afflast} require
$\{2,3\}$ in the indicated orientation. This is impossible.

\subsubsection*{A single direction of common walls}

For $C_k$ and $D'_k$ in~\eqref{eq:afflast} take $D_3$
and the parabolic decompositions
\[
 C_k=01021\cdot Y_k\,03210,\qquad D'_k=12101\cdot Y_k.
\]
Write $x=U\cdot y$ accordingly. The only term in
\eqref{eq:afftest} reaching $N$ is $w=1021$. In all four
directions step (2) gives
\[
 E=N-1,\qquad d_w=N-2,\qquad c_w=2,\qquad
 \max_{z\ne w}(d_z+c_z)=N-1
\]
where $z$ ranges over the other full-support terms.
The entries need only the indices in~\eqref{eq:afflast}
by the truncation argument. We show that this last term
cannot contribute to the required coordinate.
Choose an index $\kappa$ at which
$\mathsf T_{x^{-1}}\mathsf T_x$ has canonical coefficient
of degree $N$ in the quotient of
Lemma~\ref{lem:aainduct}. Such an index exists by
\eqref{eq:aadiag}. We have $\mathcal R(\kappa)=\mathcal R(x)$.
Indeed right multiplication by $v^{-L(i)}C_i$ is bounded
in degree by zero and has constant matrix the projection
onto the indices with right descent $i$, both in the full
algebra and in the quotient. Multiply the square on the
right by this element and take degree $N$. Applying it
first to $\mathsf T_x$ gives the same indicator at $x$,
since negative coefficients cannot contribute at $N$.
By the proof of
Lemma~\ref{lem:individualcut}, including the replacement by
$h'_E$, its degree-$N$ part comes entirely from the indicated
full-support terms. Thus
\begin{equation*}\tag{\theequation c}\label{eq:affsingle}
    \deg[C_\kappa]\big(\mathsf T_{y^{-1}}\mathsf T_w\mathsf T_y\big)
                      \ge N-d_w=2 .
\end{equation*}

Write $(u,v,z)$ for coordinates in the fundamental alcove.
The images under $Y_{2h+1},Y_{2h}$ are, respectively,
\[
          (v,z-h,-u-h),\qquad (v,1-h-u,z-h).
\]
In particular, writing $(R,S,T)$ for the image under $y$,
both families have
\[
     0<R<1/2,\qquad T<S<R,\qquad S-T<1,\qquad R+T<0 .
\]
For $C_k$ one uses $03210(u,v,z)=(1-v,z,u-1)$
in the two formulas. Also $w(R,S,T)=(T,1-S,R)$.
Comparing~\eqref{eq:affforms} shows that the only common
inversion walls of $y,wy$ are
\[
               X_1+X_3+j=0\qquad(0\le j<-R-T,\ j\in\Z).
\]
Indeed both entries for $X_2-X_3$ cannot be at least one,
and the other seven directions have either opposite signs
of displacement or zero displacement on one side.

Let $r_j$ be the reflection in one of these walls.
All positive-degree terms of $T_{y^{-1}}T_wT_y$ are of the
form $T_{z_j}$ with coefficient of degree at most $b$, where
\[
                    z_j=y^{-1}r_j w y .
\]
In fact $wy$ is reduced, and one may strip the letters of
$y$ from the left as in Lemma~\ref{lem:commonparallel}.
Up to the first use of a quadratic term the two words move
by the same reflections. That term must come from a common
wall and has degree $b$. There can be no second one since
the common walls are parallel. Equivalently the ordinary
degree bound is $b$ and the highest terms of the products
of quadratic coefficients have positive sign. Omitting
just the letter at the first such step gives precisely
$y^{-1}r_jwy$.

The map $r_jw$ is the central inversion
\[
          X\longmapsto(-j,1,-j)-X .
\]
Thus $z_j$ is a central inversion about a vertex with one
half-integral and two integral coordinates when $j$ is even,
and three half-integral coordinates when $j$ is odd. Here
half-integral means in $\frac12+\Z$. It has a factor
$w_{D_1}$ in the first case and $w_{D_3}$ in the second.
Indeed the centre is $p v_i$ with $i=1$ or $3$. Choose $p$
shortest in $pW_{D_i}$. Then
$p\cdot w_{D_i}\cdot p^{-1}$ is reduced. The middle gallery
crosses precisely the walls through the vertex, and the
outer galleries cross walls on opposite sides of it,
since $w_{D_i}$ acts by central inversion.

For $D'_k$ both longest elements have value greater than
seven. The image of $T_{z_j}$ therefore has strictly negative
degree by canonical triangularity. This leaves degree less
than $b=2$ in~\eqref{eq:affsingle}. For $C_k$, the first
coordinate of $y(u,v,z)$ is $z$. Consequently the last
coordinate of $z_j(u,v,z)$ is $-j-z$. On the fundamental
alcove this coordinate is negative, so $z_jP$ is on the
opposite side of the wall $X_3=0$ from $P$. This gives
$3\in\mathcal L(z_j)$. Since $z_j$ is a conjugate of the
central inversion $r_jw$, it is an involution. Hence
$\mathcal L(z_j)=\mathcal R(z_j)$, and in particular
$3\in\mathcal R(z_j)$. It is absent from
$\mathcal R(x)=\mathcal R(\kappa)$.
In
\[
                 T_{z_j}=T_{z_j3}C_3-v^{-c}T_{z_j3}
\]
the first term has only canonical indices with right descent
$3$. Thus the coefficient at $C_\kappa$ has degree at most $-c$.
The left side of~\eqref{eq:affsingle} is at most
$\max(0,b-c)<2$ for all three directions of $C_k$.
This contradiction proves $\sigma_L\le F$.
Lemma~\ref{lem:aainduct} gives $\ba=F$, {\rm(T)} and P15
at positive integral weights.

\subsubsection*{The marked corner}

We prove P2 before passing to ordered weights. Let $D$
be a right cell of value $e$. For $x\in D$ the product
$t_xt_x^*$ has trace one and support in $D\cap D^{-1}$.
Thus this intersection is nonempty. Let $n$ be the
minimum length in it. By Proposition~4.9 of~\cite{SeriesII} the
row description used in Theorem~3.20 of~\cite{SeriesV}
holds, using {\rm(T)} and {\rm(H4)} from Lemma~\ref{lem:aainduct}.
We explain explicitly the local part of that argument.
A pair for $D$ consists of $(p_0,d_0)$, with
$p_0\in W^K$ for spherical $K$, $d_0$ distinguished in
$W_K$ of value $e$, and $p_0d_0\in D$. Its cost is
$2\ell(p_0)+\ell(d_0)$. For such a pair put $u_0=t_{p_0d_0}$,
and use the finite sign $n_{d_0}$.
Write $c_{d_0}$ for the image of $C_{d_0}$ in the section
at $e$. The finite parabolic unit argument of
\cite[Lemma~3.2]{SeriesV} gives the two identities of \cite[(3.8)]{SeriesV}, namely
\[
 \begin{aligned}
 u_0(n_{d_0}t_{d_0})&=u_0,\\
 [v^0](T_{p_0}c_{d_0}T_{p_0^{-1}})&=n_{d_0}u_0u_0^* .
 \end{aligned}
\]
Indeed, degree $e$ in $(T_{p_0}c_{d_0})c_j
=T_{p_0}(c_{d_0}c_j)$ for finite distinguished $j$
gives the finite selector on the right, and inserting
the finite unit between the two outside representatives
gives the second identity. These are identities in the
current section and do not require $\ba=m_L$ in the
ambient group.

If the least cost $r$ of a pair for $D$ is at most $n+1$,
choose a pair attaining it. By leading support and the
trace identity, $u_0u_0^*$ is nonzero and is supported on
$D\cap D^{-1}$. Its constant-degree expression above has
indices of length at most $r$. At length $r$ there is
at most the one term from the reduced expression
$p_0d_0p_0^{-1}$, with coefficient one. At length $r-1$
a lower term of $C_{d_0}$ must have negative degree if
no letter is lost. Starting from the top term instead,
a loss of exactly one in length requires precisely
one use of a quadratic coefficient
$v^{L(i)}-v^{-L(i)}$, with every other step increasing
length. Its constant coefficient is zero. Triangular
change to the canonical coordinates, and removal of
the higher-value indices, preserve these assertions at
length at least $r-1$ because the length-$r$ coefficient has
degree zero, and all its lower corrections have strictly
negative degree. Since the corner has no index of length
below $n$, the nonzero vector $u_0u_0^*$ is a signed single
basis vector. Write it as $n_{d_0}t_{d'}$.

For P2 on this row we use the projection argument of
\cite[Theorem~3.6]{SeriesV}, following
\cite[round~5, \S\S12--13]{TangArchive}. Cyclicity
and orthonormality give $\|u_0^*u_0\|^2=1$ and, by the
finite selector above,
$\langle u_0^*u_0,n_{d_0}t_{d_0}\rangle=1$.
Thus $u_0^*u_0=n_{d_0}t_{d_0}$ and left multiplication
by $u_0u_0^*$ is a self-adjoint integral projection.
The squared norm of the image of any basis vector is
its corresponding diagonal entry, an integer between
zero and one. Hence that vector is killed or fixed.
The projection fixes $u_0$, commutes with all right
multiplications, and vanishes outside $D$ by leading
support. Since $D$ is connected under right leading
multiplication by the row description above, its
diagonal is one throughout $D$. It is therefore exactly
the row projection. For $z\in D$, with $\tau_J$ denoting
the leading trace, orthonormality gives
\[
        \tau_J(t_z)=\tau_J(u_0u_0^*t_z)
                =n_{d_0}\delta_{z,d'} ,
\]
where $d'=d'^{-1}$ because $u_0u_0^*$ is self-adjoint.
Thus $d'$ is the unique distinguished index of $D$.
In particular,
\[
 n_{d_0}[t_{d'}](t_y t_x^*)
 =\tau_J(t_x^*u_0u_0^*t_y)
 ={\bf1}_{y\in D}\delta_{xy}
\]
for indices $x,y$ at this level, proving P2 on $D$.

If all shortest indices of $D\cap D^{-1}$ have attaining
spherical factors, the local calculation of the proof
of \cite[Theorem~3.20]{SeriesV} applies to this row.
Indeed those factorizations give pairs for the row by
the parabolic lifting argument of
\cite[Theorem~3.6]{SeriesV}. If $r\ge n+2$, the length
comparisons in that proof involve the spherical middle
factors of the shortest indices only. There is no
spherical subgroup of type $H_3$ here. The remaining
$B_3$ calculation uses the vanishing of the leading
trace at the shortest indices and the shorter-pair
contradiction there, using the finite selectors,
{\rm(T)} and {\rm(H4)}. Consequently it requires no
attaining spherical factor at any nonshortest index.
Together with the case $r\le n+1$ proved above this
establishes P2 on such a row.

Otherwise, by diagram reversal and inversion if necessary,
a shortest index has a reduced factorization
$z=U\cdot\eta\cdot V$ with
$\ba(z)=\ba(\eta)=L(d)$ and no attaining spherical factor,
where $p=012$, $d=01013$, $q=232$ as in
Section~\ref{sub:aabridge}. The left descents of $\eta$
are $0,1$. Both $2\eta$ and $3\eta$ have $d$ as a factor,
since $2\eta=p\cdot d\cdot q$ and
$3\eta=01013\cdot210323$. Thus $U$ is empty.
As $z\sim_R z^{-1}$, its left and right descent sets agree.
For $\eta$ these are $\{0,1\}$ and $\{0,2,3\}$.
The only reduced one-letter extension on the right is
$\eta1$, with sets $\{0,1\}$ and $\{1,3\}$. All three
calculations follow by applying the simple inequalities
at the alcove points of the words and their inverses.
It follows that $n\ge12$.

We claim $1p d\sim_R\eta$. Indeed
$p d\sim_R2\eta$ since $p\cdot d\cdot q=2\eta\sim_L\eta$
and $\ba(d)=\ba(\eta)$. Apply the elementary left star
on $\{1,2\}$, which sends the prefixes $2,21$ to $12,1$,
respectively. Indeed $(pd)P=(9,5,6)/8$ and
$(2\eta)P=(9,5,10)/8$, with parabolic prefixes $2$
and $21$ respectively.
At these positive weights the left star preserves right
equivalence by inversion of \cite[arXiv~v1, (6.4) and Corollary~6.5]{BGVogan}.
This proves the claim.

Now $\eta\sim_R z$ by equal-value comparison. Also
$1p=1012$ is shortest modulo $W_{\{0,1,3\}}$ on the right
and $d$ is its longest parabolic element, hence distinguished.
Thus $(1p,d)$ is a pair for $D$ in the sense of
Theorem~3.6 of~\cite{SeriesV}, of cost $2\cdot4+5=13\le n+1$.
The least pair cost is therefore at most $n+1$.
The local projection argument just proved gives P2 on
this row as well. This proves P2 and hence all four
integral properties at positive integral weights.
P12 follows by the restriction argument of
Theorem~4.7 of~\cite{SeriesII}. Thus P1--P15 hold. The argument gives a pair
$(p_0,d_0)$ for every such row. Since $p_0d_0\sim_L d_0$
by the equal-value comparison, the two-sided cell of
the row meets the spherical subgroup containing $d_0$.

We record explicitly the positive reflection systems
of Section~\ref{sub:zero} at weights with zero
coordinates, using the numbering of the four generators
above. If $b>0$ and exactly one end weight is zero,
say $a=0<c$, then $G=\langle0\rangle$ and
\[
                  \widetilde S=\{1,010,2,3\}.
\]
The generators $1,010,3$ commute in pairs, and their
exponents with the centre $2$ are $3,3,4$ respectively.
Indeed $1$ and $010$ are the reflections in
$X_1-X_2=0$ and $X_1+X_2=1$, respectively, and the
other pairings follow from the matrix rule of
Section~\ref{sub:zero}. This gives the affine $B_3$ star
of Proposition~\ref{prop:star334}. The case $c=0<a$
is its diagram reversal. If $b>0$ and $a=c=0$, then
$G=\langle0,3\rangle$ and
$\widetilde S=\{1,010,2,323\}$. Now $1,010$ commute
and $2,323$ commute, while every pair between these
two sets has exponent three, by the same matrix rule.
Thus the positive diagram is the affine $A_3$ square,
with all four weights equal to $b$.

If $b=0$, first reduce by the two middle generators,
as in \cite[proof of Theorem~7.2]{ZAffine} for rank three.
Here $G$ also includes any end generator of weight zero.
The middle generators $1,2$ permute the three coordinates. When $a,c>0$, these generate $G$
and their conjugates of the two end generators act
as $X_i\mapsto1-X_i$ and $X_i\mapsto-X_i$.
When $a=0<c$, $G=\langle0,1,2\rangle$ additionally
contains the three reflections $X_i\mapsto1-X_i$.
It acts by signed permutations about the point
$(1/2,1/2,1/2)$, and the conjugates of the surviving
end reflection are $X_i\mapsto-X_i$ and
$X_i\mapsto2-X_i$. When $c=0<a$, the zero group
$G=\langle1,2,3\rangle$ acts by signed permutations
about the origin, and the conjugates of the surviving
end reflection are $X_i\mapsto1-X_i$ and
$X_i\mapsto-1-X_i$. In each case these are exactly
the two positive simple reflections on each coordinate
axis. Reflections on distinct axes commute, and on one axis their
product is a nontrivial translation of infinite order.
Thus the positive system is a product of three
infinite dihedral systems whenever at least one end
weight is positive. If both end weights also vanish,
the positive system is trivial. This accounts for every
proper zero set of simple classes. The value and cell
comparisons with these positive systems use the
crossed product~\eqref{eq:zero}. The asserted value
formula at zero coordinates follows from specialization
as described next.

At every ordered weight {\rm(T)} and the projection of
values follow from Theorem~4.7 of~\cite{SeriesII}. For a positive
injective order a failure of the formula on a word would
persist at an integral weight by the finite sign tests of
Lemma~4.2 of~\cite{SeriesII} for that word and its finitely
many spherical factors. For an arbitrary nonnegative order
take a positive injective refinement and apply
Theorem~4.5 of~\cite{SeriesII} to the ambient system and its
parabolics. The finite maximum and~\eqref{eq:etaordinary}
commute with this projection.
\end{proof}

\begin{example}\label{ex:aff434}
At $(a,b,c)=(11,10,9)$ the separate maxima on $D_0,D_1,D_2,D_3$
in the proof of~\eqref{eq:etaordinary} are $39,49,42,43$.
Their maximum is $m_L(\eta)=49$,
whereas $\ba(\eta)=51$ by the theorem. At
$(1,10,2)$ the term $c+3b$ in~\eqref{eq:etaordinary} is
strictly largest and gives $\ba(\eta)=32$.
\end{example}

\begin{corollary}\label{prop:affshortnine}
On the path of labels $4,3,4$ one has $\ba(x)=m_L(x)$
for $\ell(x)\le9$ at every nonnegative ordered weight.
\end{corollary}
\begin{proof}
All the additional factors of~\eqref{eq:aff434} have
length ten.
\end{proof}

\section{A cycle with a leaf and the five-cycle}\label{sec:cyclefive}

\subsection{Deleting a leaf at the last step}
\label{sub:squareleaf}

Consider a four-cycle with a single leaf $h$. Throughout this
subsection all labels are finite and no four vertices form a
spherical set. In particular the three vertices of the cycle
which commute with $h$ form a nonspherical path. We first
prove a restriction for a cut just before the fourth vertex
of the cycle appears.

\begin{lemma}\label{lem:leafpenultimate}
Write the cycle as $r,a,s,b,r$, where $\{r,a,b\}$ is
spherical. Suppose the leaf is joined to $r$ or $a$.
Let $D=\{a,b,s\}$, let $y$ have $r$ as its only left
descent and let $w$ have full support in $W_D$.
All the roots of the pairs in $P(w,y)$ lie in the
root system of the four-cycle.
\end{lemma}

\begin{proof}
Use simple letters also for roots. Write
\[
\begin{gathered}
 A=c_{ra},\quad B=c_{rb},\quad C=c_{sa},\quad D'=c_{sb},
 \quad M=c_{hr}+c_{ha},\\
 d=1-A^2-B^2,\quad e=1-C^2-(D')^2,\quad g=AC+BD'.
\end{gathered}
\]
Then $d>0$. If the leaf is at $r$ we have $e\le0$.
If it is at $a$ we have $B^2+(D')^2\ge1$, so
$D'\ge1/\sqrt2$ and $e\le1/4$.
In either case
\[
 g\ge (1+\sqrt3)/4.
\]
Indeed for the first case use $C+D'\ge(1+\sqrt3)/2$,
and for the second $BD'\ge\sqrt3/4$, by separating
labels three from labels at least four.

Suppose a pair uses $h$. Write its root in
Lemma~\ref{lem:grammotion} as
\[
 H=P r+Q s+I a+J b+R h,\qquad
 X=-(H,a),\quad Y=-(H,b),\quad Z=-(H,s).
\]
All these numbers are nonnegative, with $R\ge1$
since the $h$ coordinate is fixed by $W_D$, and
$P\ge1$ since $H$ is inverted. As in
Lemma~\ref{lem:cyclesmall} we have
\begin{equation}\label{eq:leafpairs}
 X^2+Y^2<1,\quad X^2+Z^2+2CXZ<1,\quad
 Y^2+Z^2+2D'YZ<1.
\end{equation}
Let $\lambda$ be the sum of the coordinates after applying
$y^{-1}$. It is positive on $a,b,s,h$ and negative on
\[
 H+X a+Y b+Z s
  =P r+(Q+Z)s+(AP+CQ+c_{ha}R)a
                +(BP+D'Q)b+R h.
\]

We claim $Q<2P/5$. Otherwise, putting $t=2/5$, we
would have $\lambda(V)<0$ for
\[
          V=r+t s+(A+Ct)a+(B+D't)b.
\]
The pairings with $r,s$ are $d-gt,et-g$, respectively.
For $d\le1/4$ these and all other simple pairings
are nonpositive, which is impossible. Otherwise
$A=B=1/2$, $e\le0$. Reflect $V$ successively by
$r,a,b,r$. The result is
\[
          p r+t s+(p/2+Ct)a+(p/2+D't)b,
                      \qquad p=4gt-1>0 .
\]
Here the pairings with $r,s$ are $gt-1/2\le0$ and
$et-gp<0$, and the others are nonpositive. This again
contradicts the sign of $\lambda(V)$.

Now
\[
 gP-eQ+C c_{ha} R=Z+CX+D'Y
      <1+\min(CX,D'Y)\le1+1/\sqrt2 .
\]
If $Q>0$, then $Q\ge1$ and $P>5Q/2$.
For $e\le0$ the left side exceeds
$5(1+\sqrt3)/8>1+1/\sqrt2$. For $e>0$ the leaf
is at $a$, so $C c_{ha}R\ge1/4\ge e$.
Using $5g/2-e>0$ and $Q\ge1$ gives the same
contradiction. Hence $Q=0$.

We have $Z=CI+D'J<1$, so at most one of $I,J$ is
positive. If $I>0$ then $J=0$ and
$Y=BP$, $Z=CI$. The last inequality
in~\eqref{eq:leafpairs} forces $B=C=1/2$.
Consequently $D'\ge\sqrt3/2$ in either case
and
\[
          P^2+I^2+\sqrt3\,PI<4,
                  \qquad 1\le P,I<11/10 .
\]
In a construction by increasing coordinates on
$\{r,a,h\}$ the first crossing of $ra$ gives a
coordinate of at least $2A$ at one end. Hence
$A=1/2$. For the leaf at $r$ this contradicts
$X=AP-I\ge0$. For the leaf at $a$ we have
$M\ge\sqrt3/2$, since $h,a,r,b$ form a nonspherical
path with its last two labels three. The first
crossing of $ha$ therefore gives $R\ge2M$.
Now $X=AP+MR-I>9/10$ and $Y\ge1/2$, impossible.
For the leaf at $r$ the same argument excludes $J>0$
by symmetry. For the leaf at $a$ connected support
requires $I>0$.

This leaves only the leaf at $r$ and $I=J=0$.
Then $(A^2+B^2)P^2<1$ gives $P<\sqrt2$, so the
dihedral root list forces $P=1$, $R=2M$.
But $r+Aa+Bb+Mh$ has all simple pairings nonpositive
since $A^2+B^2+M^2\ge1$. Its negative $\lambda$
is a final contradiction.
\end{proof}

\begin{proposition}\label{prop:leaflast}
For the four-cycle with a leaf, suppose that all proper
parabolics satisfy the finite factor formula at the given
positive integral weight. If there is a shortest
counterexample at a step of Theorem~\ref{th:gramtest},
it has a reduced expression in which the last new
letter is a vertex of the cycle of valency two and
forms a spherical triple with its two neighbours.
\end{proposition}

\begin{proof}
We may use the integral properties on the proper
parabolics as in Theorem~\ref{th:gramfive}.
Choose a reduced expression by Lemma~\ref{lem:gramorder}.
Only the leaf or a vertex as in the statement can be last.
Suppose it is the leaf $h$. Name the other four vertices
$r,a,s,b$ in cyclic order with $r$ penultimate. Then
$\{r,a,b\}$ is spherical. Thus $h$ is not joined to $s$,
and we may assume it is joined to $r$ or to $a$.
Write $x=U\cdot y$ on $D=\{a,b,s\}$, with $U$ of
full support. If $h$ is a left descent of $y$, take it
after $U$. The last new vertex is then $r$ and the
assertion follows from Proposition~\ref{prop:laststar}
and Lemma~\ref{lem:gramcut}.

Otherwise $r$ is the only left descent of $y$.
Let $Y$ be the parabolic prefix of $y$ on the cycle.
The cycle has a label greater than three, since the
three vertices commuting with $h$ form a nonspherical
path. For every full-support $w$ on $D$ we have
\[
                      P(w,y)=P(w,Y)
\]
by Lemma~\ref{lem:leafpenultimate} and the parabolic
description of inversions. Thus the proof of
Proposition~\ref{prop:cyclestep}, including
Lemma~\ref{lem:cycleequal}, applies with $Y$ in
place of $y$ in the root and prefix arguments.
Indeed all the bounds on the gain in degree use only
these pairs. The two lifts of the square and the
strict suffix inequality use the original $U,y,N$,
and each factor giving a lower bound on $f(x)$ is
a factor of $U Y$. This excludes the remaining case.
\end{proof}

\begin{corollary}\label{cor:leafnone}
If neither of the two cycle neighbours of the vertex
carrying the leaf forms
a spherical triple with its neighbours, the finite
factor formula on proper parabolics implies the
formula and P1--P15 on this group at the same
positive integral weight.
\end{corollary}

\begin{proof}
Apply Proposition~\ref{prop:leaflast} and finish
as in Theorem~\ref{th:gramfive}.
\end{proof}

\begin{example}\label{ex:leafnone}
Take the cycle $r,a,s,b,r$ with respective labels
$3,6,6,3$ and a leaf at $r$ of label four.
The path $a,r,b$ is spherical of type $A_3$, but
neither $a$ nor $b$ is the centre of a spherical
triple. Each four-set containing the leaf either
contains a nonspherical triple or is the affine
star with labels $3,3,4$. The corollary applies
at every choice of the three positive integral
weights on $\{r,a,b\},\{s\},\{h\}$ for which the
proper parabolic hypothesis holds.
\end{example}

\subsection{A spherical triple away from the last vertex}
\label{sub:squareleafpath}

Use the cyclic order $r,i,g,j,r$, with leaf $f$ at $i$,
and write
\[
     A=c_{ri},\quad B=c_{rj},\quad C=c_{ig},\quad
     D'=c_{jg},\quad M=c_{if}.
\]
As before there is no spherical four-set and all labels
are finite. In particular
\begin{equation}\label{eq:leafopposite}
                   B^2+(D')^2\ge1
\end{equation}
by deleting $i$. We use this notation with the choice
of $r$ in Proposition~\ref{prop:leaflast}, so $A^2+B^2<1$.

\begin{lemma}\label{lem:leafpath}
Under the hypotheses of Proposition~\ref{prop:leaflast}
a shortest counterexample requires a spherical consecutive
triple on the path $f,i,g,j$. In particular
$\{i,r,j\}$ must have type $B_3$ or $H_3$.
\end{lemma}

\begin{proof}
Suppose
\[
              M^2+C^2\ge1,\qquad C^2+(D')^2\ge1 .
\]
In the order of Lemma~\ref{lem:gramorder} the last
vertex must be $r$ or $f$. In the latter case the
argument of Proposition~\ref{prop:leaflast} allows us
to put $f$ fourth and $r$ fifth, retaining the first
three vertices. Indeed the fourth vertex of the cycle
must be $r$ by that proof and $f$ is a left descent
of the remaining word on completing the prefix on the
first three vertices. Thus any admissible initial
order on at most three vertices can be completed with
$r$ last. Every initial set on the path must be
connected, since two components could not subsequently
be joined on this path. In particular $x$ cannot
begin in commuting letters.

Let $F$ be the first edge and write $x=U\cdot y$ on
$F$. The letter $r$ is not a left descent of $y$,
since it has just one neighbour in $F$ and hence
$U r$ would be admissible. Neither is the opposite
endpoint of the path if $F$ is an end edge. Thus we
can use~\eqref{eq:pairouter} for every common pair
with full support in $F$. Use $H,H_0,Z,\lambda,E$
as there and put $\Delta=1-c_{kl}^2$ if $F=\{k,l\}$.
Suppose $R$, the $r$ coordinate of $H_0$, is positive.
We will exclude all but one possibility. Recall that
$R\ge1$ and $\lambda(r)>0$.

\smallskip
\noindent\emph{The edge $f,i$.}
The only left descent of $y$ is $g$, so its coordinate
$T$ in $H_0$ is positive. The $j$ coordinate must
also be positive. Otherwise the prefix of $x$ on the
other four letters contains all four, since $H_0$ is
an inversion of $y$ in this subsystem. This would
make $j$ last, contrary to~\eqref{eq:leafopposite}
and Proposition~\ref{prop:laststar}. Hence $Z\ge B+D'$.

Write $I$ for the $i$ coordinate of $H_0$,
$X=-(H_0,i)$ and $Y=-(H_0,f)$. Then
\[
     \Delta I=CT+AR-X-MY,\qquad X+MY<1 .
\]
If $AR\ge1$, the vector $H_0+X i+Y f$ dominates
\[
                 T\big(g+(C/\Delta)(i+M f)\big)
\]
with difference supported off $g$. This is impossible
by~\eqref{eq:pairouterlambda}, since the displayed
vector has nonpositive simple pairings. Thus $AR<1$.
Using $C^2\ge\Delta$ in~\eqref{eq:pairouter} gives
\begin{equation}\label{eq:leafend}
 E\ge C^2+\Delta(B+D')
                   +R\big(2CA+(A^2-\Delta)R\big).
\end{equation}
If $A^2\ge\Delta$, the right side is at least
$(C+A)^2+\Delta(B+D'-1)>1$.
If $A^2<\Delta$, the path $f,i,r,j$ being nonspherical
leaves only the triples of labels
\[
       (m_{if},m_{ir},m_{rj})=(p,3,q)\quad
       (p,q\in\{4,5\}),\qquad (3,5,3).
\]
Indeed the first two and last two edges each form a
spherical triple. For $(p,3,q)$ we have
$C\ge1/\sqrt2$, $\Delta>1/4$, $\Delta\le1/2$ and
$R<2$. The right side of~\eqref{eq:leafend} is at least
\[
      1/2+(1+\sqrt3)/8+1/\sqrt2-1/2>1.
\]
For $(3,5,3)$ we have $C^2,\Delta\ge3/4$ and the
parenthesis is positive since $R<1/A$.
This excludes the first edge.

\smallskip
\noindent\emph{The edge $i,g$.}
Here $H_0=H$. Write $T,V$ for its $j,f$ coordinates.
We have $T>0$. Otherwise $V>0$ since a left descent
of $y$ occurs in $H$, and again $j$ could be last.
Write $I$ for the $i$ coordinate, $X=-(H,i)$,
$Y=-(H,g)$. We have
\[
       \Delta I=AR+MV+CD'T-X-CY,\qquad X+CY<1 .
\]
In fact $I<(MV+CD'T)/\Delta$, since otherwise
$H+Xi+Yg$ dominates
\[
        V\big(f+(M/\Delta)(i+Cg)\big)
        +T\big(j+(D'/\Delta)(g+Ci)\big)
\]
with difference supported on $i,g,r$. Both summands
pair nonpositively with all simple roots. This proves
$AR<1$. Dropping the nonnegative terms involving $V$
in~\eqref{eq:pairouter}, we have
\begin{equation}\label{eq:leafmid}
 E\ge (D')^2+
      R\big((2CAD'+2\Delta B)T+(A^2-\Delta)R\big).
\end{equation}
For $A^2\ge\Delta$ this is at least
$(D')^2+A^2+2CAD'>1$, since $D'\ge1/\sqrt2$.
If $A^2<\Delta$, the parenthesis is positive whenever
\[
       2CAD'+2\Delta B-(\Delta-A^2)/A>0 .
\]
More precisely, if $A\ge1/\sqrt2$ we have
$\Delta\le3/4$ and the right side of~\eqref{eq:leafmid}
is greater than one, using $2CAD'\ge1/2$,
$2\Delta B\ge\Delta>1/2$ and $R<\sqrt2$.
For $A=1/2$ the parenthesis is greater than or equal to
\[
                CD'-\Delta+1/2 .
\]
If $C\ge1/\sqrt2$, this is at least $1/2$, as required.
Otherwise $C=1/2$, $\Delta=3/4$, $D'\ge\sqrt3/2$.
The lower bound is positive. If $V>0$ the omitted term
$2MAVR\ge1/2$ already suffices. For $V=0$, if $I=0$
then the $g$ coordinate must vanish too since $X<1$.
This would give a root on $r,j$ with both vertices
present, and $E\ge (D')^2+A^2+2CAD'>1$ directly
from $X=AR$, $Y=D'T$. If $I>0$ the strict bound on
$I$ gives $T>\Delta/(CD')>3/2$. Now the parenthesis
in~\eqref{eq:leafmid} is greater than
$3(\sqrt3/4+3/4)/2-1>1/4$, also impossible.

\smallskip
\noindent\emph{The edge $g,j$.}
The only left descent of $y$ is $i$. Let $T$ be
the $i$ coordinate of $H_0$, so $T\ge1$.
By~\eqref{eq:leafopposite} and $C^2\ge\Delta$,
\[
\begin{split}
 E&=\Delta+(C^2-\Delta)T^2+(B^2-\Delta)R^2
             +2(D'CB+\Delta A)TR+\Delta Z\\
  &\ge C^2+B^2+2D'CB+\Delta(2A-1)+\Delta Z .
\end{split}
\]
It follows that $C=B=1/2$, $D'\ge\sqrt3/2$ and
$M\ge\sqrt3/2$. Also $A=1/2$, since for
$A\ge1/\sqrt2$ the lower bound is at least
$(1+D')/2+\Delta(\sqrt2-1)>1$.
The same argument excludes the $f$ coordinate in $H_0$,
as it would give $Z\ge M$. From $T^2+R^2\ge2TR$
we obtain
\[
  TR<\frac{(D')^2}{(D')^2+D'/2-1/2}<11/10 .
\]
The last bound follows by taking $D'\ge\sqrt3/2$.

Write $I,J$ for the $g,j$ coordinates of $H_0$.
If one is positive, both are, since the two numbers
$X=T/2+D'J-I$, $Y=R/2+D'I-J$ are less than one.
But $H_0+Xg+Yj$ then dominates
\[
                  T\big(i+9r/10+11(g+j)/10\big)
\]
with difference supported off $i$. Indeed $R\ge1$ and
$I+X,J+Y\ge1/2+\sqrt3/2$. This contradicts
\eqref{eq:pairouterlambda}, since the displayed vector
has all simple pairings nonpositive. Thus $H_0=i+r$,
using the roots of type $A_2$. The only possible
change to $H$ is to add $2M f$. It is impossible
by~\eqref{eq:pairouterlambda} for $H$ since
$i+g/2+M f$ has nonpositive simple pairings.

We have proved that the only possible exception uses
\[
      F=\{g,j\},\quad H=i+r,\quad
       A=B=C=1/2,\qquad D',M\ge\sqrt3/2 .
\]
Here both $gH=i+r+g$ and $jH=i+r+j$ are inversions.
A further effective move makes the root dominate
$i+r+g+j$ with difference supported in $F$, which
is impossible. The stabilizer of $H$ in $W_F$ is
trivial. Thus the only full-support words for this
pair are $gj,jg$, each with just one such pair.
For any pair not using $r$ we can apply
Lemma~\ref{lem:pairtail} on the path $f,i,g,j$.
Its additional root $H'=f+2Mi$ is impossible here,
since the inversions $jH,gH'$ would have pairing
$-M-2MD'<-1$.

Write $Y_0$ for the prefix of $y$ on $i,g,j$.
It starts with $i$ and has length at most two.
Indeed the next letter can only be $g$ and the third
could only be $j$. But $igj$ gives the inversion
$j+2D'(g+i)$ whose pairing with $jH$ is
$1/2-2(D')^2\le-1$. All four weights on the cycle
are equal, say to $l$. For $gj,jg$ the degree
bound of~\eqref{eq:path3transfer} is therefore at
most $3l$, allowing the extra pair of weight $l$.
By Corollary~\ref{lem:gramsuffix}, $U=w_F$.
The leading lift in Lemma~\ref{lem:cyclelift}
is $v^{L(w_F)}C_{w_F}$, using the longest-element
formula. Its coefficient at either word has degree
$2l$, giving total at most $5l<L(w_F)$.
All other full-support indices have their common
pairs confined to $i,g,j$, so~\eqref{eq:path3six}
bounds the total by $L(w_F)$ there as well.
This contradicts $N>f(x)\ge L(w_F)$.

If there is no exception all pairs lie on the path
$f,i,g,j$, contradicting Lemma~\ref{lem:pairpath}.
This proves the first assertion. If $A=B=1/2$, the
nonspherical path $f,i,r,j$ gives $M\ge\sqrt3/2$
and~\eqref{eq:leafopposite} gives $D'\ge\sqrt3/2$.
Then the path $f,i,g,j$ has no spherical consecutive
triple. This proves the last assertion.
\end{proof}

\begin{example}\label{ex:squareleaffour}
Give $r,i,g,j,r$ respectively the edge labels
$3,5,4,4$ and give $if$ label six. The spherical
triple $\{i,r,j\}$ has type $B_3$. The four vertices
$f,i,g,j$ have neither consecutive triple spherical,
so the lemma rules out this last vertex. The opposite
vertex $g$ is excluded by its two incident labels.
Thus the factor formula on proper parabolics suffices
even though the cycle has a spherical triple centred
at a vertex of valency two.
\end{example}

\subsection{Removing a light descent}
\label{sub:gramshift}

We give a refinement of the descent comparison that uses
only two simple generators. Work in the intrinsic quotient
of $\HH_D$ by the canonical ideal of values greater than
$N$ as in Lemma~\ref{lem:gramexclude}, allowing the fraction
field and using degree at infinity. Assume the intrinsic
properties P1, P4, P8 and P12 on this parabolic and its
standard subparabolics, and
write $h_U$ for the surviving standard lift of
$T_{U^{-1}}T_U$, with $\ba_D(U)<N$. As in that lemma
$\deg h_U<N$. For $s,t\in D$ of weights $a<b$,
respectively, put $d=b-a$ and
\[
  \epsilon_R(w)={\bf1}_{\,t\notin\mathcal R(w),\
                                  t\in\mathcal R(ws)},
        \qquad \epsilon_L(w)=\epsilon_R(w^{-1}).
\]
A nonzero right indicator requires $s\in\mathcal R(w)$.
Indeed otherwise $w$ would be minimal on the right
for the pair.

\begin{lemma}\label{lem:gramshift}
For every surviving $w$, its coefficient in $h_U$
has degree strictly less than $N-d$ if either
$\epsilon_L(w)$ or $\epsilon_R(w)$ differs from
$\epsilon_R(U)$. If both differ, the bound is at most
$N-2d$. If
\[
          \epsilon_L(w)=\epsilon_R(w)=\epsilon_R(U)=1 ,
\]
then $sws$ has length $\ell(w)-2$ and
\[
          \deg\big([T_w]h_U-[T_{sws}]h_{Us}\big)<N-d .
\]
\end{lemma}
\begin{proof}
Write $O(-q)$ for coefficients or matrices of degree
at most $-q$. In the ordinary standard basis let
$D_k$ be the diagonal right descent indicator at $k$
and $S_k$ the permutation by right multiplication by
$k$, acting on row vectors. Put
\[
 e=\frac{T_t+v^{-b}}{v^b+v^{-b}},\qquad
 B=(1-e)T_s e,\qquad P=B B^* ,
\]
where $*$ is linear and sends $T_w$ to $T_{w^{-1}}$.
Right multiplication by $e$ has matrix $D_t+O(-b)$,
and that by $T_s$ has matrix $S_s+(v^a-v^{-a})D_s$.
As the diagonal part vanishes between $1-D_t$ and
$D_t$, right multiplication by $B$ has matrix
\[
                    (1-D_t) S_s D_t+O(-d).
\]
It sends the indicated inputs to $T_{ws}$ and the
others to zero up to this error. The matrix for $B^*$
is the transpose by standard orthogonality. Thus $P$
acts by the diagonal indicator $\epsilon_R$ up to
$O(-d)$. The formulas for right multiplication by $B,P$
pass to the surviving standard basis with the same
error bounds. Indeed every standard image has degree
at most zero, and the forward moves of $B$ always
survive if the input does since they strip a descent.
The analogous left formulas use $B^*,P$.

For $A=P-\epsilon_R(U)$ we have $\deg T_U A\le-d$.
Consequently the images of $A h_U,h_U A$ have
degree below $N-d$ and that of $A h_U A$ has degree
at most $N-2d$. Indeed all standard products in the
quotient have degree at most $N$, strictly below
$N$ when one input is $U$ or its inverse, by P4
and P8. Comparing with the two diagonal indicators
proves the first assertion. For the second, replacing
the two multiplication operators by their diagonal
parts in $A h_U A$ costs degree below $N-2d$.
For each single error use the bound below $N-d$ on
the other operation, and for the double error use
$\deg h_U<N$.

For the last assertion $T_U B=T_{Us}+O(-d)$
and $\ba_D(Us)\le\ba_D(U)<N$, so the image of
$B^* h_U B$ agrees with $h_{Us}$ up to degree
strictly below $N-d$. Left multiplication of a group
element by $s$ preserves its right descent indicator
at $t$, since a change would require it to carry
$\alpha_t$ to $\pm\alpha_s$, contradicting the
different weights. Thus $\epsilon_R(sw)=\epsilon_R(w)$,
by applying this observation to $w$ and $ws$.
The leading matrix for the two operations therefore
takes $T_w$ to $T_{sws}$ and strips two letters.
No other basis vector can have the same leading image.
Since $\deg h_U<N$, this proves the claimed estimate.
\end{proof}

In using the lemma, an indicator can also be the
ordinary descent indicator at a letter $k$, with
the gap $d$ replaced by $L(k)$. Use the self-adjoint
operator $e_k=(T_k+v^{-L(k)})/(v^{L(k)}+v^{-L(k)})$
in place of $P$ in its proof. In particular, two
discrepancies on opposite sides, of gaps $d_1,d_2$,
give a bound of $N-d_1-d_2$, even for different
indicators. We need three refinements.

\begin{lemma}\label{lem:gramshiftmixed}
Use the assumptions and notation of Lemma~\ref{lem:gramshift}.
\begin{enumerate}
\item If $s,t\notin\mathcal R(U)$ and both
$\epsilon_L(w),\epsilon_R(w)$ are one, then
$\deg[T_w]h_U<N-2d$.
\item Suppose $k$ commutes with $s,t$, its weight
$l$ differs from both $a,b$, $k\notin\mathcal R(U)$,
$k\in\mathcal L(w)$ and
$\epsilon_L(w)=\epsilon_R(w)=\epsilon_R(U)=1$.
Then
\[
          \deg\big([T_w]h_U-[T_{sws}]h_{Us}\big)
                                      \le N-d-L(k).
\]
\item Let $i,j$ commute with each other, let
$L(i)=L(j)=a_0$ and let $L(t)\ge3a_0$.
Suppose $i,j\in\mathcal R(U)$ and
$\deg[T_w]h_U\ge N-a_0$. Write $K=\{i,j\}$,
$d_A=\prod_{k\in A}k$ for $A\subseteq K$ and put
\[
     q(z)=\sum_{A\subseteq K}(-1)^{|A|}
                         {\bf1}_{\,t\in\mathcal R(z d_A)}.
\]
Suppose $q(w)=q(w^{-1})=1$, and $w=d_K\cdot w_0\cdot d_K$
is reduced. Then $t\in\mathcal R(U d_K)$ and
\[
                    \deg[T_{w_0}]h_{U d_K}\ge N-a_0 .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), $T_U B=O(-b)$. In fact in the expansion of
$T_U(1-e)T_s e$ the terms $T_{Us}e$ and $T_{Uts}e$
before their scalar coefficients have degrees at most
$-b,0$, respectively, by parabolic minimality.
The coefficient of the latter has degree $-b$.
Consequently $\deg T_U P\le-b$. Use the two-sided
argument with $A=P$ in the lemma. Its main term has
degree at most $N-2b$, and the errors have degree
strictly below $N-2d$.

For (2) put $l=L(k)$. The ordinary standard expansion of
$T_U B-T_{Us}$ is supported in $U W_{\{s,t\}}$.
Every element there lacks the right descent $k$.
Therefore
\[
       (T_U B-T_{Us}) e_k=O(-d-l),\qquad
                        T_{Us}e_k=O(-l).
\]
It follows by the degree bound on standard products
that $e_k(B^*h_U B-h_{Us})$ has degree at most
$N-d-l$. Indeed expand the difference
as a sum of two standard products using the displayed bounds
and $T_U B=T_{Us}+O(-d)$. Thus the coefficients at any
left descent $k$ of $B^*h_U B-h_{Us}$ have degree at most
$N-d-l$, since this difference has degree less than $N-d$
and $e_k$ differs from the indicator by $O(-l)$.

In replacing the two $B$-operators on $h_U$ by their
leading shifts, the error at a target with left descent
$k$ has degree below $N-d-l$. Indeed the ordinary
error on any input is $O(-d)$ and has the same left
descent status at $k$ as that input. For multiplication
on the left use commutation with $s,t$. On the right
use the different weights as in Lemma~\ref{lem:gramshift}.
Inputs with this descent already have coefficient
of degree less than $N-l$. For inputs without it,
passage to the quotient costs at least $l$ at the
target, since for such an ordinary index $z$ the
element $e_k T_z$ has degree at most $-l$, and $e_k$
has the diagonal approximation in the quotient.
All nonzero leading shifts of surviving inputs
survive. Since $sws$ has the required descent, this
proves (2).

For (3) use the commutator $[A,B]=AB-BA$ and put
\[
           H=e_i e_j[T_i,[T_j,e_t]] .
\]
Right multiplication by $H$ takes
\[
 T_z\ \longmapsto\
 {\bf1}_{\,K\subseteq\mathcal R(z)}q(z)T_{z d_K}
                                      +O(-a_0).
\]
Indeed replacing $e_t$ by its diagonal costs
$O(2a_0-L(t))$. In the double commutator each $T_i,T_j$
can then be replaced by its permutation matrix, since
the two different letters commute and each permutation
preserves the other descent. This gives $q(z)$ by
expansion. The first two projections cost $O(-a_0)$.
The formula passes to the quotient, since the leading
moves strip two descents. The left version uses $H^*$.

Now $K\subseteq\mathcal R(U)$ by the ordinary descent
comparison at $w$. In $H^*h_U H$ the coefficient at
$w_0$ agrees with that at $w$ in $h_U$ modulo degree
strictly below $N-a_0$. In fact both shifts there have
coefficient one. The second shift still has the indicated
$q$ since left multiplication by $i,j$ preserves the
right descent at $t$, and the remaining end is reduced.
No other index can give this leading output.
On the other hand $T_U H=q(U)T_{U d_K}+O(-a_0)$.
As in Lemma~\ref{lem:gramshift}, the product agrees
with $q(U)^2 h_{U d_K}$ modulo degree below $N-a_0$.
Thus $q(U)\ne0$, and $t$ is a right descent of some
$U d_A$. It stays a descent on stripping the remaining
letters of $K$. Indeed stripping one of two simultaneous
descents preserves the other, by the dihedral longest
suffix. This proves (3).
\end{proof}

\begin{lemma}\label{lem:shifttrace}
Assume P1 as well. To exclude
$\deg[T_w]h_U\ge N-l$ for $l>0$, it suffices that
for every $z\in W_D$ one has, with $E=\ba_D(z)$,
\[
 E+\deg[T_w]C_z\le\max(H,E-l),\qquad H<N-l.
\]
In particular $\deg[T_w]h_U\le L(w)$.
\end{lemma}

\begin{proof}
Expand the surviving standard lift in the full canonical
basis. The coefficients have degree less than $N$.
At $E\le N$ they are the ordinary canonical coefficients
of $T_{U^{-1}}T_U$, hence have degree at most $E$.
This proves the test. For the last claim use
$E+\deg[T_w]C_z\le L(w)$ by the trace bound of
Lemma~\ref{lem:cycletrace} and the same expansion.
\end{proof}

\begin{lemma}\leavevmode\label{lem:shiftabsent}
Let $s,t$ be distinct members of $D$ of arbitrary
positive weights. If $s,t\notin\mathcal R(U)$ and
a surviving $w$ has $s\in\mathcal R(w)$ and
$t\in\mathcal R(ws)$, then
\[
                    \deg[T_w]h_U<N-L(t).
\]
The corresponding left assertion holds with the
same right descents of $U$.
\end{lemma}

\begin{proof}
Put $b=L(t)$. The product $h_U T_s$ in the quotient
is the image of $T_{U^{-1}}T_{Us}$. It has degree
less than $N$ since $\ba_D(U)<N$. Moreover $Us$ lacks
the right descent $t$, so right multiplication by
$e_t$ gives degree less than $N-b$ for this product.
Indeed $T_{Us}e_t$ has degree at most $-b$.
Thus its coordinate at the surviving index $ws$ has
degree less than $N-b$ by the diagonal approximation.

Before projection the coefficient there is exactly
$[T_w]h_U$, since $ws$ lacks the descent $s$.
Every discarded output must arise from an ascent
$z\mapsto zs$ in the surviving standard lift, since
stripping a descent preserves survival. If $z$ has
the descent $t$, its coefficient has degree less than
$N-b$ by the ordinary comparison. Otherwise $z$
lacks both descents, so $zs$ lacks $t$. Then the
standard projection of $T_{zs}$ has coordinate of
degree at most $-b$ at $ws$, by applying $e_t$ as
above. This proves the estimate. Inversion proves
the left version.
\end{proof}

\subsection{The two neighbours on a four-cycle with a leaf}
\label{sub:leaflastpair}

Retain the notation of Lemma~\ref{lem:leafpath}. Let $x$
be a shortest counterexample in that lemma, with
$D=\{f,i,g,j\}$, $x=U\cdot y$ on $D$ and
$J=\mathcal R(U)$. Put
\[
 R=\{i,r,j\},\quad K=\{i,j\},\qquad
 a=L(r),\quad b=L(g),\quad c=L(f),\quad d=L(i),\quad e=L(j).
\]
One of $A,B$ is $1/2$, the other is $1/\sqrt2$
or $\cos(\pi/5)$. We have $m_{jg}\ge4$ and
$m_{if}\ge4$ except that $m_{if}=3$ is possible
for $m_{ri}=5$. These bounds follow from
\eqref{eq:leafopposite} and the nonspherical path
$f,i,r,j$. By Lemma~\ref{lem:leafpath}, $m_{ig}=3$ and $m_{if}\ge4$
except possibly when
\begin{equation}\label{eq:leafexception}
       m_{ri}=5,\quad m_{if}=3,\quad m_{ig}\in\{3,4,5\}.
\end{equation}
Indeed otherwise both consecutive triples on $D$
would be nonspherical.

\begin{lemma}\label{lem:leafmarked}
Some surviving index $w$ of full support on $D$ satisfies
\begin{equation}\label{eq:leafcandidate}
   w=d_P f g d_Q,\qquad P,Q\subseteq K,\qquad
   P\cup Q=K,\qquad \deg[T_w]h_U\ge N-a.
\end{equation}
Its descent sets in $K$ are $P,Q$ respectively.
Every member of $K$ of weight at least $a$ belongs
to $P\cap Q\cap J$. The root $ijr$ is inverted by
$y^{-1}$ and $ij y$ starts in $w_R$. Thus
\begin{equation}\label{eq:leaffloor}
 f(x)\ge
 \begin{cases}
      L(w_R),& K\subseteq J,\\
      6a-2h,& K\not\subseteq J ,
 \end{cases}
\end{equation}
where in the second case $R$ has type $B_3$ and
$h<a$ is the weight of the missing neighbour.
\end{lemma}

\begin{proof}
Lemmas~\ref{lem:gramtwoH} and~\ref{lem:gramtwounique}
and Proposition~\ref{prop:gramtwosplit} apply, allowing
interchange of $i,j$. Each full-support index with a
common pair has a single pair of weight $a$.
The surviving lift in Lemma~\ref{lem:gramexclude}
therefore gives such an index of coefficient degree
at least $N-a$. In particular $r,ir,jr$ are inversions.
No representative of a root in a pair can use $g$
since $R$ is not of type $A_3$.

We first exclude the remaining possible extra letter
$f$. If $A>1/2$, put
$\rho=r(ijr)=j+2Ai+4A^2r$ in root notation.
It is an inversion as it equals $ir+jr+(4A^2-2)r$.
But
\[
              (\rho,fir)=6A^2-1/2-8A^4-8A^2M^2\le-1 .
\]
For $m_{ri}=4$ use $M\ge1/\sqrt2$ and for $m_{ri}=5$
use $M\ge1/2$. Thus neither $fir$ nor $fijr$ can
be inverted. For $A=1/2$ use instead
$\rho=i+2Bj+4B^2r$. We have
\[
      (\rho,fir)=1/2-2M^2,\qquad
      (ijr,fir)=1-2B^2-2M^2\le-1 .
\]
If $fir$ is inverted then $m_{if}=4$ or $5$ and
$ijr$ is not inverted. The two representatives must
cover $i,j$ between them. Thus the possible words,
up to inversion, are
\[
                   i f g j,\qquad f i g j,\qquad f i f g j .
\]
The first is impossible at the chosen index by the
discrepancy of descent indicators at $i$. The other
two have a discrepancy at $j$, whence $e<a$ and
$m_{rj}=4$. Here $b=d=a$, since $m_{ig}=3$.

Write $y=r\cdot y'$. The inversion $jr$ implies
that $j y$ starts in $w_{\{j,r\}}$, so $y'$ starts
in $jr$. The inversion $fir$ gives $f\alpha_i$ in
$\operatorname{Inv}(y')$, so $f y'$ starts in
$w_{\{f,i\}}$. Since $f$ commutes with $j,r$, and
$j$ commutes with $i$, the product $f\cdot(j y')$
has all of $f,i,r$ as left descents. Put $M_0=\{f,i,r\}$.
If $f\in J$, the word $f y=r\cdot j\cdot(f j y')$
contains $w_{M_0}$. Thus $f(x)\ge L(w_{M_0})$,
which exceeds $L(w)+a\le3a+2c+e$ for either word,
contrary to Lemma~\ref{lem:shifttrace}. If $f\notin J$,
the left descent at $f$ forces $c<a$. Now $m_{if}=4$
and $j y'$ begins in $f w_{M_0}$, so $f(x)\ge6a-2c$
by Lemma~\ref{lem:cycleB}. For $f i f g j$ both
indicators at $f$ disagree with $J$, forcing $2c\le a$.
Then $L(w)+a<5a$, again too small. For $f i g j$
at most three letters can fold since $D$ is nonspherical.
Their weight is at most $2a+\max(c,e)<3a$.
The trace estimate in Lemma~\ref{lem:shifttrace}
therefore gives $N<4a$, also impossible.

We are left with representatives in $W_K$. Full
support forces the middle word $fg$. Each of $i,j$
is taken by $fg$ to a root with a positive $g$
coordinate. Thus the double coset decomposition
in~\eqref{eq:leafcandidate} is reduced and unique,
with the indicated descents in $K$. The ordinary
descent comparison gives the assertion for neighbours
of weight at least $a$. At least one such neighbour
occurs, so $P$ or $Q$ is all of $K$. This gives
the inversion $ijr$. The argument of
\eqref{eq:cyclefloor} now proves~\eqref{eq:leaffloor}.
\end{proof}

\subsection{Trace estimates on the complementary path}
\label{sub:leaftrace}

We give the estimates for $m_{ig}=3$ and $m_{if}\ge4$. Thus $b=d$,
$m_{if},m_{jg}\ge4$, $C=1/2$ and $M,D'\ge1/\sqrt2$.
A bound $H$ in the following lemma means that
\[
          E+\deg[T_w]C_z\le\max(H,E-a)
                \qquad(z\in W_D,\ E=\ba_D(z)).
\]
By Lemma~\ref{lem:shifttrace} a word as in
\eqref{eq:leafcandidate} therefore requires $N\le H+a$.

\begin{lemma}\label{lem:leaftrace}
Let $w=d_P f g d_Q$ as in~\eqref{eq:leafcandidate},
including the coefficient condition there.
\begin{enumerate}
\item If $e=a$ and $c\le d+a$, one can take $H=3d+5a$.
For $e=a$, $d<a$, $i\notin J$ and $m_{jg}\ge6$,
one can take $H=3a$.
\item If $d=a$, $e<a$, $j\notin J$ and $c\le2a-e$,
one can take $H=5a-2e$.
\item For the shorter word $w'=jfgj$ we may take
$H=c+2a$ if $e=a$, $d\le2a$, $c\ge d+a$ and
$m_{jg}\ge6$, without a coefficient condition.
\end{enumerate}
\end{lemma}

\begin{proof}
As in Lemma~\ref{lem:gramKtrace}, use the successive
standard product by $w$ in the trace of $C_{z^{-1}}T_w$.
Both middle letters act at commuting vertices. The
folded letters from $P$ are right descents immediately
before the middle block, and those from $Q$ are right
descents immediately after it. We first record two
restrictions.

If $f$ folds but $g$ does not, at most two letters
from $P,Q$ together fold. Otherwise one endpoint of
the step by $g$ has both $i,j$ as right descents.
Both endpoints have the descent $f$. Hence the
endpoint with the descent $g$ must be the other one,
since $D$ is nonspherical. At this endpoint let $k$
be the folded letter of $K$, and $l$ the other one.
There are simultaneous inversions
\[
                         f,\quad k,\quad g\alpha_l
\]
for the inverse of the current index. Their pairings
off the diagonal are $0,-M,-D'$ in some order.
This is impossible since $M^2+(D')^2\ge1$.
Indeed the vector
\[
                    V=i+g+M f+D'j
\]
has nonpositive pairings with all simple roots.
If $k=j$, this is the sum of $g\alpha_i$, $M f$
and $D'j$. If $k=i$, the vector $gV=i+M f+D'g\alpha_j$
is a positive combination of the three inversions.
Both possibilities contradict the sign test of
Section~5.2 of~\cite{SeriesV}.

If $g$ folds but $f$ does not, three folds from
$P,Q$ require an endpoint with descents $i,j,g$,
so $m_{jg}\le5$. Moreover $j$ must occur in both
$P,Q$. In fact the endpoint with the additional
descent $f$ cannot have both $i,j$, and $j$ is a
descent at both endpoints since $f$ commutes with $j$.
Thus only $j$ can fold at the endpoint with descent $f$.
If both middle letters fold, at most one letter of $K$
can fold, possibly twice. In each argument we use the
fact that the descents of a group element form a
spherical subset.

Here are two estimates when the same leaf letter folds
on both sides of the two middle folds. Write $v_0$ for
the current index between the middle block and $d_Q$.
For two folds at $i$ use~\eqref{eq:gramKsub} with
$M_1=\{f,i,g\}$ and $v_0=p_0\cdot w_{M_1}$.
This is a spherical triple of type $B_3$ or $H_3$,
so $L(w_{M_1})\ge 6d+3c$. The gain before $d_Q$
is at most $c+2d$. Put $e'=e$ if $j\in Q$, and
$e'=0$ otherwise. In the sum of corrections the
tail degree after the cost is at most
\[
                    d+e'-\min(c,d).
\]
The part containing $C_{w_{M_1}}$ has degree at most
$d+e'$ before the earlier gain is included. Its
bound in the trace is at most $E+c+3d+e'-(6d+3c)$.
When $j$ is present only once one can take $e'=0$
here by choosing between $w$ and $w^{-1}$ before
starting the trace calculation.

For two folds at $j$ use $M_2=\{f,g,j\}$. The gain
before $d_Q$ is at most $c+d+e$, and $v_0$ has no
descent $i$. When $d\le a=e$ the correction at
$j$ costs $a$ and leaves neither $i$ nor $j$ as
a descent. The correction at $f$ leaves $j$ but
can introduce $i$. The correction at $g$ may also
leave both. We will use the more precise estimate
when the tail is just $j$. Then the three deletions
of $j,f,g$ give respective tail bounds $-a,a-c,a-d$
including their cost, and these also bound the
longer deletions by their maximum. This last
estimate does not require $d\le a$.

\smallskip
\noindent\emph{First bound in (1).}
Here $e=a$, $c\le d+a$. Except for simultaneous
folds at $f,g$ and twice at $i$, the total weight
is at most $3d+5a$. Indeed if $f$ does not fold
even the sum of all the remaining weights suffices.
If $f$ folds but $g$ does not, the same estimate uses
$c+2d+2a$. If both fold and $i$ folds at most once,
use $c+d+\max(d,2a)$. For the excluded pattern
apply the estimate at $M_1$. Its corrections give
at most
\[
             c+3d+a-\min(c,d)\le3d+2a
\]
and the part containing $C_{w_{M_1}}$ gives at most
$E-a$ when $3d+2c\ge2a$. If $3d+2c<2a$ the raw
bound $c+3d$ already suffices, and no substitution
is needed.

\smallskip
\noindent\emph{Second bound in (1).}
Since $i\notin J$ we have $c<a$. To see this, orient
$w$ with $i\in Q$. Then $f$ is not a right descent of
$w$, but is one of $wi$, since $f$ commutes with $g,j$.
If $f\in J$ use the discrepancy at $f$ and otherwise
use Lemma~\ref{lem:shiftabsent} on $i,f$.
Also, if $i$ occurs twice we have $2d\le a$ by the
two discrepancies at $i$.

When neither middle letter folds, the leaf gain is
at most $3a$, allowing $i$ twice only if $2d\le a$.
When just one folds, at most two leaf letters fold
by the two restrictions above, since $m_{jg}\ge6$.
If both fold, their sum is $c+d<2a$ and even two
additional folds at $i$ are allowed by $2d\le a$.
Only two folds at $j$ remain. At $M_2$ we have
$L(w_{M_2})\ge c+3(a+d)$. The part with the longest
canonical element has bound at most
\[
          E+c+d+a+d+a-(c+3(a+d))\le E-a .
\]
If the tail includes $i$, orient with $i$ before
the middle block when it occurs only once. Thus for
a tail containing both letters we have $2d\le a$.
Deletion of $j$ gives the bound $c+d$. Deletion of
$g$ costs $d$ and gives at most $c+d+2a$ if both
tail letters fold. In fact $v_0 g$ cannot have both
$i,j$ as right descents: it still has the descent
$f$, and at $v_0$ the simultaneous inversions
$f,j,g\alpha_i$ would have the forbidden pairings
already used above. Deletion of $f$ gives at most
$2d+2a$ if $i$ is in the tail, and $d+2a$
otherwise. A deletion of at least two letters costs
at least the sum of the two smallest weights in a
reduced word of length two on $M_2$, hence at least
$c+d$ here. These bounds give at most $3a$ in
all cases.

\smallskip
\noindent\emph{Bound (2).}
Here $d=a$, and $2e\le a$ whenever $j$ occurs twice.
Without a fold at $f$ the gain is at most $3a$ unless
$g$ and three leaf letters fold. In that case $j$ must
occur twice, and the gain is at most $2a+2e\le3a$.
With a fold at $f$ but none at $g$ the gain is at most
$c+2a\le4a-e$. The latter bound also works if both
middle letters fold, except possibly for two folds
at $i$, since a double fold at $j$ costs at most $a$
in total leaf weight. For two folds at $i$ use $M_1$.
The part with the longest canonical element has bound
at most $E-a$. For the corrections, if $j$ occurs
only once we may take $e'=0$, obtaining
\[
              c+3a-\min(c,a)\le\max(3a,4a-e).
\]
If $j$ occurs twice add $e$, using $2e\le a$.
All these bounds are at most $5a-2e$.

\smallskip
\noindent\emph{Bound (3).}
If $f$ does not fold use $d+2a$.
If $g$ does not fold use $c+2a$.
If both fold but $j$ does not, use $c+d$.
Otherwise the current index has all three descents
in $M_2$. Before the last $j$ the gain is at most
$c+d+a$. The bounds $-a,a-c,a-d$ above for the
corrections give at most $c+2a$ in all, and
$L(w_{M_2})\ge c+3(a+d)$ gives at most $E-a$
for the part with $C_{w_{M_2}}$. This proves the lemma.
\end{proof}

\subsection{The last degree comparison for the cycle with a leaf}
\label{sub:leafend}

\begin{proposition}\label{prop:leafend}
Let the diagram be a four-cycle with one leaf, with
all edge labels finite and no spherical four-set.
At any positive integral weight at which the finite
factor formula holds on proper standard parabolics,
it holds on the whole group, with P1--P15.
\end{proposition}

\begin{proof}
For a shortest counterexample at a step $N$, choose
$r$ by Proposition~\ref{prop:leaflast}. Apply
Lemmas~\ref{lem:leafpath} and~\ref{lem:leafmarked}.
Continue with the word $w$ of~\eqref{eq:leafcandidate}.

First suppose~\eqref{eq:leafexception} holds.
Then $c=d=e=a$, $P=Q=K\subseteq J$ and $N>15a$.
Lemma~\ref{lem:shifttrace} gives $N\le b+6a$.
Thus $b>9a$. Apply Lemma~\ref{lem:gramshiftmixed}(3)
with $t=g$. The right descent $g$ is available only
on removing both letters of $K$ from the end of $w$.
Indeed $g$ joins both, and in $ijfg$ the right descent
$g$ is lost on appending either neighbour: the suffix
on this neighbour and $g$ has length at most three
and both labels at $g$ are even, at least four.
Equivalently evaluate the root $w d_A\alpha_g$ for
$A\subsetneq K$, whose $g$ coordinate is positive
since it equals $-1+4\sum_{k\in K\setminus A}c_{kg}^2$.
Thus $q(w)=q(w^{-1})=1$. We obtain
\[
              \deg[T_{fg}]h_{Uij}\ge N-a .
\]
The ordinary descent comparison at $f,g$ gives
$U=U_0\cdot fg\cdot ij$.
But $ij y$ starts in $w_R$, hence in $r$.
This gives the commuting factor $fgr$ of value
$b+2a$ in $x$, whereas $N\le b+2a$ by
Lemma~\ref{lem:shifttrace}.

Henceforth $b=d$. Suppose $K\subseteq J$.
If $m_{ri}=3$ we have $d=a$ and $m_{rj}\in\{4,5\}$.
The inequalities
\[
             L(w_R)<N\le L(w)+a\le c+4a+2e
\]
force $c>d+a$. If $m_{ri}>3$ then $e=a$ and
$L(w_R)=6a+3d$ or $15a$ with $d=a$ in the latter case.
Lemma~\ref{lem:leaftrace}(1) again forces $c>d+a$.

Use Lemma~\ref{lem:gramshift} with $s=i,t=f$.
On either side containing $i$, removing it uncovers
the descent $f$ as $f$ commutes with $g,j$.
On a side lacking $i$ the descent $f$ is already
present. Thus both sides must contain $i$ and
\[
      U=U_1\cdot f\cdot ij,\qquad
      \deg[T_{iwi}]h_{Ui}\ge N-a .
\]
Indeed $Ui$ ends in both $f,j$. Since $ij y$ begins
in $w_R$, it can begin in $w_{\{r,j\}}$.
Consequently
\begin{equation}\label{eq:leaffprefix}
                f(x)\ge c+L(w_{\{r,j\}}).
\end{equation}
If $m_{ri}=3$, this contradicts
$N\le L(iwi)+a\le c+2a+2e$.
Otherwise $e=a$, $m_{jg}\ge6$ and $iwi=jfgj$.
For $d\le2a$ use Lemma~\ref{lem:leaftrace}(3) to get
$N\le c+3a$, contradicting~\eqref{eq:leaffprefix}.
For $d>2a$ use a second shift with $s=j,t=g$,
now on the index $jfgj$ and the square at $Ui$.
It gives $\deg[T_{fg}]h_{Uij}\ge N-a$.
Both $f,g$ have weight greater than $a$, so the
commuting factor $fgr$ gives a contradiction as before.

Finally suppose $K\not\subseteq J$. If $i\notin J$,
we have $d<a=e$ and $m_{jg}\ge6$.
Lemma~\ref{lem:leaftrace}(1) gives $N\le4a$,
contrary to~\eqref{eq:leaffloor}. If $j\notin J$
we have $e<a=d$ and $N>6a-2e$.
By Lemma~\ref{lem:leaftrace}(2), $c>2a-e$.
Use $s=i,t=f$ again and put $\delta=c-a>a-e$.
Both sides of $w$ have the shift indicator one.
If $U$ lacks that indicator, use the shift discrepancy
on one side and the ordinary discrepancy at $j$ on
the opposite side, choosing a side on which $j$ occurs.
This gives at most $N-\delta-e<N-a$.
Otherwise Lemma~\ref{lem:gramshiftmixed}(2), inverting
$w$ if necessary, gives
\[
                   \deg[T_{iwi}]h_{Ui}\ge N-a.
\]
Here $j$ commutes with $i,f$, and has weight strictly
smaller than both. A single occurrence of $j$ would
give different descent indicators at $g$ in $iwi$,
which has the form $jfg$ or $fgj$. Thus $iwi=jfgj$.
The ordinary descent comparison forces $g$ absent
from $\mathcal R(Ui)$, and $j$ is absent since it
commutes with $i$. Apply Lemma~\ref{lem:shiftabsent}
with $s=j,t=g$, a final contradiction. The assertion
follows as in Theorem~\ref{th:gramfive}.
\end{proof}

\subsection{A consecutive spherical triple in a five-cycle}
\label{sub:gramP5prefix}

Throughout this subsection assume a five-cycle with finite
edge labels, no spherical four-set, and the integral properties
and finite factor formula on all proper parabolics at the
positive integral weight in question. Call a vertex eligible
if the consecutive triple centred there is spherical.
The last new vertex of a shortest counterexample is eligible
by Proposition~\ref{prop:laststar}.

\begin{lemma}\label{lem:gramP5prefix}
If $x$ is a shortest counterexample, some expression of
$x$ has a prefix with four-letter support $D$ such that
the path on $D$ contains a spherical consecutive triple.
\end{lemma}
\begin{proof}
Suppose otherwise. In every order of
Lemma~\ref{lem:gramorder} the first four vertices form
a path without a spherical consecutive triple. All its
initial sets are therefore connected, as no later vertex
of the path could join two earlier components. In particular
$x$ cannot start in commuting letters. Also, for each such
order, every eligible vertex distinct from the last vertex
must be adjacent to it.

Use the first edge $F=\{r,s\}$ and factor $x=U\cdot y$ on $F$.
List the vertices cyclically as $r,s,t,k,l$. As in
Proposition~\ref{prop:pairpentagon}, $k$ cannot be a left
descent of $y$. Each left descent $t$ or $l$ of $y$ gives
a connected three-letter prefix admitting a completion,
so the corresponding consecutive triple is nonspherical.
Use the notation of~\eqref{eq:pairouter}, with
$B_t=c_{st}$, $B_l=c_{rl}$, $C=c_{tk}$ and $G=c_{kl}$.

We first prove that $T_t,T_l$ cannot both be positive.
If neither endpoint of $F$ is eligible then
$B_t^2,B_l^2\ge\Delta$. The opposite-side estimate
of Theorem~\ref{th:paircomponents} leaves only
$B_t=B_l=1/2$, $A\ge\sqrt3/2$. At least one of $t,l$
is ineligible. Indeed if both were eligible, the last
new vertex in our order would have to be $k$, and one
of $m_{tk},m_{kl}$ would be three, the other at most
five. Together with $m_{st}=m_{lr}=3$ this gives a
spherical four-set. Thus $C+G\ge(1+\sqrt3)/2$, and
both cases $Q_k=0$ and $Q_k>0$ are excluded exactly
as in Proposition~\ref{prop:pairpentagon}.

Otherwise, say $r$ is eligible. The last vertex has
to be $l$, so $l$ is eligible and $s,t$ are not.
In particular $y$ has just the left descent $t$.
If $Q_k=0$ then $H_0$ is an inversion in the subsystem
on $F\cup\{t,l\}$ with both $t,l$ present. The parabolic
prefix of $y$ on this subsystem must contain both of
them. Thus a four-letter prefix of $x$ contains the
spherical consecutive triple $l,r,s$, a contradiction.

Suppose $Q_k>0$. We claim $B_lT_l<1$. Indeed
\[
             \Delta J=B_lT_l+AB_tT_t-v-Au,\qquad
             v+Au<1
\]
in the notation of~\eqref{eq:pairouter}. If $B_lT_l\ge1$,
then $J>AB_tT_t/\Delta$, and
$H_0+us+vr$ dominates
\[
        T_t\big(t+(B_t/\Delta)s+(AB_t/\Delta)r\big)
\]
with difference supported off $t$. The displayed vector
has all simple pairings nonpositive since
$A^2+B_t^2\ge1$. This contradicts
\eqref{eq:pairouterlambda}, proving the claim.

The labels $m_{sr},m_{rl},m_{lk}$ are either
$p,3,q$ with $p,q\in\{4,5\}$, or $3,5,3$, by
eligibility and the absence of spherical four-sets.
Since $Z\ge C+G$ and $T_t,T_l\ge1$, we have
\[
 E\ge B_t^2+\Delta(C+G)
       +T_l\big(2AB_tB_l-(\Delta-B_l^2)T_l\big).
\]
For $p=4,5$ we have $B_t\ge1/\sqrt2$,
$G\ge1/\sqrt2$ and $T_l<2$.
For $p=4$ the parenthesis is positive and the first
two terms exceed one. For $p=5$ the parenthesis is
greater than $1/4$, since $\Delta<3/8$, and the
first two terms exceed $3/4$. For $3,5,3$ use
$B_t\ge\sqrt3/2$, $\Delta=3/4$ and $B_lT_l<1$
to see again that $E>1$. The contradiction completes
the exclusion of two positive coordinates.

Thus only one outside neighbour occurs, say $t$, and
it is a left descent by~\eqref{eq:pairouterlambda}.
The path on $F\cup\{t\}$ is nonspherical. If $H$ also
uses $k$, its inversion gives a four-letter prefix
on $F\cup\{t,k\}$ as above. Hence $t$ is ineligible,
and Lemma~\ref{lem:pairtail} gives $m_{tk}\ge6$.
In this event a pair involving $l$ would give both
$t,l$ as left descents of $y$. Since they commute,
$k$ could then be last, contrary to $m_{tk}\ge6$.
We may therefore use Lemma~\ref{lem:pairpath} on
$F\cup\{t,k\}$. If no pair uses $k$, apply that
lemma to $F$ and the one or two neighbours that occur.
All its hypotheses have been checked, and the
contradiction proves the lemma.
\end{proof}

\subsection{The last vertex of a five-cycle}
\label{sub:gramP5single}

Choose the prefix in Lemma~\ref{lem:gramP5prefix} and
name the vertices cyclically $r,i,f,g,j$, with $r$
the remaining one. Thus $D=S\setminus\{r\}$.
The vertex $r$ is eligible. Use
\[
       K=\{i,j\},\qquad F=\{f,g\},\qquad R=K\cup\{r\},
       \qquad d_A=\prod_{k\in A} k\quad(A\subseteq K).
\]
We may take $m_{ri}=3$. In fact $m_{rj}=4$ or $5$,
since otherwise $m_{if},m_{jg}\ge6$ would preclude
a spherical consecutive triple on $D$.
Write $c=c_{rj}$, $d=c_{if}$, $e=c_{jg}$ and
$a=L(i)=L(r)$, $h=L(j)$. The rank bound gives
$m_{if}\ge4$ and $m_{jg}\ge4$ except that
$m_{jg}=3$ is allowed if $m_{rj}=5$. Thus
\begin{equation}\label{eq:gramP5inner}
 m_{fg}=3\quad\text{or}\quad
     m_{rj}=5,\quad m_{jg}=3,\quad m_{fg}\in\{4,5\}.
\end{equation}
Here we used the spherical consecutive triple in $D$.

\begin{lemma}\label{lem:gramP5single}
Write $x=U\cdot y$ on $D$ and $J=\mathcal R(U)$.
For each $w\in W_D$ of full support there is at most
one pair in $P(w,y)$ and its weight is $a$. One of
the following alternatives holds.
\begin{enumerate}
\item The root $ijr$ is inverted by $y^{-1}$. Every
full-support index giving a pair has the reduced form
\[
                w=d_A\,v\,d_B,\qquad
           A\cup B=K,\quad v\in W_F,\quad
                       \operatorname{supp}(v)=F .
\]
Here $i\in J$, and $j\in J$ if $h\ge a$.
The lower bounds~\eqref{eq:cyclefloor} apply.
\item The root $fir$ is inverted by $y^{-1}$,
$m_{rj}=4$, $m_{if}=4$ or $5$, $m_{fg}=3$, $h<a$,
and $i\notin J$. Every full-support index giving
a pair has, up to inversion, one of the reduced forms
\[
               i\,v\,j,\qquad f\,i\,v\,j
                    \qquad(v\in W_F,\ g\in\operatorname{supp}(v)).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Use the root notation and representatives in
Proposition~\ref{prop:gramtwosplit}. The existence of a
pair for some full-support index follows from
Lemma~\ref{lem:gramcut}. Thus $r,ir,jr$ are inversions,
and so is the root
\[
        \rho=r(ijr)=i+2c j+4c^2 r
                      =ir+jr+(4c^2-2)r .
\]
We have
\[
      (\rho,gjr)=6c^2-1/2-8c^4-8c^2e^2\le-1 .
\]
For $c=1/\sqrt2$ use $e\ge1/\sqrt2$ and for
$c=\cos(\pi/5)$ use $e\ge1/2$.
Consequently $gjr$ cannot be inverted. The same
excludes $gijr$ since it dominates $gjr$ with
difference supported on $D$. The pairings
\[
      (fir,ijr)=1-2c^2-2d^2\le-1,\qquad
      (\rho,fir)=1/2-2d^2
\]
show that $fir$ and $ijr$ cannot both be inverted,
that $fijr$ is impossible, and that $fir$ requires
$m_{if}\in\{4,5\}$.

If $fir$ is absent, every pair gives
$w=d_A v d_B$ with $v\in W_F$ containing both
letters by full support. This expression is reduced
and unique by parabolic double coset factorization,
since $K\cap vKv^{-1}=\varnothing$. Indeed $v$ takes
each simple root in $K$ to a root with a positive
coordinate in $F$. The two descent sets in $K$ are
$A,B$. Therefore the pair is unique, and the argument
of Proposition~\ref{prop:cyclestep} gives $i\in J$,
$j\in J$ for $h\ge a$, inversion of $ijr$ and
the stated lower bounds.

Otherwise $ijr$ is absent, and the two representatives
must cover $i,j$ between them. This gives the two forms
in the second alternative, initially as group products.
In the indicated orientation $j$ is a right descent
but not a left descent in both forms. Indeed $v$ uses
$g$, so $w^{-1}\alpha_j$ has a positive $g$ coordinate.
In the first form $i$ is a left descent. In the
second it is not, since $i f\alpha_i$ has $i$
coordinate $4d^2-1>0$, unchanged by $jv^{-1}$.
This distinguishes all possible pairs. The expressions
can therefore be taken reduced by
Proposition~\ref{prop:gramtwosplit}.

Apply the descent comparison in the proof of
\cite[Lemma~5.6]{SeriesV}. At every full-support index
the gain is at most $a$. Thus some such index with
a pair has both descent indicators at $i$ equal
to the indicator for $J$. This excludes the first
form, since its middle word uses both letters and
its only right descent in $K$ is $j$. The second
form requires $i\notin J$ and $h<a$.
In particular $m_{rj}=4$, so~\eqref{eq:gramP5inner}
gives $m_{fg}=3$.
\end{proof}

\begin{proposition}\label{prop:gramP5equal}
On a five-cycle with finite edge labels and no spherical
four-set, the finite factor formula and P1--P15 hold
at equal positive weights if the finite factor formula
holds on all proper parabolics.
\end{proposition}
\begin{proof}
As in Theorem~\ref{th:gramfive} the proper parabolics
satisfy the integral properties. Use the common weight
as unit and suppose there is a shortest counterexample.
Lemmas~\ref{lem:gramP5prefix} and~\ref{lem:gramP5single}
give $N>9$ by~\eqref{eq:cyclefloor}. In
Lemma~\ref{lem:cyclelift} every possible index $w$
has length at most $4+m_{fg}\le9$.
Use the trace estimate of Lemma~\ref{lem:cycletrace}
on $C_{z^{-1}}T_w$. At most eight letters can fold,
since a fold at every letter would give all of $D$
as simultaneous descents. Thus
\[
                   N\le\ba_D(z)+\deg[T_w]C_z+1\le9 ,
\]
a contradiction. Conclude by Theorem~\ref{th:gramtest}
and the proof of Theorem~\ref{th:gramfive}.
\end{proof}

\begin{lemma}\label{lem:gramP5heavy}
Keep the notation of Lemma~\ref{lem:gramP5single}.
In the first alternative, if
\[
               L(f),L(g)\ \ge\ a+\max(a,h),
\]
there is no shortest counterexample.
\end{lemma}
\begin{proof}
Use the surviving standard lift $h_U$ as in
Lemma~\ref{lem:gramexclude} and choose a full-support
$w=d_A v d_B$ with a common pair and
$\deg[T_w]h_U\ge N-a$. Thus $i\in A\cap B$,
and $i\in\mathcal R(U)$. The middle word $v$
lies on $F$ of type $A_2$ by~\eqref{eq:gramP5inner}.
In fact the other case would give $L(g)=a$.

Apply Lemma~\ref{lem:gramshift} with $(s,t)=(i,f)$.
The two indicators of $w$ are precisely the left
and right descent indicators of $v$ at $f$.
Indeed $f$ is not a descent on either side of $w$,
since the right $i$ in $w\alpha_f$ gives
$i$ coordinate $2c_{if}>1$, unchanged by the
middle word and the possible left $j$. Thus the
positive root before the last reflection by $i$
cannot be $\alpha_i$. Apply inversion on the other
side. On stripping the right $i$, the
remaining right $j$, if present, commutes with $f$,
and $d_A$ is minimal on the right for $F$.
This proves the indicator assertion.

The two indicators must agree, forcing $v=w_F$.
They are both one, so $Ui$ has right descent $f$ and
\[
     \deg[T_{d_{A\setminus\{i\}} w_F d_{B\setminus\{i\}}}]
             h_{Ui}\ge N-a.
\]
The same comparison at $(j,g)$ forces $j$ in both
end blocks and both indicators equal to one.
Indeed if just one block contains $j$, the opposite
side has no $j$ descent, while the side with $j$
has no $g$ descent and acquires one upon stripping
$j$. At this side the assertion is immediate if
there is no opposite $j$, and otherwise follows by
the same root argument as at $i$.
We obtain $j\in\mathcal R(Ui)$,
$g\in\mathcal R(Uij)$ and
\[
                     \deg[T_{w_F}]h_{Uij}\ge N-a.
\]
Also $f\in\mathcal R(Uij)$ since $f,j$ commute.
Consequently $U$ ends in $w_F ij$, and $ij y$
starts in $r$. Thus $f(x)\ge L(w_F)+a$.

On the other hand every coefficient $[T_v]h_V$
has degree at most $L(v)$ for $\ba_D(V)<N$.
Indeed this holds in the ordinary square by taking
the trace after multiplication by $T_{v^{-1}}$,
or by the standard multiplication rule. In passing
to the surviving standard lift, a discarded canonical
term $C_z$ has coefficient of degree below $\ba_D(z)$,
and $\ba_D(z)+\deg[T_v]C_z\le L(v)$ by the trace
argument of Lemma~\ref{lem:cycletrace}. This gives
$N\le L(w_F)+a$, the required contradiction.
\end{proof}

\subsection{A short middle word}
\label{sub:gramP5bound}

\begin{lemma}\label{lem:gramP5bound}
Let $M$ be a three-vertex path $p,s,t$ with
$m_{ps}\ge4$, $m_{st}=3$, and put
$c=L(p)$, $b=L(s)=L(t)$, $q=\max(b,c)$.
Let $V\in W_{\{s,t\}}$ have full support there, and
write $w=p V p$. For $u\in W_M$ with $p$ a descent
on both sides, one has
\[
  \deg[T_w] C_u>-\min(b,c)
       \quad\Longrightarrow\quad
       \ba_M(u)+\deg[T_w] C_u\le 3q .
\]
\end{lemma}
\begin{proof}
For $m_{ps}\ge6$ the argument of
Lemma~\ref{lem:cycletrace} applies directly, with
middle letter $s$ and commuting ends $p,t$.
Indeed $sts=tst$ and $p$ commutes with $t$.
For $m_{ps}=5$ the weights agree and the hypothesis
forces $u=w$. At equal weights each $w$ has value
at most $3b$. Up to inversion the words are
$pstp$ and $pstsp$. For the first, stripping the
initial $p$ gives the new left descent $s$ and
the remaining length is three. For the second
strip both outer letters, using the new descents
at $s$ on their respective sides. At each step
the return follows from~\eqref{eq:covercoef}.

Suppose $m_{ps}=4$. By the eigenrelations, each
descent of $u$ on either side must be a descent
of $w$ on that side. Up to simultaneous inversion the
subword criterion and these restrictions give
$u\in\{w,psptsp\}$, with two more possibilities
$ptspst$ and $w_M s$ when $w=pstsp$.
For instance, to obtain the list take the parabolic
prefix on $p,t$, which must be $p$ or $pt$, and
append the shortest representatives modulo this
pair, retaining the indicated right descents.
These representatives are obtained from the reduced
words of $pt w_M$ by taking prefixes, since
$pt$ times each is a prefix of $w_M$.

For $pstsp$ the coefficients at the two extra
indices have degree at most $-\min(b,c)$.
The first is $v^{-b}$ by the cover. For the last,
with $z=w_M s=p s p t s p s t$, the coefficient is
\[
       v^{-c-2b}+
 \begin{cases}
      v^{c-2b}+v^{-c},&c<b,\\
      v^{-c},&c=b,\\
      0,&c>b .
 \end{cases}
\]
For clarity, this follows from bar invariance on the
interval of length three. Its interior elements of
length six are $psptsp,pst sps,pts pst,spstsp$
and those of length seven are
$psptsps,pspstsp,psts pst,spts pst$.
Writing $P_x=[T_x]C_z$, start with $P_z=1$ and
take the negative part of
$\sum_{x<y\le z}\overline{P_y}[T_x]\overline{T_y}$
at each lower index, replacing a simple factor
$T_l$ by $T_l-(v^{L(l)}-v^{-L(l)})$ under the bar.

It remains to consider $u=w$ and $u=psptsp$ up to
inversion. At equal weights both have value at most
three in the common unit. For $w$ use the descent
steps above. For $psptsp$ remove the initial $p,s$
and then the final $p$, using successive new descents
and~\eqref{eq:covercoef}. Section~\ref{sub:dom} and
Theorem~4.5 of~\cite{SeriesII} give the bound $3q$ on their
values at all weights. Indeed in the variable $c/b$
the forms specializing to at most three at one
remain at most $3\max(1,c/b)$ on the adjacent
intervals, and the forms continuing across the
crossings at $1/2,2,3,5$ satisfy the same bound.
\end{proof}

\begin{lemma}\label{lem:gramP5projection}
In Lemma~\ref{lem:gramP5bound} let $M\subset D$ and
assume P1, P4, P8 and the finite factor formula on
both parabolics. Take $0<\eta\le\min(b,c)$.
\begin{enumerate}
\item If $p\in\mathcal R(V_0)$,
$\ba_D(V_0)<N$ and
$\deg[T_w]h_{V_0}\ge N-\eta$ in the notation of
Lemma~\ref{lem:gramshift}, then $N\le 3q+\eta$.
\item Suppose $l\in D\setminus M$ commutes with $p,s$
and is joined to $t$. Let $z\in W_D$ have $p,l$
as descents on both sides. For $w'=l^m w l^n$ with
$m,n\in\{0,1\}$ and $\deg[T_{w'}]C_z>-\eta$,
\[
        \ba_D(z)+\deg[T_{w'}]C_z\le 3q+(m+n)L(l).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Use the standard projection $\Pi_M$ of
Lemma~\ref{lem:gramcut}. Its proof gives
\[
          \deg[C_u]\Pi_M C_z\le\ba_M(u)-\ba_D(z).
\]
Indeed apply the functional $[C_u]\Pi_M$ to the
factorization in that proof. On each standard
product it has degree at most $\ba_M(u)$ by the
parabolic projection formula. The same triangular
induction gives the inequality.

For the first assertion the coefficients of
$\Pi_M h_{V_0}$ at $C_u$ have degree at most
$\ba_M(u)$ and strictly below $N$. The first bound
holds for the ordinary square by projection, and
for its discarded canonical terms by the inequality
just proved and the strict bound in
Lemma~\ref{lem:gramexclude}. If $p$ is absent from
either descent set of $u$, this coefficient has
degree below $N-c$. Indeed the standard coefficients
with this missing descent have that bound by the
descent comparison. Descending triangular elimination
preserves it, by the eigenrelation for columns having
the descent. Thus some $u$ with both descents at $p$
has $\deg[T_w]C_u>-\eta$ and
$N-\eta\le\ba_M(u)+\deg[T_w]C_u$. Use
Lemma~\ref{lem:gramP5bound}.

For the second assertion $\Pi_M C_z$ is an eigenvector
on both sides at $p$, so its canonical expansion uses
only indices with both descents at $p$.
For every $u$ containing $t$ we have
$\deg[C_u]\Pi_M C_z\le-2L(l)$. Indeed $l u l$ is
reduced, so $[T_u]C_z=v^{-2L(l)}[T_{l u l}]C_z$,
and triangular elimination uses only larger indices
still containing $t$. Also
$[T_{w'}]C_z=v^{(m+n)L(l)}[T_w]C_z$.
Consequently a contributing $u$ as in the statement
must satisfy $\deg[T_w]C_u>-\eta$. Apply the first
displayed estimate of this proof and
Lemma~\ref{lem:gramP5bound}.
\end{proof}

\begin{proposition}\label{prop:gramP5two}
In the first alternative of Lemma~\ref{lem:gramP5single}
with $m_{fg}=3$, a shortest counterexample cannot
have $j\in J$.
\end{proposition}
\begin{proof}
Suppose $j\in J$. Put $b=L(f)=L(g)$. Choose $w,z$
by Lemma~\ref{lem:cyclelift}. Thus
\[
 N>6a+3h,\qquad
 N\le \ba_D(z)+\deg[T_w]C_z+a,\qquad
                         \deg[T_w]C_z>-a .
\]
The lower bound uses~\eqref{eq:cyclefloor}, also
when $m_{rj}=5$ since then $h=a$. The ordinary
trace bound $\ba_D(z)+\deg[T_w]C_z\le L(w)$
gives $3b>3a+h$. Both descent sets of $z$ are $J$.
Hence $w=d_A v d_B$ has $i$ at both ends in the
commuting blocks, and $j$ at both if $h\ge a$,
by the eigenrelations.

If $h\ge a$, then $m_{jg}\ge4$. Indeed $m_{jg}=3$
would imply $m_{rj}=5$ and $b=h=a$, contrary to $3b>3a+h$.
Use Lemma~\ref{lem:gramP5projection}(2)
with $(p,s,t,l)=(j,g,f,i)$, $\eta=a$.
This gives $N\le3\max(b,h)+3a$, hence
$b>h+a$. Lemma~\ref{lem:gramP5heavy} applies.

Suppose $h<a$. Apply the same estimate with
$(p,s,t,l)=(i,f,g,j)$. Thus $N\le3b+2h+a$ and
\[
        3b>5a+h,\qquad b-h>a,\qquad 2(b-a)>a.
\]
Choose now an index $w$ in the surviving square $h_U$
with a common pair and coefficient of degree at
least $N-a$, by Lemma~\ref{lem:gramexclude}.
Again both end blocks contain $i$, and at least one
contains $j$. The indicators at $g$ on both sides
must agree, since $b>a$. At an end containing $j$
there is no descent at $g$, by the same argument
as in Lemma~\ref{lem:gramP5heavy}. At an end
without $j$ the descent at $g$ would be exactly that
of $v$ there. Thus each descent of $v$ at $g$
requires a $j$ in the corresponding end block.
The indicators of Lemma~\ref{lem:gramshift} at
$(s,t)=(j,g)$ therefore give exactly the descent
indicators of $v$ at $g$. They must agree, forcing
$v=w_F$ and both occurrences of $j$. The shift gives
\[
       g\in\mathcal R(Uj),\qquad
       \deg[T_{i w_F i}]h_{Uj}\ge N-a.
\]
Here $i\in\mathcal R(Uj)$ since $i,j$ commute.
Both indicators at $(i,f)$ are one on $i w_F i$.
The double mismatch estimate and $2(b-a)>a$ now
force $f\in\mathcal R(Uji)$. Since $g$ commutes
with $i$, $U$ ends in $w_F ij$. Hence
$N>3b+a$ from the prefix $r$ of $ij y$.
But Lemma~\ref{lem:gramP5projection}(1) on $i,f,g$
with $\eta=a$ gives $N\le3b+a$, a contradiction.
\end{proof}

\begin{proposition}\label{prop:gramP5H}
The first alternative of Lemma~\ref{lem:gramP5single}
is impossible when $m_{fg}\ne3$.
\end{proposition}
\begin{proof}
Here $m_{rj}=5$, $m_{jg}=3$, all weights but $b=L(f)$
are $a$, and $N>15a$. For $m_{fg}=5$ we are in equal
parameters. Thus $m_{fg}=4$. Put $M=\{f,g,j\}$.
The surviving standard lift has a coefficient of
degree at least $N-a$ at some $w=ij v ij$, with
$v\in W_F$ of full support. By the bound $L(w)$ on
its coefficient degree in Lemma~\ref{lem:gramP5heavy}
we get $15a<N\le7a+2b$, so $b>4a$.

We recall two details about the finite algebra on $M$.
First, in this range the change between standard and
canonical coordinates differs from the identity by
degree at most $-a$. Indeed each exponent in
$[T_u]C_z$ is $k b+l a$ with $|k|,|l|$ bounded by
the respective differences in the numbers of $f$
and of the other two letters between $z$ and $u$.
These counts are well defined by the braid relations.
The bounds follow by expanding a barred word using
$T_s^{-1}=T_s-(v^{L(s)}-v^{-L(s)})$, and then by the
negative-part recursion for the canonical coefficients.
More explicitly, at each multiplication the absolute
exponent counts already used plus the counts in the
current standard word are bounded by the counts in
the letters read. In the recursion these bounds add
along Bruhat intervals.

In addition, each exponent count is congruent modulo
two to the corresponding difference. In fact in the
bar expansion a simple step either changes the count
in the standard index by one or contributes a scalar
of exponent count $1$ or $-1$ in that letter class.
The congruences add under the same recursion.

Suppose a degree strictly between $-a$ and zero occurs.
Every descent of $z$ must be a descent of $u$ on the
same side by the eigenrelations. Also the count of
letters from $\{g,j\}$ must drop by at least four
since $b>4a$. At the maximal count six the only
possibilities for $z$ are $w_M,f w_M$, by taking
the complement in the longest element. Both begin
in $w_{\{g,j\}}$, so $u$ would have count at least
three, a contradiction. At count at most five some
letter from $\{g,j\}$ must be a left descent of $z$
if the count is at least four, as otherwise
$w_{\{g,j\}}z$ would be reduced. The same holds on
the right. We are left with counts five and one
for $z,u$, respectively. The exponent must be
$-b+4a$, so the number of $f$'s drops by an odd integer.

As $u$ contains just one letter from $\{g,j\}$, a
descent from this pair on both sides forces
$u=g,j$ or $fj$. For $u=g$ the product $fjz$ is
reduced and has count six, hence is $w_M$ since it
starts in $f$. Then $z$ contains two $f$'s, an even
drop. For $u=j$ the product $w_F z$ would be reduced
and have count seven. For $u=fj$ the product $gz$
is reduced with count six. The odd drop now requires
$z$ to have two $f$'s, giving $gz=f w_M$. But
$g f w_M$ has right descent $g$ since $w_M$ is
central, contradicting the descent condition.
This proves the asserted gap.

Second, if $\mathcal R(z_0)=\{f,j\}$ in $W_M$, then
a value $2b-a$ forces the suffix $fgfj$, and a value
$2b+2a$ forces the suffix $w_Fj$. These values occur
at $jfgfj$ and $jw_Fj$, respectively. To check these implications, take $z_0=p f j$ where $p$ runs
over the distinct suffixes of reduced expressions for
$w_M f j$, omitting $w_M f j$ itself. A computer calculation
on the eleven columns in the sector $b>4a$ gives three indices
at each of $b+a,2b-a,2b+2a$ and two at $3b+a$.
At $2b-a$ the possible $p$ are $fg,jfg,gjfg$, and at $2b+2a$
they are $gfg,jgfg,gjgfg$. In particular, already for $b>2a$,
\[
 C_{j f g f j}= C_f C_{j g j} C_f
             -(v^{b-2a}+v^{2a-b})C_{f j},
 \qquad
 \tau(C_{j f g f j})=v^{-2b-3a}-v^{a-2b}.
\]
The formula follows by expanding the longest word
on $g,j$. Only the terms on $1,j$ can produce
nonnegative lower coefficients.

As in Lemma~\ref{lem:gramP5heavy} the indicators at
$(i,f)$ are exactly the descent indicators of $v$
at $f$, so they agree. If they are one, then
$v=f g f$ or $w_F$. By Lemma~\ref{lem:gramshift}
\[
        f,j\in\mathcal R(Ui),\qquad
            \deg[T_{j v j}]h_{Ui}\ge N-a .
\]
The projection argument of Lemma~\ref{lem:gramP5projection}(1)
onto $M$ gives $N\le\ba_M(j v j)+a=\ba_F(v)+a$.
Indeed by the coordinate gap only the column at
$j v j$ can contribute in that range.

Let $z_0$ be the right parabolic factor of $Ui$
on $M$. We have $\ba_M(z_0)=\ba_M(j v j)$.
To see this, right multiplication by the central
identity of the finite ideal of values at least $e$
has matrix equal to the corresponding diagonal
indicator modulo degree at most $-a$. This follows
from the Gram formula~(3.5) of~\cite{SeriesV}
and the coordinate gap. In $W_D$ it acts by this
matrix on each right coset block, and the same
diagonal estimate holds after projection to the
surviving standard basis. Compare the action on
$h_{Ui}$ as in Lemma~\ref{lem:gramshift}. Indeed
the action on $T_{Ui}$ differs from the indicator
times $T_{Ui}$ by degree at most $-a$, and multiplication
by $T_{(Ui)^{-1}}$ then gives error below $N-a$.
This proves equality for every threshold $e$.
The ordinary descent comparisons also exclude $g$
from $\mathcal R(Ui)$. Thus the suffix implications show $U$
ends in $v j i$, giving the contradiction
$N>\ba_F(v)+a$ since $ij y$ starts in $r$.

It remains to consider $v=g f g$. We use the
surviving square directly. Put
\[
                    H=\Pi_M(T_i h_U T_i).
\]
For every $u\in W_M$ containing $f$,
$[T_u]H=[T_{i u i}]h_U$ by standard orthogonality.
Thus the coefficients $[C_u]H$ at these indices
have degree strictly below $N$, by triangular
elimination. They also have degree at most
$\ba_M(u)+2a$. In fact the functional
$[C_u]\Pi_M(T_i\,\cdot\,T_i)$ has this bound on
every standard product, since each of the two
outside multiplications costs at most $a$.
Apply the same proof as for the projection inequality
in Lemma~\ref{lem:gramP5projection} to the discarded
canonical terms. By the coordinate gap only
$u=j g f g j$ can contribute at degree at least $N-a$
to its standard coordinate. This $u$ has value $b$.
Strip the two outer letters, with new descents at
$g$, then use the dihedral formula on $g f g$.
Consequently
\[
                         b>12a,\qquad N\le b+3a .
\]

As $b\le E=\ba_D(U)<N$, the possible values of $E$
are now just $b,b+a$, by the dihedral formula and
Section~\ref{sub:dom}. An attaining prefix at
$b+a$ must contain $f j$ as a factor. Indeed on the
triple $M$ this is the same observation as in
Proposition~\ref{prop:gramKequal}: in the absence
of $f j$, successive occurrences of $f$ give the
forbidden factor $f g f$, and a word with a single
$f$ has value $b$. On the product of the dihedral
edge $i,f$ with $j$ the assertion is immediate.
Thus $U$ starts in $f j$ by Theorem~3.33 of~\cite{SeriesV}.
Apply Lemma~\ref{lem:gramcommutingprefix}. A next
choice $g$ gives $f j g f$, containing $f g f$
of value $2b-a>N$. A choice $i$ gives
$f j i f=f i f j$, exhibiting $f j$ in a proper
suffix of $U$, also impossible.

A choice $r$ would allow the first three letters
$f,j,r$. The remaining last vertex, either $i$ or
$g$, would then have its edge to $f$ of label four,
by eligibility and the unequal weights.
The resulting four-letter prefix contains a spherical
consecutive triple. If the last vertex is $i$, take
$g,j,r$, and if it is $g$, take $j,r,i$.
For either last vertex the two inner vertices have
edge label three and the neighbour of the last
vertex along the edge of label four has weight $b>a$.
Lemma~\ref{lem:gramP5single} therefore gives its
first alternative with both neighbours in the
right descent set of that prefix. This contradicts
Proposition~\ref{prop:gramP5two}.

Finally if $E=b$, uniqueness of the common pair
and Lemma~\ref{lem:cyclelift} give $N\le b+a$.
The right parabolic factor of $U$ on $i,j,g$
ends in $ij$ and has the form $z\,ij$, with
$z=1,g$ or $jg$. The preceding part ends in $f$
by minimality, and is nonempty by support.
For $z=jg$ this gives $f j$, and otherwise the
prefix $r$ of $ij y$ gives a factor $f r$ or
$f g r$. Each has value $b+a$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:gramP5sharp}
Keep the notation of Lemma~\ref{lem:gramP5bound} and
suppose $c>b$. For $u$ with $p$ a descent on both sides,
\[
     \deg[T_w]C_u>-c
       \quad\Longrightarrow\quad
          \ba_M(u)+\deg[T_w]C_u\le 2c+b .
\]
If $\ell(V)=2$ and $\deg[T_w]C_u>-b$, the bound
improves to $2c$.
\end{lemma}
\begin{proof}
First suppose $m_{ps}\ge6$. For the first estimate
keep the actual weights in the infinite case of
Lemma~\ref{lem:gramP5bound}. Without a fold at $s$
the gain is at most $2c+b$ and with such a fold it
is at most $b+2c$.

For the second estimate use $w=p s p t$ up to inversion
and apply the same trace calculation. If $s$ folds,
at most one of $p,t$ can fold at the neighbouring steps
since they commute and the triple is nonspherical.
To exceed $2c$ both occurrences of $p$ must fold.
If $s$ does not fold, a gain exceeding $2c$ would
require both $p$ and the final $t$ to fold. This
would give an index $v_0$ just before $s$ with
$p\in\mathcal R(v_0)$ and $p,t\in\mathcal R(v_0s)$.
Then $s$ is a descent of $v_0$ since it cannot be
a descent of $v_0s$. But whenever $v_0$ ends in
$w_{\{p,s\}}$, $v_0s$ cannot have right descent $t$.
Indeed its right inversions in the dihedral group
include every positive root other than $s$. One of
them has $s$ coordinate at least two by the dihedral
list, since $m_{ps}\ge6$. Its pairing with $t$ is
at most $-1$.

At the remaining fold of $s$, substitute at
$w_{\{p,s\}}$ in $T_{v_0}T_{pt}$ as in
\eqref{eq:gramKsub}. Deleting the final $p$ costs
$c$ and leaves neither $p$ nor $t$ a descent.
Deleting $s$ costs $b$ and leaves no descent $t$
by the preceding argument. Other deletions cost
at least $b+c$. Hence the correction degrees are at
most $c-b$, giving $2c$ with the earlier gain $c+b$.
The canonical longest term has degree at most $c$
before the earlier gain, at value at least $3(c+b)$.
The resulting trace bound is at most
$\ba_M(u)-c-2b$, proving the assertion.

When $m_{ps}=4$, only the two coordinates at $pstp$
and $pstsp$ are required, up to inversion. Restrict
the columns by the two descents at $p$ and apply the
negative-part recurrence of Lemma~\ref{lem:gramP5bound}.
Write $w_2=pstp$, $w_3=pstsp$. A computer calculation on
the ten columns at or above at least one of these words, with the
two descents at $p$, gives both degrees at most $-c$ except
possibly for
\[
 w_2,\ pspst,\ w_3,\ psptsp,\ ptspst .
\]
For these five, the degree vectors at $w_2,w_3$ respectively are
\[
 (0,-b,-b,b-c,-2b),\qquad
 (-\infty,-\infty,0,-c,-b).
\]
For example the fourth coefficient at $w_2$ is
$v^{-c-b}-v^{b-c}$. The same column calculation in the
two sectors $1<c/b<2$, $2<c/b$ and on $c=2b$ bounds the
values in order by
\[
 2c,\quad 2c+2b,\quad \max(3b,2c-b),\quad
 \max(2c,3c-3b),\quad 2c+2b .
\]
In the third case for $c>2b$ the trace calculation at $jfgfj$
above with $(j,f,g)=(t,p,s)$ also gives the bound by P1.
Adding the degrees proves both assertions.
\end{proof}

\begin{proposition}\label{prop:gramP5one}
The first alternative of Lemma~\ref{lem:gramP5single}
is impossible when $m_{fg}=3$ and $j\notin J$.
\end{proposition}
\begin{proof}
Now $h<a$, $m_{rj}=4$, $m_{jg}\ge4$, and
$N>6a-2h$. Put $b=L(f)=L(g)$.
By Lemma~\ref{lem:gramexclude} choose a full-support
index $w$ giving a pair and satisfying
$\deg[T_w]h_U\ge N-a$. We have
\[
          w=j^m i V i j^n,\qquad
         m,n\in\{0,1\},\quad m+n>0,\quad
                    \operatorname{supp}V=F ,
\]
by the descent comparison at $i$. At any end containing
$j$ there is no descent at $g$, since the corresponding
$j$ coordinate after reflecting $\alpha_g$ is
$2c_{jg}>1$, as in Lemma~\ref{lem:gramP5heavy}.
In particular if $b\ge a$ the comparison at $g$
forces $g\notin J$. At an end where $V$ has a
descent at $g$ the block must therefore contain $j$,
and removing it exposes $g$. Lemma~\ref{lem:shiftabsent}
is a contradiction. Hence $b<a$.

Let $M=\{i,f,g\}$ and put
\[
                H=\Pi_M(T_j^m h_U T_j^n).
\]
For $u\in W_M$ containing $g$ the coefficient at $T_u$
is exactly $[T_{j^m u j^n}]h_U$, since the outside
products are reduced. Write $\nu=(m+n)h$. As in
Lemma~\ref{lem:gramP5projection}, the canonical
coefficients of $H$ at all these indices have degree
at most $\ba_M(u)+\nu$ and strictly below $N$.
Indeed the projected standard product bound increases
by at most $\nu$, and triangular elimination involves
only indices still containing $g$. They have degree
below $N-a$ if $i$ is missing on either side, since
$i$ commutes with $j$. The coefficient at $T_{iVi}$
therefore gives some $u$ having $i$ on both sides with
\begin{equation}\label{eq:gramP5core}
     N-a\le \ba_M(u)+\nu+\deg[T_{i V i}]C_u,\qquad
                     \deg[T_{i V i}]C_u>-a.
\end{equation}
By Lemma~\ref{lem:gramP5sharp} the right side is at
most $2a+b+\nu$. For $2h\le a$ this contradicts
$N>6a-2h$.

Now $2h>a$. Since $j\notin J$, two occurrences of
$j$ are excluded by the double discrepancy estimate
following Lemma~\ref{lem:gramshift}. Take $m=0,n=1$
by inversion. Lemma~\ref{lem:shifttrace} gives
$6a-2h<N\le 3a+3b+h$, hence $b+h>a$.
If $g\notin J$, a left descent at $g$ would cost
$b$ in addition to the right discrepancy $h$,
which is impossible. Hence $V=fg$. All the indicated
standard coordinates of $H$ have degree below $N-h$
by the right discrepancy, and this improves the second
inequality of~\eqref{eq:gramP5core} to
$\deg[T_{iVi}]C_u>h-a>-b$. Thus
$N\le3a+h$ by the second bound of
Lemma~\ref{lem:gramP5sharp}, again impossible.

Suppose finally that $g\in J$. Return to the leading
canonical lift of Lemma~\ref{lem:cyclelift}. Write
$E=\ba_D(U)$, put $e=e_j$, and use $C_z$ for an
index in this lift. We may replace each $C_z$ by
$C_z-e C_z e$ in the full-support test. Indeed on
a standard product insertion of $e$ at both ends
costs no degree, so the proof of~(3.19) of~\cite{SeriesV}
applies unchanged with these insertions. It therefore
suffices to check that the full-support part of
$e T_{U^{-1}} T_U e$ contributes nothing at degree $N$.
Since $j\notin J$, $T_U e$ has degree $-h$.
The surviving standard lift of the product consequently
has degree at most $N-2h$. Replacing by this lift is
permissible by~(3.19) of~\cite{SeriesV}, since each discarded
canonical coefficient has degree strictly below its
intrinsic value. The gain is at most $a<2h$ on
every full-support index, proving the assertion.

Thus some $z$ with $\ba_D(z)=E$ and
$\mathcal L(z)=\mathcal R(z)=J$ gives a contributing
coefficient of $C_z-e C_z e$ of degree greater
than $-a$. Both ends still have the eigenrelation at
$i$ since $i,j$ commute, so the index again has the
form above. Write $u_0=i V i$. On the four standard
coordinates indexed by $j^\epsilon u_0 j^\delta$ the
two projections $e$ act by the two copies of the
matrix
\[
      \frac1{1+v^{-2h}}
           \begin{pmatrix}v^{-2h}&v^{-h}\\v^{-h}&1\end{pmatrix}.
\]
For $C_z$ the coordinates with at least one $j$ have
degree at most $-b$, by the missing descent at $g$.
Consequently $C_z-e C_z e$ has degree at most
$-\min(2h,h+b)$ at $j u_0 j$, and agrees with $C_z$
up to this same bound at the two single occurrences.
We can take the contributing index to be $u_0 j$
and use the coefficient of $C_z$ itself.

Let $e_{gj}$ denote the central identity of the
longest line on $\{g,j\}$. Put
\[
         B=e_g T_j(1-e_{gj}),\qquad d=\max(0,h-b).
\]
Right multiplication by $B$ has degree at most $d$.
Indeed $e_g$ and $e_{gj}$ act as the indicators of
descent at $g$ and simultaneous descent at $g,j$,
with errors of degrees at most $-b,-\min(h,b)$.
For the second assertion use the longest-word formula
on each coset. The degree-$h$ diagonal term of $T_j$
therefore cancels. As $g\in J$,
\[
               C_z T_j=C_z B+v^h C_z e_{gj}.
\]
At $T_u$ with $u\in W_M$ the second term has degree
at most $h+b-L(w_{\{g,j\}})\le-h-b$, since $u$
has right parabolic factor $1$ or $g$ there and the
product is an eigenvector at both letters.
The first term therefore suffices at $u_0$.

The canonical coefficients of $\Pi_M(C_z B)$ at $u$
have degree at most $\ba_M(u)-E+d$ by the projection
argument above, and at most zero by the last display
and $[T_u](C_z T_j)=[T_{u j}]C_z$. Only indices with
$i$ on both sides occur since $B$ commutes with $T_i$.
Consequently Lemma~\ref{lem:gramP5sharp} gives
\[
       N-a\le E+\deg[T_{u_0}]\Pi_M(C_z B)
                       \le2a+b+d<3a.
\]
This contradicts $N>6a-2h$ and completes the proof.
\end{proof}

\begin{proposition}\label{prop:gramP5marked}
The second alternative of Lemma~\ref{lem:gramP5single}
is impossible.
\end{proposition}
\begin{proof}
Write $b=L(f)=L(g)$, $Q=\{f,i,r\}$ and
$y=r\cdot y'$. We first show
\[
                     f j y'\ \text{starts in } w_Q.
\]
In fact $jr$ is inverted, so $j y$ starts in
$w_{\{j,r\}}$ and $y'$ starts in $jr$. Also
$r(fir)=f\alpha_i$ in root notation is inverted
by $(y')^{-1}$. The letter $f$ is an ascent of $y'$
since it commutes with $r$. Hence $f y'$ starts in
$w_{\{f,i\}}$. Removing the left descent $j$ of
$f y'$ preserves the descents $i,f$, and $f j y'$
also has left descent $r$ by commutation. This
proves the claim.

The index of the surviving square selected by
Lemma~\ref{lem:gramexclude} must have the form
$w=f i V j$ up to inversion, by the comparison at
$i$ in Lemma~\ref{lem:gramP5single}. As $i\notin J$,
$V=g$ is also excluded, since $i$ would be a right
descent. The remaining words for $V$ are $fg,gf,w_F$.

Suppose first $f\in J$. Then $x$ contains $w_Q$
since $f y=r j\cdot(f j y')$. Consequently
\[
           6a+3b<N\le a+L(w)\le 2a+h+4b
\]
by Lemma~\ref{lem:shifttrace}, using $15a$ instead
of $6a+3b$ for $m_{if}=5$, in which case $b=a$.
Thus $m_{if}=4$, $b>3a$ and $V=w_F$.
With $M=\{i,f,g\}$ use $H=\Pi_M(h_U T_j)$.
As in~\eqref{eq:gramP5core}, its canonical
coefficients on full-support indices $u$ have
degree less than $N$ and at most $\ba_M(u)+h$.
The coordinate at $w_0=f i w_F$ has degree at
least $N-a$. For $u>w_0$ in this $B_3$,
$\deg[T_{w_0}]C_u\le-a$. Indeed in the exponent
count of Proposition~\ref{prop:gramP5H} the number
of $i$'s can differ by at most two, and $b>3a$.
Hence only $u=w_0$ contributes at the required
degree. But $\ba_M(w_0)=3b$: remove the initial $f$
with new left descent $g$, then $i$ with new descent
$f$. This gives the contradiction $N\le3b+h+a$.

Suppose $f\notin J$. The left discrepancy at $f$
forces $b<a$ and $m_{if}=4$. Now $j y'$ is a suffix
of $y$ and starts in $f w_Q$. By Lemma~\ref{lem:cycleB}
with exceptional end $f$,
\[
              6a-2b<N\le2a+h+4b .
\]
Thus $b>a/2$. If $V=gf$ or $w_F$, both descent
sets of $w$ contain $f$, impossible by the double
discrepancy estimate. Therefore $w=f i f g j$.
It lacks $g$ on both sides, so the same estimate
excludes $g\in J$. We obtain $J=\{j\}$.

Again put $H=\Pi_M(h_U T_j)$. Its full-support
coefficients have degree below $N-b$: for any
$u\in W_M$ of full support, the standard coefficient
there is that of $u j$ in $h_U$. This word has
a left descent from $M$, necessarily missing in $J$.
Triangular elimination preserves the bound.
Consequently a contributing canonical column $C_u$
at $w_0=f i f g$ must satisfy
$\deg[T_{w_0}]C_u>b-a>-b$. Its left and right descent
sets are therefore contained in those of $w_0$,
namely $\{f\}$ and $\{g\}$. The only such $u\ge w_0$
is $w_0$ itself. Indeed the words with no right
descent at $i,f$ are suffixes of
$w_M w_{\{i,f\}}$, and among them the words of
length at least four are $f i f g$ and $g f i f g$.
The second begins in $g$. Finally
$\ba_M(f i f g)=a$ by stripping the initial $f$ with
new descent $i$, and then the final $g$ with new
descent $f$. Hence $N\le 2a+h$, a contradiction.
\end{proof}

\begin{theorem}\label{th:gramP5}
On a five-cycle with finite labels and no spherical
four-set, if the finite factor formula holds on all
proper standard parabolics at a positive integral
weight, it holds on the entire system at that weight,
with P1--P15.
\end{theorem}
\begin{proof}
Apply the induction of Theorem~\ref{th:gramfive}
on the proper parabolics. For a shortest counterexample
use Lemmas~\ref{lem:gramP5prefix} and~\ref{lem:gramP5single}.
The first alternative is excluded by
Propositions~\ref{prop:gramP5two}, \ref{prop:gramP5H}
and~\ref{prop:gramP5one}, and the second by
Proposition~\ref{prop:gramP5marked}.
Theorem~\ref{th:gramtest} and the same integral
argument as in Theorem~\ref{th:gramfive} give
the conclusion.
\end{proof}

\section{A factor beyond finite parabolics}\label{sec:stargram}

\subsection{The coefficient on the compact path}\label{sub:path435obstruction}
\begin{lemma}\label{lem:435bridge}
On the path $4,3,5$, number the vertices consecutively from $0$. Put $L(0)=a$ and $L(1)=L(2)=L(3)=b$, both positive. Digits denote simple generators. Put $H=\{1,2,3\}$, $F=\{0,2,3\}$, $B=\{0,1,2\}$,
$U=w_H12$, $x=\xi=U\cdot010$, and $x'=s_1\xi$.
Then $\xi\sim_Lx'$ and $x'=p\cdot w_F\cdot q$, where
$p=w_H21w_{\{2,3\}}$ and $q=101$.
In the full Hecke algebra,
\[
      [v^0][C_\xi]T_{s_2p}C_{w_F}T_q=1,\qquad
              \deg[C_\xi]T_{s_2p}C_{w_F}T_q=0.
\]
\end{lemma}
\begin{proof} Write $x=\xi$.
The determinant of the standard form is
$\frac14-\frac12\cos^2(\pi/5)<0$, and all proper standard parabolics are spherical.
The longest element of $H_3$ has length $15$, the number of positive roots \cite[Ch.~2]{Humphreys}.
It is central since the labelled diagram has no nontrivial automorphism and the longest element conjugates the set of simple reflections to itself. Set
\[
     v_0=w_{\{2,3\}}=23232,\qquad k=w_F=0v_0,\qquad
                      p=w_H\,21v_0,\qquad q=101 .
\]
Here concatenation in a formula for a group element does not
assert additivity unless indicated. The word $010$ is shortest
on both sides for $H$, as its only reduced expression begins
and ends with $0$. It commutes with $s_1,s_3$ by the four-term
braid and commutations, respectively.
In particular $x$ has length $16$, $x'=w_H\,2\cdot010$
has length $17$, and
\[
 \mathcal L(x)\cap H=\{2,3\},\qquad \mathcal L(x')\cap H=\{1,3\}.
\]
The cover with equal parameters at $1,2$
gives $[C_x]C_{s_2}C_{x'}=1$ by the simple rule in
Section~\ref{sub:weight}. Also $C_{s_1}C_x$ has leading
index $x'$. These are the two arrows of the elementary
left star operation.

The word $21$ has neither $2$ nor $3$ as a right descent,
so $21v_0$ is reduced and $\ell(p)=8$. Using the
braid on $0,1$ and commutation of $0$ with $2,3$ gives
\[
              x'=p\cdot k\cdot q,\qquad
              x=p\cdot(02323)\cdot q.
\]
Indeed $pv_0=w_H\,21$ and $p(2323)1=w_H\,12$ by the
braid on $1,2$. Thus $m_L(x')\ge L(k)=a+5b$.

\smallskip
\noindent\emph{The coefficient at $x$.}
Let $A=T_p C_k T_q$. The three coatoms $v_0,02323,03232$
of $k$ all give reduced expressions between $p$ and $q$.
For $v_0$ the product is $w_H\,2\cdot01$, of length $16$.
For the last two, move $0$ past the commuting letters
and use $0101=1010$. The products are respectively $x$
and $w_H\,23\cdot010$, again of length $16$.
Since $[T_j]C_k=v^{L(j)-L(k)}$ for $j\in W_F$, it follows
that $[T_x]A=v^{-b}=[T_x]C_{x'}$ and every other
coefficient of $A$ at length $16$ has strictly negative
degree. The same negative bound holds at length $15$.
Indeed the coatom products are reduced, and a term of
length at most four from $C_k$ can reach length $15$
only by a reduced product. Passing to canonical coordinates
gives
\[
         [C_{x'}]A=1,\qquad [C_x]A=0,\qquad
                                \deg[C_{s_2x}]A<0 .
\]
As $x'$ is the only index of length greater than $16$
in $A$, the simple multiplication rule yields
$\deg[C_x](C_{s_2}A)=0$. But
\[
        C_{s_2}A=T_{s_2p} C_k T_q+v^{-b}T_p C_k T_q.
\]
The two products through $k=w_F$ have minimal outside
representatives since $\ell(s_2 x')=18$.
The second summand has zero $C_x$ coefficient.
The coefficient of $C_x$ on the left has constant term one
from $C_{x'}$, and its only other possible contribution,
from $C_{s_2x}$, has strictly negative degree.
This proves both assertions.
\end{proof}

\subsection{Products through an arbitrary standard parabolic}
\label{sub:starfunctional}

Tang's notes \cite[round~18, finite and bounded sources,
\S\S1--5]{TangArchive} give a pointwise support bound for the
ordinary ideal generated by a parabolic cell when the source
satisfies P1--P15 and has a uniform bound on its values.
In particular an attaining reduced factor gives a lower
bound for the ambient value \cite[round~18, finite sources,
(9.1)]{TangArchive}. For a degree difference with a single
heavy generator see also \cite[round~18, higher targets,
(2.2)]{TangArchive}. We need the degree and the coefficient
at the bound, extending \cite[Theorem~3.4]{SeriesV} to
arbitrary standard parabolics. We first prove a linear
estimate that requires no choice of parabolic factorizations.

\begin{lemma}\label{lem:starfunctional}
Let $W_D$ satisfy {\rm(H1)--(H4)} at a positive integral
weight. Let $G$ be a linear map on $\HH_D$ to a free
module over the coefficient ring, with degree measured
in a fixed basis. Suppose
$\deg G(T_u T_v)\le B$ for all $u,v\in W_D$. Then
\begin{equation}\label{eq:starfunctional}
                \deg G(C_z)\le B-\ba_D(z)
                       \qquad(z\in W_D).
\end{equation}
In particular for $M\subseteq D$ the standard coordinate
projection $\Pi_M$ satisfies
\[
        \deg[C_h]\Pi_M C_z\le \ba_M(h)-\ba_D(z).
\]
\end{lemma}
\begin{proof}
It suffices to prove the assertion on each finite-rank
standard parabolic in $W_D$. Indeed {\rm(H1)--(H4)} restrict
there with unchanged values by \cite[Proposition~3.4]{SeriesII},
and the restriction of $G$ satisfies the same bound.
Thus we may suppose $D$ finite and use the uniform bound
of \cite{CHbound} on $\ba_D$.

The hypothesis also bounds $G(C_u C_v)$ by $B$,
and $G(C_z)$ by $B$ on taking one factor to be the
identity. Descend on $e=\ba_D(z)$ from the integral
bound. If the desired estimate fails, choose $z$ of
value $e$ with $\deg G(C_z)$ greatest among such
indices. Let $d$ be the distinguished member of the
left cell of $z$. In the canonical expansion of
$n_d C_z C_d$ only values at least $e$ occur, and
the part at value $e$ in degree $e$ is $C_z$ by the
selector property. After applying $G$ the terms
of value above $e$ have degree at most $B$ by induction.
At value $e$ the term $v^e G(C_z)$ has degree greater
than $B$ and strictly greater than all other terms
there. This contradicts the hypothesis. For the
projection use $G=[C_h]\Pi_M$, with $B=\ba_M(h)$
by the parabolic projection calculation in
Lemma~\ref{lem:gramcut}.
\end{proof}

\begin{corollary}\label{cor:starthrough}
Let $W_D$ satisfy {\rm(H1)--(H4)} at a positive integral
weight, with no hypothesis on the ambient group.
For $h\in W_D$ and $p,q^{-1}\in W^D$ let
$e=\ba_D(h)$ and let $d$ be the distinguished member of
the intrinsic left cell of $h$. Take any output $z$ for which
$A=\ba(z)$ is finite.
Then
\begin{equation}\label{eq:starthrough}
 \begin{aligned}
 \deg[C_z]T_p C_h T_q&\le A-e,\\
 [v^{A-e}][C_z]T_p C_h T_q
       &=n_d [v^A]h_{ph,dq,z}.
 \end{aligned}
\end{equation}
Consequently whenever $h$ is a reduced factor of $w$ some
canonical product has coefficient at $w$ of degree at least
$\ba_D(h)$. In particular $\ba(w)\ge\ba_D(h)$ when the
maximum exists.
\end{corollary}

\begin{proof}
Apply Lemma~\ref{lem:starfunctional} to
$G(H)=[C_z]T_p H T_q$ with $B=A$. Indeed on $T_uT_v$
the outside product is $T_{pu}T_{vq}$, whose canonical
coefficient at $z$ has degree at most $A$. This proves
the first assertion. Now extract degree $A$ in
$G(n_d C_h C_d)$. In the intrinsic product only values
at least $e$ occur. At a larger value $E$ the
coefficient has degree strictly below $E$ by {\rm(H2)},
so the first bound excludes a contribution. At value
$e$ only the selector term $v^e C_h$ can contribute.
On the other hand $T_p C_h$ and $C_d T_q$ have
canonical degree at most zero with sole constant terms
at $ph$ and $dq$, by minimality. This proves the
identity. For the last assertion the result is immediate if the degrees
at $w$ are unbounded. Otherwise absorb any adjacent
parabolic parts into $h$, so the two outside words
are minimal. The enlarged middle value cannot decrease
by intrinsic P4. The coefficient at the entire reduced
word is one.
\end{proof}

In a quotient by a based ideal, if all products of
standard basis elements have degree at most $N$, the
same proof gives the bound $N-e$ in surviving coordinates
and the corresponding identity in degree $N-e$. It
suffices that each surviving output has degree bounded
by $N$. In particular the constant vector through a
middle index of value $N$ is a single product for
the degree-$N$ multiplication, with sign $n_d$.

\subsection{Two additional sources on four-vertex paths}
\label{sub:starcut}

Let $\mathcal A$ consist of the induced paths of labels
$4,3,4$. These are affine of type $\widetilde C_3$.
Use the intrinsic $\ba_D$ on each $W_D$, $D\in\mathcal A$.
It exists at all nonnegative ordered weights by Theorem~\ref{th:aff434}.
For an induced path of labels $4,3,5$ use the ordering
by those labels and denote the word $x$ of
Lemma~\ref{lem:435bridge} by $\xi$. The simple weights in this orientation are $a,b,b,b$. Define
\begin{equation}\label{eq:starcut}
\begin{aligned}
 m^{\rm aff}_L(w)&=
 \max\big(\{m_L(w)\}\cup
 \{\ba_D(h):D\in\mathcal A,\ h\in W_D,\ h\text{ a factor of }w\}\big),\\
 f^+(w)&=\max\big(\{m^{\rm aff}_L(w)\}\cup
   \{a+5b:\xi\text{ or }\xi^{-1}\text{ is a factor of }w\}\big).
\end{aligned}
\end{equation}

\begin{center}
\begin{tikzpicture}[x=0.71cm,y=.68cm,every node/.style={font=\small}]
\foreach \x/\w in {0/a,1/b,2/b,3/c} {
 \fill (\x,1) circle(1.6pt); \node[below] at (\x,1) {$\w$}; }
\draw (0,1)--node[above]{$4$}(1,1)--node[above]{$3$}(2,1)--node[above]{$4$}(3,1);
\node[anchor=east] at (-.4,1) {affine};
\foreach \x/\w in {0/a,1/b,2/b,3/b} {
 \fill (\x,-.3) circle(1.6pt); \node[below] at (\x,-.3) {$\w$}; }
\draw (0,-.3)--node[above]{$4$}(1,-.3)--node[above]{$3$}(2,-.3)--node[above]{$5$}(3,-.3);
\node[anchor=east] at (-.4,-.3) {compact};
\end{tikzpicture}

\small Edge labels above, simple weights below; nonadjacent vertices commute.
\end{center}

The second line ranges over all the indicated paths
$4,3,5$. Both maxima are finite at each word. The number $a+5b$ is the weight of the longest element on
$\{0,2,3\}$. At positive integral weights the affine
contributions also belong to the finite parabolic list
by Theorem~\ref{th:aff434}. Thus the whole function
takes only finitely many values there.
It restricts to the analogous function on every standard
parabolic. Indeed all factors are supported there.
An affine factor supported on a proper part of an affine
path is already spherical, with the same value by P12.
Both $\xi$ and its inverse use the entire path $4,3,5$.
Thus on a spherical parabolic $f^+$ agrees with the
intrinsic function. On $W_D$ for $D\in\mathcal A$ it equals
$\ba_D$ by affine P4 and P12. It is invariant under inversion and cannot
decrease on extending a reduced word at either end.

In the step hypotheses of Section~\ref{sub:gramtest} we
may replace $f$ by $f^+$ everywhere, in particular in
the specification of the higher values. The test is now
\begin{equation}\label{eq:stargram}
       f^+(x)<N\quad\Longrightarrow\quad
               \deg(\mathsf T_{x^{-1}}\mathsf T_x)<N .
\end{equation}

\begin{theorem}\label{th:stargram}
Let $S$ be finite. At a positive integral weight the test~\eqref{eq:stargram}
under the modified step hypotheses gives
$\{\ba=N\}=\{f^+=N\}$ and the step hypotheses for $N-1$.
The test at every step is equivalent to $\ba=f^+$.
In that case {\rm(T)} and P15 hold, and each two-sided
cell meets a spherical standard parabolic.
\end{theorem}

\begin{proof}
Use the quotient and product $\circ$ of
Section~\ref{sub:gramtest}. By~\eqref{eq:stargram}
each $t_x$ with $f^+(x)<N$ satisfies $t_x^*\circ t_x=0$.
Such $t_x$ belong to $\mathscr Z=\mathscr B^\perp$.
Consequently every input or output of a nonzero
degree-$N$ coefficient in this quotient has $f^+$-value
$N$. Every index of actual value $N$ occurs as such an
output, since discarded inputs belong to the higher ideal.
Let $V$ be the integral span of the images, in constant
canonical coordinates, of the corrected columns of
\cite[Lemma~3.1]{SeriesV}. Use as middle modules
$\mathcal Q_N(F)$ for $F$ spherical or $F\in\mathcal A$.
For the spherical cases use
Section~\ref{sub:affinput}, and for the affine cases use
Theorem~\ref{th:aff434}. Higher middle terms are
discarded since $f^+$ restricts to the intrinsic
function on these subgroups. The initial products
$T_p C_k T_q$ have degree at most zero in the quotient
by Corollary~\ref{cor:starthrough}. Just as in
Theorem~\ref{th:gramtest}, each corrected column is
bar fixed with integral constant coordinates equal
to the constant part of the initial product.
By~\eqref{eq:starthrough} in the quotient that vector
is $n_d\widetilde t_{pk}\circ\widetilde t_{dq}$, where
a discarded input is read as zero and $d$ selects the
intrinsic left cell of $k$. Thus $V$ is supported
at $f^+=N$ and every index in its support has actual
value $N$. It is preserved by all coefficient operators
on the quotient, since the corrected maps have constant
matrices and intertwine the actions.

We prove that $V$ contains each coordinate vector $t_z$
with $f^+(z)=N$, by induction on length. If
$m^{\rm aff}_L(z)=N$, a reduced product through the
attaining factor, with parabolic ends absorbed into it,
gives $t_z$ plus shorter terms in $V$.
If a proper factor has
$f^+$-value $N$, we can remove one letter at an end
without decreasing the value. The constant coefficient
of multiplication back by the corresponding simple
canonical element gives $t_z$ plus shorter terms.
Both arguments suffice by the induction hypothesis.

The remaining word is $\xi$ or $\xi^{-1}$, with
$N=a+5b$. Take $z=\xi$ by inversion. In the notation
of Lemma~\ref{lem:435bridge}, $x'=s_1\xi$
is in the same left cell, so it survives. Its factor
$k=w_F$ has value $N$. The reduced product $T_p C_k T_q$
gives $t_{x'}$ plus terms of length at most $15$ in
constant coordinates. Indeed all terms at length $16$
from a proper subword have strictly negative degree:
they require a coatom of $k$ and no further loss in
length. The change to canonical coordinates preserves
this assertion. Thus $t_{x'}\in V$ by the induction
hypothesis. Its parabolic prefix on $\{1,2\}$ is $12$.
In fact it starts with $1$ followed by $\xi$ with
left descent $2$, and has no left descent $2$ itself.
Apply Lemma~\ref{lem:starcut} with $s=s_2,t=s_1$ to
obtain $t_\xi\in V$.

This proves equality of the levels, and the canonical
span of the new level is an ideal in the quotient.
For P1 it suffices to prove the trace bound on $V$.
Lift the corrected columns using the canonical middle
representatives. For each initial product, minimality
and standard orthogonality give
\[
 \tau(T_p C_k T_q)=\delta_{q,p^{-1}}\tau_F(C_k).
\]
Indeed in the expansion of $C_k$ only the middle
standard index $1$ can give $p^{-1}=j q$ with $j\in W_F$.
Thus the traces have degree at most $-N$ by intrinsic P1
and the negative degrees of the corrections.
For each discarded index of value $M>N$
the coefficient degree is at most $M-N$ by
Corollary~\ref{cor:starthrough}, and the trace degree there
is at most $-M$. The same bound $-N$ therefore holds
after removing those terms. The argument uses no
strict inequality for the discarded contribution.
Since these constant columns span every new coordinate
over $\mathbb Z$, the trace bound holds on every new
$C_z$. The cell support assertion for the new leading
coefficients follows as in Theorem~\ref{th:gramtest}.
Commutation of opposite coefficient operators descends
from the jointly surjective corrected maps by
Lemma~3.1 of~\cite{SeriesV}.

The downward induction starts above both the global degree
bound of \cite{CHbound} and the finite list in~\eqref{eq:starcut}.
The inner induction used only smaller lengths at the same
level, including in the transfer from $x'$ to $\xi$. Conversely if $\ba=f^+$, then at a step satisfying
the higher hypotheses, a nonzero degree-$N$ square
would by cyclicity force its input also to be a
degree-$N$ output. This rules out $f^+(x)<N$ at
such a square and verifies the test by descent. At the end apply
Lemma~4.1 of~\cite{SeriesII} and Proposition~4.9 of~\cite{SeriesII}.
A word is two-sided equivalent to a factor attaining
its value, by comparison at equal value. In an affine
parabolic the meeting assertion follows from
Theorem~\ref{th:aff434}, and intrinsic arrows lift.
In the remaining case $\xi$ is left equivalent to $x'$ which contains the
spherical factor $k$ of that value. The same proof with
inversion applies to $\xi^{-1}$.
\end{proof}

\subsection{The parabolic cut for the enlarged maximum}
\label{sub:starpar}

\begin{proposition}\label{prop:starcut}
Suppose the modified step hypotheses hold and $x$ is a
shortest counterexample to~\eqref{eq:stargram}.
Assume that on every proper standard parabolic
$\ba_D=f^+|_{W_D}$ and {\rm(H1)--(H4)} hold.
Then $x$ has full support. The conclusions of
Lemmas~\ref{lem:gramcut} and~\ref{lem:gramexclude}, together
with \cite[Lemma~3.32 and Theorem~3.33]{SeriesV},
hold with $f^+$ in place of $f$, for proper parabolic
prefixes. The strict suffix assertion of the last
theorem requires no attaining spherical factor in
the prefix.
\end{proposition}
\begin{proof}
The higher cut on a proper parabolic is the intrinsic
one by the restriction of $f^+$. Thus the quotient there
embeds in the ambient quotient by canonical triangularity.
A surviving element in that parabolic of intrinsic
value below $N$ has square of degree below $N$ by
the intrinsic leading table. This proves full support.

The proof of \cite[Lemma~3.31]{SeriesV} needs the attaining
factor only to prove~(3.19) of~\cite{SeriesV}. Apply
Lemma~\ref{lem:starfunctional} to $g\Pi_K$, with $B=N$
by the standard product calculation in that proof.
The prefix $U$ has $\ba_D(U)=f^+(U)<N$. The same
deletions and inclusion--exclusion now give the whole
lemma. The refinement using the surviving standard
lift and the descent indicators in
Lemma~\ref{lem:gramexclude} is unchanged.

For Lemma~3.32 of~\cite{SeriesV}, shorter surviving
indices of value $f^+<N$ are in $\mathscr Z$ by
minimality. For those of value $f^+=N$ we need
membership in $\mathscr B$. Use the integral span $V$ of
the proof of Theorem~\ref{th:stargram}, still contained
in $\mathscr B$ and stable under coefficient operators.
Although that test is now only known for shorter words,
its spanning argument still puts the required shorter
vectors in $V$. Indeed in each induction step the
shorter terms of value $f^+<N$ have zero coefficient
by $\mathscr B\perp\mathscr Z$. The only use of an
intermediate longer word is $x'=s_1\xi$, or its inverse.
The column for this word has no corrections in constant
coordinates of length $\ell(\xi)$, so only strictly
shorter indices than $\xi$ enter the induction.

Finally take $\Phi(b_u)=\widetilde t_{uy}$ as in
Section~\ref{sub:gramtest}. On $J_D$ put
$\lambda(b_j)=[v^{N-\ba_D(j)}]g(C_j)$.
The estimate above with $K=D$ gives
\[
 \Phi(b_u)^*\circ\Phi(b_v)=[v^N]g(T_{u^{-1}}T_v)
                         =\lambda(b_u^* b_v)
\]
as in \cite[(3.21)]{SeriesV}. Thus $\Phi^{-1}(\mathscr Z)$
is the left kernel of this form and a left ideal.
It contains no vector $b_U$ plus shorter terms. Its image
would be $t_x$ plus shorter terms in $\mathscr Z$, since
orthogonality eliminates every shorter coordinate with
$f^+=N$. This would put $t_x$ in $\mathscr Z$.

On each intrinsic level any left coefficient operator
$A$ preserves the kernel. Indeed, for a vector $b$ on
the level take a finite sum of row selectors $a$ with
$ab=b$. By intrinsic {\rm(H4)}, $A(b)=A(a)b$.
If a proper suffix had the value of $U$, there would be
a left descent $s$ of $U$ with $\ba_D(sU)=\ba_D(U)$.
Then $b_{sU}$ lies in the kernel by minimality of $x$.
The constant coefficient of left multiplication by $C_s$
on this level would give $b_U$ plus shorter terms, a
contradiction. This proves the strict suffix assertion
and hence the prefix assertion whenever a spherical
factor attains the prefix value.
\end{proof}

Here and below the numerical comparison $N>f^+(x)$
implies every lower bound on $N$ obtained from a
spherical factor of $x$. In particular the arguments
of Lemmas~\ref{lem:gramorder}--\ref{lem:gramfirstpair},
Propositions~\ref{prop:gramordersix} and
\ref{prop:gramtrianglefive} apply to this test.
They use the cut, the descent comparisons, and in the
first-pair argument the intrinsic values on at most
three letters. The proof of Theorem~\ref{th:gramfive}
excluding rank at least six and the diagram argument
in Corollary~\ref{cor:gramtriangleclass} therefore also
apply. For the rank five estimates the degree bound
for a projected product in Lemma~\ref{lem:starfunctional}
continues to hold with fixed left and right multipliers
before or after projection, adding the sum of their
standard operator degree bounds. Before projection
apply the left multiplier to $T_u$ and the right one
to $T_v$ in the hypothesis of the lemma. After
projection use linearity and the operator bounds.
A fixed scalar denominator may be cleared before applying
Lemma~\ref{lem:starfunctional} and cancelled afterwards.
This includes the rational projectors in the argument
for the five-cycle.

\subsection{An affine parabolic of type \texorpdfstring{$\widetilde C_3$}{affine C3}}
\label{sub:affine434corner}

\begin{lemma}\label{lem:affine434corner}
Assume that every spherical subset has size at most three.
Let $F$ be the path $0,1,2,3$ with successive labels $4,3,4$,
let $p\in W^F$ and let $x\in W_F$. Then
\[
                  p x p^{-1}=p\cdot x\cdot p^{-1}
\]
if $\ell(x)>8$, or if $\operatorname{supp}(x)=F$ and
$\ell(x)>6$. Both bounds are sharp.
\end{lemma}

\begin{proof}
Suppose additivity fails. By Lemma~\ref{lem:grammotion}
there are positive roots $\beta,x\beta$ outside $F$,
both taken to negative roots by $p$. First consider
$x$ of proper support and length at least nine.
Then $x=w_D$ for $D=012$ or $123$. The orthogonal
projection $P_D\beta$ onto the simple span of $D$
has squared norm at least one. Otherwise $\beta$
and the three simple roots of $D$ would span a
positive definite space of dimension four, impossible
by the finite subgroup argument in
Lemma~5.2 of~\cite{SeriesV}. Since $w_D$ acts
by $-1$ on that span of three simple roots,
\[
                    (\beta,x\beta)=1-2\|P_D\beta\|^2\le-1.
\]
This contradicts simultaneous inversion, as in
Lemma~5.2 of~\cite{SeriesV}.

Now let $x$ have full support. Write $C$ for the Gram
matrix on $F$ and use the same symbol $\delta$ for
the column $(1,\sqrt2,\sqrt2,1)^t$ and the corresponding
null root on $F$. For an outside letter $h$ put
$\lambda_h=-(\alpha_h,\delta)$. We have
\begin{equation}\label{eq:affine434lambda}
                         \lambda_h\ge\sqrt2 .
\end{equation}
Indeed $h$ has at least two neighbours on $F$, since
deleting a single neighbour would leave a spherical
set of size four. Three neighbours or an infinite
label already suffice. For exactly two neighbours
and finite labels, the pair must be $0,3$, $0,2$
or $1,2$ up to reversal. Both labels are at least
four, except that the label at $2$ may be three
for the pair $0,2$.
The pair $0,1$ would make $h023$ spherical.
For $0,3$ a label three would give $F_4$ on $h012$
or $h123$. For $0,2$ and $1,2$ the stated fours
are forced by excluding $B_3\times A_1$ on $h013$
or $h023$. This proves~\eqref{eq:affine434lambda}.

Choose $H$ in the $W_F$-orbit of $\beta$ as in
Lemma~\ref{lem:grammotion}. Put
\[
 e_i=-(H,\alpha_i)\ge0,\quad
 \lambda=-(H,\delta)=e^t\delta,\qquad
 V=H+\sum_{i\in F}e_i\alpha_i .
\]
Every nonzero simple coordinate of a positive root is
at least one, as recalled in Lemma~3.11 of~\cite{SeriesV}.
Thus $\lambda\ge\sqrt2$. We claim
\begin{equation}\label{eq:affine434positive}
       (V,V)=1-e^t(2I-C)e>0 .
\end{equation}
In fact the same positivity holds for $H+z$ with $z$
in the simple span of $F$ whenever
$(\beta+x\beta)/2-(H+z)$ has nonnegative coordinates
on $F$ and vanishes off $F$.

To see this, put $R=\langle W_F,s_H\rangle$ and
write $p=p'g$ with $g\in R$ and $p'$ shortest in
$pR$. For any positive root $\rho$ with $s_\rho\in R$
we have $p'\rho>0$ by minimality. Hence $g$ has the
same signs as $p$ on $\beta,x\beta$ and the simple
roots of $F$. It follows that $g(H+z)$ has nonpositive
coordinates and is nonzero. This applies to $V$ by
\eqref{eq:grammotion}. Suppose $(H+z,H+z)=q\le0$.
Follow any expression in the generators of $R$,
writing successive translates as $cH+u$ with
$u$ in the simple span of $F$. Initially $c=1$.
The generators in $F$ preserve $c$, and $s_H$
changes it to $c'$ with
\[
                         cc'=(u,u)-q\ge0.
\]
If $c>0$ and $c'=0$, then $q=0$ and $u=d\delta$.
The norm equation gives $d=c/(2\lambda)>0$.
The resulting positive multiple of $\delta$ is fixed
by $W_F$ and $s_H$ takes it back to a vector with
positive $H$-coefficient. Thus no translate can have
all coordinates nonpositive, a contradiction.

The matrix $2I-C$ is positive semidefinite since its
conjugate by $\operatorname{diag}(1,-1,1,-1)$ is $C$.
It acts by $2$ on $\delta$, whose ordinary coordinate
square sum is $6$. Consequently
\[
                      \lambda^2/3\le e^t(2I-C)e<1.
\]
By~\eqref{eq:affine434lambda} there is just one
outside letter $h$ in $H$, with coefficient
$0<b\le\lambda/\sqrt2<\sqrt2$. Since
$1=(H,H)\le b(H,\alpha_h)$, the $h$-coordinate of
$s_h H$ is at most $b-2/b<0$. Hence $H=\alpha_h$.
Three neighbours would give $e^t(2I-C)e\ge
3/4+1/(2\sqrt2)>1$, and an infinite label is
excluded as well. The label bounds leave only the pair
$0,2$ up to reversal, with labels $m=4$ or $5$ and
$3$, respectively. Put $a=\cos(\pi/m)$, so
$\lambda=a+1/\sqrt2$.

We next bound the positions of the two inverted
roots in this orbit. Realize the affine group on
$\mathbb R^3$ with fundamental alcove closure
\[
                     A=\{0\le t_1\le t_2\le t_3\le1\}.
\]
Write its inequalities as $n_i\cdot t\le b_i$
for $i=0,1,2,3$ in order, taking the outward unit
normals. Thus $b_3=1$ and the other $b_i$ are zero.
The $n_i$ have Gram matrix $C$. For $\rho\in W_F H$
define $T(\rho)$ by
\[
       (\rho,\alpha_i)=\lambda(n_i\cdot T(\rho)-b_i).
\]
These equations are consistent by the relation with
$\delta$. They intertwine the simple reflections,
and
\[
       T(H)=(d,d,1),\qquad d=a/\lambda\ge1/2,\qquad
       1-d=1/(\sqrt2\lambda).
\]
Whenever $p\rho<0$ we have
\begin{equation}\label{eq:affine434distance}
                    \operatorname{dist}(T(\rho),A)<1/\lambda .
\end{equation}
Indeed for the nearest point $u\in A$ write
$T(\rho)-u=\sum_{i\in J}q_i n_i$, where $J$ consists
of the active faces and $q_i\ge0$, by the normal
cone formula for orthogonal projection. Indeed the
difference pairs nonpositively with every feasible
first-order displacement, and those displacements are
the polar of the cone on the active normals. Apply
Moreau's decomposition in Section~\ref{sec:pre} to
take the polar again. The set $J$
is proper, and for $r=\sum_{i\in J}q_i\alpha_i$ one
has $P_J\rho=\lambda r$ by pairing with $J$.
This lies in the nonnegative simple cone, so
Lemma~3.11 of~\cite{SeriesV} on $J$ gives
$\lambda\|T(\rho)-u\|=\|P_J\rho\|<1$.

The affine action uses signed permutations and
translations by even coordinates. The odd integral
coordinate of $T(\rho)$ must be $1$ by
\eqref{eq:affine434distance}. The others belong to
$\{-d,d,2-d\}$, and at most one differs from $d$
since two coordinates outside $[0,1]$ would cost
at least $\sqrt2(1-d)=1/\lambda$ in distance.
A coordinate $-d$ must be first and $2-d$ must
follow the other $d$. Otherwise the distance to a
required order half-space alone is at least
$\sqrt2(1-d)$. The resulting eight candidates are the
images of $T(H)$ by
\begin{equation}\label{eq:affine434eight}
                  1_W,\quad 0,\quad 2,\quad 02,\quad
                  12,\quad 32,\quad 132,\quad 232.
\end{equation}
The map $T$ is injective on this orbit. Two roots
with the same image differ by a multiple of $\delta$,
and equality of norms forces that multiple to vanish
since $\lambda>0$.

It follows that $x=u j v^{-1}$ with $u,v$ on
\eqref{eq:affine434eight} and $j\in W_{\{1,3\}}$,
the stabilizer of $H$. Full support requires one
of $u,v$ to be $0$ or $02$. Thus $\ell(x)\le7$,
and equality would require $02$ paired with $132$
or $232$. The roots for $02$ and $132$ are
\[
   H+2a\alpha_0+\alpha_2,\qquad
   H+\alpha_1+\alpha_2+\sqrt2\alpha_3 .
\]
Their pairing is $-2a^2-\sqrt2 a-1/2\le-1$, which
is impossible. The root for $232$ is
$H+2\alpha_2+\sqrt2\alpha_3$. Its average with
the root for $02$ dominates
$H+a\alpha_0+\alpha_2+\alpha_3/\sqrt2$
with difference supported on $F$. The latter has
squared norm $1/2-a^2\le0$, contradicting the
positivity proved with~\eqref{eq:affine434positive}.
This gives the full-support bound.
\end{proof}

\begin{example}\label{ex:affine434sharp}
Adjoin to $F$ one letter $h$ joined to $1,3$ by
labels $3,4$, respectively. Every four-letter
subdiagram is nonspherical. Indeed $h012$ is
affine of type $\widetilde B_3$, $h013$ and $F$
are affine of type $\widetilde C_3$, $h023$
contains the affine path $2,3,h$, and $h123$
contains a cycle. Let $p^{-1}=w_{\{0,1\}}w_{\{h,0,1\}}$.
The second parabolic has type $B_3$, so $p\in W^F$
and $p$ inverts all its positive roots outside
$\{0,1\}$. In particular it inverts
\[
     101\alpha_h=\alpha_h+\sqrt2\alpha_0+2\alpha_1
                     =\delta'-\alpha_2,
\]
where $\delta'$ is the null root on $h012$.
The length-eight word $w_{\{0,1,2\}}s_2$ fixes
this root. Thus additivity can fail at eight.

Reverse the diagram, so $h$ now meets $0,2$ by
labels $4,3$. Take
$p^{-1}=w_{\{0,2\}}w_{\{h,0,2\}}$.
Again $p\in W^F$, and $p$ inverts $02\alpha_h$.
The element $x=02\cdot13\cdot20$ fixes this root
and has full support and length six. For the length,
the interior point $(1/4,1/2,3/4)$ goes to
$(-3/4,3/2,-1/4)$. The three coordinate walls
$t_1=0,t_2=1,t_3=0$ and the three walls
$t_1+t_3=0,t_2-t_3=0,t_1-t_2=-2$ separate the
two alcoves. Hence this bound is also attained.
\end{example}

\subsection{The corner at the additional factor}
\label{sub:starcorner}

We keep the spherical rank bound three. The following
separation property holds even if the ambient group
has infinite pair exponents.

\begin{lemma}\label{lem:starangle}
Let $F=\{0,2,3\}$ with $0$ commuting with $2,3$ and
$m_{23}=5$. Write $d=w_F$, $J=\{2,3\}$, $v_0=w_J$.
For every $u\in W^F$ the products
\[
       u\cdot d\cdot u^{-1},\qquad
       u\cdot d s_i\cdot u^{-1}\quad (i=2,3)
\]
are length-additive, with $d s_i$ regarded as a single
middle element.
\end{lemma}
\begin{proof}
Use orthogonal projection $P_F$ as in
Lemma~3.11 of~\cite{SeriesV}, with components $P_0$
and $P_J$. For an exterior positive root $\beta$ we claim
\begin{equation}\label{eq:starangle}
       2\|P_0\beta\|^2+(1+c)\|P_J\beta\|^2\ge2,
                  \qquad c=\cos(\pi/5).
\end{equation}
Every outside letter $h$ has $\|P_F\alpha_h\|^2\ge1$
by the Schur complement, since $F\cup\{h\}$ cannot
be spherical. If $h$ is joined to $J$, a stronger bound is
\[
           \|P_F\alpha_h\|^2\ge
           M=\tfrac12+\frac{1}{4(1-c^2)}.
\]
Indeed, writing $A=c_{h2}, B=c_{h3}$, the norm squared is
$c_{h0}^2+(A^2+2cAB+B^2)/(1-c^2)$.
Two nonzero entries $A,B$, or one of size at least
$1/\sqrt2$, suffice. For a single entry $1/2$ the
bound one already requires $c_{h0}^2\ge1/2$ since
$1/4+1/(4(1-c^2))<1$.
If such an $h$ occurs in $\beta$, the last argument of
Lemma~3.11 of~\cite{SeriesV} gives
$\|P_F\beta\|^2\ge M$: the exterior projections
$(1-P_F)\alpha_k$ have nonpositive squares and mutual
pairings, and the $h$ coordinate is at least one.
Now $(1+c)M>2$. Otherwise the support is disconnected
from $J$, so $P_J\beta=0$ and $\|P_0\beta\|^2\ge1$.
Here we use connectedness of the support of a positive
root, also immediate from the increasing-coordinate
construction in that lemma. This proves~\eqref{eq:starangle}.

The element $d s_i$ acts by $-1$ on the line of $0$
and by a rotation through $\pm4\pi/5$ in the plane of $J$.
Consequently $(\beta,d s_i\beta)\le-1$. Two such positive
roots cannot both be inverted by $u$, by the dihedral
argument of Lemma~5.2 of~\cite{SeriesV}. If $\beta$
and $d\beta$ were both inverted, then for $i=2$ either
$s_i\beta\le\beta$ or $d s_i\beta\le d\beta$, the
differences being supported on $F$, since $d$ sends a
simple root in $J$ to a negative simple root. In the
first case $s_i\beta,d\beta$, and in the second
$\beta,d s_i\beta$, are inverted by $u$ since $u\in W^F$.
Both alternatives contradict the result for $d s_i$.
Apply Lemma~\ref{lem:grammotion} with $y=u^{-1}$.
\end{proof}

\begin{proposition}\label{prop:starcorner}
Let $S$ be finite. Suppose every spherical subset has at most three
members. At a positive integral weight the identity
$\ba=f^+$ implies {\rm(H1)--(H4)}.
\end{proposition}
\begin{proof}
By Theorem~\ref{th:stargram} we have {\rm(T)} and P15.
Proposition~4.9 of~\cite{SeriesII} identifies the rows
with right cells. We will use
Corollary~\ref{prop:affshortnine} for short elements
of the affine path.

Fix a row $D$ at value $e$ and let $n$ be the minimum
length in the corner $D\cap D^{-1}$. If every shortest
index has a spherical factor of value $e$, the proof
of Theorem~3.20 of~\cite{SeriesV} applies on this row.
Indeed only the shortest indices there require such
factorizations, once P15 and the row description are
known. Suppose then that a shortest $z$ has no such
factor. 
First suppose $z$ has a factor of value $e$ in
$W_F$ with $F\in\mathcal A$. After absorbing parabolic
ends write
\[
       z=P\cdot k\cdot Q,\qquad k\in W_F,\qquad
       P,Q^{-1}\in W^F,\qquad \ba_F(k)=e .
\]
Here we use P12 and monotonicity. The choice of $z$
excludes a spherical factor of $k$ of value $e$, so
$\ell(k)\ge10$ by Corollary~\ref{prop:affshortnine}.
Invert $z$ if necessary to have $\ell(P)\le\ell(Q)$.
Let $d$ be the distinguished element in the intrinsic
right cell of $k$. As in Theorem~3.6 of~\cite{SeriesV},
$P d\in D$ by lifting the right equivalence.
With $u=t_{P d}$ one has
\[
       u(n_dt_d)=u,\qquad
       [v^0](T_P c_d T_{P^{-1}})=n_d u u^* .
\]
The first equality follows by extracting degree $e$
in $(T_P c_d)c_d=T_P(c_d c_d)$, using parabolic
minimality and the intrinsic selector. The second
is~\eqref{eq:starthrough} on the level. No unit for
the whole affine level is required. For each standard
index $j$ in $C_d$ with $\ell(j)>\ell(k)$ the product
$P\cdot j\cdot P^{-1}$ is reduced by
Lemma~\ref{lem:affine434corner}. An index $j$ with
$\ell(j)\le\ell(k)$ gives terms of length at most
$2\ell(P)+\ell(k)\le n$, with equality only for a
reduced product. The proof of
Lemma~3.10 of~\cite{SeriesV} now gives a single
constant basis vector in the corner and the integral
projection argument proves the selector assertion.

It remains to consider the case where $z$ has no
attaining factor in a spherical or indicated affine
subgroup. Inverting as necessary, write
\[
        z=P\cdot\xi\cdot Q,\qquad n=\ell(P)+16+\ell(Q),
               \qquad e=a+5b .
\]
Use $F,H,U,p,q,x'$ as in
Lemma~\ref{lem:435bridge}. Set
\[
        d=0v_0=w_F,\qquad p_1=s_2p,\qquad
        u=P p_1,\qquad v=Q^{-1}q^{-1}.
\]
We claim that $(u,d),(v,d)$ are pairs for $D$ in the
sense of Theorem~3.6 of~\cite{SeriesV}, with
$\ell(u)=\ell(P)+9$ and $\ell(v)=\ell(Q)+3$.

Since $\xi$ is a factor of $z$, monotonicity and
\eqref{eq:starcut} give $\ba(\xi)=e$.
For the first pair the coefficient of $C_\xi$ in
$T_{p_1}C_dT_q$ has degree zero by the coatom calculation
in Lemma~\ref{lem:435bridge}. That calculation
requires only $a,b>0$. By~\eqref{eq:starthrough} and
$n_d=1$ for the longest element,
$[v^e]h_{p_1d,dq,\xi}=1$. The same coefficient occurs
in the four-letter parabolic, with the same degree
bound by P12 under {\rm(T)}. By cyclicity and inversion
the reverse right arrow occurs in $C_\xi C_{(dq)^{-1}}$
within this parabolic. Hence $p_1d\sim_R\xi$ there. The element $P$ is shortest modulo
the whole four-letter subgroup on the right. Indeed
$2,3$ are left descents of $\xi$, whereas both
$0\xi$ and $1\xi$ have the factor $d$, the first
because $U$ starts in $v_0$ and the second by the
factorization of $x'$. Lift this right equivalence
with common prefix $P$. Since $P\xi\sim_R z$ by
comparison at equal value, $ud\in D$ and the first
length assertion holds.

For the second pair, the parabolic prefix of $\xi Q$
on $H$ is exactly $U$. Otherwise the suffix $010 Q$
would have a left descent in $H$, necessarily $2$
because $U$ has right descents $1,3$. It would then
begin with $20$ by commutation. But $U2=w_H s_1$
ends in $v_0$, giving $d$ in $z$. Thus the same
elementary left star operation as in
Lemma~\ref{lem:435bridge} takes $\xi Q$
to $x'Q=p\cdot d\cdot q\cdot Q$. In particular this
expression is reduced. Its suffix $d q Q$ has value $e$
and is left equivalent to it. As $z\sim_L\xi Q$ and
$z^{-1}\in D$, this gives the pair $(v,d)$, including
the asserted length and minimality.

The two costs are $2\ell(P)+24$ and $2\ell(Q)+12$,
with sum $2n+4$. If either is
at most $n+1$, the first paragraph of the proof of
Theorem~3.20 of~\cite{SeriesV} settles this row.
We may therefore assume that both are $n+2$, so
$n=2\ell(P)+22$. Use the pair $(u,d)$, whose outside
part ends in $p_1$.
By Lemma~\ref{lem:starangle} the top word of
$T_u C_d T_{u^{-1}}$ is reduced, as are both words
through the coatoms $d s_2,d s_3$. Their coefficients
have strictly negative degree. The remaining coatom
$v_0$ gives a product through
$T_{p_1}T_{v_0}T_{p_1^{-1}}$ in type $H_3$,
hence has length at most $2\ell(P)+15<n$.
Every lower term of $C_d$ starts with strictly negative
degree and can reach length $n$ only with no loss of
length. Therefore in lengths at least $n$ the sole
constant term is the top one, also in canonical
coordinates. By~(3.8) of~\cite{SeriesV} that constant
vector on the level is nonzero and supported in the
corner. It must be the single top vector. The integral
projection argument of Theorem~3.6 of~\cite{SeriesV} now
proves the selector assertion on $D$.

\end{proof}

\subsection{Reduction of the enlarged formula to paths}
\label{sub:starreduce}

\begin{theorem}\label{th:starreduce}
Let $S$ be finite and let every spherical subset have
size at most three. At a positive integral weight the
following are equivalent.
\begin{enumerate}
\item $\ba=f^+$ on $W$.
\item The same equality holds on every induced four-vertex
path with finite edge labels and at least one spherical
consecutive triple.
\end{enumerate}
Either condition implies P1--P15.
\end{theorem}
\begin{proof}
The forward implication uses Theorem~\ref{th:stargram}
and P12 under {\rm(T)}. For the converse work first on
$2$-spherical subsets, inducting on their rank. In ranks
at most three use finite type and Theorem~4.1 of~\cite{SeriesVI}.
Whenever the equality has been proved, we have {\rm(T)}
by Theorem~\ref{th:stargram}, the four integral properties
by Proposition~\ref{prop:starcorner}, and P12 by
restriction. Thus P1--P15 hold, as in the proof of
Theorem~4.1 of~\cite{SeriesVI}. These conclusions will be available
on all proper standard parabolics in each induction step.

For a direct product the assertions about $\ba$ follow
by tensor products. The finite maxima add by placing the
attaining factors together. Each additional path,
$4,3,4$ or $4,3,5$, contains a spherical triple. No
vertex in another component can therefore occur under
the rank bound. This proves the direct product step for
$f^+$ as well.

Take an irreducible system. By
Proposition~\ref{prop:starcut} and the order of first
appearances a shortest counterexample to
\eqref{eq:stargram} requires rank four or five and one
of the diagrams in Corollary~\ref{cor:gramtriangleclass}.
In rank four, paths without a spherical consecutive
triple satisfy Theorem~\ref{th:path3}. For stars with
no irreducible spherical triple use
Theorem~\ref{th:paircomponents}. The other nonspherical
stars are covered by Theorems~\ref{th:starlarge}
and~\ref{th:starsmall} and Proposition~\ref{prop:star334}.
Neither additional path occurs in a star.
For $K_{2,3}$ the four-vertex subdiagrams are stars
and four-cycles, so Corollary~\ref{cor:gramKfull}
applies in its original form.

For precision, the following are the uses of the proper
parabolic hypotheses in the two remaining diagrams.
\begin{enumerate}
\item For a cycle with a leaf use the proof of
Proposition~\ref{prop:leaflast} with
Proposition~\ref{prop:starcut} for the cuts. In reducing
to the four-cycle all factors used for lower bounds
are spherical. The first-edge argument of
Lemma~\ref{lem:leafpath} involves only edge squares,
the restricted pairs and lower bounds on factors, so
also applies. In Lemmas~\ref{lem:leafmarked}
and~\ref{lem:leaftrace} and the proof of
Proposition~\ref{prop:leafend} the complementary path
is used through the intrinsic square, descents and
trace inequalities. In particular the shifts of
Section~\ref{sub:gramshift} use the intrinsic values,
and all comparisons with $f(x)$ need only $N>f(x)$.
The path $f-i-g-j$ may itself have labels $4,3,4$ or
$4,3,5$. In the trace substitutions of
Lemma~\ref{lem:leaftrace} the subsets $M_1,M_2$ are
used only when contained in a descent set, hence
are spherical. The filtration on $D$ throughout these
substitutions is the intrinsic one.
Thus the same inequalities exclude a shortest failure.
\item For a five-cycle the first-edge argument of
Lemma~\ref{lem:gramP5prefix} again only requires the
cut and the lower bounds. Apply Lemma~\ref{lem:gramP5single}.
The estimates for the lifts, including those with
fixed outside multipliers in
Propositions~\ref{prop:gramP5H} and~\ref{prop:gramP5one},
use Lemma~\ref{lem:starfunctional} in the proof of
Lemma~\ref{lem:gramP5projection}. The use of an actual
attaining prefix in Proposition~\ref{prop:gramP5H}
is on the path $i-f-g-j$ remaining after deletion of
$r$. Its labels are $m_{if},4,3$. Both additional
paths have middle label three, so the ordinary formula
holds on this $D$ by induction. All other lower bounds in
the proof of Theorem~\ref{th:gramP5} are spherical,
including those for the alternative with a marked
root. This gives the same contradiction for the
enlarged test.
\end{enumerate}
Theorem~\ref{th:stargram} completes the rank induction.

Finally apply Theorem~4.8 of~\cite{SeriesV}. Every spherical
subset and every path contributing to~\eqref{eq:starcut}
lies in a maximal $2$-spherical subset. A reduced factor
of a reduced factor is itself a reduced factor, so
(4.13) of~\cite{SeriesV} gives exactly $f^+$.
\end{proof}

\section{Four-vertex paths with a spherical triple}\label{sec:fourpaths}

\subsection{A path with an end of type \texorpdfstring{$A_3$}{A3}}
\label{sub:path33}

We consider a path
\[
          a\ \stackrel{3}{-}\ b\ \stackrel{3}{-}\
          c\ \stackrel{p}{-}\ d,\qquad 6\le p<\infty .
\]
Put $A=\cos(\pi/p)$, $\Delta=1-A^2$, $l=L(a)=L(b)=L(c)$,
$k=L(d)$, $F=\{c,d\}$, $M=\{b,c,d\}$, $J=\{a,b,c\}$
and $W=p(k+l)/2=L(w_F)$. We assume positive integral
weights. The proper parabolics have the factor formula
and the cell properties by finite type and
Theorem~4.1 of~\cite{SeriesVI}. We work throughout with a shortest
counterexample $x$ at a step $N$ of
Theorem~\ref{th:gramtest}. In particular $N>f(x)$.
For a parabolic prefix $x=U\cdot y$ we use
Lemma~\ref{lem:gramcut} with $g(T_w)=\mathsf T_{y^{-1}}
\mathsf T_w\mathsf T_y$. Write $d_w$ for the degree of
the ordinary product $T_{y^{-1}}T_w T_y$, an upper bound
on $\deg g(T_w)$. If $U$ has full support on its parabolic,
some full-support index in the chosen lift must contribute
at $N$. For a proper active alternating word we use the signed
formula~\eqref{eq:pathsigned} from \cite[Lemma~4.2]{XieComplete}.
For a longest word use the ordinary longest-element
formula, and for an additional commuting letter take
the product of the corresponding formulas.

We record a useful simplification for the signed formula.
If $h,j$ are the two generators of a finite dihedral
parabolic with $L(h)>L(j)$, then
\[
 \deg g(T_{hj}),\ \deg g(T_{jh})\ \le N-L(h)
\]
for the parabolic factorization on this pair. Indeed expand
$T_{hj}=(C_h-v^{-L(h)})(C_j-v^{-L(j)})$ and use
(3.19) of~\cite{SeriesV} on the canonical terms, since $C_h C_j=C_{hj}$
and the intrinsic value of $hj$ is $L(h)$. The same proof
applies with an additional commuting generator $a$ in the
parabolic and in the standard index, subtracting $L(a)$
from the bound. Thus the two-letter terms, with or without
that extra generator, cannot contribute for an active proper
dihedral prefix, since $L'(hj)=L(h)-L(j)$.

Use letters also for simple roots. For a common pair
on a parabolic $D$ with full-support index let $H$ be
the antidominant root from Lemma~\ref{lem:grammotion},
$e_i=-(H,i)$ for $i\in D$, and let $\lambda$ sum the
coordinates after applying $y^{-1}$. We repeatedly use
\[
  \lambda\left(H+\sum_{i\in D}e_i i\right)<0,\qquad
  e_i^2+e_j^2+2c_{ij}e_i e_j<1\quad(i\ne j\text{ in }D)
\]
and the inversions $H,iH$ for $i\in D$.
An effective step at pairing at most $-1$ is excluded
as in Lemma~\ref{lem:path3support}. A vector with
nonnegative coordinates and nonpositive simple pairings
stays nonnegative, as do all its translates. In particular
\[
                        \delta=b+2c+2A d
\]
has this property. At $p=6$ all proper subdiagrams are
finite or affine, so any nonzero nonnegative vector of
nonpositive norm stays nonnegative. Indeed a reflection
making a coordinate negative for the first time would
make the norm strictly positive by the form on the
remaining coordinates.

\begin{lemma}\label{lem:path33front}
The parabolic prefix of $x$ on $J$ cannot have full
support.
\end{lemma}
\begin{proof}
Suppose the prefix $U$ in $x=U\cdot y$ on $J$ has full support.
The strict decrease on proper suffixes from
Theorem~3.33 of~\cite{SeriesV} leaves just $acb,w_{\{a,b\}}c,w_{\{b,c\}}a,w_J$,
with values $2l,3l,3l,6l$ respectively. In
lexicographic order the full-support permutations other
than these four are
\[
 2341,\ 2431,\ 3142,\ 3412,\ 3421,\ 4123,\ 4213,\ 4231,\ 4312 .
\]
Deleting respectively the initial letters
$a,a,b,b,b,c,c,a,b$ preserves the insertion shape,
so preserves the value by Section~\ref{sub:properties}.
We use adjacent transpositions $a,b,c$ in this order.
For the four possibilities the ordinary square
$T_{U^{-1}}T_U$ suffices. For $acb$ its only full-support term is $bacb$ with
degree $2l$. For $w_{\{a,b\}}c$ the terms are $cvc$ with
$v=ab,ba,aba$, of degrees at most $l\ell(v)$, and similarly
with $a,c$ interchanged for $w_{\{b,c\}}a$. For $w_J$ the
bound at $w$ is $l\ell(w)$. These follow by squaring the inner commuting or longest
factor and then multiplying by the outer letter on both
sides. The calculation with the ordinary square is valid
directly by the projection argument before deletion
in Lemma~\ref{lem:gramcut}. Its full-support part
must alone contribute at degree $N$.

We give the root bounds for these terms. Write
\[
 H=T d+X c+Y b+Z a,\qquad
 (e_a,e_b,e_c)=(Y/2-Z,(X+Z)/2-Y,AT+Y/2-X).
\]
We claim that the only possibilities are $H_0=d$,
$H_1=d(c)$ and $H_2=dc(d)$, of weights $k,l,k$.
For the endpoints $g H_i$, the allowed $g$ belong to
$\{1,c\},\{1,c,b,ab\},\{1,b\}$, respectively. Use $H_1$
only for $p=6,7$ and $H_2$ only for $p=6$.
To see completeness for $p\ge7$, the vector
$d+A c+b/3$ has norm $1-A^2+1/9-A/3<0$
and stays nonnegative by the triple observation of
Section~5.2 of~\cite{SeriesV}. For example
$\cos(\pi/7)>9009/10000$ by the cubic
$8z^3-4z^2-4z+1=0$. Therefore $X+Z<2T/3$.
If $Y>0$ then $1\le Y\le(X+Z)/2<T/3$ and
$e_c>(A-2/3)T+1/2>1$. Thus $Y=Z=0$ and $X<2$
by $e_b<1$. The dihedral root list gives just
$d,d(c),dc(d)$ after imposing $e_c\ge0$.
For the last root $e_b=A$, $e_c=A(4A^2-3)$ violate
the pair inequality, and for $d(c)$ the values
$1/2,2A^2-1$ violate it when $p\ge8$.

At $p=6$, the coordinates on $a,b,c,d$ lie in
$\mathbb Z^3\times\sqrt3\mathbb Z$ or in
$(\sqrt3\mathbb Z)^3\times\mathbb Z$, directly by
reflection. Thus $e_i$ is $0,1/2$ or $\sqrt3/2$.
The vector $H+\sum e_i i$ has positive norm
$1-\sum e_i^2-e_a e_b-e_b e_c$. Hence only a single
$\sqrt3/2$ or at most two entries $1/2$ can occur.
For $e=(e_a,e_b,e_c)^{\rm tr}$ and
\[
       B=\begin{pmatrix}3/2&1&1/2\\1&2&1\\1/2&1&3/2\end{pmatrix}
\]
the equations are
$1=e^{\rm tr}B e-T^2/8$ and
$(Z,Y,X)^{\rm tr}=B((0,0,AT)^{\rm tr}-e)$.
With $T>0$ and nonnegative coordinates they leave
$(0,0,\sqrt3/2),(0,1/2,1/2),(0,\sqrt3/2,0)$,
giving the three displayed roots.

Starting from $H_0$, the second effective move would
give $d+2A(c+b)$, which dominates $\delta/(2A)$
with differences on $J$. Starting from $H_1$, using
both $b,c$ would give a step at pairing at most $-1$.
The stabilizer is generated by $a$, giving the indicated
list. Starting from $H_2=2d+\sqrt3 c$ at $p=6$,
the move $cb$ gives a root dominating $2\delta/\sqrt3$.
The move $ab$ would give three inversions with sum
\[
       H_2+bH_2+abH_2=\sqrt3\,dcba(\delta),
\]
also impossible. This proves the restrictions on the endpoints.

For clarity, the endpoint count can be made by permuting
four positions, with $a,b,c$ the successive adjacent
swaps. Represent the three orbits by the tuples
$1112,1123,1122$ respectively. Their stabilizers are
exactly the corresponding zero-pairing parabolics.
We must map a tuple of each list back into the same list. The three lists are
\[
    \{1112,1121\},\quad
    \{1123,1132,1213,2113\},\quad
    \{1122,1212\}.
\]
For a full-support word each list contributes at most
one tuple. Scanning the thirteen full-support permutations in one-line
notation gives the following simple rule. The first list
contributes for all except $3412,3421,4312,4321$.
The second contributes only for
$2341,3241,4123,4213,2413,3142$, and the third only for
$2413,3142,3412$. Omit orbits excluded at the given edge
label.

A contribution from $H_0$ forces inversion of $c(d)$,
so $cy$ starts in $w_F$ and $f(x)\ge W$ whenever
$U$ can end in $c$. A contribution from $H_2$ forces
inversion of $bH_2$. Both $y$ and $by$ invert $H_2$
and do not invert $c$, so they start in $dcd$. Indeed
they also invert $d$ and $d(c)$ by decreasing the
$c$ coordinate after rescaling. Write $y=d y_1$.
Both $y_1$ and $by_1$ start in $cd$. Since $by_1$
also starts in $b$, it starts in $bcb$ and $y_1$
starts in $cb$. Thus $y_1=cbd V$ by commutation.
Now $by_1=cbcd V$ starts in $cd$, so $bcd V$ starts
in $d$, and hence $cd V$ starts in $w_F$. Consequently
$f(x)\ge W$ whenever $U$ can end in $b$, since
$b$ commutes with $d$.

For $acb$ the bound including the common roots is
$2l+k$ if there is any contribution at all, covered
by $W$. For the two squares with a longest rank-two factor
the bound is $3l$ without $H_0$ and at most $3l+k$
with it, since the length-five word is $4231$.
Here $U$ can end in $c$. For $w_J$, the bound is
at most $6l$ if neither $H_0$ nor $H_2$ occurs.
Otherwise it is at most
$\max(6l,5l+k,4l+2k)\le\max(6l,W)$.
Thus no full-support term can contribute at $N$,
by Lemma~5.5 of~\cite{SeriesV}.
\end{proof}

\begin{lemma}\label{lem:path33mixed}
Write an $F$-antidominant root as
\[
        H=T b+Z a+P c+Q d,\qquad
        u=T/2+A Q-P,\quad v=A P-Q .
\]
Suppose $T>0$, $0<Z<T$ and
$E=u^2+v^2+2Auv<1$. Then $p=6$, $T=P=3$,
$Q=\sqrt3$, and $Z=1$ or $2$.
\end{lemma}
\begin{proof}
Orthogonal projection as in Lemma~\ref{lem:path4local}
gives
\[
             E=\Delta+(1/4-\Delta)T^2+\Delta Z(T-Z).
\]
Both $Z$ and $T-Z$ are positive root coordinates, using
also the reflection by $a$. When $p=6$ the coordinate
lattices in the proof of Lemma~\ref{lem:path33front} and
$Z(T-Z)<3$ force $Z,T-Z$ to be integers, and $u,v$
to belong to $\frac12\mathbb Z$ and
$\frac{\sqrt3}2\mathbb Z$, respectively. Of the possibilities
$E=1/2,3/4$, only $3/4$ occurs, with $u=0,v=\sqrt3/2$.
This gives the assertion.

For $p\ge7$ build a positive root from a simple root
by increasing coordinates. If it starts at $d$, the
first appearance of any of $c,b,a$ is at least $2A$.
If it starts in $J$, the initial positive coordinates
before using $d$ are ones. The first appearance of $d$
is $2A$, and a subsequent increase of the $c$ coordinate
from one gives at least $4A^2-1>2$, or at least
$4A^2$ if $b$ was already present. An increase of $b$
from one therefore gives at least $4A^2-1$, or at
least $4A^2$ if $a$ was already present. The same
lower bound $4A^2-1$ follows for an increase of $a$
from one. Thus $Z,T-Z$ are each one or at least $2A$.
They cannot both be one since $Z=1$ forces a start in
$J$ and then $T\ne2$. But
\[
        E\ge \Delta+(1/4-\Delta)(1+2A)^2+2A\Delta>1,
\]
the last expression being increasing for $A\ge9/10$
and already greater than one at $9/10$. This is impossible.
\end{proof}

\begin{lemma}\label{lem:path33middle}
The parabolic prefix on $D=\{a,c,d\}$ cannot have
full support.
\end{lemma}
\begin{proof}
Write $x=a U\cdot y$ on $D$, $U\in W_F$.
For a common pair on $D$ the root $H$ has the form
in Lemma~\ref{lem:path33mixed}, with $T>0$,
$Z\le T/2$ and $E<1$. If $Z>0$, that lemma
gives $H=3b+a+3c+\sqrt3 d$, and the vector
$H+\sum e_i i$ has norm $1-E-e_a^2=0$,
impossible. Suppose $Z=0$ and $H\ne b$. Reflecting
at $b$ gives $P\ge T$, and $e_c\ge0$ gives
$A Q\ge T/2$. Now $H+\sum e_i i$ dominates
$T(b+a/2+c+A d)$ with differences on $D$.
Reflecting the vector in parentheses first by $b$,
then by $a$, leaves $b/2+c+A d=\delta/2$, a contradiction.
Hence $H=b$.

The possible endpoints are
\[
             a^\epsilon z b,\qquad
             \epsilon\in\{0,1\},\quad z\in\{1,c,dc\},
\]
where $z b$ here denotes $z(b)$. The next move by $c$
would have pairing $1/2-2A^2\le-1$. Full support
forces $a(b)$ and $c(b)$ to be inverted, so $y$
starts in $bac$. The root $adc(b)$ has pairing
$1-2A^2-1/2\le-1$ with $c(b)$, and $dc(b)$
has the same pairing with $ac(b)$. Thus $adc(b)$
is excluded, and $dc(b),ac(b)$ cannot both occur.
Applying the dihedral words to the three positions
$1,c,dc$ with stabilizer $\langle d\rangle$ now
gives at most two pairs for a full-support $w=a v$.
Here $v$ must be $dc,cd,dcd$ or $cdc$. The last two
require inversion of $dc(b)$ and $ac(b)$ respectively.
All these roots have weight $l$. Inversion of $ac(b)$
means that $y$ starts in $bacb$. Inversion of $dc(b)$
means that $y$ starts in $ba\cdot(d w_F)$. Indeed
$by$ then inverts $d(c)$ but not $d$, so has the
dihedral prefix $d w_F$, and the left descent $a$
commutes with $F$.

By Corollary~\ref{lem:gramsuffix} $U$ is longest,
active proper, or has length two with heavier initial
letter. For $U=w_F$, the sum to bound is
$l+L(v)+2l$, at most $W+l$ for $v=dc,cd,dcd$.
For $v=cdc$ we have the additional factor $w_J$
since $ca\cdot bacb=w_J$, so $k+5l\le\max(W+l,6l)$.
For active proper $U$ the two-letter terms were
excluded at the start of this subsection. Put
$E_U=\ba_F(U)$. If $k>l$ then
$l+L'(cdc)+2l=k+l\le E_U+l$.
For $dcd$ the end $d$ of $U$ and the prefix
$ba\cdot(d w_F)$ of $y$ give $a w_F$ as a factor
by commutation, and $l+L'(dcd)+2l=2k+2l\le W+l$.
If $l>k$, the bound for $dcd$ is $2l-2k+2l$,
at most $E_U+l$ since $p\ge6$. For $cdc$ the
factor $w_J$ again suffices.

If $U=cd$ the initial segment $acdbac=acbadc$
is impossible by Lemma~\ref{lem:path33front}.
If $U=dc$, use the ordinary square. Its only
full-support term on $D$ is at $acdc$, with coefficient
of degree $k+l$. A contribution forces $y$ to start
in $bacb$, so $x$ starts in $d w_J$ and contains
$d w_{\{a,b\}}$. Its weight $k+3l$ suffices.
This proves the lemma.
\end{proof}

\begin{lemma}\label{lem:path33initial}
The shortest counterexample starts with the two
letters of $F$ in some order. In its parabolic
factorization $x=U\cdot y$ on $F$, the only left
descent of $y$ is $b$.
\end{lemma}
\begin{proof}
No expression can have $c$ last new by
Proposition~\ref{prop:laststar}. The previous two
lemmas exclude $d,b$ last new. Thus any two initial
letters are among $b,c,d$. Each such prefix already
satisfies the order condition, since each pair is
spherical. By the last assertion of Lemma~\ref{lem:gramorder}
we may retain this particular prefix while arranging the
remaining first appearances. The pair cannot be $b,d$,
since the next new letter would give either a
prefix on $a,b,d$ or the forbidden nonspherical
star at $c$.

If they are $b,c$, the prefix is $w_{\{b,c\}}$
by Corollary~\ref{lem:gramsuffix}. Denote the
remaining word by $z$. Its only left descent is
$d$ by Lemma~\ref{lem:path33front}. For a common
pair with a full-support index on $b,c$ write
$H=T d+R a+P c+Q b$. We have $T>0$ by left
minimality on $J$. Suppose $R>0$. The projection
identity of Lemma~\ref{lem:path4local} gives
\[
        1>3/4+(A^2-3/4)T^2+R(AT-R)/2 .
\]
Consequently $R\ge 2AT/3$. Indeed for $AT\le3/2$
use $R\ge1$, and otherwise $R>AT-1/2$.
Reflection by $a$ gives $Q\ge R$, while
$e_c=AT+Q/2-P<1$ gives $P+R>4AT/3$.
It follows that
\[
 H+e_c c+e_b b
       \ \ge\ T\big(d+(4A/3)c+(2A/3)b\big)
\]
with differences on $J$. The vector on the right
has nonpositive norm in the triple $M$, a contradiction
by the triple observation. Thus all pairs lie in $M$
and Lemma~\ref{lem:path3first} applies. Its proof
uses only the support of the pairs and the proper
suffix property on $M$, giving a contradiction.
The last assertion for $F$ follows from
Lemma~\ref{lem:path33middle}.
\end{proof}

It remains to work on $F$ with $x=U\cdot y$ as
in Lemma~\ref{lem:path33initial}. Write $y=Y\cdot y_0$
on $M$ and put $d_w^M=\deg(T_{Y^{-1}}T_w T_Y)$.
The prefix on $M$ is $UY$ and has the strict proper
suffix property. For a full-support index $w$ on $F$
we call a common pair exterior if its roots have
positive $a$ coordinate. This coordinate is constant
under $W_F$. If there are no exterior pairs for $w$,
then $d_w=d_w^M$ by Lemma~\ref{lem:commontransfer}.

\begin{lemma}\label{lem:path33exterior}
An exterior pair for $w$ forces $a+b$ to be inverted
and $d_w\le d_w^M+l$. There are two mutually exclusive
possibilities. If $H=a+b$ then $w\in\{dc,cd,cdc\}$ and
$a+b+c$ is inverted. Otherwise $p=6$,
$H=a+3b+3c+\sqrt3 d$, $w\in\{dc,cd,dcd\}$ and
$b+c+\sqrt3 d$ is inverted.
\end{lemma}
\begin{proof}
Use the notation of Lemma~\ref{lem:path33mixed}.
We have $T>0$ by minimality on $a,c,d$, and
$Z\le T$ by reflection at $a$. If $Z=T$, then
$H=a(H')$ for a root $H'$ on $M$. Because $\lambda(a)>0$,
also $H',cH',dH'$ are inverted. Pairing $dH'$ with
$cH$ gives
\[
             \Delta+(1/2-\Delta)T^2<1 .
\]
Indeed their pairing is $1-2E-T^2/2$.
If $H'\ne b$, then $T>1$ by
$1=T(T-P/2)-uP-vQ$, and $T\ge2A$ by the
coordinate observation preceding
Lemma~\ref{lem:path3support}. This contradicts
the displayed inequality. For $H=a+b$, $cH=a+b+c$
is inverted, as is $c(b)$ by decreasing the $a$
coordinate. The next root $dcH$ has pairing
$1/2-2A^2\le-1$ with $c(b)$, so only $H,cH$ can
occur. Their stabilizer calculation gives the first
case, with at most one exterior root in $P(w,y)$.

If $0<Z<T$, Lemma~\ref{lem:path33mixed} applies.
For $Z=2$ the root $aH$ has smaller $a$ coordinate,
so $c(aH)$ is inverted. Its pairing with $dH$ is
$1-2E-1/2=-1$, impossible. For $Z=1$ we have
$u=0$, $v=\sqrt3/2$. Only $H,dH$ can occur,
since the next move by $c$ has pairing $-3/2$.
Here $a+b+c$ and $b+c+\delta$ both have pairing
$-1$ with $dH$, so neither is inverted.
Since
\[
 H=(a+b)+(b+c+\delta),\qquad
 dH=(a+b+c)+2(b+c+\sqrt3d),
\]
the two required inversions follow. The stabilizer of $H$ is
generated by $c$, giving the second case and again
only one exterior root for each index. Its weight is
$l$ by the coordinate lattices. The degree assertion
follows from~\eqref{eq:path3transfer}.
\end{proof}

In the second case $y$ starts in $ba\cdot(d w_F)$
by the argument of Lemma~\ref{lem:path33middle}.
In the first case $y$ starts in $bacb$, and
$dc(b)=b+c+2A d$ cannot be inverted since its
pairing with $a+b+c$ is $1/2-2A^2$. We refine
the degree bound in the first case.

\begin{lemma}\label{lem:path33degree}
Assume the first case of Lemma~\ref{lem:path33exterior}.
For $p\ge8$ we have $d_{cdc}\le l+k$.
For $p=6$ we have $d_{dc}=d_{cd}\le2(k+l)$
and $d_{cdc}\le2k+l$ if $b+c+\delta$ is not
inverted. If it is inverted then $d_{cdc}\le2l$
and $f(x)\ge6l$ whenever $U$ can end in $c$.
\end{lemma}
\begin{proof}
For the index $cdc$ the two projections of
$y,(cdc)^{-1}y$ on $J$ are $bacb,cba$, respectively.
Indeed $bacb$ is longest among the representatives
minimal on the left for $a,c$. The second word
inverts exactly $c,b+c,a+b+c$ on $J$, since
$cdc$ fixes $a,b+c$ and takes $b$ to
$b+4A^2 c+2A d$, which is not inverted by $y$.
The contribution on $J$ in~\eqref{eq:path3transfer}
is $l$ by
\[
       T_{abc}T_{bacb}
            =T_{cba}+\xi_c(T_{caba}+T_{w_J}) .
\]
The first case of Lemma~\ref{lem:path33exterior}
already lies in $J$.

Consider the other pairs, with $H=T b+P c+Q d$
on $M$. For $H=b$, the inversion $dc(b)$ is
excluded, leaving only endpoints on $J$. For $H\ne b$
we have $P\ge T$ by reflection at $b$, so
$Q>0$ by antidominance. Pairing $dH$ with $a+b+c$
gives
\begin{equation}\label{eq:path33limit}
       1>(2A^2-1/2)P-A Q\ge(A^2-1/2)P .
\end{equation}

Suppose $p\ge8$ and put $G=A^2-1/2\ge\sqrt2/4$.
Then $P<1/G$ and $Q<A/G$. Build $H$ by increasing
coordinates. For a start on $b,c$, the first positive
$d$ coordinate is $2A$. Since $Q\le AP$, the
$c$ coordinate must increase from one and becomes
at least $4A^2-1$. The next increase at $d$ would
give at least $2A(4A^2-2)\ge A/G$. With $Q=2A$
the middle expression of~\eqref{eq:path33limit} is at
least $(2A^2-1/2)(4A^2-1)-2A^2>1$.

For a start at $d$, the first $c$ coordinate is $2A$.
The case $Q=1$ gives at least $A(4A^2-2)>1$ in
\eqref{eq:path33limit}. Before the first increase
of $Q$ the $c$ coordinate cannot increase, since
the $b$ coordinate is at most $2A$. Thus $Q$ becomes
$4A^2-1$. The $c$ coordinate must then increase
by $Q\le AP$, giving $P\ge2A(4A^2-2)$. If $b$ was
already present, the bound is $2A(4A^2-1)>1/G$.
For $p\ge9$ even the former bound gives
$GP\ge8AG^2>1$. At $p=8$ the increase gives
$P=2A(4A^2-2)$ with $Q=AP$. The only possible
next step introduces $b$ with $T=P$, and a further
increase at $c$ would again give $2A(4A^2-1)$.
This leaves just $H=bcdc(d)$ of weight $k$.
Here $u=A$, $v=0$, and only $H,cH$ can occur,
since the next move would have pairing $-2A^2$.
For $cdc$ only $cH$ maps into this list, giving
the extra bound $k$.

Now $p=6$. The projection formula gives
$u^2+v^2+\sqrt3uv=1/4$. The coordinate lattices
give $(u,v)=(1/2,0)$ or $(0,1/2)$. The solutions
in the first case are $b+n\delta$ with integral
$n\ge0$, and in the second case
$B+n\sqrt3\delta$, $B=bc(d)=\sqrt3(b+c)+d$,
with integral $n\ge0$. Indeed the kernel of the
two pairing equations is spanned by $\delta$.
The left bound in~\eqref{eq:path33limit} leaves
only $b,b+\delta,B$. For $b+\delta$ the endpoints
are this root and $b+c+\delta$, since the next
image $dc(b+\delta)$ pairs to $-3/2$ with $a+b+c$.
For $B$ the list is $B,dB,cdB$ since the next
pairing is $-1$. For $dc$ the first two orbits
give just one direction of weight $l$ in $M$,
and the last gives at most two of weight $k$.
Apply Lemma~\ref{lem:commonparallel} and then
Lemma~\ref{lem:path33exterior}.

For $cdc$, if $b+c+\delta$ is not inverted,
the bound on $J$ plus the at most two roots
$B,cdB$ gives $l+2k$. Suppose it is inverted.
Then $y$ begins in $bcdcb$. Indeed $b+\delta$
is also inverted, its image under $cb$ is $d(c)$,
and the word after stripping $bc$ cannot start
in $c$, hence starts in $dc$. The next inversion
for $bcdcb$ is $b+c+\delta$.

We also have the prefix $bcab$. After $bc$ the
word therefore begins in $ab$ and $dcb$.
It begins in $adc$ by commutation. After the $a$
there are prefixes $b,dc$, and hence $dcbc$,
since $b,d$ commute. Write the word after $bc$
as $adcbc\cdot Z=dcabc\cdot Z$. It also starts
in $dcb$, so $abc Z$ starts in $b$ and hence in
$aba$. Therefore $Z$ starts in $a$ since $a,c$
commute. We have proved that
\[
             y=bcdcabca\cdot Z'=bcdcbabc\cdot Z' .
\]
If $U$ can end in $c$, this exposes $w_J$ by
\[
                  cbcdcabca=bcd\cdot bacbca=bcd\cdot w_J .
\]

The root $cdB$ cannot be inverted in this case.
Otherwise $dB$ is inverted as well. After removing
$bcdcb$ their images are $c(d)$ and $d$. Removing
the next $a$ preserves both, and the remaining word
starts in $bc$, hence inverts $b+c$. But
\[
       (b+c)+\tfrac1{\sqrt3}c(d)+\tfrac2{\sqrt3}d=\delta ,
\]
which cannot be inverted. Thus for $cdc$ only
$b+c,b+c+\delta$ can occur on $M$. These are
parallel, so the bound on $M$ is $l$ and the
exterior contribution costs at most another $l$.
\end{proof}

\begin{theorem}\label{th:path33}
For the four-vertex path with labels $3,3,p$,
$6\le p<\infty$, the conclusions of
Theorem~\ref{th:path4} hold.
\end{theorem}
\begin{proof}
Retain the notation of Lemma~\ref{lem:path33initial}.
Choose a contributing full-support index $w$ on
$F$, using the ordinary square for $\ell(U)=2$
and~\eqref{eq:pathsigned} otherwise. If it has no
exterior pairs then the single-triple proof of
Theorem~\ref{th:path3} applies with $r=d,s=c,t=b$.
In detail, the proof there excluding $U=sr$ uses
only the proper suffix property of $UY$ and the
active prefix property on $M$. For $U=rs$ use
the case of pairs on $M$ alone, and for the two
singleton cells use the estimates starting
at~\eqref{eq:path3six}. Thus one of the two cases of
Lemma~\ref{lem:path33exterior} occurs.

The length-two possibility $U=cd$ is always excluded
by the same argument for $sr$. If $U=dc$ then only
$cdc$ can contribute, requiring the first case. But
$dcbacb=badcba$ would give initial letters $b,a$,
contrary to Lemma~\ref{lem:path33initial}.

Suppose the second case occurs. In particular $Y$
begins in $bc$. If $U$ is active proper and $l>k$,
then $\ba_F(U)=3l-2k<3l$. The prefix $UY$ contains
$cbc$ as a proper suffix factor, hence must have
value greater than $3l$. An active prefix of this
value must have $c$ as a left descent by
Theorem~3.17 of~\cite{SeriesVI}, leaving only $c,U,cbc$,
a contradiction. Thus $U$ can end in $d$ and the
prefix $ba\cdot(d w_F)$ of $y$ exposes the factor
$a w_F$ in $x$. By~\eqref{eq:path3six} the total
degree in question is at most
$L(w)+d_w^M+l\le W+l\le f(x)$.

It remains to consider the first case. For $U=w_F$,
if $p\ge7$ use the bounds following~\eqref{eq:path3six}
and add $l$ for the exterior root. For $p=7$ we
have $k=l$, and for $p\ge8$ we have $W\ge4(k+l)$.
Thus $L(w)+d_w^M+l\le W$ for $dc,cd,cdc$.
At $p=6$ use Lemma~\ref{lem:path33degree}, giving
$L(w)+d_w\le W$ except possibly for $cdc$ in its
last case. There the bound $k+4l\le\max(W,6l)$
also suffices.

For $U$ active proper the two-letter terms have
already been excluded by the signed formula and
the canonical estimate. Consider $w=cdc$.
When $k>l$ we have $L'(cdc)=k-2l$.
For $p\ge8$ the bound $d_{cdc}\le k+l$ gives
at most $2k-l\le\ba_F(U)$. When $p=6$, a simpler
bound applies. In the notation of the proof of
Theorem~\ref{th:path3}, the active prefix ending
in $d$ excludes the prefix $b\cdot(dc w_F)$ of
$Y$. Hence $Y$ is one of $bc,bcd,bcdc,bcdcb$
and $d_{cdc}^M\le l$ by that proof. Adding the
exterior cost $l$ gives $L'(cdc)+d_{cdc}\le k$.

When $l>k$, the proper suffix factor $cbc$ in $UY$
forces $\ba_M(UY)>3l$, as in the second case above.
The active prefix attaining this value can only be
$U$, so $p\ge8$ and $\ba_F(U)>3l$. Now
$L'(cdc)+d_{cdc}\le 2l-k+l+k=3l$.
This completes the contradiction to the degree test.
The final assertions follow as in
Theorem~\ref{th:path4}.
\end{proof}

\subsection{An end edge of label four or five followed by three}
\label{sub:path53}

Retain the notation $a,b,c,d,A,\Delta,F,M,J,W,l,k$
of Section~\ref{sub:path33}, but change $m_{ab}$ to
$m=4$ or $5$. In particular $A=\cos(\pi/p)$ for
$p=m_{cd}\ge6$, $l=L(b)=L(c)$ and $k=L(d)$.
Write $B=\cos(\pi/m)$ and $\phi=2B$. At $m=5$,
$\phi$ is the golden ratio and $L(a)=l$.
We use the same shortest counterexample and the
same conventions for roots and degrees.

\begin{lemma}\label{lem:path53front}
Suppose $x=U\cdot y$ is the parabolic factorization
on $J$, with $U$ of full support. For each full-support
index $w\in W_J$ the common roots lie in at most three
$W_J$-orbits, each contributing at most one root.
The possible antidominant representatives are
$H_0=d,H_1=d(c),H_2=dc(d)$, of weights $k,l,k$,
respectively. Only $H_0$ can occur for $p\ge8$, and $H_2$
requires $p=6$. For the endpoints $gH_i$ the possible $g$ lie in
$\{1,c\}$, $W_{\{a,b\}}\cup\{c\}$, $\{1,b\}$ respectively.
The corresponding full-support indices lie in
\[
 S_0=\{cv,vc,cvc\},\qquad S_1=\{cv,vc\},\qquad
 S_2=\{acb,bac,bacb\},
\]
where $v$ ranges over the elements of $W_{\{a,b\}}$ of
support $\{a,b\}$.
If $H_1$ occurs with either other representative, $y$
contains $w_F$. The representatives $H_0,H_2$ are
incompatible.
\end{lemma}
\begin{proof}
Write $H=T d+X c+Y b+Z a$. For $p\ge7$ the argument
in the proof of Lemma~\ref{lem:path33front} works with
$X/2+BZ<T/3$ in place of $(X+Z)/2<T/3$.
It gives $Y=Z=0$. At $p=6$ let $G$ be the Gram
matrix on $J$ and set $e=(e_a,e_b,e_c)^{\rm tr}$
as in that proof. The strict positivity of the norm
of $H+\sum e_i i$ gives
$e^{\rm tr}(2I-G)e<1$. The eigenvalues of $G$ are
$1,1\pm\sqrt{B^2+1/4}$, so
\[
   1+\left(\frac{3(1-B^2)}{4(3/4-B^2)}-1\right)T^2
       =e^{\rm tr}G^{-1}e
       \le\frac{e^{\rm tr}(2I-G)e}{3/4-B^2}.
\]
Here the equality is the projection formula on $J$.
Consequently $T^2<4+B^{-2}\le6$. The only possible
positive simple pairing of $H$ is at $d$, so
$X<T/A<\sqrt8$, and $Y\le X/(2(1-B^2))$.

To see $Y=0$, first suppose the construction by
increasing coordinates starts in $J$. The first
$d$ coordinate is $\sqrt3 X_0$, where $X_0$ is
the $c$ coordinate at that time. The positive $c$
coordinates of roots on $J$ are $1,2B$, by the
simple reflections. The strict bound gives $X_0=1$.
A first increase of $X$ would give at least three
if the $b$ coordinate were positive. Otherwise it
gives two, and $T$ cannot increase while $X=2$.
A further increase of $X$ requires $Y$ to have
appeared with size two and hence gives at least
three. Ending at $X=2$, $T=\sqrt3$ contradicts
$T>AX$. Thus $X=1$. At this coordinate the bound
$Y\le1/(2(1-B^2))$ leaves only $0,1$ for $Y$.
This follows also by reflecting on $a,b$ from $c$.
For $Y=1$ we would have $Z\le B<1$ and hence
$Z=0$, contrary to $e_b\ge0$.

For a start at $d$, if $b$ appears it first has
coordinate $Y_0\ge\sqrt3$, equal to the then
$c$ coordinate. It cannot increase before $a$
appears, since $X<2Y_0$. Without $a$ the bound
$Y\le X/2$ is impossible. When $a$ appears with
coordinate $2B Y_0$, the $b$ coordinate must then
increase by $Z\le BY$. Its first increase gives
at least $4B^2 Y_0$, greater than
$\sqrt8/(2(1-B^2))$ for both $m$, a contradiction.
This proves $Y=Z=0$ in all cases.

We now recover exactly the same dihedral candidates
as in Lemma~\ref{lem:path33front}, using $X<2$ and
the pair inequality on $b,c$. The image list for $H_0$
is unchanged. For $H_1$, the first $b$ move adds at
least one to the $b$ coordinate, preventing a later
$c$ move by the pairing bound $-1$. After a $c$ move
no $b$ move is possible either. For $H_2$, after $b$
the pairing at $a$ is $-\sqrt3 B<-1$ and the $c$
move is excluded just as before. The stabilizers are
$W_{\{a,b\}},\langle a\rangle,W_{\{a,c\}}$ in this
order. For $H_0,H_2$ the two images cannot both be
sent back into the list by a full-support word.
Indeed a word permuting the two images takes their
difference to itself up to sign. After a possible
swap it is in the stabilizer of the original root
and fixes $c$ or $b$, respectively. The stabilizer
of $c$ in $W_{\{a,b\}}$ is $\langle a\rangle$,
and that of $b$ in $W_{\{a,c\}}$ is trivial.
For $H_1$ one of the endpoints must be $cH_1$
and the other an image under $W_{\{a,b\}}$.
Both orders cannot occur for a fixed $w$, since
$cv=v'c$ would force $v$ to commute with $c$
and lie in $\langle a\rangle$ by parabolic
intersection. This gives the asserted lists.

The orbits of $H_0,H_1,H_2$ force the respective
inversions $c(d)$, $\{bH_1,cH_1\}$ and $bH_2$.
The first and last roots have pairing $-1$
when $p=6$. For $H_0,H_1$ the word $y$ has
prefixes $c w_F$ and $dcb$, by $bH_1=d c(b)$.
After $dc$ the word starts both in $b$ and in
$dcd$. Any word with these two prefixes contains
$w_F$. Indeed after the first $d$ it starts in $b$
by commutation and in $cd$, so write it there as
$cbc Z$ with $bc Z$ starting in $d$. Then $c Z$
starts in $w_F$.

For $H_1,H_2$ use the argument of
Lemma~\ref{lem:path33front} at $p=6$. It gives
$y=dcbd V$ where $cd V$ starts in $w_F$.
The inversion of $cH_1=dcd(c)$ gives the prefix
$dcdc$ of $y$. Thus $b V$ starts in $c$, while
$V$ starts in $cdcd$. It follows that $V$ starts
also in $cb$. After its initial $c$ we again have
both $b$ and $dcd$ as prefixes.
\end{proof}

\begin{lemma}\label{lem:path53Hfront}
For $m=5$ the prefix on $J$ cannot have full support.
\end{lemma}
\begin{proof}
Use the sets $S_i$ of Lemma~\ref{lem:path53front}.
We give the finite calculation on $J$ in units of $l$.
Retain just the full-support elements $U$ for which
deleting any initial letter strictly decreases the
value, by Theorem~3.33 of~\cite{SeriesV}. Put
$E=\ba_J(U)$ and let $D_i$ be the maximum degree on
$S_i$ in the lift $h_0$ of Lemma~\ref{lem:cyclelift}.
Write $q=ababa$. The following recurrence gives the degree
bounds and the value test. In increasing length
form the canonical column of $u s$ from $C_u C_s$
by subtracting the bar completions of the nonnegative
parts at lower indices in decreasing length.
For each $U$ form $H_z=[C_z]T_{U^{-1}}T_U$ by
\[
     H_z=[T_z]T_{U^{-1}}T_U-\sum_{r>z}p_{z,r}H_r .
\]
The value $E$ is any $\Delta(z)$ for which
$\deg H_z=\Delta(z)$, by finite P1, P3 and P8 and
triangularity. Then $D_i$ is the maximum on $w\in S_i$
of the degree of
\[
             v^E\sum_{\ba_J(z)=E}([v^E]H_z)\,p_{w,z}.
\]
For a short enumeration of the indices take the
representatives minimal on the left for $a,c$,
starting at $1$ and appending a letter that increases
length and keeps both left ascents. Their numbers
at lengths zero through thirteen are
$1,1,2,2,3,3,3,3,3,3,2,2,1,1$.
Prepend $1,a,c,ac$ for the four elements over
each representative. For example for $U=acb$
the leading lift is $v^{2l} C_{bacb}$, giving $(D_0,D_1,D_2)=(l,l,2l)$.

Grouping the retained $U$ by $E/l=2,3,5,6,15$ leaves
$4,3,4,7,1$ respectively. To detail the comparisons, for
each $U$ and $i$ take the maximum of the degrees in the
displayed sum over $w\in S_i$, and then group by the
indicated descents. Throughout, $D_1+l\le E$, which suffices
if only the orbit of $H_1$ occurs. If the orbit of $H_0$ occurs and $c$
is a right descent of $U$, the prefix $c w_F$ of
$y$ gives $f(x)\ge W$.
Including a possible contribution from $H_1$,
the bound is $\max(D_0,D_1+l)+k$.
For $U=qc$ this is $5l+k$, covered by the factor
$qd$ since $cy$ starts in $w_F$. For all other
prefixes with $E\le5l$ it is at most $3l+k$.
For $E=6l$ use $5l+k\le\max(6l,W)$ and for
$w_J$ use $7l+k\le\max(15l,W)$.

If the orbit of $H_0$ occurs without a right descent
$c$, a simultaneous contribution from $H_1$ is
covered by $W$ by Lemma~\ref{lem:path53front}.
For $H_0$ alone we obtain $f(x)\ge l+k$ by
commuting the last letter of $U$
with the first $d$ of $y$. The only larger bound
needed is $2l+k$ at $E\ge5l$. For $k\le 2l$ this
is covered by $E$. For
$k>2l$ the factor $c w_F$ is active of value at least
$3k-2l\ge2l+k$.

For $H_2$ the recurrence gives $D_2\le2l$ except at
$w_J$, where $D_2=4l$. Thus $D_2+l+k$ for a simultaneous
contribution from $H_1$ is covered by $W$ or, at $w_J$,
by $\max(15l,W)$. With $H_2$ alone a right
descent $b$ gives the factor $w_F$ by the argument
in the proof of Lemma~\ref{lem:path33front}. Without this descent $D_2\le l$, and a right descent $a$ gives
the bound $l+k$ as above. The sole remaining case
$acbabc$ has $D_2<0$. These bounds contradict
Lemma~\ref{lem:gramcut} and the leading lift.
\end{proof}

\begin{lemma}\label{lem:path53tail}
Assume $m=5$ and $y$ is minimal on the left for
$a,c,d$. Consider a common pair with index $w$ on
$F$ of full support, or on $\{a,c,d\}$ of full
support. Its root $H$ from Lemma~\ref{lem:grammotion}
lies on $a,b$ if the index uses $a$, and also if
the index is on $F$ and $H$ has positive $a$
coordinate.
\end{lemma}
\begin{proof}
Write $H=T b+Z a+P c+Q d$ as in
Lemma~\ref{lem:path33mixed}, with $u=T/2+AQ-P$,
$v=AP-Q$. We have $T>0$ and
\[
       E=u^2+v^2+2Auv
          =\Delta+(1/4-\Delta)T^2+\Delta Z(\phi T-Z)<1 .
\]
In addition $P<2T$, for otherwise
$H+uc+vd$ dominates $T\delta$ with differences
on $a,c,d$, contradicting the negative sign.
If $Z=0$ and the index uses $a$, then $BT<1$
by the pair inequality. The coordinate bound on
$M$ from Section~\ref{sub:path3} gives $T=1$,
so $H=b$ by $1=T(T-P/2)-uP-vQ$.

If $Z>0$, reflection at $a$ gives $Z\le\phi T$.
For equality the index cannot use $a$ since
then $H$ would be antidominant also on $a$.
The root $aH$ has zero $a$ coordinate, and
$c(aH)$ is inverted by decreasing the $a$
coordinate in $cH$. Pairing this root with $dH$
gives $E+B^2T^2<1$. Since $T\ge1$ and $E\ge1/4$,
the coordinate bound applied to $aH$ gives $T=1$
as before.

Suppose $0<Z<\phi T$. Both $Z,\phi T-Z$ are
positive root coordinates, so $Z(\phi T-Z)\ge\phi T-1$.
Thus
\[
      1>(1/4-\Delta)T^2+\phi\Delta T,\qquad T<2/B<\phi^2 .
\]
On $J$, the possibilities for $(T,P)$ under this
last bound with $P>0$ are $(0,1),(1,1),(\phi,\phi)$.
To obtain these pairs, reflect $c$ and the five positive
roots on $a,b$, discarding $T\ge\phi^2$ and $P=0$.
More explicitly, at $P=1$ the pairs $(Z,T)$ are
$(0,0),(0,1),(\phi,1),(\phi,\phi^2),(\phi^2,\phi^2)$.
At $P=\phi$ they are $(1,\phi),(\phi,\phi),(\phi,\phi^2)$,
$(\phi^2,\phi^2),(\phi^2,2\phi)$. These are the two
$W_{\{a,b\}}$-orbits through $c$ and $a+\phi b+\phi c$,
exhausting the ten positive roots off $\{a,b\}$. Hence $Q=0$ forces $P=0$ by $u\ge0$.

Suppose $Q>0$ and build $H$ by increasing coordinates.
If $d$ is the starting letter, $b$ first appears
with $T_0=P_0\ge2A$. Before $a$ appears, $b$
could increase only if $P>2T_0$. In fact we need
only the last increase of $b$ after $a$ appears.
If $T_1$ is the $b$ coordinate at the first
appearance of $a$, we have $Z\ge\phi T_1$.
The strict condition $Z<\phi T$ requires a subsequent
increase at $b$. At the first such increase the
new value is at least $(\phi^2-1)T_1+P_0>2/B$.

For a start in $J$, let $P_0$ be the $c$ coordinate
when $d$ first appears. Then $Q\ge 2A P_0$,
so $P\ge2P_0$ by $v\ge0$. Just before the first
increase of $P$ the coordinates on $J$ form a root
on $J$, since intervening reflections on $a,b$
commute with $d$. With $T_0$ the then $b$ coordinate,
the new $c$ coordinate is $T_0+(4A^2-1)P_0$.
As $T_0\le P_0$, we have to increase $T$ afterwards
to have $P<2T$. This increase yields at least
$\phi Z_0+2P_0$ for the then $a$ coordinate $Z_0$.
Consequently $Z_0=0$. The eventual first appearance
of $a$ would again require a subsequent increase
at $b$ impossible by the preceding argument.
This completes the proof.
\end{proof}

For $m=5$ define
\[
 \begin{split}
 (R_0,R_1,R_2,R_3)&=(b,b(a),ab(a),a(b)),\\
 X_i&=c(R_i).
 \end{split}
\]
Thus $a R_i=R_{3-i}$ and $a X_i=X_{3-i}$, with
the letters acting on roots. After normalizing
the $b$ coordinate to one the $X_i$ are
$b+c+\eta a$ for $\eta=0,1/\phi,1,\phi$ in order.
Let $j$ be the number of these four roots inverted
by a word $y$ minimal on the left for $a,c,d$.
They form an initial segment since $\lambda(a)>0$.

\begin{lemma}\label{lem:path53small}
Suppose $j\ge2$ and let $V$ be the prefix of $y$
on $J$. Then $\ba_J(cV)\ge5l$ for $j=2$ and
$\ba_J(cV)\ge6l$ for $j\ge3$. The same bounds hold
for $acV$, and if $j=4$ then $acV=w_J$.
If $V'$ on $J$ has sole left descent $c$ and
\[
       \operatorname{Inv}(V')\cap\operatorname{Inv}(V)
                  =\{X_i:0\le i<j\},
\]
then $\deg T_{(V')^{-1}}T_V\le (j-1)l$.
\end{lemma}
\begin{proof}
In the enumeration of Lemma~\ref{lem:path53Hfront} keep the
representatives inverting $X_1$. For $j=2$ this leaves the
successive prefixes of $babcbabcab$ of lengths eight through
ten, together with $bacbab,bacbabc,babacbabacb$.
For $j=3$ the two words are $babcbabacba,babacbabacba$,
and $j=4$ leaves $babacbabacbab$. The finite value test
there gives $\ba_J(cV)=\ba_J(acV)=5l$ for the first five
words at $j=2$ and $6l$ for the sixth. Both extensions
at $j=3$ have value $6l$. At $j=4$ we have
$\ba_J(cV)=6l$ and $acV=w_J$.

For $V'$ start with $c$ and append letters keeping $a,b$
as left ascents. The intersection test using the positive
roots of Lemma~\ref{lem:path53tail} leaves
$cba,cbab,cbaba$ at $j=2$, the last two at $j=3$ and the
last one at $j=4$. Start at $(V')^{-1}$ and multiply by the
successive letters of $V$. At each descent the additional
term retaining the index adds one unit of degree. Taking
the largest sum gives the degrees in units of $l$, since all
leading signs are positive. These are $1,1,1$ at $j=2$,
$1,2$ at $j=3$ and $3$ at $j=4$ in the order just given.
\end{proof}

\begin{lemma}\label{lem:path53middle}
For $m=5$ the prefix of $x$ on $\{a,c,d\}$ cannot
have full support.
\end{lemma}
\begin{proof}
Write $x=aU\cdot y$ with $U\in W_F$ of full support.
Lemma~\ref{lem:path53tail} leaves $R_0$ and $R_1$
as the possible antidominant roots. On the latter
orbit the endpoints must belong to
$\{R_1,R_2,X_1,X_2\}$, since applying $d$ after
$c$ would be a step at pairing $-\phi A<-1$.
On the former orbit the list is
$R_0,R_3,X_0,X_3,dX_0,dX_3$ before imposing
compatibility. As in Lemma~\ref{lem:path33middle},
$dX_3$ is incompatible with $X_0$, and $dX_0$
with $X_3$. Also $(dX_0,X_1)=\phi(1/2-2A^2)<-1$.
Full support forces $cH$ to be inverted.
In particular $y$ starts in $bc$.

For $w=a v$ the possible contributions follow by
applying the words on $c,d$ to these lists.
If $dX_0$ contributes, only the $R_0$ orbit occurs
and $v=dc,cd,dcd$ with at most two roots.
Here $R_3$ is inverted by full support, so $y$
starts also in $ba$, and hence in $ba\cdot(d w_F)$
as in Lemma~\ref{lem:path33middle}. In all other
cases $v=dc,cd,cdc$. For $dc,cd$ there are at most
$j$ roots, since $dc$ maps $X_i$ to $R_i$ and its
inverse reverses this. For $cdc$ the two endpoints
are $X_i,X_{3-i}$, so $j\ge3$ and the count is
two for $j=3$, four for $j=4$. All weights are $l$.

If $U=cd$, the prefix $acdb=acbd$ contradicts
Lemma~\ref{lem:path53Hfront}. If $U=dc$ use
$adcbc=ab dcb$, impossible since $c$ cannot be
last new by Proposition~\ref{prop:laststar}.
For $U=w_F$ we have $f(x)\ge W+l$.
With at most two roots the bound for $dc,cd,dcd$
is at most $W+l$. For $dc,cd$ with $j=3$ and
$cdc$ with $j=3$ the total is at most $k+5l$,
covered by $\max(W+l,6l)$ since $acV$ occurs.
For $j=4$, $acV=w_J$ and the upper bound
$k+7l$ is at most $\max(W+l,15l)$.

Finally suppose $U$ is active proper. Use
\eqref{eq:pathsigned} with the extra commuting
letter $a$ and discard the two-letter terms as
in Section~\ref{sub:path33}. For $dcd$ with $k>l$
the prefix $ba\cdot(d w_F)$ exposes $a w_F$ and
the bound is $2k+2l\le W+l$. For $l>k$ it is
$4l-2k\le \ba_F(U)+l$. For $cdc$ and $l>k$
the bounds are $5l-k$ at $j=3$ and $7l-k$ at $j=4$.
Use $acV$ as before. For $k>l$ the bound at $j=3$
is $k+l$. At $j=4$ the bound is $k+3l$.
Here $X_3$ inverted implies $R_3$ inverted, so $ay$
starts in the longest word on $a,b$. Since $U$
ends in $d$, this gives a factor of weight $k+5l$.
The degree test is therefore impossible in every case.
\end{proof}

\begin{lemma}\leavevmode\label{lem:path53end}
Suppose $m=5$ and $x=U\cdot y$ on $F$, with
$U$ of full support and $a$ not a left descent of
$y$. If an exterior pair occurs for $w$ of full
support on $F$ then $j\ge2$ and
\[
        w\in\{dc,cd,cdc\},\qquad
        d_w\le
        \begin{cases}
           3l& j=2,3,\\
           4l& j=4.
        \end{cases}
\]
For $w=cdc$ one can subtract $l$ from the two bounds.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:path53tail} the exterior root $H$
is $R_i$ with $i>0$. Only $R_i,X_i$ are possible
endpoints, since $dX_1,dX_2$ require a step at
pairing $-\phi A<-1$, and $dX_3$ is incompatible
with $X_0$. Thus the index is as stated. In particular
$X_1$ is inverted, and $dX_0$ is not.

For any remaining pair on $M$ with
$H=T b+P c+Q d\ne b$, pair $dH$ with $X_1$ to get
\[
       1/\phi>(2A^2-1/2)P-A Q\ge(A^2-1/2)P .
\]
As in Lemma~\ref{lem:path33degree}, $P\ge T$ and
$Q>0$. For $p\ge7$ the case $Q=1$ gives at least
$A(4A^2-2)>1/\phi$ in the middle. Otherwise
$Q\ge2A$ and $P\ge2$, so even the right side
is at least $2\cos^2(\pi/7)-1>1/\phi$.
At $p=6$ the same two series as in that lemma
leave only $H=b+\delta$. It contributes at most
one root, of weight $l$, since $dcH$ has pairing
$-3\phi/2$ with $X_1$. Moreover $X_2$ has pairing
$\phi(1/2-2B)<-1$ with $H$, so this possibility
requires $j=2$.

On $J$ each $R_i$ with $X_i$ inverted contributes
at most one root for a fixed $w$, and there are
no others. This gives the two bounds. For $cdc$
the common roots in $J$ are precisely the inverted
$X_i$, since $cdc$ fixes $a,b+c$. The projection
of $(cdc)^{-1}y$ on $J$ has sole left descent $c$,
since $cdc$ takes $b$ to $dX_0+(4A^2-1)c$, and
takes $c$ to a negative root on $F$. Apply
Lemma~\ref{lem:path53small} and~\eqref{eq:path3transfer}
to obtain the improvement.
\end{proof}

\begin{theorem}\label{th:path53}
For the four-vertex path with labels $5,3,p$,
$6\le p<\infty$, the conclusions of
Theorem~\ref{th:path4} hold.
\end{theorem}
\begin{proof}
Only $a$ can be last new by
Lemmas~\ref{lem:path53Hfront}, \ref{lem:path53middle}
and Proposition~\ref{prop:laststar}. The first two
letters cannot be $b,d$, by the order argument
of Lemma~\ref{lem:path33initial}. If they are $b,c$
use the notation $T d+R a+P c+Q b$ of that lemma.
For $R>0$ the projection inequality now reads
\[
     1>3/4+(A^2-3/4)T^2+(B^2-3/4)R^2+ABTR.
\]
As $R,T\ge1$ it gives
$(3/4-B^2)R>(AB-1/4)T$, so $R>4T$.
Reflection at $a$ gives $Q\ge R/(2B)$, and the
same nonpositive norm vector as in
Lemma~\ref{lem:path33initial} yields a contradiction.
Thus all pairs lie in $M$ and the proof of
Lemma~\ref{lem:path3first} applies as before.

This leaves the first edge $F$ with $a$ not a left
descent of $y$. As in Theorem~\ref{th:path33}, a
contributing index $w$ must have an exterior pair.
In particular $y$ begins in $bc$ by the inverted
root $X_0$. The length-two case $U=cd$ is excluded
as in that theorem, and $U=dc$ gives the prefix
$dcbc=bdcb$, also excluded above.

For $U=w_F$, Lemma~\ref{lem:path53end} gives
$L(w)+d_w\le k+4l$ when $j\le3$, and $k+5l$
when $j=4$. Use $f(x)\ge W$ and the factor
$cV$ of Lemma~\ref{lem:path53small}. The bounds
are covered by $\max(W,5l)$ and $\max(W,6l)$
respectively. For active proper $U$ the two-letter
terms cannot contribute by the canonical estimate
in Section~\ref{sub:path33}. For $cdc$ we have
$d_w\le3l$. If $k>l$ this gives
$L'(w)+d_w\le k+l$, covered by the factor $db$.
If $l>k$ it gives $5l-k$, covered by $cV$.
This proves the required contradiction. Finish
as in Theorem~\ref{th:path4}.
\end{proof}

\subsection{The path with labels \texorpdfstring{$4,3,p$}{4,3,p}}
\label{sub:path43}

Take $m=4$, $p\ge6$ in Section~\ref{sub:path53},
and put $t=L(a)$, $B=1/\sqrt2$, $\phi=2B$.
In the finite estimates write $Q_*=2t+2l$.
For the proof on integral directions we may omit the two
equalities $t=l,2l$ by Corollary~3.30 of~\cite{SeriesV}.
On this path the even label $4$ separates the class of
$a$ from that of $b,c$, even when $k=l$ is forced by
an odd $p$. Thus the remaining integral directions are
dense in the positive directions of the path.
We extend the result to all weights on the path before
using it in a larger diagram, where additional odd edges
may impose equalities.

\begin{lemma}\label{lem:path43front}
If the prefix on $J$ has full support, it is $acb$
and the orbit of $H_2$ in Lemma~\ref{lem:path53front} occurs.
In particular $x$ then has prefix $acdc$.
\end{lemma}
\begin{proof}
Use the notation of Section~\ref{sub:path43}, in particular
$t=L(a)$ and $Q_*=2t+2l$. Write $x=U\cdot y$ on $J$
and put $E=\ba_J(U)$.
Use $R$ for the ordinary square and $L$ for the
leading lift in Lemma~\ref{lem:cyclelift}.
For two prefixes with $t<l$ we replace the leading lift by the following expression.
\[
   v^{3l+t} C_{abacbabc}
         -v^{3l-t}(C_{abcb}+C_{bcba}).
\]
Both subtracted terms have coefficient degree strictly
less than the intrinsic value $3l$ of their index.
By~(3.19) of~\cite{SeriesV} the modification is admissible
also after all standard projections.

For the chosen lift let $D(S)$ be the largest degree
on a set $S$ of standard indices, with the usual
convention for zero. We give upper bounds for
\[
  B_0=\max\{D(S_0),D(S_1)+l\},\qquad D_2=D(S_2),
  \qquad B_2=\max\{D_2,D(S_1\cap S_2)+l\}.
\]
The sets $S_i$ are defined in Lemma~\ref{lem:path53front}.
The ranges I, II, III are $t<l$, $l<t<2l$,
$t>2l$, respectively. The two prefixes $acb,abacb$
are treated separately.
For the other prefixes use the following rule, after imposing
the strict decrease on deleting each initial letter.
Use $R$ on the retained members of
\[
 \{abc,acba,bcba,abcb,ababc,bcbab,ababcb,bacbab,w_J\}.
\]
Use the modified lift on $ababcba,bacbabc$ in range I, and
$L$ in every other case. The numbers of ordinary, modified and
leading lifts in ranges I, II, III are respectively
$(7,2,3),(7,0,3),(5,0,4)$.

For details of the finite calculation use the recursion in
the proof of Lemma~\ref{lem:path53Hfront}, retaining
the powers of $v^t,v^l$ separately. The minimal
representatives for $a,c$ have length counts
$1,1,2,2,2,2,1,1$ in lengths zero through seven.
In the canonical recursion take a positive power
$X=v^{h t+j l}$ together with $X^{-1}$ for its bar
completion and take the constant once. The canonical
columns are constant in these two formal variables
within each indicated range. This can be checked by
bar invariance and strict negativity of every lower
monomial throughout the range. For $L$, retain the signed column of value $E$ at the
leading degree of the canonical expansion of the square.
For example the two columns for $bcbabc$ in I and II are
$+C_{bcbabc}$ and $-C_{bcbabc}$ after suppressing $v^E$.
For the modified lift the two entries of the leading
lift on $acb,bac$ each have a term $v^{2l-t}$.
The correction removes these terms since
$p_{acb,abcb}=p_{bac,bcba}=v^{-l}$ and the crossed
entries vanish. To check a bound, compare each remaining exponent of each
standard coordinate with the indicated linear form on the
two boundary rays. For a maximum of several forms split
first at their crossings. This gives degree at most $E$
on full support and $D(S_1)+l\le E$.

To apply the bounds write $r(V)$ for the intrinsic
value of the right parabolic component of $V$ on
$a,b$. Always $f(x)\ge E,r(U)+k$, since $y$ starts
in $d$. If the orbit of $H_0$ occurs and $c\in\mathcal R(U)$,
then $cy$ begins in $w_F$, whence
\[
 f(x)\ \ge\ \max\{r(Uc)+k,\ W+t{\bf1}_{a\in\mathcal R(U)}\}.
\]
For the first bound rewrite $w_F$ starting in $d$.
For the second use the commuting descents $a,c$
when both are present. If the orbit of $H_2$ occurs
and $b\in\mathcal R(U)$ then $f(x)\ge W$, by the
factorization of $by$ in the proof of Lemma~\ref{lem:path33front}.
Simultaneous contributions from $H_1,H_2$ give
$f(x)\ge W$ by Lemma~\ref{lem:path53front}.

For the other two orbits apply the same degree test to the
sets $S_0,S_2,S_1\cap S_2$ as indicated in $B_0,B_2$.
Without a right descent $c$ we have $B_0\le r(U)$.
With this descent we have
\[
 B_0\le\max\{r(U),r(Uc),
            (2E+3l+t{\bf1}_{a\in\mathcal R(U)})/3\}.
\]
Likewise $B_2\le\max\{r(U),(2E+3l)/3\}$, and
$D_2\le r(U)$ without a right descent $b$.
These follow by substituting the last alternating
suffix on $a,b$ of $U$, and of $Uc$ when appropriate.
For example $U=bcbabc$ has $(E,B_0,D_2,B_2)$ bounded by
$(3l+t,2l+t,l+t,l+t)$ in I and by
$(5l-t,4l-t,3l-t,3l-t)$ in II, with equality for $E$. Since $W\ge3l+3k$,
the weighted average of $E,E,W$ is at least
$(2E+3l)/3+k$, and similarly with $W+t$.
Thus all full-support contributions have degree
at most $f(x)$, contrary to Lemma~\ref{lem:gramcut}.

For $U=abacb$ the strict test requires $t>2l$.
Cut instead on $a,b$ with prefix $aba$ and remainder
$cb y$. In the signed formula the two-letter terms
were excluded in Section~\ref{sub:path33}, so the
only possible term is $aba$. Inside $J$ the word
\[
                     bc\cdot aba\cdot cb=babcbab
\]
is reduced and its index belongs to none of
$S_0,S_1,S_2$. Thus conjugating further by $y$
is still length-additive by
Lemma~\ref{lem:path53front}. This excludes the term.

For $U=acb$ the ordinary square has just one
full-support term, at $bacb$ with degree $t+l$.
Only the orbit of $H_2$ can raise its degree. In that case
$y$ starts in $dcb$ and
$acbdcb=acdcbc$, as claimed.
\end{proof}

Define
\[
 R_0=b,\qquad R_1=b(a),\qquad R_2=a(b),\qquad
 X_i=c(R_i),\qquad Z_*=\phi a+2b+c=R_2+X_0 .
\]
The reflection $a$ exchanges subscripts $0,2$ and
fixes $R_1,X_1,Z_*$. The weights of these roots are
$l$ except for $R_1,X_1$ of weight $t$.

\begin{lemma}\label{lem:path43roots}
Let $y$ be minimal on the left for $a,c,d$. For a
full-support index on $\{a,c,d\}$ the antidominant
root of a common pair belongs to $\{R_0,R_1,Z_*\}$.
For a full-support index on $F$, if this root has
positive $a$ coordinate it belongs to
$\{R_1,R_2,Z_*\}$.
\end{lemma}
\begin{proof}
As in Lemma~\ref{lem:path53tail}, write
$H=T b+Z a+P c+Q d$ with $T>0$ and use the
same $u,v,E$ and bound $P<2T$. For $Z=0$ and
an index using $a$ we have $BT<1$, forcing $T=1$
and $H=b$. For $Z=\phi T$ the same pair comparison
with $c(aH)$ gives $E+B^2 T^2<1$ if the index is
on $F$, hence $T=1$ and $H=a(b)$.

For $0<Z<\phi T$ the bound of that lemma gives
$T<2/B=2\sqrt2$. The roots on $J$ with $P>0$
have coordinates $(Z,T,P)$
\[
 (0,0,1),\ (0,1,1),\ (\phi,1,1),\
             (1,\phi,\phi),\ (\phi,2,1).
\]
Thus when $Q=0$ only the last of these is possible
by $u\ge0$. If $Q>0$, a start at $d$ in the
increasing construction would require an increase
at $b$ after $a$ first appears. The resulting
$b$ coordinate would be at least $4A>2\sqrt2$,
as in Lemma~\ref{lem:path53tail}. For a start on
$J$, let $P_0$ be the $c$ coordinate at the first
appearance of $d$. As in that proof the first
increase at $c$ gives $T_0+(4A^2-1)P_0$ with
$T_0\le2P_0$ by the list. Since $P<2T$ a further
increase at $b$ is necessary, giving at least
$\phi Z_0+2P_0$ for the then $a$ coordinate $Z_0$.
Thus $Z_0=0$. The subsequent first appearance of
$a$ again requires an increase at $b$, giving
at least $2P_0+2P_0>2\sqrt2$. This rules out $Q>0$.
The list of roots on $a,b$ and the required
antidominance now give the assertion.
\end{proof}

Write $j$ for the number of $X_i$ inverted by $y$.
Again the indices form an initial segment, by
normalizing the $b$ coordinate and using the sign
on $a$. We record some consequences of the lemma.

The orbit of $Z_*$ permits only $Z_*,dZ_*$ as
endpoints since the next $c$ step has pairing
$-2A^2$. Its contribution requires $dZ_*$ inverted,
so $X_0$ cannot be inverted by
$(dZ_*,X_0)=1/2-2A^2\le-1$. Then $R_2$ is inverted
since $Z_*=R_2+X_0$, giving the prefix $bab$ of $y$.
Removing this prefix carries $Z_*,dZ_*$ to
$c,d(c)$. The remainder cannot start in $d$
by commutation, so
\begin{equation}\label{eq:path43Z}
                     y\ \text{starts in}\ bab\cdot(d w_F).
\end{equation}
Here the alternating word $d w_F$ starts in $c$.
This orbit gives at most one root for $dc,cd,dcd$
or their products with $a$, and none for other
full-support indices.

For the orbits on $a,b$ the endpoints are among
$R_i,X_i,dX_i$. Indeed the only next move after
$dX_i$ in the $c,d$ direction is at pairing at
most $1/2-2A^2\le-1$. Already $dX_1$ is excluded
by the pairing $-\phi A$ and $dX_2$ is incompatible
with $X_0$, which would also be inverted. The root
$dX_0$ is incompatible with $X_1$ by the pairing
$\phi(1/2-2A^2)$. A full-support contribution
from these orbits requires $X_0$ inverted, so
$y$ begins in $bc$.

Let $V$ be the prefix of $y$ on $J$. Among the twelve representatives in
Lemma~\ref{lem:path43front}, retain those inverting $X_1$.
At $j=2$ this leaves $V=bacba,babcba$, with
\[
 \ba_J(cV)=\max(3l+t,2t+2l),\qquad
 \ba_J(acV)=\max(3l+t,3t+l).
\]
At $j=3$ it leaves $V=babcbab$, with
$\ba_J(cV)=\max(6l-2t,2t+2l)$ and
$\ba_J(acV)=6l+3t$ by the same finite calculation.
In particular $j\ge2$ forces both $ba$ and $bcaba$ as prefixes.

\begin{lemma}\label{lem:path43middle}
Neither $\{a,c,d\}$ nor $J$ can give a full-support
parabolic prefix of $x$.
\end{lemma}
\begin{proof}
First suppose $x=a U\cdot y$ on $\{a,c,d\}$,
$U$ of full support on $F$. For an index $a v$
with $v$ on $F$ we list the bounds for $d_{av}$.
The orbit of $Z_*$ was handled in~\eqref{eq:path43Z}.
If $dX_0$ occurs in a common pair, applying $a v$
to the list shows that $R_2$ is inverted as well,
that $v=dc,cd,dcd$ and that there are at most two
roots, of weight $l$. The prefix $bab$ follows
from $R_2$ and the prefix $b\cdot(d w_F)$ from
$dX_0$, by removing $b$. Hence $y$ starts in
$ba\cdot(d w_F)$ since $a$ commutes with $F$.

Otherwise on the $R_i$ orbits only $v=dc,cd,cdc$
can occur. Indeed $dc$ takes $X_i$ to $R_i$
and $cdc$ fixes $X_i$, with the extra $a$ reversing
the subscript. For $dc,cd$ the bounds in order
$j=1,2,3$ are $l,l+t,2l+t$. For $cdc$ both
$X_i,X_{2-i}$ must be inverted, so $j=1$ is
impossible and the bounds are $t,2l+t$ at $j=2,3$.

If $U=cd$ then $y$ begins in $b$, so $x$ begins
in $acb$ and the prefix on $J$ is full.
Lemma~\ref{lem:path43front} gives a longer prefix
$acdc$ on $\{a,c,d\}$, a contradiction. If $U=dc$
the only full-support term of the ordinary square
is $a cdc$. It requires $j\ge2$, so
$adcbc=ab dcb$ is a prefix of $x$, contrary to
Proposition~\ref{prop:laststar} since $c$ is last new.

For $U=w_F$ we have $f(x)\ge t+W$. This covers
$t+L(v)+d_{av}$ in the $Z_*,dX_0$ cases and at
$j=1$. For $j=2$ the bound $2t+2l+k$ is covered
by $\max(t+W,\ba_J(acV))$, using $acV$ as a
factor of $x$. At $j=3$ the bound $2t+4l+k$
is covered in the same way.

For $U$ active proper the two-letter terms are
excluded as in Section~\ref{sub:path33}.
For $dcd$ and $l>k$ the bound is
$t+3l-2k\le t+\ba_F(U)$. For $k>l$ the prefix
$ba\cdot(d w_F)$ exposes $a w_F$ in the $dX_0$
case, covering $t+2k+l$. In the $Z_*$ case
\eqref{eq:path43Z} exposes both $w_F$ and $abab d$,
since $a$ can be moved across $U$, and $d$
commutes with $a,b$. Thus $t+2k\le\max(W,Q_*+k)$.
For $cdc$ at $l>k$ use $\ba_J(acV)$ as before.
At $k>l$ the bounds at $j=2,3$ are $2t+k-2l$
and $2t+k$. At $j=2$ use the factor $aba d$
if $t>l$, of value $2t-l+k$, and use $t+\ba_F(U)$
otherwise. At $j=3$ use the factor $abab d$.
This contradicts Lemma~\ref{lem:gramcut} in all cases.
The assertion on $J$ now follows from
Lemma~\ref{lem:path43front}.
\end{proof}

\begin{lemma}\label{lem:path43outer}
In the factorization $x=U\cdot y$ on $F$, suppose
$U$ has full support and a common pair for a
full-support $w$ on $F$ is exterior. Then either
\begin{enumerate}
\item \eqref{eq:path43Z} holds, $w=dc,cd,dcd$
and $d_w\le l$, or
\item $j\ge2$, $w=dc,cd,cdc$ and
\[
  d_w\le
  \begin{cases}
   \max(l,t)+\epsilon l& j=2,\\
   \max(2l,t)& j=3 ,
  \end{cases}
\]
where $\epsilon=0$ except possibly at $p=6$.
If $\epsilon=1$ then $cy$ contains $w_J$.
\end{enumerate}
In the second case at $j=3$, for $w=cdc$ one has
the additional bound in the quotient
\begin{equation}\label{eq:path43quot}
 \deg g(T_w)\le\max\{l,t,2l+N-(4l+t)\}.
\end{equation}
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:path43middle} the word $y$ is
left minimal for $a,c,d$. Apply Lemma~\ref{lem:path43roots}.
If $dZ_*$ is inverted then $X_0$ is not inverted.
This also excludes pairs in $M$. Indeed writing
$H=T b+P c+Q d$ as in that lemma, for $H\ne b$
we have $P\ge T$ by reflection at $b$. Hence
$P\le 2A Q$ by $u\ge0$, so $cH$ dominates $T X_0$
with difference on $F$. This proves the first case.

The other possibility requires $X_1$ inverted,
with $w$ as in the second case, by the endpoints
listed after Lemma~\ref{lem:path43roots}.
Consider pairs in $M$ with $H\ne b$. Comparing
$dH$ with $X_1$ gives
\begin{equation}\label{eq:path43bound}
 1/\sqrt2>(2A^2-1/2)P-AQ\ge(A^2-1/2)P .
\end{equation}
For $p\ge7$, if $Q=1$ then $P\ge2A$ by
the first appearance of $c$ after $d$,
so the middle expression is at least
$A(4A^2-2)>1/\sqrt2$. Otherwise $Q\ge2A$
and $P\ge2$ by $v\ge0$, excluding $p\ge8$.
At $p=7$ we then have $P<2.28$, $Q<2.06$.
A start at $d$ cannot increase $Q$ from $1$,
since the first increase would give at least
$4A^2-1>2.24$. For another start the first
positive $Q$ is $2A$, since $P$ is then one in
the subsystem on $b,c$. The first increase at
$c$ gives $P\ge4A^2-1$ and a further increase
at $d$ would give $Q\ge2A(4A^2-2)>2.06$.
Thus $Q=2A$ and the middle expression in
\eqref{eq:path43bound} is at least
$(2A^2-1/2)(4A^2-1)-2A^2>1/\sqrt2$.

At $p=6$ the two series in
Lemma~\ref{lem:path33degree} and
\eqref{eq:path43bound} leave only $H=b+\delta$.
In fact the second series already gives at least
$\sqrt3/2$ in the middle. For $H=b+\delta$ only
$H,cH$ are possible endpoints since
$(dcH,X_1)=-3\phi/2$. This orbit contributes
at most one common root of weight $l$, and
$(H,X_2)=-3/2$ forces $j=2$.
Use $\epsilon=1$ exactly when this occurs.

To see the assertion on $cy$ in this case, the
inversion of $b+c+\delta$ gives the prefix $bcdcb$
as in Lemma~\ref{lem:path33degree}. There is
also a prefix $bcaba$. After $bc$ we thus have
prefixes $aba,dcb$. By commutation the word
starts there in $adc$, and after the $a$ there
are prefixes $b,dc$, hence $dcbc$. Write the
word after $bc$ as $adcbc Z=dcabc Z$. Since
$abc Z$ begins in $b$ it starts in $abab$.
It follows that $c Z$ begins in $ab$, hence
$Z$ starts in $abc$ by commutation and the
braid on $b,c$. More explicitly $Z=aZ_1$ and
$cZ_1$ begins in $b$, giving $Z_1=bcZ_2$.
The word after $bc$ now starts as
$adcbcabc Z_2=ab dcbabc Z_2$. The prefix $aba$
requires $babc Z_2$ to start in $a$, so $cZ_2$
starts in $a$ and $Z_2$ starts in $a$. We obtain
\[
   y=bcdcabcabca\cdot R,\qquad
   cy=bcd\cdot bcabcabca\cdot R=bcd\cdot w_J\cdot R .
\]

For the remaining bounds it suffices by inversion
to consider $w=dc,cdc$. On $J$ the common roots of
$w^{-1}y,y$ are exactly the inverted $X_i$.
Indeed $dc$ sends $X_i$ to $R_i$ and $cdc$ fixes
$X_i$, while $dX_0$ is not inverted.
The prefix $V'$ of $w^{-1}y$ on $J$ has sole left
descent $c$ since $w(b)$ is $dX_0$ or
$dX_0+(4A^2-1)c$. Among the words on $J$ with
this left descent set, the intersection with
$\operatorname{Inv}(V)$ thus leaves $cba,cbab$
for $j=2$ and $cbab$ for $j=3$.
For $j=2$ the degree of $T_{(V')^{-1}}T_V$
is $\max(t,l)$ in the four products, by the
simple multiplication rule. At $j=3$ the same
rule gives, with $\xi_h=v^{L(h)}-v^{-L(h)}$,
\[
 T_{(cbab)^{-1}}T_{babcbab}
  =T_{cbabc}+\xi_b(T_{bcbabc}+T_{abacbabc})
          +\xi_a T_{babcbabc}+\xi_b^2 T_{w_J}.
\]
Apply~\eqref{eq:path3transfer} for the ordinary
bounds, allowing the additional root at $\epsilon=1$.

Finally suppose $j=3$. There are no common roots
outside $J$. Write $w^{-1}y=V'\cdot P_1$,
$y=V\cdot P_2$ on $J$. By
Lemma~\ref{lem:commontransfer} all the displayed
terms stay reduced after the outer multiplications
by $T_{P_1^{-1}},T_{P_2}$. For the last term use
\[
 \deg\big(\mathsf T_{P_1^{-1}} C_z\mathsf T_{P_2}\big)
       \le N-\ba_J(z),\qquad
 \min_{z\in W_J}\{\ba_J(z)-\deg[C_z]T_{w_J}\}
       =\max(4l+t,3t).
\]
The first inequality is the proof of~(3.19) of~\cite{SeriesV}
with $K=J$ and the two minimal tails allowed to
differ. The equality follows from the triangular calculation
in the proof of Lemma~\ref{lem:path43front}, starting at the single
standard term $T_{w_J}$. The minima for $t<l$, $l<t<2l$
and $t>2l$ are respectively $4l+t,4l+t,3t$, attained
at $z=abacba$ in all three. This proves~\eqref{eq:path43quot}.
\end{proof}

\begin{theorem}\label{th:path43}
For the four-vertex path with labels $4,3,p$,
$6\le p<\infty$, the conclusions of
Theorem~\ref{th:path4} hold.
\end{theorem}
\begin{proof}
By Proposition~\ref{prop:laststar} and
Lemma~\ref{lem:path43middle} only $a$ can be last
new. As in Lemma~\ref{lem:path33initial} the first
two letters cannot be $b,d$. If they are $b,c$
use that proof with $H=T d+R a+P c+Q b$. For $R>0$
the projection inequality now gives
\[
       1>3/4+(A^2-3/4)T^2-R^2/4+ABTR .
\]
It implies $R>(4AB-1)T>\sqrt2 T$ by $R,T\ge1$.
Since $Q\ge R/(2B)>T$ by reflection at $a$,
the same comparison with the vector
$T(d+(4A/3)c+(2A/3)b)$ gives a contradiction.
Thus all pairs are in $M$ and Lemma~\ref{lem:path3first}
applies as before.

We are left with $F$ as the first edge, writing
$x=U\cdot y$ on $F$. A contributing full-support
index must have an exterior pair, by the same
argument as in Theorem~\ref{th:path33}. In particular
$y$ begins in $b$. If $U=cd$ this gives the prefix
$cbd$, excluded above. For $U=dc$ the only term to
check is $cdc$, requiring $j\ge2$. But then the
prefix $dcbc=bdcb$ was also excluded.

In the first case of Lemma~\ref{lem:path43outer},
$L(w)+l\le W$ for $U=w_F$. For $U$ active proper
the two-letter terms were excluded at the start of
Section~\ref{sub:path33}. For $dcd$ and $l>k$
the degree is at most $2l-2k\le\ba_F(U)$,
while for $k>l$ it is at most $2k$ and
\eqref{eq:path43Z} exposes $w_F$ in $x$.

Consider the second case, first with $U$ active
proper. For $w=cdc$ and $k>l$ the bound is at
most $k+\max(t,l)$, covered by the factor $dba$.
For $l>k$ we have the factor $cV$. Thus at
$j=2,\epsilon=0$ use $2l-k+\max(t,l)\le\ba_J(cV)$
and at $j=3$ use $2l-k+\max(2l,t)\le\ba_J(cV)$.
When $\epsilon=1$ use the factor $w_J$.

Suppose $U=w_F$. For $j=2,\epsilon=0$ the bound
$k+2l+\max(t,l)$ is covered by
$\max(W,\ba_J(cV))$. When $\epsilon=1$ use
$\max(W,L(w_J))$. For $j=3$ the same bound as at
$j=2,\epsilon=0$ suffices for $dc,cd$ and for
$cdc$ unless the term of degree $2l$ matters.
In the latter case the ordinary bound $k+4l$
suffices unless
\[
              k+4l>\max(W,\ba_J(cV)).
\]
This implies $k<l/2$ and $t>l-k/2>k$. But then
\eqref{eq:path43quot} gives a strict bound below
$N$ for the remaining term, since
$k+2l+2l+N-(4l+t)=N+k-t$.
This completes the contradiction. Apply the
dense-direction implication of Corollary~3.30 of~\cite{SeriesV}
and finish as in Theorem~\ref{th:path4}.
\end{proof}

\subsection{A middle edge of label four or five}
\label{sub:path3m}

Consider the remaining paths with just one spherical
consecutive triple and a middle edge of label $m=4,5$.
Our notation is
\[
 a\ \stackrel{3}{-}\ b\ \stackrel{m}{-}\
 c\ \stackrel{p}{-}\ d,\qquad 4\le p<\infty,
 \quad B=\cos(\pi/m),\quad A=\cos(\pi/p).
\]
Let $l=L(a)=L(b)$, $t=L(c)$, $k=L(d)$, so $l=t$
if $m=5$. Put $F=\{c,d\}$, $M=\{b,c,d\}$,
$J=\{a,b,c\}$, $W=L(w_F)=p(t+k)/2$.
We use positive integral directions, omitting
$t=l,2l$ when $m=4$. The even middle edge then separates
the classes of $a,b$ and $c$, so these omissions preserve
density, also when $k=t$ is forced by the last edge.
Take a shortest counterexample $x$ at a step $N$ of Theorem~\ref{th:gramtest} and retain the
conventions for roots and degrees of
Section~\ref{sub:path33}.

If the only common inversions of $P,Q$ are
$\alpha,\beta$ with $(\alpha,\beta)\ge1$, then
(5.5) of~\cite{SeriesV} gives
\begin{equation}\label{eq:path3mparallel}
 \deg(T_{P^{-1}}T_Q)\le \max\{l_L(\alpha),l_L(\beta)\}.
\end{equation}

\begin{lemma}\label{lem:path3mfront}
Suppose $y$ is minimal on the left for $J$.
For a common pair on a full-support index in $W_J$
there are at most three possible antidominant roots
$H_0=d,H_1=d(c),H_2=dc(b)$ of respective weights
$k,t,l$. The second requires $p=4$ or $(m,p)=(4,5)$,
and the third requires $(m,p)=(4,4)$.
Each orbit contributes at most one common root for
the index. For the endpoints $gH_0,gH_2$ the possible $g$
belong to $\{1,c\},\{1,a,c,ac\}$ respectively.
For $gH_1$ use $g\in\{1,b,ab\}$ at $p=4$ and allow also
$g=c$ at $(m,p)=(4,5)$. For $H_0,H_2$ the index
sets are both contained in
\[
 S_0=\{cv,vc,cvc:v=ab,ba,bab\}.
\]
For $H_1$ the index set is contained in $S_B\cup S_A$,
where
\[
 \begin{aligned}
 S_B&=\{cab,bca,bcab\},\\
 S_A&=\{cba,abc,cbab,babc,bcba,abcb,
                    bcbab,babcb,abcba,babcba\}.
 \end{aligned}
\]
This orbit requires the inversion $bH_1$ for $S_B$
and $abH_1$ for $S_A$. The pair $H_0,H_1$ requires
$(m,p)=(4,4)$, while $H_1,H_2$ cannot occur together.
For $H_0,H_2$ together the degree $d_w$ is at
most $\max(k,l)$.
\end{lemma}
\begin{proof}
Write $H=T d+X c+Y b+Z a$ and $e_i=-(H,i)$ on $J$.
The only possible positive simple pairing is at $d$,
so $X<T/A$. Also $Y\le4B X/3$ and $Z\le Y/2$ by
$e_a,e_b\ge0$. Projecting on $b,c$ with
$\Delta=1-B^2$ gives
\[
  1> e_b^2+e_c^2+2B e_b e_c
      =\Delta+(A^2-\Delta)T^2
            +(1/4-\Delta)Z^2+ABTZ .
\]
If $Z>0$ then $T>3A Z/(2B)$, so the right side
is at least $\Delta+(1/4-\Delta+3A^2/2)Z^2\ge1$.
Thus $Z=0$.

First suppose $(m,p)\ne(4,4)$. We have $T<4AB$
since $16A^2(A^2-\Delta)>1$. If $Y>0$ then
$Y<2$ by $e_a<1$. In a construction of $H$ by
increasing coordinates, a start at $d$ would give
$Y\ge4AB\ge2$, and a start at $b$ would give
$T\ge4AB$. Starting at $c$, the $c$ coordinate
when $d$ first appears must be less than $2B$,
hence one by the root list on $b,c$. The $b$
coordinate must also first appear with $X=1$.
Indeed if $X$ had previously increased on $c,d$,
it would be at least $2A$ by the dihedral root
list, giving $Y\ge4AB$. Thus $Y\ge2B$, requiring
$X\ge2$ by $e_b\ge0$. At the first increase of
$X$ with both $b,d$ present it becomes at least
$4A^2+4B^2-1>4B$, whereas $X<T/A<4B$.
This proves $Y=0$.

At $(m,p)=(4,4)$, the coordinates $(Y,X,T)$
belong to $\mathbb Z\times\sqrt2\mathbb Z\times\mathbb Z$
or $\sqrt2\mathbb Z\times\mathbb Z\times\sqrt2\mathbb Z$
by reflection. The projection identity gives
$(e_b,e_c)=(1/\sqrt2,0)$ or $(0,1/\sqrt2)$.
For $Y>0$ we have $Y=1$ or $\sqrt2$. The latter
would give $e_a=e_b=1/\sqrt2$, impossible.
The former gives $X=\sqrt2,T=2$, hence $H_2$.

When $Y=0$, the inequality $e_b=BX<1$ leaves
just $d,d(c)$ by the root list on $c,d$. For
$d(c)$ the pair inequality on $b,c$ reads
\[
        B^2+(2A^2-1)^2+2B^2(2A^2-1)<1 ,
\]
giving exactly the indicated parameters.

For $H_0$, a move by $b$ after $c$ would have
pairing $-2AB\le-1$. For $H_1$, after moving by
$b$, and possibly $a$, the pairing at $c$ is
$1-2A^2-2B^2\le-1$. At $p=5$ a first move by
$c$ prevents a subsequent $b$ by the pairing
$-B(4A^2-1)<-1$. For $H_2$ a move at $b$ after
$c$ has pairing at most $-1$, and
$(baH_2,cH_2)=-3/2$ excludes $baH_2$.
These exclusions give the image lists by the rule
for effective moves in Section~\ref{sub:path33}.

For $H_0$, $H_1$ at $p=4$ and $p=5$, and $H_2$,
respectively, the stabilizers are
$W_{\{a,b\}}, W_{\{a,c\}},\langle a\rangle,\langle b\rangle$.
With $u,v$ from the corresponding list of images,
keep the full-support words in
$v\,\operatorname{Stab}(H)\,u^{-1}$. More explicitly
in the orbit of $H_0$ the occurrence of $c$ is necessary, and
the intervening word on $a,b$ must use both letters.
In the orbit of $H_1$ with $p=4$, the middle word is $c$ or
$ac$, and $u,v\in\{1,b,ab\}$. The pairs not using
$ab$ give just $S_B$, and those using $ab$ give
$S_A$, with no repetitions after the support test.
For $p=5$ one uses $c$ at one end and $b$ or $ab$
at the other, with the middle word $1$ or $a$.
In the orbit of $H_2$ the middle letter is $b$ and $u,v$ use
$a,c$ between them, again giving $S_0$ without
repetition. Unless the index is $abc$ or $cba$
this last orbit requires $acH_2$ inverted.

For $(4,5)$ and $(5,4)$ we have $(bH_1,cH_0)<-1$,
so the orbits of $H_0,H_1$ cannot occur together. At $(4,4)$
we have
\[
       (bH_1,acH_2)=(abH_1,cH_2)=-\sqrt2 ,
\]
which excludes the orbits of $H_1,H_2$ together. Finally for
the orbits of $H_0,H_2$ and a fixed index, the two input roots
are $H_0$ and $H_2$ or $aH_2$, or the simultaneous
images of such a pair by $c$. This follows by
writing the index as $v b u^{-1}$ as above and
checking whether $u$ uses $c$. Their pairing
is one, giving the last assertion by
\eqref{eq:path3mparallel}.
\end{proof}

Here are the prefixes forced by these inversions.
The orbit of $H_0$ gives $cH_0$ inverted, so $cy$ starts in
$w_F$. In the orbit of $H_1$ the prefix is
$d\cdot(b w_{\{b,c\}})$ since $dy$ inverts $b(c)$
but not $b$. For $m=4$ and $S_A$ it is
$d\cdot cbcabc$. Indeed $dy$ inverts $ab(c)$ and
is minimal on the left for $a,b$. Among the eight
such representatives in $W_J$ only the longest,
$cbcabc$, inverts this root. This follows also
by restricting the inversion set, since
$ab(c)=c+\sqrt2(a+b)$ and subtracting any
nonnegative combination of $a,b$ gives the other
possible inversions after positive rescaling.

In the orbit of $H_2$ the inversion $cH_2=b+2\sqrt2 c+2d$
implies inversion of $c(d)$, so $y=dcd\cdot Z$.
The word $Z$ is minimal on the left for $a,c$
since both commute with $dcd$. When $acH_2$ is
inverted, $Z$ inverts $ac(b)=a+b+\sqrt2 c$.
The only such representative on $J$ is the longest
one, $bcbabcb$, since each positive root of $J$
with positive $b$ coordinate, normalized to have
that coordinate one, is dominated by $ac(b)$
with differences on $a,c$. In particular if $U$
in a prefix $x=U\cdot y$ can end in $ac$, then
$ac\cdot dcd\cdot bcbabcb=dcd\cdot w_J$ gives
a longest factor.

\begin{lemma}\label{lem:path3mfinite}
In the parabolic factorization $x=U\cdot y$ on $J$
the element $U$ cannot have full support.
\end{lemma}
\begin{proof}
Suppose $x=U\cdot y$ on $J$ with $U$ of full support.
Interchange $a,c$ in the enumerations of
the proofs of Lemmas~\ref{lem:path43front} and~\ref{lem:path53Hfront}. Again we keep
only the words $U$ with strict decrease on deleting
each initial letter. Put $E=\ba_J(U)$.
For the lift of the square let $D_0,D_B,D_A$
be the maximal degrees on $S_0,S_B,S_A$ of
Lemma~\ref{lem:path3mfront}. Every full-support
index of the lift has degree at most $E$.

First let $m=5$ and use the leading lift throughout.
Use the recurrence in Lemma~\ref{lem:path53Hfront} with the
three present index sets and put $D_1=\max(D_B,D_A)$.
There are again $4,3,4,7,1$ prefixes with $E/l=2,3,5,6,15$.
For reproducibility, taking maxima within each group
gives $1,3,3,3,5$ for $D_0/l$ and $2,2,4,4,6$ for
$D_1/l$, respectively. At $E=2l$ only $U=cab$ gives
$D_1=2l$, attained at $bcab$.
For the orbit of $H_1$ the degree bound
$D_1+l$ is at most $E$,
except for $U=cab$. But then $b$ commutes with
the initial $d$ of $y$ and the prefix
$d\cdot(b w_{\{b,c\}})$ gives the longest factor
$w_{\{b,c\}}$ of weight $5l$.

For the orbit of $H_0$ we need $D_0+k$. A last letter
$a$ or $b$ gives $f(x)\ge l+k$. A last letter
$c$ gives $f(x)\ge W$, and with commuting
right descents $a,c$ we get $f(x)\ge W+l$.
Every entry with $D_0=3l$ has both of these descents,
so $W+l\ge3l+2k$ suffices. For $D_0=2l$ the
last parabolic component on $a,b$ is $bab$,
giving $3l+k$. For $w_J$ use $\max(15l,W+l)$.
This proves the required strict bound below $N$,
since the orbits of $H_0,H_1$ cannot occur together here.

Now let $m=4$ and put
\[
 D_*=\max\{D_0,\ t+D(S_0\cap(S_B\cup S_A))\},
 \quad Q=2t+2l,\quad R_*=\max(3l-t,2l+t),
\]
where $D$ denotes maximal degree. Use $R,L$ for
the ordinary square and leading lift as before,
and ranges I, II, III for $t<l$, $l<t<2l$, $2l<t$.
For $U=cbcab$ the lift $P$ is
\[
 \begin{aligned}
  -v^{2t-l} C_{bcbabcb}+v^{2t-3l}C_{cbabc}
    &+v^{t-l}(C_{cbab}+C_{babc})\\
    &+(v^{t-2l}-v^t)(C_{cab}+C_{bca}).
 \end{aligned}
\]
The first term is the leading lift, and the added
coefficients have degrees strictly below the intrinsic
values $2t-l,t+l,t+l$ of the respective groups of
indices. Hence the modification is allowed by
(3.19) of~\cite{SeriesV}.
For all other prefixes use the rule of
Lemma~\ref{lem:path43front} with $a,c$ interchanged.
Include $cab$ with the ordinary squares and take the
uncorrected leading lift wherever a modified one was
used there. Thus the respective numbers of $R,L,P$
in I, II, III are $(8,5,0),(8,3,0),(6,4,1)$.
Use the two formal powers and the same boundary comparison.
For every $U$ take the maximum of the exponents of the
resulting standard coordinates on $S_0,S_B,S_A$ and on
$S_0\cap(S_B\cup S_A)$ separately. For instance at
$U=babcba$ the leading column is $+C_{babcba}$ in I
and $-C_{babcba}$ in II, after suppressing $v^E$.
The bounds for $(D_0,D_*,D_B,D_A)$ are respectively
\[
 (t+l,2t+l,t+l,t+3l),\qquad(3l-t,3l,3l-t,5l-t).
\]
For $P$ the added terms cancel all entries on $S_0$
in decreasing length, starting with $-v^{2t-3l}$
at $cbabc$.

For the orbit of $H_1$ alone
we need $D_B+t$ or $D_A+t$. The former is bounded
by $E$ unless $U$ can end in $b$, in which case
the prefix $dcbc$ of $y$ gives the factor $w_{\{b,c\}}$
of weight $Q$. Thus $\max(E,Q)$ suffices there.
For $D_A+t$ the same comparison applies except
possibly at $cba,bcba,cbab,cbcbab,babcba,bcbabcba$.
For $cba,bcba$ the suffix $ba$ commutes with the
first $d$ in the prefix $dcbcabc$ of $y$. This
exposes the factor $bacbcabc$, of intrinsic value
$\max(3t+l,3l+t)$ by the same finite calculation.
For the last four words the suffix $bab$ instead
exposes $w_J$.

For $H_0$ with or without $H_1$ we need $D_*+k$.
As before a last $a$ or $b$ gives $l+k$ and
a suffix $bab$ gives $3l+k$. A last $c$ gives
$W$ and a suffix $ac$ gives $W+l$. In addition
one can apply the first two bounds to $Uc$ if
$c$ is a right descent, since $cy$ starts in $w_F$
and this can start in $d$. To spell out the comparisons,
the bounds $l+k$ or $3l+k$ cover the prefixes with
$D_*\le l$ or a suffix $bab$, as well as $babc$,
$cbcbabc$ in I and $bcabcba$ by the suffix $bab$
of $Uc$. The other entries are at most $W$ or
$W+l$ after adding $k$, except for $w_J$ where
$\max(E,W+l)$ suffices.

Finally, when the orbit of $H_2$ occurs the only additional
bound to check is $D_0+l$, by
\eqref{eq:path3mparallel}. It is at most $E$
except possibly for $cabc,babc,cbca$ and
$cbcbabc,bcabcba$ in I. For $cbca$ use $2t\le W$
since $cH_2$ forces inversion of $c(d)$. In the
other cases the only indices in $S_0$ with
coefficient degree greater than $E-l$ are among
$cbabc,cbab,babc$, by the indicated lifts.
Thus $acH_2$ is inverted. For $cabc$ use the factor
$bcbabcb$ of value $3l$ in range I where the
bound is needed. For the other three words the
suffix $ac$ exposes $w_J$. This finishes the
contradiction to Lemma~\ref{lem:gramcut}.
\end{proof}

\begin{lemma}\label{lem:path3mtail}
Let $y$ be minimal on the left for $D=\{a,c,d\}$.
For a full-support index on $D$ any common pair has
antidominant root $b$. For a full-support index on
$F$ every pair with positive $a$ coordinate has
antidominant root $a+b$.
\end{lemma}
\begin{proof}
Write
\[
  H=T b+Z a+P c+Q d,\qquad
  u=BT+AQ-P,\quad v=AP-Q,\quad \Delta=1-A^2 .
\]
Here $T>0$ and $Z\le T$ by reflection at $a$.
Projection on $F$ gives
\[
  1>E_0=u^2+v^2+2Auv
          =\Delta+(B^2-\Delta)T^2+\Delta Z(T-Z).
\]
If $0<Z<T$ then $Z,T-Z\ge1$, whence
$E_0\ge4B^2-2\Delta\ge1$. At $Z=T$ only an
index on $F$ is possible by antidominance.
Since $c(aH)$ is inverted by decreasing the $a$
coordinate in $cH$, pairing it with $dH$ gives
$E_0+T^2/4<1$. In particular $T<\sqrt2$.
For the root $aH=T b+P c+Q d$, if $P>0$ then
$2BP\ge T$ by reflection at $b$ and
$1=T(T-BP)-uP-vQ\le T^2/2$, a contradiction.
Thus $H=a+b$.

For $Z=0$ we record a fact for use also on $F$.
If $H\ne b$ and $T<2$ then $H=c+2B b$.
Indeed $P<T/B$ by the norm equation.
Suppose $Q>0$ and build $H$ by increasing
coordinates. For a start at $d$ we get $T\ge4AB$.
For a start at $b$ we have $Q\ge4AB$ and hence
$P\ge4B\ge2/B$ by $v\ge0$. Starting at $c$,
the first appearance of $b$ must be with $P=1$,
since the other positive $c$ coordinates on
$c,d$ are at least $2A$. Similarly the first
appearance of $d$ must be with $P=1$, since
otherwise $Q\ge4AB$ as before. Thus $T$ reaches
$2B$ and $Q$ reaches $2A$ with $P=1$. A subsequent
increase at $c$ is needed by $v\ge0$, giving
$P\ge4B^2+4A^2-1\ge3$, impossible. For $Q=0$
the dihedral list and $u\ge0$ leave the asserted
root.

Now if the index uses $a$, we have $T/2<1$ by
the pairing at $a$. For $H=c+2B b$ the pair
inequality on $a,d$ fails since $B^2+A^2\ge1$.
This leaves just $b$.
\end{proof}

The orbit of $b$ on $D$ permits just
\[
                 b,\quad a(b),\quad c(b),\quad ac(b)
\]
as endpoints. Indeed the $d$ step after $c$ would
have pairing $-2AB\le-1$. Inversion of $ac(b)$
forces the prefix $V=ac w_J$ of $y$ on $J$.
As in the argument for $H_2$, every positive root
on $J$ using $b$, normalized to $b$ coordinate one,
is dominated by $ac(b)$. For $m=5$ this follows
from the root list in the proof of Lemma~\ref{lem:path53tail}
with $a,c$ interchanged, together with the roots
on $b,c$.

\begin{lemma}\label{lem:path3mD}
The parabolic prefix of $x$ on $D$ cannot have
full support.
\end{lemma}
\begin{proof}
Suppose $x=a U\cdot y$ with $U$ of full support
in $W_F$. Apply Lemma~\ref{lem:path3mtail}.
Since $a(b)$ is inverted and $a$ is not,
$y$ begins in $ba$. For an index $a v$ with $v$
of full support on $F$, applying the dihedral
words to $b,c(b)$ with stabilizer $\langle d\rangle$
at $b$ gives just $dc,cd,cdc$ for $v$. The other
letter $a$ exchanges each of these roots with its
image by $a$. Thus the degree bound is $2l$, or
$l$ if $ac(b)$ is not inverted. For $v=cdc$ the
inversion of $ac(b)$ is necessary.

If $U=cd$ then $acdb=acbd$ contradicts
Lemma~\ref{lem:path3mfinite}. For $U=dc$ only
$a cdc$ can occur in the full-support part of
the ordinary square, with coefficient of degree
$k+l$. The prefix $ad c V=d w_J$ gives the
factor $d w_{\{a,b\}}$ of weight $k+3l$, as needed.

Suppose $U=w_F$. With $ac(b)$ inverted we have
$acV=w_J$ as a factor and
\[
             3l+2t+k\le \max\{l+W,L(w_J)\}
\]
by separating $k\ge2l$ from $k<2l$.
Without this inversion the bound is $2l+t+k$.
It is covered by $\max(l+W,3l+k)$ since ending
$U$ in $d$ gives the factor $daba$ by commutation.
Finally if $U$ is active proper, omit $dc,cd$ as
in Section~\ref{sub:path33}. For $cdc$ and $t>k$
the bound $3l+2t-k$ is covered by $acV$, since
$U$ ends in $c$. For $k>t$ use $daba$ to cover
$3l+k-2t$. Thus no contribution at $N$ is possible.
\end{proof}

\begin{lemma}\label{lem:path3mfirst}
Every reduced expression for $x$ starts with the
two letters of $F$ in some order.
\end{lemma}
\begin{proof}
By the two prefix exclusions and
Proposition~\ref{prop:laststar} only $a$ can be
last new. Prescribe any reduced two-letter prefix.
Each pair is spherical, so Lemma~\ref{lem:gramorder}
permits us to retain it. If the pair were $b,d$,
the next new letter would have to be $c$ with a
nonspherical star. In particular no reduced expression begins
in commuting letters.

Suppose the two letters are $b,c$ and write the
parabolic factorization on this edge as $U\cdot y$.
Then $y$ is minimal on the left for $J$ by
Lemma~\ref{lem:path3mfinite}. For a full-support
index on the edge write
\[
                 H=T d+R a+P c+Q b .
\]
Here $T>0$. If $R>0$ then $Q\ge R$ by reflection
at $a$ and $P\ge1$ by connected support.
As in Lemma~\ref{lem:path3mfront} we have
\[
   1>\Delta+(A^2-\Delta)T^2+(1/4-\Delta)R^2+ABTR ,
        \qquad\Delta=1-B^2.
\]
For $m=p=4$ this gives $R(2T-R)<2$. Hence $R\ge T$,
since otherwise $R<\sqrt2$, so $R=1$, $T<3/2$ and
$T$ is integral by the reflection lattices, now
including $R$ in the same lattice as $Q$. Also
$P>AT+BQ-1\ge\sqrt2 T-1$ by $e_c<1$.
Together with $P\ge1$ this gives $P\ge T/\sqrt2$.
Thus $H+e_c c+e_b b$ dominates
$T(d+\sqrt2 c+b)$ with differences on $J$,
contrary to the nonnegative translates of the
null root.

Otherwise $R>3T/4$. Indeed if $R\le3T/4$ then
$T\ge4/3$ and the right side of the strict
inequality is at least
\[
  \Delta+(A^2-\Delta)T^2+(AB-\Delta+1/4)TR
    > 1/3+ (3/20)(4/3)^2+(31/100)(4/3)>1 .
\]
Now $AT+BQ>5T/4$ and $P>5T/4-1$, whence
$P\ge5T/8$ by $P\ge1$. Thus $BP+R/2>3T/4$.
It follows that $H+e_c c+e_b b$ dominates
\[
                      T(d+5c/4+3b/4)
\]
with differences on $J$. The displayed vector
has negative norm on $M$, since
$25/8-5A/2-15B/8<0$. This contradicts the
triple observation of Section~5.2 of~\cite{SeriesV}.
Hence every pair lies on $M$, and
Lemma~\ref{lem:pairpath} excludes this initial edge.
\end{proof}

\begin{theorem}\label{th:path3m}
For the four-vertex path with edge labels $3,m,p$,
where $m=4,5$ and $4\le p<\infty$, the conclusions
of Theorem~\ref{th:path4} hold.
\end{theorem}
\begin{proof}
Write $x=U\cdot y$ on $F$. The word $y$ is minimal
on the left for $a,c,d$ by Lemma~\ref{lem:path3mD}.
Use the ordinary square if $\ell(U)=2$, and
\eqref{eq:pathsigned} otherwise. Take a contributing
full-support index $w$ on $F$. If all its pairs
lie on $M$, Lemma~\ref{lem:commontransfer} and
the single-triple proof of Theorem~\ref{th:path4}
starting at Lemma~\ref{lem:path4short} apply to
this index, a contradiction.

By Lemma~\ref{lem:path3mtail} a pair using $a$
has root $a+b$, with possible endpoints $a+b$
and $ac(b)$. Full support requires $ac(b)$ inverted,
giving the prefix $V=acw_J$ of $y$ and
$w\in\{dc,cd,cdc\}$. We claim that there are
no additional orbits on $M$ except that of $b$.
Indeed write the root of such a pair as
$H=T b+P c+Q d$ with $H\ne b$. Then
\[
 -1<(ac(b),dH)
   =(1/2-2B^2)T+B(1-4A^2)P+2ABQ\le-T/2,
\]
since $Q\le AP$. Thus $T<2$ and the proof of
Lemma~\ref{lem:path3mtail} gives $H=c+2B b$.
Substitution yields $2B-4B^3-4A^2B<-1$,
a contradiction.

In fact $d_w=l$. Up to inversion take $w=dc,cdc$.
The common inversions of $w^{-1}y,y$ are precisely
$c(b),ac(b)$ by the two orbits, since $dc$ sends
these roots to $b,a(b)$ and $cdc$ fixes them.
Moreover $w^{-1}y$ inverts $c$ and does not
invert $a$. Since $V$ inverts all positive roots
on $J$ except $a,c$, this gives the prefix $cba$
of $w^{-1}y$ on $J$. By Lemma~\ref{lem:commontransfer}
compute just
\[
 T_{abc}T_V=T_{aba w_J}+\xi_b(T_{ba w_J}+T_{w_J}).
\]
Indeed $T_c T_V=T_{a w_J}$, then apply the two
simple multiplication rules with $L(a)=L(b)$.

If $\ell(U)=2$, the case $cd$ gives the prefix
$cdb=cbd$, excluded by Lemma~\ref{lem:path3mfirst}.
For $dc$ the full-support coefficient has degree
$k$, and $cV=a w_J$ starts in $b$, exposing
$db$ of weight $k+l$. For $U=w_F$ we have
\[
 L(w)+d_w\le2t+k+l
             \le\max\{W,\ba_J(cV)\}\le f(x).
\]
Indeed $\ba_J(cV)$ is $\max(3t+l,3l+t)$ for
$m=4$ and $6l$ for $m=5$, by the finite
calculation in Lemma~\ref{lem:path3mfinite}.
Use $W$ for $k\ge l$ and this value for $k<l$.
For active proper $U$ only $cdc$ remains by the
canonical estimate of Section~\ref{sub:path33}.
If $t>k$ use the factor $cV$ for $2t-k+l$,
and if $k>t$ use $db$ for $k-2t+l$. This
contradicts the necessary degree in all cases.
The final assertions follow as in
Theorem~\ref{th:path43}, with the same
dense-direction implication when $m=4$.
\end{proof}

\subsection{Inversions on the three compact paths}
\label{sub:compactroots}

Write $435,535,353$ for the diagrams on $0,1,2,3$
whose successive edge labels are the indicated digits.
All their proper standard parabolics are spherical.
Throughout the next two subsections use positive integral
weights, writing $a=L(0)$ and $b=L(1)=L(2)=L(3)$.
On the last two diagrams $a=b$. In words we suppress
the symbols $s_i$ as before. In a list of roots the
notation is
\[
              [i_1\ldots i_k]=s_{i_1}\cdots
                         s_{i_{k-1}}\alpha_{i_k}.
\]
Put $D=S\setminus\{h\}$. We first give the geometry
behind the degree estimates. An advantage of using a
spherical prefix of rank three here is that the possible
roots can be bounded even when the two outside words
differ.

\begin{lemma}\label{lem:compactroots}
Suppose $p,q$ are shortest in $W_Dp,W_Dq$,
respectively, and $w\in W_D$ has full support.
For
\[
             \alpha\in\operatorname{Inv}(p),\qquad
             \beta=w\alpha\in\operatorname{Inv}(q)
\]
take the root $H$ of Lemma~\ref{lem:grammotion}.
Let $C$ be the Gram matrix on $D$, $c=(c_{ih})_{i\in D}$
and $e_i=-(H,\alpha_i)$. With $\phi=(1+\sqrt5)/2$,
\begin{equation}\label{eq:compactroots}
\begin{gathered}
 e_i\in\{0,1/(2\phi),1/2,1/\sqrt2,\phi/2\},\\
 H=R\alpha_h+\sum_{i\in D}X_i\alpha_i,\qquad
 R^2=\frac{e^t C^{-1}e-1}{c^t C^{-1}c-1},\quad
 R>0,\qquad X=C^{-1}(Rc-e).
\end{gathered}
\end{equation}
If $p=q$, then $e^t(2I-C)e<1$ and all $s_i H$
for $i\in D$ are inversions of $p$.
\end{lemma}

\begin{proof}
The construction of the minimal member $H$ in
Lemma~\ref{lem:grammotion} works unchanged.
In its proof $s_iH$ is dominated by at least one of
$\alpha,\beta$, with the difference supported on $D$.
Thus each $s_iH$ is inverted on at least one side, and
$H$ on both sides. In particular $1-2e_i^2>-1$.
The dihedral group on $H,\alpha_i$ is finite by the
positive definite argument in Lemma~5.2 of~\cite{SeriesV}.
By \cite[Proposition~29]{Cass} the two reflections
belong to a conjugate of a spherical standard parabolic.
After conjugation into it their roots lie in its simple
span, since the image of one minus a product of its
generators lies in that span. They are therefore reflections
of this parabolic. If its rank is three, the two reflecting
hyperplanes fix a common nonzero vector. Moving the vector
to the closed fundamental chamber places the two reflections
in a parabolic of rank at most two by the stabilizer theorem
\cite[Ch.~1]{Humphreys}. The product has order at most
five since all edge labels here are at most five. This
gives the list, including both possible nonzero magnitudes
for order five.
The determinant of the entire form is negative while
$C$ is positive definite, so the denominator in
\eqref{eq:compactroots} is positive. The equations follow
by pairing with $D$ and using $(H,H)=1$.

For the last assertion observe that no nonzero vector
in the nonnegative cone of squared norm at most zero
can be sent to a negative vector. Indeed every simple
reflection preserves the nonnegative part of this
nonpositive-norm cone. In the reflecting coordinate
the two possible entries have nonnegative sum and
strictly positive product when the other coordinates
are nonzero as a vector, by positive definiteness on
the complementary triple. For $p=q$, the vector
$H+\sum e_i\alpha_i$ has negative image by
\eqref{eq:grammotion}. Its squared norm is
$1-e^t(2I-C)e$.
\end{proof}

Here are details of the small lists used below.
For a nonnegative $r$ with $r_h>0$ write $P_h(r)$ for
the following condition.
\begin{equation}\label{eq:compactbox}
 \min_{0\le X\le r_D}
        \{r_h^2-2r_h c^t X+X^t C X\}>0.
\end{equation}
It holds for any nonzero sum of inversions of the same
shortest representative. Otherwise a minimizing vector
would give a contradiction to the cone observation,
since only coordinates on $D$ have been decreased.
For the minimum it suffices to try the eight subsets
$I\subseteq D$. Set $X_j=r_j$ off $I$ and solve
$(CX)_i=r_hc_i$ on $I$, discarding results outside
the box. In fact at a free coordinate equal to zero
the derivative is nonpositive and hence must vanish
at a minimum.

For $p=q$ the conditions in Lemma~\ref{lem:compactroots}
and~\eqref{eq:compactbox} restrict the two inversions to
a finite set $\mathcal R$. For the eight choices of diagram and omitted vertex,
use $435$ with $h=0,1,2,3$, then $535$ and $353$ with
$h=0,1$ by reversal, always in that order. For each triple $e$ in~\eqref{eq:compactroots}
with $e^t(2I-C)e<1$, require $R\ge1$ and each nonzero
entry of $X$ to be at least one. Keep $\alpha_h$ or
require $R>c^t X$ and $2c^t X-R$ zero or at least one,
by the positive pairing at $h$ and reflection there.
The counts at this point, in the indicated order, are
$8,3,2,3,2,2,3,1$. To retain just roots, reflect
at a largest positive simple pairing until reaching
a simple root, rejecting a negative coordinate or a
positive coordinate below one. This is the usual
descent on positive roots. Equivalently one may form
the roots from the simple ones by coordinate increases
bounded by the candidate.

For each $H$ put $J_H=\{s_iH:i\in D\}$. Retain in
$W_D H$ just the roots $r$ for which $P_h$ holds at $r$
and all $r+t$ with $t\in J_H$, and require
$(r,t)>-1$ for all these $t$. Impose the same tests
on $J_H$ itself. Let $\mathcal R$ be the union of the retained lists. For
each $w$ of full support form the pairs $(r,wr)$ on
the same list satisfying $P_h(r+wr)$ and $(r,wr)>-1$.
Write $n$ for the number of $w$ giving at least one pair.
All orbit and group lists here can be formed by adjoining
one simple reflection at a time, adjoining a group
element only on a length increase. The tests use only
the displayed quadratic forms and simple reflections.
The resulting sizes are
\begin{equation*}\tag{\theequation a}\label{eq:compactorbits}
 \begin{aligned}
 (|\mathcal R|)&=(14,9,8,15,\ 10,8,\ 20,4),\\
 (n)&=(60,4,3,29,\ 45,3,\ 59,3).
 \end{aligned}
\end{equation*}
For example on $435$ at $h=0$ the three orbits through
$[0],[01],[0123]$ retain $3,7,4$ roots respectively.

We will use two consequences. First put $H_0=\{1,2,3\}$
on $435$.

\begin{lemma}\label{lem:compacthigh}
In the quotient at a step of~\eqref{eq:stargram}
on $435$, suppose $a\le3b$ and $N\le8b$. Then
$\deg\mathsf T_z\le-b$ if $z$ has a reduced factor
$w_{H_0}$.
\end{lemma}
\begin{proof}
Take $p,q$ shortest on the left for $H_0$. For
$w\in W_{H_0}$ the common inversions give, by
Lemma~5.5 of~\cite{SeriesV},
\[
 \deg(T_{p^{-1}}T_w T_q)\le (14-\ell(w))b
         \qquad(7\le\ell(w)\le14).
\]
To see this, apply~\eqref{eq:compactroots} without requiring $p=q$. For length at least
seven, $w$ necessarily has full support. The possible
$H$ and orbit sizes on retaining just $P_0(r)$ are
\[
         [0](3),\quad [01](7),\quad
                [0123](8),\quad [0123021](8).
\]
These follow by the calculation for $435$, $h=0$ in~\eqref{eq:compactorbits}, omitting the condition on
$e^t(2I-C)e$ and the tests on sums and pairings.
For each $w$ count all pairs $(r,wr)$ on these four
lists, each with the weight of its last digit in
root notation. For lengths $7,8,9,10$ and at least $11$ the
total weights are bounded respectively by
\[
 a+3b,\qquad \max(a,2b),\qquad \max(a,b),\qquad b,\qquad 0 .
\]
For instance the two words $2312323,3232312$
give one pair of weight $a$ and three of weight $b$.
These bounds apply to $\deg(T_{p^{-1}}T_w T_q)$
by Lemma~5.5 of~\cite{SeriesV}, using the pairs in
the orientation $q,p$. Since $a\le3b$ these bounds imply the displayed estimate.

Write $z=p^{-1}\cdot w_{H_0}\cdot q$. Both outside
words have the required minimality. The product
$T_{p^{-1}} C_{w_{H_0}}T_q$ is zero in the quotient
since the middle value is $15b>N$. For $w<w_{H_0}$
the coefficient in $C_{w_{H_0}}$ is $v^{(\ell(w)-15)b}$.
At lengths at most six use the degree bound $N$
on the product after projection, since $w q$
is reduced. At larger lengths use the preceding bound.
Every contribution has degree at most $-b$.
\end{proof}

Second, on any diagram, two-sided information about
the common roots permits the following use of
Lemma~\ref{lem:commontransfer}.

\begin{lemma}\label{lem:compacttransfer}
Let $y$ be shortest in $W_Dy$, $w\in W_D$, and
suppose $P(w,y)\cup P(w^{-1},y)\subseteq\Phi_E$
for a standard parabolic on $E$. Write
$y=Y\cdot v_0$ for the left decomposition on $E$.
In the ordinary standard basis every term $T_z$ of
$T_{Y^{-1}} T_w T_Y$ occurs with the same coefficient
at $T_{v_0^{-1} z v_0}$ in $T_{y^{-1}} T_w T_y$.
All these outside products are reduced and there are
no other terms.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:commontransfer} to $y,wy$.
This strips the left $v_0^{-1}$ without changing
any coefficient. In the remaining product the two
words are $w^{-1}Y,y$. Since $w^{-1}Y$ is a prefix
of $w^{-1}y$, all their common inversions still lie
on $E$. The same lemma strips the right $v_0$. Explicitly, the
first common inversions are $P(w^{-1},y)$, since
$\operatorname{Inv}(y)$ misses the roots on $D$.
The common inversions in the second step lie in $P(w,y)$.
The two applications preserve each coefficient and add
the two outside lengths.
\end{proof}

\subsection{The degree test on the compact paths}
\label{sub:compacttest}

\begin{theorem}\label{th:compactpaths}
On $435,535,353$ the formula $\ba=f^+$,
{\rm(T)} and P15 hold at every positive integral weight.
Thus on $535$ and $353$ the finite factor maximum
itself suffices. On $435$ the only additional factors
needed are $\xi,\xi^{-1}$ of~\eqref{eq:starcut}.
\end{theorem}

\begin{proof}
At a step of~\eqref{eq:stargram}, take a shortest
counterexample $x$. All proper parabolics are spherical,
so Proposition~\ref{prop:starcut} applies. Take the
parabolic prefix on the first three distinct letters
of a reduced expression and write
\[
      x=U\cdot y,\qquad D=\operatorname{supp}(U)
                          =S\setminus\{h\}.
\]
Put $V(w)=\ba_D(w)$ and $E_U=V(U)$. We have
$V(iU)<E_U$ for every left descent $i$ and
$E_U\le f^+(x)<N$.

\smallskip
\noindent\emph{Reducing a finite column.}
Use the alternating sum $G$ of the maps $g\Pi_M$
in Lemma~\ref{lem:gramcut}, with the sign
$(-1)^{|D|-|M|}$. Thus $G$ discards the proper-support
standard coordinates before multiplying on the two
sides by $\mathsf T_{y^{-1}},\mathsf T_y$.
We have $\deg G(C_w)\le N-V(w)$, and
$\deg G(T_{U^{-1}}T_U)=N$.
Starting with $A=T_{U^{-1}}T_U$, in decreasing lengths
on the full-support indices $w$ replace
\begin{equation}\label{eq:compactred}
     A\ \longleftarrow\
       A-\left(\sum_{j<V(w)}v^j[v^j T_w]A\right)C_w.
\end{equation}
The degree-$N$ vector after applying $G$ does not change.
The surviving coefficients have degree at most $E_U$.
Indeed start instead with just the canonical
coefficients of $T_{U^{-1}}T_U$ in their respective
degrees $V(w)$. By P8 they occur only at $V(w)=E_U$.
The difference is a sum of $C_w$ with coefficients of
degree strictly below $V(w)$ and is eliminated completely
on full support by the linear triangular operation
\eqref{eq:compactred}. The new input has degree at most
$E_U$, a bound preserved at each replacement.

In particular for some full-support $w$ and a power $r$
at $T_w$ after~\eqref{eq:compactred} we must have
\begin{equation}\label{eq:compactneed}
     f^+(x)<N\le r+\deg(\mathsf T_{y^{-1}}\mathsf T_w
                                      \mathsf T_y).
\end{equation}
We use the finite inversion sets $\mathcal R$ to bound
both sides of~\eqref{eq:compactneed}. On the left,
inversions forced by $U$ and $y$ give a lower bound by
the prefix recursion~\eqref{eq:starfloor}. On the right,
common inversions bound the additional degree in the
ordinary standard basis. 

\smallskip
\noindent\emph{Inversions and prefixes.}
Use $\mathcal R$ from~\eqref{eq:compactorbits}, and
let $K=\mathcal R\cap\operatorname{Inv}(y)$.
For every subset $K$ retain only those satisfying
\[
\begin{split}
  r\in K,\ t\in\mathcal R,\quad t/t_h\le r/r_h
    &\ \Longrightarrow\ t\in K,\\
  r,t\in K&\ \Longrightarrow\
                (r,t)>-1,\quad P_h(r+t).
\end{split}
\]
The first condition follows by shortestness on $D$.
For each $w$ use the pairs in~\eqref{eq:compactorbits}
whose two entries and $J_H$ all lie in $K$. This
gives exactly $P(w,y)$ in the first entries for a
realized $K$. An index without a pair cannot satisfy
\eqref{eq:compactneed}, since $r\le E_U<N$ and the
ordinary product is reduced. Discard $K$ if no index
has a pair. For the lower bound form
$Q=Q(K)$ by taking, for each $r\in K$, the positive
roots $t$ with $t_h>0$ and $t/t_h\le r/r_h$ obtained
from a simple root by at most ten coordinate-increasing
reflections. This finite choice suffices, since every
root so obtained is inverted by $y$. We may include
$K$ itself.

On $435$ put $E=\{0,1,2\}$ for $h=0$ and
$E=\{1,2,3\}$ otherwise. On $535$ with $h=0$ take
$E=\{0,1,2\}$. In these cases take also the parabolic
prefix $Y$ of $y$ on $E$. Run over the $Y\in W_E$
with no left descent on $D$ and
\[
       \operatorname{Inv}(Y)\cap\mathcal R
                             =K\cap\Phi_E.
\]
Enlarge $Q$ by $\operatorname{Inv}(Y)$. In the other cases
leave $Q$ unchanged. Discard any $Q$ with two members
having pairing at most $-1$. Write $n_0,n_1$ for the number of initial subsets and
the number admitting at least one pair, $q=|Q(\mathcal R)|$
before adjoining $Y$, and $n_2$ for the final number of
entries $(K,Y)$ or $K$ alone. In the order of~\eqref{eq:compactorbits}
the counts are
\begin{equation*}\tag{\theequation a}\label{eq:compactcounts}
 \begin{aligned}
 (n_0)&=(29,25,15,51,\ 17,15,\ 69,6),&
 (n_1)&=(26,13,6,42,\ 11,6,\ 67,2),\\
 (q)&=(22,13,13,17,\ 15,13,\ 26,13),&
 (n_2)&=(26,27,9,36,\ 18,6,\ 67,2).
 \end{aligned}
\end{equation*}
To obtain $n_0$, insert the roots successively
in increasing sum of their normalized coordinates,
including a new root only when all those it forces have
been included and it passes the second condition with
the old ones. For $|Q(\mathcal R)|$ the lists before
testing $t_h$ and dominance have respectively
$135,274,121$ roots on the three diagrams. Start with
the four simple roots and at each of ten steps adjoin
$s_i t$ whenever $(t,\alpha_i)<0$.

For each $U$ put $Q_U=\operatorname{Inv}(U)\cup UQ$.
This set is contained in $\operatorname{Inv}(x)$.
Write $F(Q_U)$ for the lower bound of
\eqref{eq:starfloor}, taking all four triples. In detail,
on a set $A$ take the largest value of a finite
parabolic word whose inversion set lies in $A$, and
also take the maximum with the bounds on
$s_i(A\setminus\{\alpha_i\})$ for $\alpha_i\in A$.
Thus $F(Q_U)\le m_L(x)$. On $435$ we may treat the
values of $h$ in order. If $h=1$, the prefix must be
$U=023232$ by the strict suffix test. Omit $Q$ containing
$\operatorname{Inv}(101)$, since $U\cdot101$ has a
prefix on $123$ of full support, using $0101=1010$.
For $h=2,3$ omit $Q_U$ containing the inversions of
$023$ or $032$, already treated at $h=1$.

\smallskip
\noindent\emph{Upper bounds.}
Initially let $B_w$ be the total weight of the pairs
for $w$, using Lemma~5.5 of~\cite{SeriesV}. Replace $B_w$ by the ordinary standard degree of
$T_{Y^{-1}}T_w T_Y$ precisely in the cases
\begin{equation*}\tag{\theequation b}\label{eq:compactreplace}
\begin{aligned}
 w&=12321 &&(435,535,\ h=0),\\
 w&\in\{21012,121012,1021\} &&(435,\ h=3).
\end{aligned}
\end{equation*}
In every listed case both roots of each pair belong
to $\Phi_E$, so Lemma~\ref{lem:compacttransfer} applies.
For example on $435$ at $h=0$ the possible pairs are
\[
 ([10],[10]),\quad ([210],[210]),\quad
 ([1021],[1012]).
\]
Here $[1021]=[1012]$. For $h=3$ all the entries are among
\[ [3],\ [23],\ [123],\ [321],\ [1232],\ [2321],\ [21232]. \]

There is one further saving on $353$, at $h=0$,
$w=32123$. If all four pairs occur, take $B_w=3b$.
Indeed $w$ interchanges $[0]$ and $[3210]$ and fixes
$[30121]$ and $[230121]$. Thus $[3210]\in K$.
Put $u=121232121$. The thirteen successive inversions $t$
of $0u321$ occur within ten coordinate-increasing reflections
and satisfy $t/t_0\le [3210]=(1,1,\phi,\phi)$.
Hence $\operatorname{Inv}(0u321)\subseteq Q(K)$.
Strip $0$ from $y$ in the standard product for the
two words $y,wy$. If the scalar branch is not taken,
the common-root count drops by one with no gain.
If it is taken, the new common roots are
$[3121],[23212],[321]$. Indeed all three lie in
$\operatorname{Inv}(u321)\cap\operatorname{Inv}(w)$.
The former set occurs after stripping $0$ from $y$.
The latter is contained in $\operatorname{Inv}(wy)$
by parabolic minimality of $y$. There can be at most
three common roots by the argument of
Lemma~\ref{lem:commontransfer}. Strip $u$. None
of these steps has a common simple root, and the
three common roots become $[3],[32],[321]$.
In fact the two words are now $(0u)^{-1}y,u^{-1}wy$,
neither inverting $\alpha_2$ since
$(0u)\alpha_2=w^{-1}u\alpha_2=\alpha_2$.
If the scalar branch at $3$ is taken, the orbit
$\{[32],[2]\}$ contributes no common root afterwards.
The orbit of $[321]$ contributes at most one.
Indeed in an orbit of size two under the simple
reflection, two new common roots require both old
ones, and a new common root requires an old one by
the same common-root argument. This proves the bound
also on that branch.

\smallskip
\noindent\emph{Comparison of the finite entries.}
We retain only indices with $r+B_w>F(Q_U)$. For fixed $U,w,K$ and
$Y$ we henceforth take $r$ to be the largest surviving
power at $T_w$, since this only increases the right
side of~\eqref{eq:compactneed}. The word
$Y_0=3231232$ is used with $j$ any prefix of $1232$,
including the empty one. Write $Y_*=Y_0\cdot1232$
and $U_*=3232312323123$.
Only $435$ remains. For $h=0,2$ the condition is
$1<a/b<2$. At $h=0$ we have $U=U_*$, $w=3123231$,
$Y=010,0102,01021$ or $010210$, and $(r,B_w)=(5b,a)$.
At $h=2$ we have $U=01013$, $w=1013$, $Y=23212323123$,
and $(r,B_w)=(a+3b,2b)$.

At $h=3$ we have $B_w=2b$ and $w=121012$ or $1021$.
For $w=121012$ one has $Y=Y_*$ and
\begin{equation*}\tag{\theequation c}\label{eq:compactexceptions}
 \begin{aligned}
 U=10121012  &\ \Longrightarrow\ 0<a<b,   && r=5b-a,\\
 U=010121012 &\ \Longrightarrow\ 0<2a<b,  && r=5b+a,\\
 U=010121    &\ \Longrightarrow\ b<a<3b,  && r=3b+a .
 \end{aligned}
\end{equation*}
These are the only three prefixes in this case.
For $w=1021$ we have $U=01021$, $2b<a<4b$, $Y=Y_0j$,
$r=a+b$ and $[3012]\notin K$.

We give details for deriving this comparison.
Use the finite column recurrence in the proof of Proposition~\ref{prop:star334}, numbering the
generators on $D$ in increasing order for $h\ne0$
and decreasing order for $h=0$. This fixes the
first shortest expression for each finite index.
Take all $U$ of full support with $V(iU)<V(U)$
on the left descents. Count $U$ and also the pairs $(U,w)$ with nonzero
coefficient after~\eqref{eq:compactred} and $w$ counted
in~\eqref{eq:compactorbits}, before testing $K$.
On $435$ these counts are $(19,166)$ for $h=0$ and $(1,4)$
for $h=1$. At $h=2$ they are $(3,4)$ for $a\ne b$ and
$(1,3)$ for $a=b$. For $535$ they are $(19,127),(1,3)$
at $h=0,1$ respectively, and for $353$ they are
$(19,163),(1,3)$.

For $435$ at $h=3$, divide the positive axis for $a/b$ at
$\tfrac14,\tfrac13,\tfrac12,\tfrac23,1,\tfrac32,2$.
On the eight open intervals the counts of $U$ are $13$ below
$1$ and $11$ above. The counts of $(U,w)$ in order are
$75,77,69,68,64,57,59,66$. At the seven finite positive
endpoints in increasing order the counts are
\[
 (13,75),\ (13,77),\ (13,69),\ (13,68),\
 (9,57),\ (11,59),\ (7,61).
\]
For the arithmetic, start the column at $T_{U^{-1}}$.
Append the letters $i$ of $U$, sending each $T_z$ to
$T_{zi}$ and adding $(v^{L(i)}-v^{-L(i)})T_z$ on
a descent. After~\eqref{eq:compactred}, delete the
columns without a pair. For~\eqref{eq:compactreplace}
start at $T_{wY}$ and use the same rule on the left
with the successive letters of $Y$.

More explicitly, throughout an open interval use
monomials $v^{p a+q b}$, collecting equal pairs
$(p,q)$. The finite canonical columns on $012$ of
$435$ are fixed in this notation on the three intervals
cut out by $1,2$. This follows also by checking that
every off-diagonal power in the finite recurrence is
negative throughout the corresponding interval.
For the test $j<V(w)$ in~\eqref{eq:compactred} split
at a zero of $j-V(w)$ inside the interval, taking the
zero itself separately. Recompute the reduced columns
on each resulting interval and repeat the test. This
gives the extra divisions at
$\frac14,\frac13,\frac12,\frac23,\frac32$ above.
At any tie between surviving monomials taking the
larger degree without cancellation is an upper bound.
Fix $U,w,K$ and, where used, $Y$. For each power $r$
at $T_w$ and each linear form contributing to the
maximum $B_w$, subtract from their sum each finite
factor value in the recursion for $F(Q_U)$.
A difference $p a+q b$ requires $a/b>-q/p$ for $p>0$
and $a/b<-q/p$ for $p<0$, and requires $q>0$ for
$p=0$. Intersect over the finite factor values, then
take the union over all pairs of summands.
At each endpoint use the one-variable recurrence.
This gives~\eqref{eq:compactexceptions} and the other
restrictions above. For example $w=1021$ requires
\[
    a+3b>\max(5b,2a-b).
\]
The first bound in the maximum comes from
$01021\cdot Y_0=0102321\cdot32323$ and the second
from $010$. The five surviving prefixes on $123$
are exactly $Y_0j$. To see the extra root restriction,
suppose $[3012]\in K$. The root
\[
        t=Y_0\alpha_0=[3210]=\sqrt2[3012]-\alpha_0
\]
is obtained from $\alpha_0$ by three coordinate-increasing
reflections. Since $t/t_3\le [3012]/[3012]_3$, it belongs
to $Q(K)$. Together with $\operatorname{Inv}(Y_0)$ this gives
$\operatorname{Inv}(Y_0 0)\subseteq Q$. The prefix
$0102321\cdot32323\cdot0$ then supplies the longest factor
on $\{0,2,3\}$. Thus $F(Q_U)\ge a+5b>a+3b=r+B_w$,
excluding both entries.

\smallskip
\noindent\emph{The cases $h=0,2$.}
For $h=0$ we have $U_*=w_{H_0}\,12$ and $x$ begins
in $\xi$. For $h=2$ we have $01013\cdot23212323123
=\xi^{-1}$. Both contradict $N>f^+(x)$ since
$r+B_w=a+5b$.

\smallskip
\noindent\emph{The terms at $121012$.}
For $Y_*$ the four terms of $T_{Y_*^{-1}}T_{121012}T_{Y_*}$
have degrees $0,b,b,2b$. The unique term of degree $2b$
has index
\[
           12132132132101232132132132
              =w_{H_0}\cdot01232132321.
\]
These statements follow by the same simple multiplication
rule. In each case of~\eqref{eq:compactexceptions} $a\le3b$ and
$N\le r+B_w\le8b$. Thus Lemmas~\ref{lem:compacttransfer}
and~\ref{lem:compacthigh} lower the bound $B_w$ to
$b$ in the quotient. For $U=10121012$ or $010121$
the word $U Y_*$ has suffix $23231232312321$, a
coatom of $w_{H_0}$ of value $6b$ by
Section~\ref{sub:properties}.
For $010121$ the prefix $0101$ gives $2a+2b$ as well,
and $a+4b\le\max(6b,2a+2b)$. For $010121012$ the
prefix itself has value $3a+6b$. In all three cases
$r+b\le m_L(x)$.

\smallskip
\noindent\emph{The term at $1021$.}
Here $2b<a<4b$ and $N\le a+3b$. Set $J=\{2,3\}$,
$F=J\cup\{0\}$, $k=w_F=0 w_J$ and $P=12323$.
With $Y=Y_0j$, the only term of degree $2b$ in
$T_{Y^{-1}}T_{1021}T_Y$ has index
$(Pj)^{-1}\cdot k\cdot Pj$. For $j$ empty the
index is $2321321013213232$ and the other three
degrees are $0,b,b$. The four degrees are unchanged on adjoining the
successive letters of $j$ on both sides, since each
of the four products stays reduced. Thus, with $y=Y\cdot v_0$ and $z=Pjv_0$, the
only index requiring attention is
$z^{-1}\cdot k\cdot z$. In particular $z$ is shortest
on the left for $F$.

For every $u\in W_F$ of full support the product
$z^{-1}u z$ is reduced. To see this, in the calculation for $435$, $h=1$ in~\eqref{eq:compactorbits}, every possible
pair uses at least one of the four roots
\[
             [01],\qquad [31012],\qquad [021],\qquad [210].
\]
For example at $0323$ the pairs are $[01],[321]$
in either order and $[31012]$ paired with itself.
The relation $y=Y_0P^{-1}z$ shows that an inversion
of $z$ in this list would make the corresponding one of
\[
        [31021],\qquad [3012],\qquad
                    [1032321],\qquad [1323210]
\]
an inversion of $y$, by applying $Y_0P^{-1}$.
The first two are impossible since
$[3012]\in\mathcal R\setminus K$ for $h=3$,
$[31021]=[3012]+\alpha_1$ and $y^{-1}\alpha_1>0$. The last two fail
$P_3$ in~\eqref{eq:compactbox}. This proves the
asserted additivity.

The image of $C_k$ vanishes since $L(k)=a+5b>N$.
Use
\[
   C_k=T_k+v^{-a}C_{w_J}
            +\sum_{u<w_J}v^{(\ell(u)-5)b} T_{0u}.
\]
After multiplying by the two outside words the second
term has degree at most $N-5b-a$ by~(3.19) of~\cite{SeriesV}
on $F$. For $2\le\ell(u)<5$ the indicated additivity
bounds each summand by $-b$. If $\ell(u)\le1$,
write $T_{0u}=C_0 T_u-v^{-a}T_u$. The canonical
indices in $C_0 T_u$ have value at least $a$ and
their coefficients have nonpositive degree, so
(3.19) of~\cite{SeriesV} gives a bound of $N-a$ after
multiplication by the outside words. The same bound
holds for the second term since $uz$ is reduced and
$\deg(\mathsf T_{z^{-1}}\mathsf T_{uz})\le N$
in the quotient. Thus the summands including their
scalar factors have degree at most
$N-a-4b\le-b$. It follows that
$\deg\mathsf T_{z^{-1}kz}\le-b$.
Again $B_w$ can be lowered to $b$, and
\[
            r+b=a+2b\le\max(5b,2a-b)\le m_L(x).
\]

This excludes~\eqref{eq:compactneed} in all cases.
Apply Theorem~\ref{th:stargram} to conclude.
\end{proof}

\subsection{Semicontinuity in spherical rank at most three}
\label{sub:sphthree}

The \emph{spherical rank} is the supremum of the sizes
of the spherical subsets of the simple set. In particular
the next theorem allows arbitrarily many simple reflections
and arbitrarily large finite pair exponents. The system
itself may have infinite order.

\begin{theorem}\label{th:sphthree}
Let $(W,S)$ have finite rank and spherical rank at most
three.
\begin{enumerate}
\item Lusztig's P1--P15 hold at every positive integral
weight. At every nonnegative ordered weight one has
{\rm(H1)--(H4)} and, with the notation of~\eqref{eq:starcut},
\begin{equation}\label{eq:sphthree}
                    \ba_L(w)=f^+(w)\qquad(w\in W).
\end{equation}
Every two-sided cell meets a finite standard parabolic.
In particular
\[
 \ba_L(W)=\bigcup_{J\ \mathrm{spherical}}\ba_{J,L}(W_J).
\]
\item Comparing the finite parabolic value forms, including
the coordinates and taking all sign images, gives
Bonnaf\'e's Conjecture~A{\rm(a)} for left, right and two-sided cells.
All three partitions refine under passage from a face to
an incident facet. The integral filtrations of
Theorem~6.3 of~\cite{SeriesIV} hold for every incidence, with at most
$c_{\rm tor}(W)$ nonzero sections.
\end{enumerate}
\end{theorem}

\begin{proof}
First take positive integral weights. Apply
Theorem~\ref{th:starreduce}. It remains to treat induced
four-vertex paths with finite edge labels and at least
one spherical consecutive triple. Orient each such path
so that its first triple is spherical.
By the triangle criterion of Section~\ref{sub:weight}
its first two labels are $3$ and one of $3,4,5$ in some
order. If the second triple is not spherical, a middle
label $3$ forces the last label to be at least $6$, and
a larger middle label forces it to be at least $4$.
For middle label $3$ use Theorems~\ref{th:path33},
\ref{th:path43} and~\ref{th:path53} according to the first
label. Otherwise use Theorem~\ref{th:path3m}.
With both triples spherical, Theorems~\ref{th:aff434}
and~\ref{th:compactpaths} cover all possibilities up to
reversal. Indeed the other paths
$3,3,3$, $3,3,4$, $3,3,5$ and $3,4,3$ would be
spherical of rank four by \cite[Ch.~2]{Humphreys}.
On $4,3,4$ the whole group is one of the allowed
parabolics, so that P4 and P12 give the equality.
This proves~\eqref{eq:sphthree} and P1--P15 for the
indicated integral weights. The intersection assertion
at these weights follows from Theorem~\ref{th:stargram}.

We now pass to zero coordinates at integral weights.
Use the positive system $(\widetilde W,\widetilde S)$
of Section~\ref{sub:zero}. It too has spherical rank at
most three. Indeed, for a spherical subset of
$\widetilde S$ the corresponding roots in the original
representation have the positive definite standard
Gram matrix of this subset. This follows from the
matrix rule there. For distinct original letters the
pairing in the finite case is the original pairing,
while for two translates of $s$ separated by one zero
letter $i$ it is
$1-2\cos^2(\pi/m_{si})=-\cos(2\pi/m_{si})$.
By \cite[Proposition~29]{Cass} the reflections of
this finite subgroup lie in a common conjugate of a
spherical standard parabolic of $W$. Write this conjugate as $uW_Fu^{-1}$. For a reflection
$r$ in it,
\[
  \operatorname{im}(1-r)\subseteq
          u\operatorname{span}\{\alpha_i:i\in F\}.
\]
Indeed the inclusion holds for the conjugated generators
and then for their products since the displayed space is
invariant. Each image is the corresponding root line.
Positive definiteness gives independence of the roots,
so their number is at most $|F|\le3$.

The positive result therefore applies on every finite
subset of $\widetilde S$, even if $\widetilde S$ is infinite.
Use \cite[Proposition~3.4]{SeriesII}. Values and
distinguished indices agree under inclusion, and each
comparison path and each product of finitely supported
elements can be tested on one finite set of generators.
This gives {\rm(H1)--(H4)} on $\widetilde W$, and hence
on $W$ by~\eqref{eq:zero}.

By Theorem~3.1 of~\cite{SeriesII} these properties now hold at
all nonnegative ordered weights. For a positive ordered
weight and a fixed word, use that theorem and
Lemma~\ref{lem:sign} on the word and all its factors
in the finitely many parabolics in~\eqref{eq:starcut}.
Retain the signs of the simple weights and all comparisons
among the exponents of the detecting products, their trace
tests and the linear entries $a+5b$. A failure of
\eqref{eq:sphthree} would give a failure at a positive
integral weight. At a zero coordinate use the positive
lexicographic refinement $(L,\mathbf 1)$ with constant
second weight one. Both this order and the order obtained
by reversing the kernel of projection to $L$ satisfy
{\rm(T)} by \cite[Theorem~4.7]{SeriesII}, on $W$ and
on all the indicated parabolics. Thus
\cite[Theorem~4.5]{SeriesII} projects every term in
the equality, including the linear entries for $\xi$.
Finite maxima commute with this projection.

At positive weights each value at each word thus comes
from a finite parabolic value, since the same is true
in the affine parabolics by the integral assertion and
finite sign tests. Use Theorem~5.1 of~\cite{SeriesIII} and
Corollary~5.6 of~\cite{SeriesIII} with the list of finite
value forms. This gives A{\rm(a)} and refinement on the
entire parameter space. The intersection assertion
also extends. A cell contains the refined cell of each
of its elements. Choose a positive lexicographic lift and
realize its facet by a positive integral weight using
Lemma~\ref{lem:sign}. The refined cell meets a spherical
standard parabolic by the integral case. The value on
that intersection is intrinsic by parabolic restriction,
which also gives the reverse inclusion of value sets.
Apply \cite[Theorem~6.3]{SeriesIV} on each incident
facet with constant two-sided partition. There is at most
one nonzero section per distinct degree of the refining
weight, hence at most $c_{\rm tor}(W)$ by
\cite[Corollary~5.7, (5.3)]{SeriesIII}, applied on the
zero set of the refining weight.

Finally, on each $4,3,4$ path, replace the intrinsic
entry in~\eqref{eq:starcut} by~\eqref{eq:aff434}.
A reduced factor of a reduced factor is again a factor,
and each marked word on that path may itself be taken
as the affine factor. This gives exactly the maximum
stated in Theorem~\ref{th:overviewVII}.
\end{proof}

\begin{corollary}\label{cor:threeforms}
Under the hypotheses of Theorem~\ref{th:sphthree}
one can construct the arrangement from the linear pieces
of the values on the irreducible spherical components.
Take one piece per component, add over the components of a
spherical subset, and use zero for the empty subset.
Compare all these sums, include the coordinates and take
all sign images. To evaluate the values themselves use
the functions before taking their pieces. At a boundary
weight project any positive generic refinement.

In rank one the values are zero and the simple weight.
In dihedral type use zero, the two simple weights $a,b$
and the weight of the longest element. For an even exponent
$2k\ge4$ also use $M+(k-1)|a-b|$, where $M=\max(a,b)$.
For $A_3$ and $H_3$ use the common weight times
$\{0,1,2,3,6\}$ and $\{0,1,2,3,5,6,15\}$ respectively.
For $B_3$ use Lemma~\ref{lem:aabthree}.
\end{corollary}
\begin{proof}
Use the rank-two formula of Section~\ref{sub:markers},
the insertion rule of Section~\ref{sub:properties}
with $\sum_i(i-1)\lambda_i$ on the five partitions
of four, and \cite[Example~5.1, arXiv~v3]{RT} in $H_3$.
For $B_3$ with weights $a,b,b$ on the path $4,3$,
use the linear forms of Lemma~\ref{lem:aabthree} on the
three open cones. Finite sign tests give the same values
at positive ordered weights in these cones. On a boundary
take a single positive generic refinement and project the
values of all the elements by
\cite[Theorem~4.5]{SeriesII}. This gives both inclusions
for the resulting set of values. In particular one obtains
$\{0,b,2b,3b,6b\}$ on $a=0$ and $\{0,a,2a,3a\}$ on $b=0$.
Direct products add the values.
Theorem~\ref{th:sphthree} proves the assertion.
\end{proof}

\begin{example}\leavevmode\label{ex:spherezero}
Consider the path $4,3,4$ at weights $(a,b,b,c)$.
At $b=0$ its two irreducible spherical triples give
$0,a,2a,3a$ and $0,c,2c,3c$. The other two triples add
the mixed values $a+c,2a+c,a+2c$. Hence the set of
values is exactly
\[
                   \{i a+j c:i,j\ge0,\ i+j\le3\}
                         \qquad (i,j\in\mathbb Z).
\]
For example, at $a=2c>0$ this set has seven members.
The two values $2a$ and $a+2c$ agree there, but this
comparison alone does not decide whether the partitions
change. That question requires the individual functions
in Theorem~6.1 of~\cite{SeriesIII}.
\end{example}

\begin{corollary}\label{cor:sphthreearbitrary}
The formula~\eqref{eq:sphthree}, the four properties,
the intersection assertion and the equality of sets
of values in Theorem~\ref{th:sphthree}{\rm(1)}
hold at nonnegative ordered weights without a bound
on $|S|$, provided the spherical rank is at most three.
\end{corollary}
\begin{proof}
Apply \cite[Proposition~3.4]{SeriesII} to the finite
subsets of $S$ at the restricted ordered weight.
For a fixed element all reduced expressions use its
finite support. Any affine factor lying on a path that
extends outside this support is already spherical,
with the same intrinsic value. The word $\xi$ uses
all four vertices of its path. Thus the maxima in
\eqref{eq:starcut} stabilize on the support, without
requiring finitely many parabolics in $W$. A two-sided
cell contains the two-sided cell of any of its members
in the parabolic on that member's support.
The finite-rank intersection result and restriction of
values give both remaining assertions.
\end{proof}


\begin{thebibliography}{99}
\raggedright
\linespread{0.96}\selectfont
\bibitem{KL}
D.~Kazhdan and G.~Lusztig, Representations of Coxeter groups and Hecke algebras, \href{https://doi.org/10.1007/BF01390031}{Invent. Math.} 53 (1979), 165--184.

\bibitem{LusztigBook}
G.~Lusztig, Hecke Algebras with Unequal Parameters, CRM Monograph Series 18, American Mathematical Society, 2003. Revised edition (2014), \arxiv{math/0208154v2}.

\bibitem{CHbound}
X.~Chen and H.~Hu, Boundedness of Lusztig's $\mathbf a$-function
for Coxeter groups of finite rank,
\href{https://doi.org/10.1007/s00222-026-01453-1}{Invent. Math.} (2026),
\arxiv{2503.06432v10}.

\bibitem{TangSharp}
Q.~Tang, Lusztig's sharp bound for Hecke algebras, \hexa{2611.00210v2} (2026).

\bibitem{EW}
B.~Elias and G.~Williamson, The Hodge theory of Soergel bimodules, \href{https://doi.org/10.4007/annals.2014.180.3.6}{Ann. of Math.} (2) 180 (2014), 1089--1136.

\bibitem{XieComplete}
X.~Xie, Conjectures P1--P15 for Coxeter groups with complete graph, \href{https://doi.org/10.1016/j.aim.2021.107565}{Adv. Math.} 379 (2021), 107565, \arxiv{1903.00078v2}.

\bibitem{GaoXie}
J.~Gao and X.~Xie, Conjectures P1--P15 for hyperbolic Coxeter groups of rank 3,
\href{https://doi.org/10.1016/j.jalgebra.2020.09.020}{J. Algebra} 567 (2021), 139--195, \arxiv{1906.09451v2}.

\bibitem{Guilhot}
J.~Guilhot, Kazhdan--Lusztig cells in affine Weyl groups of rank~2, \href{https://doi.org/10.1093/imrn/rnp243}{Int. Math. Res. Not. IMRN} (2010), 3422--3462, \arxiv{0901.1711v3}.

\bibitem{GPC}
J.~Guilhot and J.~Parkinson, Balanced representations, the asymptotic Plancherel formula, and Lusztig's conjectures for $\widetilde C_2$, \href{https://doi.org/10.5802/alco.75}{Algebr. Comb.} 2 (2019), 969--1031, \arxiv{1803.11067v2}.

\bibitem{GPG}
J.~Guilhot and J.~Parkinson, A proof of Lusztig's conjectures for affine type $G_2$ with arbitrary parameters, \href{https://doi.org/10.1112/plms.12211}{Proc. Lond. Math. Soc.} (3) 118 (2019), 1188--1244, \arxiv{1711.06551v5}.

\bibitem{TangP}
Q.~Tang, Lusztig's conjectures for $B_n$, $\widetilde B_n$, and $\widetilde C_n$, \hexa{2611.00205v3} (2026).

\bibitem{TangAff}
Q.~Tang, A proof of Lusztig's conjectures for extended affine Weyl groups, \hexa{2611.00411v4} (2026).

\bibitem{OpdamSpectral}
E.~M.~Opdam, \href{https://doi.org/10.1017/S1474748004000155}{On the spectral decomposition of affine Hecke algebras}, J.~Inst.~Math.~Jussieu 3 (2004), 531--648, \arxiv{math/0101007v4}.

\bibitem{OpdamSupport}
E.~Opdam, The central support of the Plancherel measure of an affine Hecke algebra,
\href{https://doi.org/10.17323/1609-4514-2007-7-4-723-741}{Mosc. Math. J.} 7 (2007), no.~4, 723--741, \arxiv{1310.4016v1}.

\bibitem{TangArchive}
Q.~Tang, \href{https://github.com/tqyqiqi1509/Lusztig-P1-P15/releases/tag/rounds-1-18}{Research archives for Lusztig's P1--P15 conjectures}
(2026). Round~5,
\nolinkurl{finite_amalgam_distinguished_units.md}.
Round~18, notes in \texttt{current/research} on
finite sources (\nolinkurl{finite_source_pointwise_a_lower_support.md}),
bounded sources (\nolinkurl{bounded_source_pointwise_a_lower_support.md}) and
higher targets (\nolinkurl{p3_higher_target_trace_cancellation.md}).

\bibitem{GeckInd}
M.~Geck, On the induction of Kazhdan--Lusztig cells, \href{https://doi.org/10.1112/S0024609303002236}{Bull. London Math. Soc.} 35 (2003), 608--614.

\bibitem{GeckRelative}
M.~Geck, Relative Kazhdan--Lusztig cells, \href{https://doi.org/10.1090/S1088-4165-06-00287-1}{Represent. Theory} 10 (2006), 481--524, \arxiv{math/0504216v2}.

\bibitem{SeriesII}
Y.~Zhang, Degree detection and the lowest cells of~Coxeter~groups, Paper~II in this series, revised manuscript (2026).

\bibitem{SeriesV}
Y.~Zhang, Parabolic reduction and diagonal degree tests for Lusztig's conjectures, Paper~V in this series, revised manuscript (2026).

\bibitem{SeriesVI}
Y.~Zhang, Lusztig's conjectures and cells in two-dimensional Coxeter groups, Paper~VI in this series, revised manuscript (2026).

\bibitem{BonSemi}
C.~Bonnaf\'e, Semicontinuity properties of Kazhdan--Lusztig cells, New Zealand J.~Math. 39 (2009), 171--192, \arxiv{0808.3522v2}.

\bibitem{ZS}
Y.~Zhang, Integral and Hecke-algebra semicontinuity of Kazhdan--Lusztig cells in type $B$, preprint, \hexa{2612.03882v2} (2026).

\bibitem{ZFinite}
Y.~Zhang, Integral cellular bases and wall filtrations for finite Coxeter groups, \hexa{2612.08370v1} (2026).

\bibitem{ZAffine}
Y.~Zhang, Affine cellular filtrations and sharp parameter walls, \hexa{2612.08371v1} (2026).

\bibitem{SeriesIII}
Y.~Zhang, Semicontinuity of Kazhdan--Lusztig cells for finite-rank Coxeter systems under four of Lusztig's properties, Paper~III in this series, revised manuscript (2026).

\bibitem{SeriesIV}
Y.~Zhang, Integral cell modules over parameter cones, Paper~IV in this series, revised manuscript (2026).

\bibitem{Cass}
B.~Casselman, Coxeter groups. Part I. Geometry and combinatorics, \href{https://personal.math.ubc.ca/~cass/coxeter/r.html}{University of British Columbia, online notes}.

\bibitem{BjBr}
A.~Bj\"orner and F.~Brenti, \href{https://doi.org/10.1007/3-540-27596-7}{Combinatorics of Coxeter Groups}, Graduate Texts in Mathematics 231, Springer, 2005.

\bibitem{BonDyer}
C.~Bonnaf\'e and M.~Dyer, Semidirect product decomposition of Coxeter groups, \href{https://doi.org/10.1080/00927870902980354}{Comm. Algebra} 38 (2010), 1549--1574, \arxiv{0805.4100v3}.

\bibitem{XiComplete}
N.~Xi, Lusztig's $a$-function for Coxeter groups with complete graphs, \href{https://www.math.sinica.edu.tw/bulletins/20121/2012103.pdf}{Bull. Inst. Math. Acad. Sin. (N.S.)} 7 (2012), 71--90.

\bibitem{Humphreys}
J.~E.~Humphreys, \href{https://doi.org/10.1017/CBO9780511623646}{Reflection Groups and Coxeter Groups}, Cambridge Studies in Advanced Mathematics 29, Cambridge University Press, 1990.

\bibitem{HL}
C.~Hohlweg and J.-P.~Labb\'e, On inversion sets and the weak order in Coxeter groups, \href{https://doi.org/10.1016/j.ejc.2016.01.002}{European J. Combin.} 55 (2016), 1--19, \arxiv{1502.06926v3}.

\bibitem{HLR}
C.~Hohlweg, J.-P.~Labb\'e and V.~Ripoll, Asymptotical behaviour of roots of infinite Coxeter groups, \href{https://doi.org/10.4153/CJM-2013-024-6}{Canad. J. Math.} 66 (2014), 323--353, \arxiv{1112.5415v3}.

\bibitem{BKPST}
S.~C.~Billey, M.~Konvalinka, T.~K.~Petersen, W.~Slofstra and B.~E.~Tenner, Parabolic double cosets in Coxeter groups, \href{https://doi.org/10.37236/6741}{Electron. J. Combin.} 25 (2018), no.~1, Paper 1.23.

\bibitem{Giso}
M.~Geck, On Iwahori--Hecke algebras with unequal parameters and Lusztig's isomorphism theorem, \href{https://doi.org/10.4310/PAMQ.2011.v7.n3.a5}{Pure Appl. Math. Q.} 7 (2011), 587--620, \arxiv{0711.2522v4}.

\bibitem{GeckMurphy}
M.~Geck, Kazhdan--Lusztig cells and the Murphy basis, \href{https://doi.org/10.1017/S0024611506015930}{Proc. London Math. Soc.} 93 (2006), 635--665, \arxiv{math/0504217v2}.

\bibitem{Schensted}
C.~Schensted, \href{https://doi.org/10.4153/CJM-1961-015-3}{Longest increasing and decreasing subsequences}, Canad. J. Math. 13 (1961), 179--191.

\bibitem{MMMTZ}
M.~Mackaay, V.~Mazorchuk, V.~Miemietz, D.~Tubbenhauer and X.~Zhang,
Simple transitive 2-representations of Soergel bimodules for finite Coxeter types,
\href{https://doi.org/10.1112/plms.12515}{Proc. Lond. Math. Soc.} (3) 126 (2023), 1585--1655, \arxiv{1906.11468v3}.

\bibitem{RT}
L.~Rogel and U.~Thiel, The center of the asymptotic Hecke category and unipotent character sheaves, \href{https://doi.org/10.1090/ert/714}{Represent. Theory} 30 (2026), 196--227, \arxiv{2307.07276v3}.

\bibitem{BGVogan}
C.~Bonnaf\'e and M.~Geck, Hecke algebras with unequal parameters and Vogan's left cell invariants, in \href{https://doi.org/10.1007/978-3-319-23443-4_6}{Representations of Reductive Groups}, M.~Nevins and P.~Trapa (eds.), Progr. Math. 312, Birkh\"auser, Cham, 2015, 173--187, \arxiv{1502.01661v1}.

\bibitem{ZOrder}
Y.~Zhang, The Kazhdan--Lusztig order, recursive induction and alternating paths,
\hexa{2612.03881v2} (2026).

\bibitem{Moreau}
J.-J.~Moreau, \href{https://www.numdam.org/item/BSMF_1965__93__273_0/}{Proximit\'e et dualit\'e dans un espace hilbertien}, Bull.~Soc.~Math.~France 93 (1965), 273--299.

\bibitem{BonBook}
C.~Bonnaf\'e, \href{https://doi.org/10.1007/978-3-319-70736-5}{Kazhdan--Lusztig Cells with Unequal Parameters}, Algebra and Applications~24, Springer, Cham, 2017.

\bibitem{CJ}
M.~Chlouveraki and N.~Jacon, Schur elements for the Ariki--Koike algebra and applications, \href{https://doi.org/10.1007/s10801-011-0314-4}{J. Algebraic Combin.} 35 (2012), no.~2, 291--311, \arxiv{1105.5910v1}.

\bibitem{Sol}
M.~Solleveld, Affine Hecke algebras and their representations, \href{https://doi.org/10.1016/j.indag.2021.01.005}{Indag. Math.} (N.S.) 32 (2021), 1005--1082, \arxiv{2009.03007v2}.

\bibitem{ShiOrder}
J.-Y.~Shi, The partial order on two-sided cells of certain affine Weyl groups, \href{https://doi.org/10.1006/jabr.1996.0027}{J.~Algebra} 179 (1996), 607--621.

\bibitem{ShiCounter}
J.-Y.~Shi, \href{https://doi.org/10.1016/j.jalgebra.2010.01.018}{A counter-example to a conjecture of Lusztig}, J.~Algebra 323 (2010), 2591--2598.

\bibitem{SeriesI}
Y.~Zhang, Cocenters and twisted centralizers of Hecke algebras, Paper~I in this series, revised manuscript (2026).

\bibitem{DosSantosParkinson}
F.~Dos Santos and J.~Parkinson, Cells, cacti, and the asymptotic algebra, \arxiv{2611.07439v1} (2026).
\end{thebibliography}
\end{document}